\documentclass[12pt,a4paper,oneside,reqno]{amsart}
\usepackage[margin=2.5cm,headheight=16pt,headsep=14pt,footskip=30pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,array,graphicx}
\usepackage{microtype}
\DeclareMicrotypeSet[expansion]{bodytext}{encoding=T1,family=rm*,size=normalsize}
\UseMicrotypeSet[expansion]{bodytext}
\usepackage{url,xcolor,needspace}
\usepackage[unicode,colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue,bookmarksnumbered=true]{hyperref}
\hypersetup{pdfauthor={Zhong-Peng Zhou},pdfsubject={Number theory, preprint},
pdfkeywords={Generalized Fermat equation, odd part, Frey--Hellegouarch curves, Hilbert modular forms, descent, Chabauty method},
pdftitle={Lower bounds for the odd part of z in the generalized Fermat equation x\string^r + y\string^s = z\string^p}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{computation}[theorem]{Computation}
\theoremstyle{remark}

\numberwithin{equation}{section}
\makeatletter
\renewcommand{\subsection}{\@startsection{subsection}{2}%
  {\z@}{.8\linespacing\@plus.3\linespacing}{.3\linespacing}%
  {\normalfont\bfseries\raggedright}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}%
  {\z@}{.52\linespacing\@plus.15\linespacing}{-.5em}%
  {\normalfont\itshape}}
\makeatother
\AtBeginDocument{%
  \setlength{\abovedisplayskip}{8pt plus 2pt minus 3pt}%
  \setlength{\belowdisplayskip}{8pt plus 2pt minus 3pt}%
  \setlength{\abovedisplayshortskip}{3pt plus 2pt}%
  \setlength{\belowdisplayshortskip}{6pt plus 2pt minus 2pt}}
\hypersetup{bookmarksdepth=2}
\newcommand{\sigref}[2]{\hyperref[#1]{$(#2,p)$}}
\title[The odd part of $z$ in the generalized Fermat equation]{Lower bounds for the odd part of $z$\\
in the generalized Fermat equation $x^r+y^s=z^p$}
\author{Zhong-Peng Zhou}
\date{}

\begin{document}
\begin{abstract}
We study non-trivial primitive integer solutions of $x^r+y^s=z^p$ for five pairs $(r,s)$ and primes $p\ge7$.
For $p=7$, previous work settles four of the five signatures.
For the remaining signature $(4,5,7)$, we prove that $y$ is odd and that $\max\{|y|^5,|z|^7\}>e^{124}$.
For $p\ge11$ we obtain the following bounds for the odd part $w$ of $z$, omitting $(\pm3,-2,1)$ for $(2,3,p)$.
\par\smallskip
\begingroup
\renewcommand{\labelitemi}{\textbullet}
\setlength{\leftmargini}{1.55em}
\begin{itemize}
\setlength{\itemsep}{.28\baselineskip}
\setlength{\parsep}{0pt}
\item $(2,3,p)$:\enspace $w\ge37\,487$ for $p\ge11$, and $w>10^{12}$ for $p\ge23$.
\item $(3,4,p)$:\enspace $w=|z|>10^{10}$ for $p\ge11$, and $w>10^{12}$ for $p\ge17$.
\item $(3,5,p)$:\enspace $w\ge5$ for $p\ge11$, and $w>2\cdot10^{12}$ for $11\le p\le263$.
\item $(3,7,p)$:\enspace $7\nmid v_q(w)$ for some prime $q\ge5$, and $w/3^{v_3(w)}>10^{10}$ for $p=11,13$.
\item $(4,5,p)$:\enspace $w\ge227$ for $p\ge11$, with $w\ge5001$ for $p\equiv11\pmod{20}$ and $w>1000$ for $p\equiv13\pmod{20}$.
\end{itemize}
\endgroup
\smallskip\noindent
We use the modular method and descent to treat all values of $v_2(z)$ without an a priori height bound.

\end{abstract}
\maketitle

\begingroup
\small
\tableofcontents
\endgroup

\section{Introduction}\label{sec:intro}

For integers $r,s,n\ge2$, the generalized Fermat equation of \emph{signature} $(r,s,n)$ is
\[
 x^r+y^s=z^n.
\]
We take $n=p$ with $p\ge7$ prime and study the following five signatures
\begin{equation}\label{eq:family}
 (2,3,p),\quad (3,4,p),\quad (3,5,p),\quad (3,7,p),\quad (4,5,p).
\end{equation}
An integer solution $(x,y,z)$ is \emph{primitive} if $\gcd(x,y,z)=1$ and \emph{non-trivial} if $xyz\ne0$.
The coordinates of a primitive solution are pairwise coprime, since any prime dividing two divides the third.

Each signature in \eqref{eq:family} satisfies $1/r+1/s+1/p<1$, so the theorem of Darmon and Granville~\cite[Theorem~2]{DG} gives finiteness of the primitive solutions for each fixed signature.
We allow either sign for each variable and write
\begin{equation}\label{eq:parts}
 |z|=2^a w,\qquad a=v_2(z),\qquad w>0\ \text{odd}.
\end{equation}
A lower bound for $|z|$ alone still permits arbitrarily large powers of $2$. We therefore seek lower bounds for $w$.
The difficulty is that even a single value of $w$ leaves infinitely many candidates $z=\pm2^aw$.
We treat both signs and all $a\ge0$ without assuming an upper bound on the height.

At $p=7$ there are solutions even with $|z|>1$ and $w=1$, as $71^2+(-17)^3=2^7$ shows.
We discuss this exponent separately before bounding $w$ for $p\ge11$.

\begin{theorem}\label{thm:main}
Let $p\ge7$ be prime and let $(x,y,z)$ be a non-trivial primitive integer solution of $x^r+y^s=z^p$ with one of the signatures in \eqref{eq:family}.
Omit $(\pm3,-2,1)$ for $(r,s)=(2,3)$.
\par\smallskip
\noindent\textup{(i)} If $p=7$ and $(r,s)\ne(4,5)$, then $(r,s)=(2,3)$ and $(x,y,z)$ is one of
\begin{equation}\label{eq:extra-seven}
\begin{gathered}
 (\pm71,-17,2),\quad (\pm2\,213\,459,1414,65),\\
 (\pm15\,312\,283,9262,113),\quad (\pm21\,063\,928,-76\,271,17).
\end{gathered}
\end{equation}
For $(4,5,7)$ we have $2\nmid y$ and
\begin{equation}\label{eq:div457}
 \begin{aligned}
 2\mid x &\ \Longrightarrow\ 2\cdot3\cdot11\cdot31\mid x,\\
 2\mid z &\ \Longrightarrow\ 2\cdot3\cdot11\cdot29\cdot41\cdot59\cdot71\cdot151\mid z.
 \end{aligned}
\end{equation}
Exactly one of these cases occurs. In either case
\[
 \max\{|y|^5,|z|^7\}>e^{124}.
\]
\noindent\textup{(ii)} If $p\ge11$, the following bounds hold.
\[
\begin{array}{@{}lccccc@{}}
(r,s)&(2,3)&(3,4)&(3,5)&(3,7)&(4,5)\\ \midrule
 \text{Bound}&w\ge37\,487&w>10^{10}&w\ge5&w\ge5&w\ge227
\end{array}
\]
For $(r,s)=(2,3)$ or $(3,7)$, some prime $q\ge5$ divides $w$.
For $(3,7)$ we can choose $q$ with $7\nmid v_q(w)$.
For $(2,3)$ we have $6\nmid z$, and for $(3,4)$ we have $\gcd(z,6)=1$.
Table~\ref{tab:main} gives stronger bounds for the indicated exponents.
\end{theorem}

\begin{proof}
For (i), Poonen, Schaefer and Stoll~\cite[Theorem~1.1]{PSS37} give precisely $(\pm3,-2,1)$ and the triples in \eqref{eq:extra-seven} as the non-trivial primitive solutions of $X^2+Y^3=Z^7$.
A solution of $x^3+y^4=z^7$ would give such a triple with $(X,Y,Z)=(y^2,x,z)$.
The five possible values of $|X|$ reduce to $3,7,3,11,8$ modulo $16$, whereas $y^2$ must be congruent to $0,1,4$ or $9$.

For $(3,7,7)$, writing $z^7+(-y)^7=x^3$ contradicts the theorem of Darmon, Merel and Poonen in the form of \cite[Theorem~1.6(ii)]{KL7}, since $\gcd(z,y)=1$.
For $(3,5,7)$, apply R\'o\.za\'nski~\cite[Proposition~3.1]{Roz7} to $y^5+x^3=z^7$.
That proposition allows either sign for each nonzero base and does not require the explicit $abc$ inequality used elsewhere in that paper.

For $(4,5,7)$, Proposition~\ref{prop:even} gives $2\nmid y$, so exactly one of $x,z$ is even.
Theorems~\ref{thm:div457} and~\ref{thm:box457} give \eqref{eq:div457} and the height bound, respectively.

For (ii), apply Theorems~\ref{s23:main}, \ref{s34:main}, \ref{s35:main} and~\ref{s37:main} to the first four signatures, with Proposition~\ref{s37:table} for $(3,7,p)$ when $23\le p\le89$.
For $(4,5,p)$ apply Theorem~\ref{s45:extendedbound} if $p\equiv11\pmod{20}$ and Theorem~\ref{s45:main} otherwise.
\end{proof}

\begin{table}[!ht]
\centering
\caption{Bounds by exponent in Theorem~\ref{thm:main}\textup{(ii)}.}\label{tab:main}
\small
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}llp{.59\linewidth}@{}}
\toprule
Signature & Exponent & Conclusion\\
\midrule
\sigref{s23:main}{2,3} & $p=11$ & $w\ge37\,487$ and $|z|\ge281\,901$\\
 & $p=13$ & $w\ge10\,950\,407$ and $2\nmid z$\\
 & $p=17$ & $w\ge30\,401\,149$, $|z|\ge60\,802\,298$ and $3\nmid z$\\
 & & If $z$ is odd, then $w>10^8$.\\
 & $p=19$ & $w>10^8$\\
 & $p\ge23$ & $w>10^{12}$, with $\gcd(z,6)=1$ if $p=23$\\
\midrule
\sigref{s34:main}{3,4} & $p=11,13$ & $|z|=w>10^{10}$\\
 & $p\ge17$ & $w>10^{12}$\\
\midrule
\sigref{s35:main}{3,5} & $11\le p\le263$ & $w>2\cdot10^{12}$\\
\midrule
\sigref{s37:main}{3,7} & $p=11,13$ & $w/3^{v_3(w)}>10^{10}$\\
 & $p=17,19$ & $w>10^6$\\
 & $23\le p\le89$ & $w>B_p$ with $B_p$ as in Proposition~\ref{s37:table}\\
\midrule
\sigref{s45:extendedbound}{4,5} & $p\equiv11\pmod{20}$ & $w\ge5001$\\
 & $p\equiv13\pmod{20}$ & $w>1000$\\
\bottomrule
\end{tabular}
\end{table}

\subsection{The bounds and the exceptional solutions}
For $(2,3,11)$ the candidates left by the sieve and descent in Section~\ref{s23:section} illustrate why we give separate bounds for $w$ and $|z|$.
The least $w$ occurs for $z=2^{10+12k}\cdot37\,487$ with $k\ge0$, and the least $|z|$ for $z=281\,901$.
The calculation does not show that either minimum is attained by a solution.

In a separate paper~\cite[Theorem~1.1]{Zhou13}, we prove that the only non-trivial primitive integer solutions of $x^2+y^3=z^{13}$ are $(\pm3,-2,1)$.
This also rules out $(3,4,13)$, since a non-trivial primitive solution of $x^3+y^4=z^{13}$ would give such a solution $(y^2,x,z)$ with $y^2=\pm3$.
We prove the bounds in Table~\ref{tab:main} for both signatures without using this classification.

For $(2,3,17)$, Theorem~\ref{thm:main} gives $w>10^8$ if $z$ is odd and $|z|>1$.
If $x=u^2$, we can apply the $(3,4,17)$ case to $y^3+u^4=z^{17}$ and deduce both that $z$ is odd and that $w>10^{12}$.

Unless otherwise indicated, solutions are non-trivial and primitive.
We normalize $v_q$ by $v_q(q)=1$ for each rational prime $q$.
The following lemma explains why we single out $(\pm3,-2,1)$ in Theorem~\ref{thm:main}.

\begin{lemma}\label{lem:units}
Among the five signatures in \eqref{eq:family}, the only solutions with $\min\{|x|,|y|,|z|\}=1$ are $(\pm3,-2,1)$ for $(r,s)=(2,3)$.
\end{lemma}
\begin{proof}
If two coordinates are units, the remaining term has absolute value $0$ or $2$, which is impossible.
If exactly one coordinate is a unit, the two numbers greater than one among $|x|^r,|y|^s,|z|^p$ are consecutive.
By Mih\u{a}ilescu's theorem \cite{Mih34} they are $8=2^3$ and $9=3^2$.
Thus $r=2$, $s=3$ and $x^2=9$, so $y=-2$ and $z=1$.
\end{proof}
In the proofs for $p\ge11$ we omit these two solutions.

\subsection{Outline of the proofs}

Section~\ref{sec:seven} treats $(4,5,7)$. A non-trivial primitive solution $(x,y,z)$ would give one of signature $(2,5,7)$, namely $(x^2,y,z)$.
Jaswal~\cite[Theorem~1.2]{Jaswal257} excludes the latter signature assuming that the octic algebra attached to each solution is isomorphic to the field $L_8$ specified by Putz~\cite[Theorem~4.33]{Putz}.

Putz deduces this classification from \cite[Theorem~4.32]{Putz}, which uses the enumeration of octic fields in \cite[Theorem~3.44]{Putz}.
In checking the public code for this enumeration, we found a sign error in the bound for the linear coefficient of the defining polynomial.\footnote{For $T^8+a_1T^7+\cdots+a_8$, let $s_j$ be the $j$th power sum of the roots and put $S=\sum_{i=1}^6a_i s_{7-i}$. Newton's identity gives $s_7=-7a_7-S$, so $|s_7|\le B$ requires $|7a_7+S|\le B$. The degree-eight branch in the \href{https://github.com/CPutz/hunter_search/blob/1c2e95d1e551f8d3b4e0d2b763021ce610125a56/src/bounds.cpp\#L278-L289}{revision of \texttt{hunter\_search} examined here} (\texttt{src/bounds.cpp}, lines~278--289) instead uses $|7a_7-S|\le B$. We do not know whether this revision was used for the original computation.}
We could not verify the completeness of the enumeration from this code. Since different polynomials can define the same field, the sign error alone does not show that any field was missed.

For $(4,5,7)$ we avoid this classification by proving directly the only assertion of \cite[Corollary~4.35]{Putz} that we need, namely that $y$ is odd.
If $y$ were even, the fibre of Putz's octic cover would have local degrees three and five at $2$.
In Appendix~\ref{app:octic} we first rule out a cubic factor. For the resulting octic field, the ramification conditions leave just four possible discriminants.
We treat these four cases directly to prove Proposition~\ref{prop:even}.

Each divisibility in \eqref{eq:div457} uses only the equation, primitivity and the indicated parity of $x$ or $z$.
A fivefold cover relates the $5$-torsion of an elliptic curve to a genus-two Jacobian with real multiplication.
This gives modularity, after which we work modulo $7$.
The reduction at $2$ determines two different levels. In the local trace calculations of Section~\ref{sec:457hecke}, the fourth power in the original equation allows us to restrict the first coordinate of the $(2,5,7)$ solution to squares modulo each auxiliary prime.
When $x$ is even, the traces at auxiliary primes force three odd primes to divide $x$.
When $z$ is even, the traces at $11$ rule out absolute irreducibility and a ray class character then determines seven odd prime divisors of $z$.

For even $z$ the divisibility alone makes $|z|$ large enough.
For even $x$ we have $y^5\equiv z^7\pmod{2\,046^4}$, where $2\,046=3\cdot682$.
Since $682^4$ already exceeds the length of the interval for $y$ in Section~\ref{sec:box457}, each root modulo $682^4$ gives at most one candidate there.
We can thus reserve the factor $3^4$ for the final test.

We now outline the arguments for $p\ge11$. For $x^2+y^3=z^p$, Section~\ref{s23:section} recovers the seven elliptic curves $E$ listed by Freitas, Naskr\k{e}cki and Stoll~\cite[Lemma~2.3]{FNS34}.
Each solution gives an isomorphism $F_d[p]\simeq E[p]$, where $F_d$ is a quadratic twist of the Frey--Hellegouarch curve.
The same $E$ and $d$ must work at every auxiliary prime, although the residues of $x,y$ may vary.
A change of variables by powers of $2$ shows that, for $a>0$, the tests at odd primes depend on $a$ only modulo $12$.
We treat $a=0$ separately.
For $p\ge23$ a cubic descent eliminates the four families with $w\le10^{12}$ left by the local tests.

For $x^3+y^4=z^p$ we apply this comparison to $(y^2,x,z)$.
Changing the signs of $d$ and the first coordinate together preserves the curve but would replace the square $y^2$ by $-y^2$.
If $2\mid z$, then $y^2\equiv1\pmod8$ forces $d=1$ and $E=\texttt{54a1}$ in Lemma~\ref{s23:signed}, contradicting the trace comparison at $7$ in Section~\ref{s34:section}.

For $x^3+y^s=z^p$ with $s=5,7$, put $t=-y^s/x^3$, so that $1-t=z^p/x^3$.
We use two models of Pacetti and Villagra Torcomian, the genus-two curve~\cite[\S7.1, (32)]{PVT35} for $s=5$ and the cyclic cover~\cite[\S2, (7)]{PVT35} of degree $21$ for $s=7$.
Their Jacobians yield an abelian surface in Section~\ref{s35:section} and an abelian threefold in Section~\ref{s37:section}, each with real multiplication by the maximal real subfield of $\mathbb Q(\zeta_s)$.
In both cases we prove modularity using $E_t[s]$, where $E_t$ is the elliptic curve in Lemma~\ref{lem:auxiliary}.
In the reducible case, a totally positive unit in each field lets us choose a constituent unramified above $p$ by Lemma~\ref{lem:unitdigits}.
Its values at split primes determine which of these primes must divide $w$. For $s=7$, five primes suffice for all $p\ge11$.
In the absolutely irreducible case Section~\ref{sec:common} allows us to impose all the trace conditions on a common Hecke eigenvector.

For $(3,7,p)$ the assertion about prime divisors of $w$ follows from a separate argument over $\mathbb Q$.
In Lemma~\ref{s37:outside} we study the $7$-torsion of an elliptic curve with a rational point of order three.
In the level $54$ case the associated $3$-isogeny lets us choose a comparison reversing the Weil pairing.
This reduces the problem to a single twist of the Klein quartic whose rational points were determined by Poonen, Schaefer and Stoll~\cite[\S12.3.9]{PSS37}.
The same lemma gives the rational points on $X^7+Y^3=2$ in Proposition~\ref{s37:points}.
Appendix~\ref{s37:rankappendix} gives an independent proof by descent and $2$-adic integration and shows that the Jacobian has rank two over $\mathbb Q$.
The bounds in Theorem~\ref{thm:main} do not require the appendix.

In Section~\ref{s45:section} we write $z^p=t^{20}n$, where $n=\pm2^jw^\rho$ takes only finitely many values for each $w$ as $a$ and $p$ vary.
When $z$ is neither a square nor a fifth power we obtain two norm equations, one in a quadratic field and one in a quintic field.
Proposition~\ref{s45:trivial} treats the trivial fifth-power class in the quadratic field and squares with odd $y$ by the same pair of polynomial identities.
The same classes modulo fifth powers in the quadratic field and fourth powers in the quintic field must satisfy the local conditions at every auxiliary prime.
The local tests depend on the signed triple $(\pm w,\rho,j)$, with $\rho$ determined by $p\bmod20$.
Computation~\ref{s45:computation} treats the seven columns with $\rho\ne11$, and Computation~\ref{s45:extended} treats the entire column $\rho=11$.
Together they show that $w\le225$ forces $p\equiv1\pmod{20}$ and $z\in\{-31,13,17,33,113\}$.
Proposition~\ref{s45:curves} excludes these five values independently of the sieve, using genus-two curves for $z=33,113$.
The columns $\rho=13$ and $11$ cover both signs through $w=999$ and $4999$, respectively.
The resulting bounds hold for the entire residue classes of $13$ and $11$ modulo $20$.

\subsection{Finite searches and computational material}\label{sec:intervals}
For a fixed signature with $p\ge11$, any upper bound for $|z|$ is also an upper bound for $w$.
Together with the lower bound in Theorem~\ref{thm:main}, it restricts the search to the odd integers $w$ in the resulting interval.
If this interval contains no odd integer, the signature admits no non-trivial primitive solution other than the exceptions stated in the theorem.

\paragraph{Enumeration in a finite interval.}
In several proofs we need all integers $n\in[L,U]$ passing a list of congruence tests. Group some of the tests into two sets with coprime positive moduli $m_1,m_2$.
For each allowed class modulo $m_1$, let $n_0$ be its least member at least $L$.
For each allowed $v\bmod m_2$, take all
\[
 n=n_0+m_1 j,\qquad 0\le j\le (U-n_0)/m_1,\qquad
 j\equiv m_1^{-1}(v-n_0)\pmod{m_2}.
\]
Each admissible integer determines $n_0$, $v$ and $j$ uniquely, so it occurs once and we can test the remaining conditions directly.
Both endpoints are included, even when the interval contains negative integers.

\smallskip\noindent\textbf{Programs and data.}
The programs and their outputs are available in the accompanying GitHub repository~\cite{ZhouCode}.
The \texttt{README} lists the checks by result.
In \texttt{computations}, see \texttt{seven} and \texttt{octic} for Appendix~\ref{app:octic}, and \texttt{divisibility457} and \texttt{box457} for \eqref{eq:div457} and the height bound, respectively.
The archives for Sections~\ref{s23:section}, \ref{s34:section}, \ref{s35:section} and~\ref{s37:section} are in \texttt{sections-2-6}.
For Section~\ref{s45:section} we supply \texttt{extra45.py} and PARI/GP~\cite{odd45-PARI} scripts and transcripts.
After accounting for $16\,236$ duplicates, \texttt{grid/check.py} verifies that the $50\,928$ triples in Computation~\ref{s45:computation} and the $110\,000$ in Computation~\ref{s45:extended} form disjoint sets.
In the latter, quadratic characters settle $12\,796$ cases without computing quintic class groups.

\smallskip\noindent\textbf{Use of AI.}
The author set the goal of proving lower bounds for the odd part of $z$ without an a priori height bound.
The proofs were developed in discussions with generative AI, during which the author suggested approaches, questioned individual steps, and asked for alternative arguments.
Generative AI drafted and revised the entire manuscript, including the proofs, and wrote all the accompanying code.
\Needspace{12\baselineskip}
\section{The signature \texorpdfstring{$(4,5,7)$}{(4,5,7)}}\label{sec:seven}
Let $(x,y,z)$ be a non-trivial primitive integer solution of $x^4+y^5=z^7$.
Exactly one coordinate is even, by primitivity and reduction modulo $2$.
We show that this coordinate is either $x$ or $z$ and find a divisor in each case.
For even $z$ the divisor alone gives the height bound. For even $x$ we use the resulting congruence between $y^5$ and $z^7$ in Section~\ref{sec:box457}.

\subsection{The even coordinate and the genus-two curve}\label{sec:457}
To rule out even $y$, we use the fact that $(X,Y,Z)=(y,x^2,z)$ satisfies $X^5+Y^2=Z^7$.
Following Putz~\cite[Chapter~4]{Putz}, attach to it the octic algebra
\begin{equation}\label{eq:fibre}
\begin{aligned}
 \eta&=y^5/z^7,\qquad 1-\eta=x^4/z^7,\qquad A_\eta=\mathbb Q[T]/(f_\eta),\\
 \psi(T)&=25T^3+20T^2+14T+14,\qquad g(T)=10T^4+4T^3+2T^2+2T-1,\\
 f_t(T)&=4T^5\psi(T)-t(4T-1)=g(T)^2-(1-t)(1-4T).
\end{aligned}
\end{equation}
Here $\eta\ne0,1$. The discriminant of $f_t$ is $-2^{28}5^{12}7^7 t^4(t-1)^4$, so $A_\eta$ is an \'etale algebra of dimension eight.

\begin{proposition}\label{prop:even}
For any non-trivial primitive integer solution of $x^4+y^5=z^7$, the integer $y$ is odd.
\end{proposition}
\begin{proof}
Suppose that $y$ is even. We give the details of the following argument in Appendix~\ref{app:octic}.
Since $z$ is odd, $v_2(\eta)=5v_2(y)>0$. For every such valuation the Newton polygon of $f_\eta$ at $2$ has sides of widths five and three, with slopes of respective denominators five and three.
Thus $f_\eta$ has exactly two irreducible factors over $\mathbb Q_2$, of degrees five and three.
A factorization over $\mathbb Q$ would therefore give a cubic factor.
Section~\ref{app:even} excludes this factor by associating a point on an elliptic curve to each of the three pairs of its roots.
Thus $A_\eta$ is a field, and the same two local degrees rule out proper intermediate fields.
Section~\ref{app:even-disc} restricts its discriminant to
$-2^6 5^b7^c$ with $b\in\{4,6\}$ and $c\in\{5,7\}$.
For each of the four possibilities, Section~\ref{app:even-search} enumerates polynomials of bounded coefficients, one of which would have to generate the field.
None satisfies all the necessary conditions.
\end{proof}

We now prove the two divisibilities in \eqref{eq:div457}. Each proof uses only the equation, primitivity and the indicated parity.

\begin{theorem}\label{thm:div457}
Let $x,y,z$ be pairwise coprime nonzero integers with $x^4+y^5=z^7$.
If $x$ is even, then $2\,046\mid x$. If $z$ is even, then $49\,637\,865\,486\mid z$.
\end{theorem}

Both cases use the same genus-two curve. Its reduction at $2$ gives different restrictions on the Hecke eigenvalues, depending on which coordinate is even. For even $z$ the argument allows every $v_2(z)\ge1$.
For the modularity and level arguments we use the general lemmas proved in Section~\ref{sec:common}. They allow us to impose the trace conditions at all auxiliary primes on a single eigenvector whenever the residual representation is absolutely irreducible.

Write $a=x^2$, $b=y$, $d=a^2+b^5=z^7$ and put
\[
 K=\mathbb Q(\sqrt5),\quad \phi=(1+\sqrt5)/2,\quad
 \mathfrak r=(\sqrt5),\quad \mathcal O=\mathbb Z[\phi].
\]
Let $\chi$ be the quadratic character of $K(\zeta_5)/K$.
Write $G_L$ for the absolute Galois group of a field $L$ and $q_v$ for the residue field size at a finite place $v$.
Use $\chi_\ell$ for the $\ell$-adic cyclotomic character and $\kappa_m$ for the quadratic character of $\sqrt m$.
We use covariant Tate modules and arithmetic Frobenius.
Our curve and its Jacobian are
\[
 F(U)=U^5+5bU^3+5b^2U+2a,\qquad C:\ V^2=-F(U),\qquad J=\operatorname{Jac}(C).
\]
The discriminant of $F$ is $2^4 5^5 d^2$.
This is the case $r=5$ of the family in \cite[\S3]{CGKV457}, up to a quadratic twist.
We give the torsion comparison directly to keep track of the twist and of the action of $\mathcal O$.

\paragraph{The two quotients.}
On the smooth projective model $H$ of $V^2=-(T^5-b^5/T^5+2a)$ consider
\[
 \sigma(T)=\zeta_5 T,\qquad \tau(T)=-b/T,
\]
both fixing $V$. The quotient $\pi:H\to C$ by $\tau$ has $U=T-b/T$.
The quotient $f:H\to D$ by $\sigma$ has $S=T^5$, $W=SV$ and
\[
 D:\quad W^2=-S(S^2+2aS-b^5).
\]
The divisor of $S$ on $D$ is $2P-2O$ for $P=(0,0)$ and the point at infinity $O$.
Thus the fivefold cover is connected and totally ramified just over $P,O$, giving $g(H)=5$.
The full quotient has coordinate $V$ and genus zero.

\begin{lemma}\label{lem:457five}
The Jacobian $J$ has real multiplication by $\mathcal O$ over $K$.
Its two-dimensional components have cyclotomic determinant. For
\[
 E:\quad Y^2=X^3-2aX^2+dX
\]
there is an isomorphism of $G_K$-modules
\[
 J[\mathfrak r]\simeq D[5]\otimes\chi\simeq E[5]\otimes\kappa_{-2}\chi .
\]
\end{lemma}
\begin{proof}
Let automorphisms act by pushforward and put $\theta=\pi_*\sigma\pi^*$.
Since $\pi^*\pi_*=1+\tau$ and $\tau\sigma\tau=\sigma^{-1}$, we have
$\pi^*\theta=(\sigma+\sigma^{-1})\pi^*$.
The norm for the full quotient kills $\pi^*J$, so $1+\sigma+\cdots+\sigma^4$ kills it too, by cancelling a factor of two in the torsion-free group of homomorphisms.
Hence $\theta^2+\theta=1$. The Rosati adjoint replaces $\sigma$ by $\sigma^{-1}$ and fixes $\theta$.
The group $G_K$ fixes $\theta$, whereas the other coset sends it to $-1-\theta$.
Thus its two eigenspaces on the rational Tate module over a splitting field have equal dimension two.
They are orthogonal under the polarization, so each has cyclotomic determinant.
The integral modules at the primes of $\mathcal O$ are torsion-free and hence free of rank two.
In particular multiplication by $\sqrt5$ identifies $T_5J/\sqrt5 T_5J$ with $J[\mathfrak r]\subset J[5]$.

First we show that $f^*:D[5]\to\operatorname{Jac}(H)[5]$ is injective.
Work over an algebraic closure and suppose $f^*B=\operatorname{div}(h)$.
Then $\sigma^*h/h$ is constant, so $h=T^j f^*h_0$ with $0\le j<5$.
At the point above $P$ the order of $T$ is two, forcing $5\mid2j$. Thus $j=0$ and $B$ is principal.
By duality under the Weil pairings, $f_*$ is surjective on five-torsion.
On $M=\operatorname{Jac}(H)[5]$ put $u=\sigma-1$. Then
\[
 u^5=0,\qquad u^4=1+\sigma+\cdots+\sigma^4=f^*f_*.
\]
As $\dim M=10$ and $\dim u^4 M=2$, there are exactly two Jordan blocks of length five. In particular $\ker u=f^*D[5]$.
The involution induced by $\tau$ on $D$ has quotient of genus zero, so $\tau$ acts by $-1$ on this kernel.

On $L=\pi^*J[\mathfrak r]$ we have $\tau=1$ and $\sigma+\sigma^{-1}=2$, since $2\theta+1=\pm\sqrt5$.
Hence $u^2L=0$ and $L\cap\ker u=0$.
As $\pi_*\pi^*=2$, the space $L$ has dimension two, so $u:L\to f^*D[5]$ is an isomorphism.
For $g\in G_K$ the conjugate of $\sigma$ is $\sigma^{\chi(g)}$ and $(\sigma^{-1}-1)|_L=-u|_L$.
This gives the twist by $\chi$.
On putting $X=-S$, the quotient of $D$ by $\langle P\rangle$ has equation
$W^2=X^3+4aX^2+4dX$. This is the $-2$ twist of $E$, and the isogeny has degree prime to five.
\end{proof}

\subsection{The two local representations at \texorpdfstring{$2$}{2}}\label{sec:457two}

Take $\delta=-2$ if $x$ is even and $b\equiv3\bmod4$, and $\delta=1$ otherwise.
This choice makes the conductor of $J^\delta$ constant for even $x$.

\begin{lemma}\label{lem:457x}
Suppose $2\mid x$. Inertia at $2$ acts absolutely irreducibly on $E[5]$ over $\mathbb F_5$ and on $J^\delta[7]$ over $\mathbb F_{49}$.
Each two-dimensional $7$-adic component of $J^\delta$ over $K_{(2)}$ has conductor exponent $5$ and root number $+1$.
\end{lemma}
\begin{proof}
Here $4\mid a$ and $b,d$ are odd. Both $E$ and $D$ have the form
\[
 F_c:\quad Y^2=X^3-2aX^2+cX,\qquad c=d\ \text{or}\ -b^5 .
\]
For odd $c$ the invariants $\Delta=64c^2(a^2-c)$ and $c_4=16(4a^2-3c)$ give $v_2(\Delta)=v_2(j)=6$.
After good reduction the special fibre is supersingular.

For $c\equiv1\bmod4$ the $3$-division polynomial
$3X^4-8aX^3+6cX^2-c^2$ at $X=1+t$ has coefficient valuations $3,3,\ge3,2,0$ in ascending order.
All four roots in $t$ have valuation $3/4$, giving irreducibility over the maximal unramified extension.
For $c\equiv3\bmod4$, quotienting by $(0,0)$ gives the $-2$ twist of $F_{a^2-c}$. This reduces the projective action to the preceding case.

Inertia has determinant one on $F_c[3]$. Its image on the four lines is a transitive subgroup of $A_4$ and contains the Klein four group.
The inverse image of the four group in $\mathrm{SL}_2(\mathbb F_3)$ is $Q_8$, no proper subgroup of which maps onto the four group.
Thus an inertia commutator acts by $-I$.
The origin-preserving automorphism group of the good special fibre acts faithfully on its $3$-torsion, since it acts faithfully on the Tate module and the principal congruence subgroup at $3$ is torsion-free.
Consequently this commutator acts as $[-1]$ on the special fibre, hence as $-I$ also on the $5$- and $7$-torsion and the rational $7$-adic Tate module.
A commutator acts trivially on any invariant line, proving irreducibility for $F_c$ and its quadratic twists.

For $c\equiv3\bmod4$ the change $X=1+t$, $Y=Y'+t$ gives
\[
 a_1=2,\quad a_2=2-2a,\quad a_3=0,\quad
 a_4=3-4a+c,\quad a_6=1-2a+c .
\]
Here $4\mid a_6$, $v_2(a_4)=1$ and $v_2(b_8)=2$.
The model is minimal since $v_2(\Delta)<12$. Tate's algorithm gives type III and conductor exponent $6-1=5$.
For $c\equiv1\bmod4$ the $-2$ twist is isogenous to $F_{a^2-c}$.
Thus $D^\delta$ always has exponent five.

We next explain the sign contributed by the cover $H\to D$.
Take a finite Galois extension containing $\mu_5$ and $D[3]$ over which $D$ has good reduction.
On the good model $P$ and $O$ meet since the special fibre is supersingular.
A nonzero $3$-torsion section misses this point and has $\bar S=1$ by the division polynomial modulo $2$.
It follows that $S$ has no vertical divisor. On the special fibre the horizontal contributions cancel, so $\bar S$ is constant and equals $1$.
Blow up the intersection of the two sections until they separate.
Each blowup reduces their intersection multiplicity by one and adds vertical multiplicity $2-2=0$.
The reduction of $S$ on every component except the last is constant, with value $1$ by agreement at the nodes.
On the last component its divisor is twice the difference of two distinct points.

Normalize in $T^5=S$. The cover is \'etale at the nodes.
At either branch section its strict local form, after inverting $T$ if needed, is $v^5=u^2$, with normalization $u=w^5,v=w^2$.
Thus the last component lifts to a rational component joining five disjoint copies of the rest of the chain.
The graph is a tree and the only components of positive genus are five copies of the elliptic special fibre. The rational components have valency two or five.
The involution on $D$ is a translation composed with an automorphism fixing the origin. It extends over the good model and preserves the successive centres, so the construction is equivariant.

By \cite[Theorems~1.5 and 4.4]{DDM457}, with labels $\bar T=\bar\zeta_5^i$, we have
\[
 T_7\operatorname{Jac}(H)\simeq T_7D\otimes_{\mathbb Z_7}\mathbb Z_7[\mathbb Z/5],
 \qquad \tau(v\otimes e_i)=-v\otimes e_{-i}.
\]
Indeed $\tau$ acts by $-1$ on $\operatorname{Jac}(D)$ and by inversion on the labels.
The $\tau$-fixed part is $T_7J$ since $\pi_*\pi^*=2$.
The two differences $e_i-e_{-i}$ for $i=1,2$ are fixed by inertia and negated by Frobenius over $K_{(2)}$, since $4\equiv-1\bmod5$.
Thus the commutator above acts by $-I$ on $J^\delta[7]$, and each two-dimensional component is isomorphic to $V_7(D^\delta)|_{G_{K_{(2)}}}\otimes\nu$ after extending coefficients, where $\nu$ is unramified quadratic.
Here we use absolute irreducibility on inertia.

Over the unramified extensions of $\mathbb Q_2$ of degrees two and four, $D^\delta$ has root number $(-1)^5=-1$ by \cite[Corollary~4.6]{Ces457}.
For an additive character of conductor zero the unramified induction constant is one. Inducing the trivial character from the fourth-degree field to $K_{(2)}$ gives $1\oplus\nu$, so the root number after twisting by $\nu$ is $(-1)/(-1)=+1$.
Dualizing the elliptic representation changes it by a norm power and leaves this sign unchanged.
\end{proof}

\begin{lemma}\label{lem:457z}
If $2\mid z$, each two-dimensional $7$-adic component of $J$ has unramified Weil part and monodromy of rank one at $(2)$. Its conductor exponent there is one.
\end{lemma}
\begin{proof}
Now $x,b$ are odd and $m=v_2(d)\ge7$.
Set $S=4r-a$ and $W=4(xr+2s)$ in $D$ to obtain
\[
 s^2+xrs=-r^3+(4r-a)d/64.
\]
Writing $R=-r$ gives a Weierstrass equation with $a_1=-x$, $a_2=a_3=0$, $a_4=-d/16$ and $a_6=-ad/64$.
Its invariants are $c_4=x^4+3d$ and $\Delta=b^{10}d/64$.
We continue to use the original coordinates $r,s$.
This is a minimal model with split multiplicative reduction.
The node has thickness $m-6$ and distinct tangents $s=0,s=r$.
Indeed the Hessian at the origin has unit determinant, so the critical point lifts with both coordinates in $2^{m-4}\mathbb Z_2$.
The critical value has valuation $m-6$ since the constant term does.
After translation, the two distinct linear factors of the quadratic term lift and give coordinates $A,B$.
Higher homogeneous terms can be eliminated successively by replacing $A,B$ by $A+P,B+Q$, since each is a sum $AQ+BP$.

At infinity $h=-r/s$ is a parameter and $h^2r$ has value $-1$ there.
The section $P$ has $h=2/x$. Blowing up the smooth closed point $(2,h)$ separates $P$ and $O$.
On the old component $\bar S=1$, and on the exceptional component $h=2k$ gives $\bar S=(k+1)^2/k^2$.
Neither component has a vertical zero or pole. The model is normal (the only possible singularity is an isolated hypersurface singularity), so $S$ is a unit at both nodes.

After adjoining $\mu_5$ by an unramified extension, the normalization in $T^5=S$ therefore gives five copies of the old nodal component, each with its own loop.
The exceptional component lifts to a connected rational curve, totally ramified at the two sections as in Lemma~\ref{lem:457x}.
It connects the five copies. Resolving thick nodes subdivides edges without changing the graph homology.
All components have geometric genus zero and the graph has five independent cycles.
By \cite[Theorem~1.5 and Corollary~1.6]{DDM457} inertia is unipotent and monodromy $N$ has rank five on $V_7\operatorname{Jac}(H)$.
Thus $\ker N=\operatorname{im}N$. The projector $\pi^*\pi_*/2$ commutes with $N$, so the same equality holds on $V_7J$.
Its rank there is two over $\mathbb Q_7$ and one over $K_{(7)}$ since $7$ is inert.
This proves the assertion in characteristic zero, regardless of whether inertia becomes trivial on reduction modulo $7$.
\end{proof}

\subsection{Modularity for the two parities}\label{sec:457mod}

For even $x$ Lemma~\ref{lem:457x} supplies the residual irreducibility at $5$.
For even $z$ we prove irreducibility by ruling out rational $5$-isogenies.

\begin{lemma}\label{lem:457iso}
If $2\mid z$, the curve $E$ has no rational cyclic $5$-isogeny.
\end{lemma}
\begin{proof}
We show that a rational $5$-isogeny would give a rational point of order ten on a suitable curve.
Parametrizing this curve together with the point will give two coprime integers whose squares sum to a square and whose odd parts are seventh powers.
Factoring a difference of squares will then put us in the range of Ribet's theorem.

\smallskip\noindent\emph{A curve with rational torsion.}
Suppose that $E$ has a rational cyclic $5$-isogeny.
Quadratic twisting preserves the existence of a Galois-stable line in the $5$-torsion.
We twist by $-1/2$ to obtain
\[
 E_*:\quad Y^2=X^3+x^2X^2+(z^7/4)X .
\]
The point $T_*=(0,0)$ has order two.
The advantage of this twist is that it is semistable even at $2$.
Indeed, setting $X=4\xi$ and $Y=8\eta+4x\xi$ gives the integral model
\[
 \eta^2+x\xi\eta=\xi^3+(z^7/64)\xi,\qquad
 c_4=x^4-3z^7/4,\qquad \Delta=-y^5z^{14}/2^{12}.
\]
At each prime dividing $z$, including $2$, the invariant $c_4$ is a unit.
For each prime $\ell\mid y$ we have $\ell\ne2$ and $c_4\equiv x^4/4\not\equiv0\pmod\ell$.

Let $\psi$ be the character on a stable line $H\subset E_*[5]$ and let $\omega$ be the mod~$5$ cyclotomic character.
By \cite[Propositions~2.11 and~2.12]{DDT34}, $\psi$ is unramified away from $5$ and its restriction to inertia at $5$ is either $1$ or $\omega|_{I_5}$.
Indeed, supersingular reduction at $5$ would give a locally irreducible representation, while ordinary and multiplicative reduction give these two inertia characters.
Thus one of $\psi,\psi\omega^{-1}$ is unramified at every finite prime and hence trivial by Minkowski's discriminant bound.

If $\psi=1$, take $E_0=E_*$, $T=T_*$ and a generator $P$ of $H$.
If $\psi=\omega$, let $\varphi:E_*\to E_0=E_*/H$ be the quotient and set $T=\varphi(T_*)$.
The Weil pairing gives $\det E_*[5]=\omega$, so $\varphi(E_*[5])$ has trivial character.
Take a generator $P$ of this group, which is the kernel of the dual isogeny.
As the degree of $\varphi$ is odd, $T$ still has order two.
In both cases $P+T$ is a rational point of order ten.
Write $E_1=E_0/\langle P\rangle$ and mark it by the image of $T$.
Then $(E_*,T_*)$ is isomorphic over $\mathbb Q$ to one of these two marked curves, since $\widehat\varphi\circ\varphi=[5]$ fixes $T_*$ in the second case.

\smallskip\noindent\emph{Equations for the two curves.}
Put $E_0$ in Tate normal form
\[
 V^2+(1-t)UV-tV=U^3-tU^2,\qquad P=(0,0).
\]
To see this, move $P$ to $(0,0)$ and make its tangent $V=0$, which is possible since $2P\ne O$.
The coefficients of $V$ and $U^2$ are nonzero by smoothness and $3P\ne O$, respectively.
Scale them to the same value $-t$, and write the coefficient of $UV$ as $1-c$.
Then $2P=(t,tc)$ and the line $V=cU$ gives $U(3P)=c$.
Since $3P=-2P$, we have $c=t$.

Completing the square shows that $r=U(T)$ satisfies
\[
 (r+1)^2t^2-2r(3r+1)t+r^2(4r+1)=0.
\]
For $r\ne-1$ the discriminant in $t$ is $-16r^5$, and $r\ne0$ since $t\ne0$.
Thus $r=-s^2$ with $s\in\mathbb Q$, and the quadratic formula allows us to choose the sign of $s$ so that
\[
 t=\frac{s^2(2s-1)}{(s-1)^2}.
\]
For $r=-1$ the equation is linear and gives $t=-3/4$, corresponding to $s=-1$.
Write $s=j/(j-k)$ with coprime integers $j,k$.
Then $t=j^2(j+k)/(k^2(j-k))$, so $jk(j-k)(j+k)\ne0$.
Put
\[
 m=jk,\qquad n=j^2-k^2,\qquad S=j^2+k^2,\qquad G=n-m,\qquad W=n+4m .
\]
In particular $(m,n)=1$ and $S^2=n^2+4m^2$.

For $i=0,1$ use models $Y^2=X^3+A_iX^2+B_iX$ with the marked point at $(0,0)$.
The coefficient $B_i$ will determine the odd parts of $j$ and $k$, while $A_i$ will control $S$. We obtain
\begin{equation}\label{eq:457torsion}
\begin{array}{c|c@{\qquad}c@{\qquad}c}
 i & A_i/S & B_i & A_i^2-4B_i\\ \hline
 0 & n^2+2nm-4m^2  & -16m^5G & n^5 W\\
 1 & n^2-22nm-4m^2 & -16mG^5 & n W^5 .
\end{array}
\end{equation}
For the first row set $\lambda=2k^2(j-k)$ and take
\[
 X=\lambda^2(U-r),\qquad
 Y=\lambda^3\bigl(V+((1-t)U-t)/2\bigr).
\]
Substitution gives the first row and the abscissas $\alpha=4j^2k^4$ and $\beta=4j^4k^2$ of $P$ and $2P$.

For the second row scale the coordinates on $E_1$ so that the quotient map pulls back $dX_1/(2Y_1)$ to $dX/(2Y)$.
Since the map commutes with negation, $X_1=f(X)$ for a rational function $f$, and the differential gives $Y_1=Yf'(X)$.
The map is unramified at the identity, so $f(X)$ has a simple pole at infinity.
If $f(X)\sim cX$, comparison of leading terms in the two curve equations gives $c^2=c^3$, hence $c=1$.
The poles of $X_1$ on $E_0$ are the points of $\langle P\rangle$ and its zeros are their translates by $T$, all with multiplicity two.
The addition law gives $X(T+Q)=B_0/X(Q)$ for $Q\ne O,T$, hence
\[
 f(X)=X\left(\frac{(X-B_0/\alpha)(X-B_0/\beta)}
                       {(X-\alpha)(X-\beta)}\right)^2.
\]
Since $\alpha+\beta=4m^2S$ and $B_0/(\alpha\beta)=-G/m$, we have $f(X)=X+8mnS+O(X^{-1})$ at infinity and $f'(0)=(G/m)^4$.
Comparing the coefficients of $X^2$ at infinity and of $X$ at zero in
\[
 (X^3+A_0X^2+B_0X)f'(X)^2=f(X)^3+A_1 f(X)^2+B_1 f(X)
\]
gives $A_1=A_0-24mnS$ and $B_1=B_0(G/m)^4$.
The last column of \eqref{eq:457torsion} follows by expanding and using $S^2=n^2+4m^2$.

\smallskip\noindent\emph{Removing the scale factor.}
In these models the marked point is at $(0,0)$ and negation changes the sign of $Y$.
Thus an isomorphism preserving the marked point acts by scaling the coordinates.
For the row $i$ corresponding to $E_*$ there is therefore a $q\in\mathbb Q^\times$ with
\[
 x^2=q^2A_i,\qquad z^7/4=q^4B_i,\qquad -y^5=q^4(A_i^2-4B_i).
\]
If $j,k$ were both odd, then $8\mid n$, $m$ would be odd and $v_2(S)=1$.
Both entries $A_i/S$ are then $4$ modulo $8$, giving $v_2(A_i)=3$, impossible for a square.
Thus $j,k$ have opposite parity and $n,G,W$ are odd.

The integers $z^7/4$ and $-y^5$ are coprime.
Hence at each prime $\ell$ the minimum of the valuations of $B_i$ and $A_i^2-4B_i$ is $-4v_\ell(q)$.
By $(m,n)=1$, a common prime must divide both $G$ and $W$, hence must be $5$ since $W-G=5m$.
If $5\mid G$, then $5\nmid k$ and
\[
 4G=(2j-k)^2-5k^2,\qquad W=(j+2k)^2-5k^2.
\]
Both squares on the right are divisible by $25$, so $v_5(G)=v_5(W)=1$.
As $5\nmid mn$, the minimum would be $1$ for $i=0$ and $5$ for $i=1$, neither divisible by four.
Consequently the minimum is zero everywhere, $q=\pm1$ and $5\nmid G$.

\smallskip\noindent\emph{A seventh-power equation.}
Since $(m,G)=1$, an odd prime $\ell\mid m$ satisfies $7v_\ell(z)=5v_\ell(m)$ or $7v_\ell(z)=v_\ell(m)$ by \eqref{eq:457torsion}.
Thus $7\mid v_\ell(m)$ in either case.
At $2$, writing $h=v_2(m)$, we have
\[
 7v_2(z)=
 \begin{cases}6+5h & (i=0),\\6+h & (i=1).\end{cases}
\]
Thus $h\equiv3$ or $1\pmod7$, respectively.
Since $j,k$ are coprime, we obtain
\[
 \{|j|,|k|\}=\{2^e u^7,v^7\},\qquad
 e=\begin{cases}3 & (i=0),\\1 & (i=1).\end{cases}
\]
Here $u,v$ are positive and coprime, with $v$ odd.

We claim that $S$ is a square. Since $A_i=x^2$ and $S$ is odd, only odd primes common to $S$ and $A_i/S$ can occur in $S$ to odd order.
An odd prime dividing both $S$ and $A_i/S$ cannot divide $m$.
Reducing \eqref{eq:457torsion} modulo this prime and using $n^2\equiv-4m^2$ gives
$n\equiv4m$ for $i=0$ or $11n\equiv-4m$ for $i=1$.
Squaring shows that the prime divides $20$ or $500$, respectively, so it is $5$.
For $i=1$ this would imply $5\mid G$, already excluded.
For $i=0$ the only alternative to a square is five times a square.
But $8\mid m$ for $i=0$, so $S=j^2+k^2\equiv1\pmod8$.
This proves the claim.

Write $S=L^2$ with $L>0$.
Then $(L-2^eu^7)(L+2^eu^7)=v^{14}$.
Both factors are positive and odd. A common prime would divide both $v$ and $2^eu$, contrary to $(2^eu,v)=1$.
Thus $L+2^eu^7=M^{14}$ and $L-2^eu^7=N^{14}$ with $M,N>0$.
Subtracting gives
\[
 (N^2)^7+2^{e+1}u^7+(-M^2)^7=0 .
\]
This contradicts Ribet's theorem \cite[Theorem~3]{Ribet457}, which excludes $a^p+2^\alpha b^p+c^p=0$ in nonzero integers for $p=7$ and $2\le\alpha<7$. Here $\alpha=e+1$ is $4$ or $2$.
\end{proof}

\begin{proposition}\label{prop:457mod}
In either parity, if the representation $\bar\rho$ of $G_K$ on $J^\delta[7]$ over $\mathbb F_{49}$ is absolutely irreducible, it is modular of parallel weight two.
\end{proposition}
\begin{proof}
We first show that $E[5]$ is absolutely irreducible over $\mathbb Q(\zeta_5)$.
For even $x$ this follows from Lemma~\ref{lem:457x}, since the extension is unramified at $2$.
For even $z$ we first prove absolute irreducibility over $\mathbb Q$.
Any $G_{\mathbb Q}$-stable line over $\overline{\mathbb F}_5$ would be one of the two eigenspaces of complex conjugation.
Both are defined over $\mathbb F_5$, contradicting Lemma~\ref{lem:457iso}.
Furthermore $E$ is semistable at $5$, since $\Delta=-64b^5d^2$ and $c_4=16(4a^2-3d)$ is a unit if $5\mid bd$.
In the multiplicative case the inertia characters are $1,\bar\chi_5$.
In the good case the digits are $0$ or $1$ by \cite[Th\'eor\`eme~3.4.3 and Corollaire~3.4.4]{Ray35} over the strict henselization.
We apply Lemma~\ref{s35:cliff} over $\mathbb Q$ before passing to the field $K$, which is ramified at $5$.

By Lemma~\ref{lem:457five} the residual representation at $\mathfrak r$ is that of the twist of $D_K$ by $\chi\kappa_\delta$.
This elliptic curve is modular by \cite[Theorem~1]{FLS35}, and the restriction just checked remains absolutely irreducible after twisting since $K(\zeta_5)=\mathbb Q(\zeta_5)$.
Fix an embedding of $K$ into $\overline{\mathbb Q}_5$ and take the duals on both sides of the comparison.
The dual $5$-adic component of $J^\delta$ is unramified almost everywhere and de Rham above $5$.
Its weights lie in $\{0,1\}$ in the convention of \cite[\S2]{KT35}, and its determinant $\chi_5^{-1}$ forces both weights to occur at each embedding.
Thus \cite[Theorem~1.1]{KT35} gives a cuspidal representation $\Pi$ of parallel weight two with trivial central character.

To transfer this comparison to $7$, let $P_v$ be the $q_v$-power Frobenius of the reduction of $J^\delta$ at a good place $v\nmid35$.
The full traces of $P_v$ and $\theta P_v$ are integers independent of the Tate prime by \cite[Proposition~12.9]{MilAV}.
If the two eigenvalues of $\theta$ are $\lambda,\lambda'$, the traces are
$a_v+a'_v$ and $\lambda a_v+\lambda'a'_v$.
Solving these equations gives a conjugate pair in $K$ independent of the Tate prime.
Let $j_5$ denote our coefficient embedding and put $j_\infty=\iota_5\circ j_5$ for the comparison isomorphism $\iota_5$ used above.
Label $a_v$ by the corresponding eigenvalue of $\theta$. Then $t_v(\Pi)=j_\infty(a_v)$ for almost all $v$.
For a fixed $j_7:K\hookrightarrow\overline{\mathbb Q}_7$, extend $j_7\circ j_\infty^{-1}$ from $j_\infty(K)$ to its compositum with the Hecke field of $\Pi$, once for all $v$.
Chebotarev and Brauer--Nesbitt now identify the semisimplified component with the dual of the associated $7$-adic representation.
An invariant line in characteristic zero would reduce to one modulo $7$ by intersecting with a lattice, so in the asserted case this proves residual modularity.
\end{proof}

\subsection{The level and the sign at two}\label{sec:457level}

\paragraph{The prime above five.}
We need only an upper bound for the conductor, so we can avoid a classification by factorization type.
Over $\mathbb Q_5$ the Swan conductor of $J$ equals that of the permutation representation on the roots of $F$ by \cite[Theorem~11.3]{DDMM35} and the conductor--discriminant formula.
For $5\nmid z$ the discriminant of the root algebra divides the polynomial discriminant, of valuation five.
If wild inertia acts nontrivially it contains a five-cycle, so the codimension of inertia invariants is four and the Swan conductor is at most one.

If $5\mid z$, choose $a_0^2=-b^5$ with $a_0\equiv a\bmod5$, and put $r=a_0/b^2$.
Then $r^2=-b,\ r^5=a_0$, and
\[
 F(-2r)=2(a-a_0),\qquad F'(-2r)=25r^4.
\]
The first valuation is $7v_5(z)>4$ since $a+a_0$ is a unit.
Hensel's lemma gives a rational root over $\mathbb Q_5$, so wild inertia acts trivially on all five roots.
Tame quadratic base change to $K_{\mathfrak r}$ doubles the Swan conductor, and the twist is unramified here.
The two $7$-adic components are conjugate over $\mathbb Q_7$ since $7$ is inert.
Their equal Swan conductors are therefore at most one each, giving conductor exponents at most three.

\paragraph{The other odd primes.}
Let $v\mid q$, where $q\nmid10$. If $q\nmid z$, the discriminant gives good reduction.
For $q\mid z$ take $a_0,r$ as above, now over $\mathbb Q_q$ with $a_0\equiv a\bmod q$.
Writing $U=rw$ gives
\[
 V^2=-r^5(w+2)(w^2-w-1)^2-2(a-a_0).
\]
There are two nodes, one at each root $\phi_i$ of $w^2-w-1$.
At either node take a square root $h$ of $-r^5(w+2)$ in the completed local ring after unramified base change.
The coordinates $V\pm h(w^2-w-1)$ have invertible Jacobian and product $-2(a-a_0)$.
Thus both thicknesses are $7v_q(z)$.
The normalization has genus zero, so the graph is a bouquet of two loops.
Since $r\equiv(x/b)^2\bmod q$, the tangent characters are given by $-(2+\phi_i)$.
These two numbers are $(\zeta_5^i-\zeta_5^{-i})^2$ in some order for $i=1,2$.
Frobenius thus acts by the same sign $\chi(v)$ on both loops.

Let $X$ and $Y$ be the character and period lattices of the toric uniformization of $J$.
Via the principal polarization, the valuation pairing is the length pairing on the graph by \cite[Theorem~2.9, Remark~6.4 and \S6.5]{BR35}.
It has matrix $7v_q(z)I_2$ in the loop basis.
The action of $\mathcal O$ on both lattices is functorial, and each rational lattice has dimension two over $\mathbb Q$, hence dimension one over $K$.
In particular in
\[
 0\longrightarrow\operatorname{Hom}(X,\mu_7)\longrightarrow J[7]
   \longrightarrow Y/7Y\longrightarrow0
\]
the outer terms are lines over $\mathbb F_{49}$ with characters $\chi\bar\chi_7$ and $\chi$.
Choosing seventh roots of the period coordinates gives the extension class.
After removing the common sign, it is a linear combination of unit classes since every period valuation is divisible by seven.
Indeed the valuation modulo seven vanishes after the unramified splitting extension and hence already over $K_v$, as the normalized valuation is unchanged.

For $J^\delta$ the common sign is $\xi_v=\chi\kappa_\delta$.
By Lemma~\ref{lem:kummer}, at $q\ne7$ the residual representation is unramified with trace $\xi_v(v)(1+q_v)$ in this nodal case.
At $q=7$ the lemma gives a crystalline lift of the actual extension with determinant $\chi_7$ and weights $0,1$.
In the good case the original representation is already crystalline at $7$.

\paragraph{A simultaneous lift.}
Assume $\bar\rho$ absolutely irreducible.
At $7$ the inertia digits lie in $\{0,1\}$ by the description just given if $7\mid z$, and by \cite[Th\'eor\`eme~3.4.3 and Corollaire~3.4.4]{Ray35} applied to the finite flat torsion otherwise.
Since $K$ is unramified at $7$, Lemma~\ref{s35:cliff} gives absolute irreducibility over $K(\zeta_7)$.
By Proposition~\ref{prop:457mod} we may apply Lemma~\ref{lem:prescribed} with the places above $2,5,7$, taking the original local lifts at $2,5$ and the crystalline one at $7$.
Lemmas~\ref{lem:457x} and~\ref{lem:457z} give exact level
\[
 (2)^n\mathfrak r^j,\qquad 0\le j\le3,\qquad
 n=\begin{cases}5&\text{if }2\mid x,\\1&\text{if }2\mid z.\end{cases}
\]
One embedding matches all the residual traces simultaneously.

For $n=5$ we must also transport the local sign.
The prescribed pair at $2$ fixes inertia and $N$, but does not specify Frobenius.
Here inertia is absolutely irreducible, so $N=0$ and, after identifying inertia, the two Frobenius matrices differ by a scalar, necessarily $\pm1$ by the determinant.
Scale the intertwiner to be integral and nonzero modulo the maximal ideal.
Residual inertia is absolutely irreducible too, so the reduction is an isomorphism, unique up to scalars.
It must therefore also intertwine Frobenius by the given residual isomorphism.
Since $7\ne2$ and Frobenius is invertible, the scalar is $+1$.
By \cite[Theorem~3.2.2]{Sch35} the reversal of the $2$-adic segment acts by $+1$ on the new line.
Indeed the central character is trivial and passage from the covariant normalization to the unitary one only changes the parameter by a real norm power, which does not affect this sign.

\subsection{Hecke operators and local traces}\label{sec:457hecke}

To compare the Hecke eigenvalues with the traces on $J^\delta[7]$, we construct a space of functions for each of the two values of $n$ in Section~\ref{sec:457level}.
At $\mathfrak r$ we can always use the smaller subgroup $K_0(\mathfrak r^3)$.
At $2$ we must retain the exact exponent $n$, since a newvector has zero average at the next lower level.
The programs in \texttt{computations/divisibility457} treat both levels in the same way.

\paragraph{The function spaces.}
We use the Hamilton quaternion algebra over $K$, split at every finite place.
In its usual basis $1,i,j,k$ take
\[
 h=(1+i+j+k)/2,\qquad g=(i+\phi j+(\phi-1)k)/2,\qquad
 \mathcal R=\mathcal O\langle1,h,g,hg\rangle .
\]
The relations $h^2=h-1$, $g^2=-1$ and $hg+gh=g-\phi$ prove closure under multiplication.
The change of basis has determinant $(2-\phi)/4$, so the reduced trace pairing has determinant $-(2-\phi)^2=3\phi-5$.
This is a unit, whence the order is self-dual and maximal.
The algebra has class number one, so this order is conjugate to the icosian order.
By \cite[Theorem~2.3 and Proposition~3.1]{Dem35} the required vector occurs among functions on
\[
 \mathcal R^1\backslash
 \bigl(\mathbb P^1(\mathcal O/2^n)\times\mathbb P^1(\mathcal O/\mathfrak r^3)\bigr),
\]
where $\mathcal R^1$ is the norm-one group. Every totally positive unit of $K$ is a square, so allowing all units gives the same orbits.

Here are details for reproducing the matrices in \texttt{algebra.py}.
In each residue ring use
\[
 h\longmapsto\begin{pmatrix}0&-1\\1&1\end{pmatrix},\qquad
 g\longmapsto\begin{pmatrix}u&v\\v-u+\phi&-u\end{pmatrix},\qquad
 u^2+v(v-u+\phi)=-1 .
\]
We find $u,v$ by a finite search and check that the four basis images span the matrix ring by elimination with unit pivots.
At $\mathfrak r^3$ use $1,\phi-13$ with coefficients modulo $25,5$ respectively, since $25,5(\phi-13)\in\mathfrak r^3$ and the resulting index is $125$.
Group primitive columns into lines under multiplication by all units.
There are $150$ lines at $\mathfrak r$, and $5$ or $1280$ at $2$ for $n=1$ or $5$.

For $\alpha=A+Bh+Cg+Dhg$, expansion gives
\[
 4\operatorname{nrd}(\alpha)
 =(2A+B-\phi D)^2+(2C+D+\phi B)^2+(B/\phi)^2+(D/\phi)^2.
\]
For norm $\pi$ each base $i_0+j_0\phi$ of a square satisfies
$i_0^2+(i_0+j_0)^2+2j_0^2\le4\operatorname{Tr}(\pi)$.
Pairing sums of two squares within these integer bounds and keeping just the solutions giving integral $A,C$ recovers all elements.
Norm one gives $120$ units. For $n=1$ we find one orbit of size $30$ and twelve of size $60$.
For $n=5$ there are $3200$ orbits of size $60$.

For a prime ideal $(\pi)$ away from the level use one norm-$\pi$ element per kernel line modulo $\pi$.
Indeed, equal kernels imply $\beta\operatorname{adj}(\alpha)\equiv0\bmod\pi$, so $\beta\alpha^{-1}\in\mathcal R^1$.
Conversely left multiplication by a unit preserves the kernel.
We find $120$ elements per line and sum the values at the images of the source under the chosen elements, counting repetitions.
Right multiplication by a norm-one unit permutes the left classes, so the sum is well defined.
For $3,13$ we use the rational prime itself, and for $11,19,31,59$ we use
$3+\phi,4+\phi,5+2\phi,7+2\phi$ respectively and their conjugates.

For reversal $W_2$ use norm $2^n$ elements $\alpha$ nonzero modulo $2$.
The elementary divisors are $1,2^n$. If $\Lambda'$ is the inverse image in $\Lambda=\mathcal O_{(2)}^2$ of the kernel line, then $\alpha\Lambda'=2^n\Lambda$ by containment and equality of indices.
Applying $\alpha/2^n$ to the reversed segment $(\Lambda',2^n\Lambda)$ thus replaces the first line by the image of $\alpha$ and acts on the second by $\alpha$.
Equal kernels again give left associates, by the lattice equality.
The program checks coverage of every kernel line and verifies that reversal descends to an involution on the orbits.
Write $R_0$ for summation over the lifts of a line one level below at $2$, keeping the second coordinate fixed.
There are four lifts for $n=5$, and for $n=1$ we sum over all five lines.
Averaging over the lower level subgroup annihilates a newvector and its reversal.
Consequently both $R_0$ and $R_0W_2$ annihilate the vector.

\paragraph{Local trace data.}
Let $q$ be one of the auxiliary primes used below, so $q\nmid70$.
At good reduction put $t_i=q^i+1-\#C(\mathbb F_{q^i})$.
For split $q$, conjugation over $\mathbb Q$ exchanges both the places and the two components, each of determinant $q$ on Frobenius.
The sum and product of the two traces for a fixed embedding are therefore
\[
 \left(t_1,\ (t_1^2-t_2-4q)/2\right).
\]
For inert $q$, rational Frobenius exchanges the components and its square has equal traces on them, giving $t_2/2$ at the unique place.
At a node use the trace from Section~\ref{sec:457level}.
A rational quadratic twist leaves the inert data unchanged and multiplies both split traces by the same sign.
For even $x$ this sign is positive at $11,19,59$ since all are $3\bmod8$.
At $31$ we use only simultaneous vanishing.

If $q\nmid z$, the pair $(a,b)=(x^2,y)\bmod q$ satisfies $a^2+b^5=z^7\ne0$ in $\mathbb F_q$.
To obtain a list containing all possible traces at good reduction, we may drop the requirement that the sum be a seventh power.
Thus \texttt{points.py} runs through every square $a$ and every $b$ in $\mathbb F_q$ with $a^2+b^5\ne0$, allowing either entry to vanish.
The omitted nonzero pairs are $(r^5,-r^2)$ for nonzero squares $r=a/b^2$, leaving $(q^2-1)/2$ smooth pairs.
For each pair $t_i$ is minus the quadratic character sum of $-F$ since there is one point at infinity.
In the quadratic extension there are $1-\left(\frac{s^2-4m}{q}\right)$ elements with trace $s$ and norm $m$.
Reducing $F(U)$ modulo $U^2-sU+m$ gives $rU+t$, whose norm is $r^2m+rts+t^2$.
Its quadratic character in the ground field gives the character of $-F(U)$ in the extension.
The computations use integer arithmetic throughout.

\subsection{The divisibility argument}\label{sec:div457}
\begin{proof}[Proof of Theorem~\ref{thm:div457}]
We compare the traces from Section~\ref{sec:457hecke} with those allowed by the Hecke operators in the absolutely irreducible case and by the two characters in the reducible case.
The program \texttt{modules.py} performs the linear algebra below.
The command \texttt{python3 -B verify.py} checks both levels and the local tables.

\smallskip\noindent\textbf{Even $x$.}
Lemma~\ref{lem:457x} gives absolute irreducibility.
At $n=5$ take the vector from Section~\ref{sec:457level}. By Lemma~\ref{lem:kernel} we may scale it so that its reduction is nonzero and satisfies all the eigenvalue and auxiliary equations simultaneously.
At an inert prime we use the trace modulo seven. At a split prime we use the sum and product of the two Hecke operators, since their eigenvalues on the common vector lie in $\mathbb F_7$ even when the individual traces do not.
For each admissible choice of data at the next prime we intersect the current space with the corresponding eigenspaces and retain each nonzero intersection separately.
The same vector attached to a solution must survive at every step. Starting in dimension $3200$ we obtain
\[
\begin{array}{c|rrrrrrr}
 \text{last condition}& W_2=1 & R_0=0 & 3&11&13&19&59\\ \hline
 \text{nonzero spaces}&1&1&4&8&3&2&1\\
 \text{sum of dimensions}&1600&900&144&24&10&6&4
\end{array}
\]
The last space has data $(3,(0,0),0,(0,0),(0,0))$ in the order shown.
We can now test the operators at $31$ on this four-dimensional space.
On all four basis vectors both the sum and product operators vanish at $11$ and at $31$.
Thus on the required simultaneous eigenvector both eigenvalues at either prime are zero, being roots of $X^2$.
Neither prime can divide $z$, since the nodal traces would be $\pm12$ or $\pm32$.
For both primes the smooth pairs yielding $(0,0)$ all have $a=0$.
At $3$ the nodal trace is $-10\equiv4\bmod7$.
The smooth pairs $(1,0),(0,1),(1,1),(0,2)$ give $0,3,2,3$ respectively, so the required trace $3$ again forces $a=0$.
As $a=x^2$, this proves $2\cdot3\cdot11\cdot31\mid x$.

\smallskip\noindent\textbf{Even $z$, absolutely irreducible case.}
Now $\delta=1$. In the space of dimension $13$ write $X,Y$ for the two Hecke operators above $11$ and stack $R_0,R_0W_2$ to form $R$.
Over $\mathbb Q$ we obtain
\[
 \operatorname{rank}R
 =\operatorname{rank}\binom{R}{X-Y}
 =\operatorname{rank}\binom{R}{(X-2I)(X+3I)}=5 .
\]
Therefore on the characteristic-zero newvector the eigenvalues coincide and are either both $2$ or both $-3$.
Reducing gives $(4,4)$ or $(1,2)$.
The nodal pair is $(3,4)$, and the smooth pairs at $11$ give precisely
\[
 (0,0),(0,1),(0,4),(1,4),(2,3),(2,5),(3,1),(4,5),(5,3),(6,4),(6,6).
\]
This excludes absolute irreducibility.

\smallskip\noindent\textbf{Even $z$, reducible case.}
A stable line over the algebraic closure is an eigenline of complex conjugation, hence defined over $\mathbb F_{49}$.
Write $\bar\rho^{\mathrm{ss}}=\xi\oplus\bar\chi_7\xi^{-1}$.
Both characters are unramified at $2$ by unipotence.
At $\mathfrak r$ their conductor exponents agree and sum to at most three, so each is at most one.
Indeed reduction and semisimplification cannot increase the conductor here.
Inertia invariants can only increase in dimension, and averaging over the higher ramification groups preserves the lattice since their finite images have order prime to seven.

At $7$ we have $\xi|_I=\omega_2^{e_0+7e_1}$ with $e_i\in\{0,1\}$ by the inertia calculation in Section~\ref{sec:457level}, repeating a digit for niveau one.
The totally positive unit $\phi^4$ is $1$ modulo $\mathfrak r$.
Since $\xi$ is unramified away from $\mathfrak r,7$ at finite places, the only possibly nontrivial factor in global reciprocity for this unit is the one at $7$.
If the digits differed, reciprocity would force its residue at $7$ or its seventh power to be $1$, contrary to $\mathrm N_{K/\mathbb Q}(\phi^4-1)=-5$.
Thus after interchanging the characters we may suppose $\xi$ unramified at $7$.
The Minkowski bound is $\sqrt5/2<2$, and $\phi$ has norm $-1$, so the narrow class number is one.
Totally positive units reduce to $\{\pm1\}$ modulo $\mathfrak r$ since $\phi^2\equiv-1$ there.
The narrow ray class group modulo $\mathfrak r$ has order two, giving $\xi=1$ or $\chi$.

For $\xi=\chi$ the required data are exactly the nodal data, by the two characters of Section~\ref{sec:457level}.
The last column counts smooth pairs giving those data. A zero count forces $q\mid z$ in this case, since every pair with $q\nmid z$ was included in the trace calculation.
\[
\begin{array}{r|rrcr}
 q &\text{smooth pairs}&\text{distinct data}&\text{required data}&\text{matches}\\ \hline
 3&4&3&4&0\\
 11&60&11&(3,4)&0\\
 29&420&21&(3,4)&0\\
 41&840&22&(0,0)&0\\
 59&1740&24&(6,2)&0\\
 71&2520&26&(4,4)&0\\
 151&11400&27&(3,4)&0
\end{array}
\]
At $29$ the alternative $\xi=1$ would give $(4,4)$, which occurs neither at a node nor among the smooth pairs.
Thus $\xi=\chi$, and every prime in the table divides $z$.
Including $2$ gives $49\,637\,865\,486\mid z$ as asserted.
\end{proof}
\Needspace{8\baselineskip}
\subsection{A height bound from the two divisibilities}\label{sec:box457}

\begin{theorem}\label{thm:box457}
Every non-trivial primitive integer solution of $x^4+y^5=z^7$ satisfies
\[
 |y|>6\cdot10^{10}\quad\text{or}\quad |z|>5\cdot10^7.
\]
In particular, $\max\{|y|^5,|z|^7\}>e^{124}$.
\end{theorem}

\begin{proof}
Set $Y=6\cdot10^{10}$ and $Z=5\cdot10^7$.
Suppose $|y|\le Y$ and $|z|\le Z$. By Proposition~\ref{prop:even}, $y$ is odd.
If $z$ were even, Theorem~\ref{thm:div457} would give $|z|\ge49\,637\,865\,486>Z$.
Thus $x$ is even and the same theorem gives $2\,046\mid x$.
To treat the two signs of $z$ together, put $u=|z|$ and $v=\operatorname{sgn}(z)y$. Then
\[
 1\le u\le Z,\qquad |v|\le Y,\qquad
 D=u^7-v^5=\operatorname{sgn}(z)x^4.
\]
Write $2\,046=3m$, where $m=2\cdot11\cdot31=682$. We first use
$v^5\equiv u^7\pmod{m^4}$ with $\gcd(uv,m)=1$ by primitivity.
Since $m^4=216\,340\,335\,376>2Y$, each class for $v$ meets $[-Y,Y]$ at most once.
We can therefore reserve the condition at $3$ for the last step.

For $q=2,11,31$ the seventh power map permutes the units modulo $q$.
Hence $u^7$ is a fifth power precisely when $u$ is.
The fifth power map has kernel of order $\gcd(5,q-1)$, giving $1,2,6$ classes for $u$ and $1,5,5$ choices of $v$ per class, respectively.
Combining the fifth powers of units modulo these three primes gives
\[
 u\equiv\pm1,\ \pm67,\ \pm87,\ \pm243,\ \pm285,\ \pm309\pmod{682}.
\]
Since $Z=73\,313\cdot682+534$ and nine of the twelve least positive representatives are at most $534$, there are $12\cdot73\,313+9=879\,765$ possible values of $u$.

For each such $u$, every local root $v$ lifts uniquely modulo $q^4$ since $q\nmid5v^4$.
The Chinese remainder theorem therefore gives $1\cdot5\cdot5=25$ classes for $v$ modulo $m^4$.
In each class we keep the representative nearest zero if it lies in $[-Y,Y]$.

In \texttt{computations/box457}, \texttt{reduce.cpp} examined all $879\,765\cdot25$ classes and found $12\,199\,394$ pairs in the rectangle.
For each prime $q$ in
$\{17,41,73,89,97,113,137,193,233\}$
we retain a pair only if $D\equiv r^4\pmod q$ for some $r$, including $r=0$.
Since $8\mid q-1$, a generator of $\mathbb F_q^\times$ raised to the power $(q-1)/8$ has fourth power $-1$. Thus one test covers both signs of $D$.
The sieve left $88$ pairs. Running \verb|check.py --full| reproduced the entire list.
Finally, $3\mid x$ requires $3\nmid uv$ and $81\mid D$.
Applying these two tests in \texttt{check.py} leaves exactly
\[
 (u,v)=(t^5,t^7),\qquad t\in\{1,5,7,13,17,19,23,25,29\}.
\]
All give $D=0$, contrary to $x\ne0$. This excludes the closed rectangle.
For the last assertion, the exponential series gives
$e<\sum_{j=0}^4 1/j!+6/(5\cdot5!)<68/25$ since the ratios after $1/5!$ are at most $1/6$,
and the integer inequalities $68^{124}<25^{124}Y^5<25^{124}Z^7$ give the claim.
\end{proof}
\Needspace{9\baselineskip}
\section{The signature \texorpdfstring{$(2,3,p)$}{(2,3,p)}}\label{s23:section}

Let $p\ge11$ be prime, and suppose that $x,y,z$ are pairwise coprime nonzero integers satisfying
\begin{equation}\label{s23:equation}
 x^2+y^3=z^p.
\end{equation}
We exclude $(x,y,z)=(\pm3,-2,1)$, so $|z|>1$ by Lemma~\ref{lem:units}.
Write $|z|=2^a w$ with $w$ positive and odd.

To bound $w$ independently of $a$, we compare the $p$-torsion of a quadratic twist of the Frey--Hellegouarch curve with that of one of seven elliptic curves.
We keep track of the sign of $x$ in this comparison, since in Section~\ref{s34:section} we shall apply it with a square in place of $x$.
For $a>0$ the sieve depends on $a$ only through its residue class modulo $12$.
For $p\ge23$ a cubic descent then excludes the four families with $w\le10^{12}$ left by the sieve.

\subsection{The Frey--Hellegouarch curve and its conductor}\label{s23:local}

Let $\mathcal D=\{\pm1,\pm2,\pm3,\pm6\}$ and consider the quadratic twists
\[
 F_d:\quad V^2=U^3+3d^2yU-2d^3 x,\qquad d\in\mathcal D.
\]
We have $c_4=-144d^2y$, $c_6=1728d^3x$, $\Delta=-1728d^6z^p$ and $j=1728y^3/z^p$.
As $v_q(j)=v_q(1728)-pv_q(z)<0$ at every $q\mid z$, the curves have no complex multiplication.

The conductor of $F_d[p]$ determines which levels we must consider.
We choose $d$ to control the exponents at $2$ and $3$.

\Needspace{20\baselineskip}
\begin{lemma}\label{s23:conductor}
One can choose $d_0\in\mathcal D$ so that
\[
 N(F_{d_0})=N_0\prod_{\substack{q\mid z\\q\ge5}}q,\qquad N_0=2^{i_2}3^{i_3},
\]
where $N_0$ is the prime-to-$p$ Artin conductor of $F_{d_0}[p]$.
Choose $d_0$ according to the following conditions at $2$.
\begin{center}\small
\begin{tabular}{@{}lllc@{}}
\toprule
Condition & $d_0$ & $z^p\bmod8$ & $i_2$\\
\midrule
$2\mid z$ & odd, $d_0 x\equiv1\bmod4$ & $0$ & 1\\
$2\nmid z,\ 4\mid y$ & $2k$, $kx\equiv-1\bmod4$ & $1$ & 0\\
$2\nmid z,\ y\equiv1\bmod4$ & odd & $1,5$ & 5\\
$2\nmid z,\ y\equiv3\bmod4$ & even & $3,7$ & 5\\
$2\nmid z,\ y\equiv2\bmod4$ & even & $1$ & 5\\
\bottomrule
\end{tabular}
\end{center}
Require also that $3\mid d_0$ if and only if $3\mid z$.
Then $i_3=1$ if $3\mid z$, and otherwise $i_3=2$ or $3$ according as $9\mid x(x^2+3y+2)$ or not.
There is a weight-two newform of exact level $N_0$ and trivial character whose residual representation at some $\lambda\mid p$ is isomorphic to $F_{d_0}[p]$ over $\overline{\mathbb F}_p$.
\end{lemma}

\begin{proof}
At $q\ge5$ reduction is good if $q\nmid z$.
If $q\mid z$, then $q\nmid c_4$, giving multiplicative reduction with minimal discriminant valuation $p v_q(z)$.
For $\ell\in\{2,3\}$ dividing $z$, put $u=x/y$ in $\mathbb Z_\ell^\times$.
Then $y\equiv-u^2$ and $x\equiv-u^3\bmod\ell^p$ by \eqref{s23:equation}.
Put $(U,V)=(d_0u+4X,8Y+4X)$ at $2$ or $(d_0u+9X,27Y)$ at $3$.
Both models are integral with $c_4$ a unit and minimal discriminant valuations $pa-6$ and $p v_3(z)-3$, respectively.
Thus the reduction is multiplicative in both cases.

Suppose now that $z$ is odd.
If $4\mid y$, putting $(U,V)=(4X,8Y+4)$ gives the good model
$Y^2+Y=X^3+(3k^2y/4)X+(-k^3x-1)/4$.
For $y\equiv1\bmod4$, $(U,V)=(X+1,Y+X)$ gives $v_2(b_8)=2$ and hence type $\mathrm{III}$ by Tate's algorithm.
In the other cases $d_0=2k$ and the auxiliary cubic is $T^3+yT$ modulo $2$.
For $y\equiv2\bmod4$ the root is triple and translating $V$ by $4$ gives $v_2(a_3)=v_2(a_4)=3$, $32\mid a_6$, hence type $\mathrm{III}^*$.
For $y\equiv3\bmod4$ translate $U,V$ by $2,4$ respectively, giving
\[
 a_2=6,\quad a_3=8,\quad a_4=12(1+k^2y),\quad
 a_6=8(-1+3k^2y-2k^3x).
\]
Then $16\mid a_4$ and $32\mid a_6$ as $x$ is even.
Translate $U$ by four times the double root of $(a_2/2)T^2+(a_4/8)T+a_6/32$ modulo $2$.
The next quadratic has linear coefficient $a_3/8=1$, giving $\mathrm I_3^*$.

It remains to treat $3\nmid z$, for either parity of $z$.
Translating by $-d_0x$ gives constant term $-d_0^3x(x^2+3y+2)$ and a linear coefficient of valuation one since $3\nmid x^2+y$.
Tate's algorithm gives type III if $9$ divides the constant term, II otherwise.
Ogg's formula now gives the stated exponents.

At each $\ell\in\{2,3\}$ where $F_{d_0}$ has potentially good reduction, the image of inertia has order dividing $24$.
Averaging over the image of each ramification group shows that reduction modulo $p$ preserves the dimension of its fixed subspace.
At multiplicative primes away from $p$, inertia acts trivially on $F_{d_0}[p]$ precisely when $p$ divides the minimal discriminant valuation.
At the primes in $\{2,3\}$ dividing $z$, the valuations above are nonzero modulo $p$, so inertia acts through a nontrivial tame unipotent group, giving conductor exponent one.
Finite flatness at $p$ follows from good reduction if $p\nmid z$.
Otherwise the Tate parameter has valuation $pv_p(z)$, so its class modulo $p$th powers has a unit representative.
This gives finite flatness also in the nonsplit case, since the quadratic twist is unramified \cite[Propositions~2.11 and 2.12]{DDT34}.

Suppose $F_{d_0}[p]$ is reducible.
Supersingular reduction at $p$ would give local irreducibility, and in both the ordinary and multiplicative cases one constituent $\psi$ is unramified at $p$.
Away from $p$ the two characters are inverse on inertia, so $\operatorname{cond}(\psi)^2\mid N_0$.
Thus $\operatorname{cond}(\psi)\mid12$ and $\psi^2=1$ by Kronecker--Weber.
Twisting by $\psi$ gives a trivial constituent.
If this occurs only as a quotient, the isogeny killing the stable line maps the $p$-torsion onto a rational subgroup of order $p$ fixed pointwise.
Either way we obtain a rational point of order $p$, contradicting \cite[Theorem~8]{Maz34}.
Irreducibility is absolute since complex conjugation has distinct eigenlines over $\mathbb F_p$.
By modularity \cite[Theorem~A]{BCDT34} we may apply the level lowering theorem in \cite[(2.4.1), Lemma~2.22(c) and Theorem~3.15]{DDT34}.
Finite flatness and the cyclotomic determinant give level exponent zero at $p$.
Thus the weight-two newform has exact level $N_0$ and character of order prime to $p$.
The determinant makes the reduction of this character trivial, so the character itself is trivial.
\end{proof}

For the curves $E$ in \cite[Lemma~2.3]{FNS34} we give the Cremona labels and the coefficients of models $V^2=U^3+CU+D$ minimal at every $q\ge5$.
\begin{equation}\label{s23:models}
\begin{array}{c|rrrrrrr}
E&\texttt{27a1}&\texttt{54a1}&\texttt{96a1}&\texttt{288a1}&\texttt{864a1}&\texttt{864b1}&\texttt{864c1}\\\hline
C&0&189&-189&3&-3&-24&24\\
D&-432&702&540&0&6&48&-16
\end{array}
\end{equation}
Write $E^{(u)}$ for the quadratic twist by $u$.

\begin{lemma}\label{s23:support}
We have $6\nmid z$ and $y\not\equiv4\bmod8$.
Moreover, $w$ has a prime divisor $q\ge5$.
\end{lemma}

\begin{proof}
There are no weight-two cusp forms at levels $3,6,9,18$.
This excludes $6\mid z$ (level $6$) and leaves only level $27$ for $4\mid y$.
Its unique newform has trace zero at $2$, whereas the good model above has trace $\pm2$ if $y\equiv4\bmod8$.

If no prime $q\ge5$ divides $w$, then $|z|$ is a power of $2$ or $3$ and $N(F_{d_0})=N_0$ is $54$ or $96$, respectively.
The two-dimensional new subspaces come from \texttt{54a1} and its twist by $-3$, and \texttt{96a1} and its twist by $-1$, respectively.
By modularity and the isogeny theorem a twist of $F_{d_0}$ is $\mathbb Q$-isogenous to the corresponding curve.

At $5$ the Frobenius polynomials of \texttt{54a1} and \texttt{96a1} are $T^2-3T+5$ and $T^2-2T+5$.
Their irreducibility modulo $2$ and $3$, respectively, excludes rational isogenies of those degrees.
For $\ell\ge5$ the images of inertia on the $\ell$-torsion are $\mathrm{Dic}_{12}$ at $3$ for \texttt{54a1} and $Q_8$ at $2$ for \texttt{96a1} \cite[proof of Theorem~5.1]{FNS34}.
These images are the same up to isomorphism throughout each isogeny class, since isogenous curves have isomorphic rational Tate modules and reduction is faithful on groups of order prime to $\ell$.
Neither nonabelian group can lie in a Borel subgroup of $\mathrm{GL}_2(\mathbb F_\ell)$, since it would inject into the diagonal quotient.

For $m=2$ or $3$ the nonzero points of a kernel of order $m$ have a common abscissa $u$, rational precisely when the kernel is Galois stable.
On \texttt{54a1} the rational roots of the $3$-division polynomial $U^4+2CU^2+4DU-C^2/3$ are $3,-9$.
On \texttt{96a1} the rational roots of $U^3+CU+D$ are $3,12,-15$.
By V\'elu's formulas the quotient coefficients are
\[
 C'=C-5(m-1)(3u^2+C),\qquad D'=D-7(m-1)(5u^3+3Cu+2D).
\]
Repeating the test with $C',D'$ gives just one rational root on each quotient, namely $-9,27$ and $-6,-24,30$ in the same order.
These roots give the dual kernels.
To see that this exhausts each isogeny class, let $H$ be the kernel of a rational isogeny from $E$ and take the largest $n$ with $E[n]\subseteq H$.
Then $[n]H\simeq H/E[n]$ is cyclic by maximality of $n$.
For each prime $\ell$ dividing its order, the unique subgroup of order $\ell$ is Galois stable.
Thus $\ell=m$, with $m=3$ for \texttt{54a1} and $m=2$ for \texttt{96a1}.
A second step of degree $m$ would have the dual kernel, contradicting cyclicity.
The reduced denominators of $j$, including the original curves, are $\{8,512,2\}$ and $\{9,81,3\}$.
For $F_{d_0}$ the denominator is $2^{pa-6}$ or $3^{p v_3(z)-3}$, respectively.
Thus $pa\in\{9,15,7\}$ or $p v_3(z)\in\{5,7,4\}$, impossible for prime $p\ge11$.
\end{proof}

\subsection{The seven curves and the trace congruences}\label{s23:curves}
We now derive the list of seven curves in \cite[Lemma~2.3]{FNS34}, keeping track of the twists for each sign of $x$.

\begin{lemma}\label{s23:signed}
There exist a curve $E$ in \eqref{s23:models}, an integer $d\in\mathcal D$ and a Galois-equivariant isomorphism $\phi:F_d[p]\to E[p]$ over $\mathbb F_p$ satisfying the following conditions.
\begin{equation}\label{s23:branches}
\begin{array}{c|l|c|c}
\text{condition}& E & d & z^p\bmod9\\\hline
2\mid z&\texttt{54a1}&d_0\{1,-3\}&2,8\\
3\mid z&\texttt{96a1}&\{\pm d_0\}&0\\
\gcd(z,6)=1&\texttt{27a1}&d_0&1,4\\
 &\texttt{288a1}&d_0\{1,3\}&1,5,7,8\\
 &\texttt{864a1}&d_0\{\pm1,\pm3\}&2,8\\
 &\texttt{864b1},\ \texttt{864c1}&d_0\{\pm1,\pm3\}&1,4
\end{array}
\end{equation}
Products in the third column are taken in square classes, using signed squarefree representatives.
The condition $\gcd(z,6)=1$ applies to the last four rows.
In every row $d$ has the parity of $d_0$ in Lemma~\ref{s23:conductor}.
If $2\mid z$, then $d_0=\pm1$ as prescribed there and $d x\equiv1\bmod8$.
If $3\mid z$, then $(d/3)(x/y)\equiv1\bmod3$, where $d/3$ is an integer.
\end{lemma}

\begin{proof}
\emph{Rational newforms.}
The genus formula and oldform decomposition give new subspaces of dimensions $1,2,2,5,16$ at $27,54,96,288,864$, respectively.
Lemma~\ref{s23:support} accounts for the first three levels.
At $288$ we have \texttt{288a1} and its twist by $3$, the twists of \texttt{96a1} by $\pm3$, and $V^2=U^3-9U$.
At $864$ each curve of that conductor in \eqref{s23:models} contributes its twists by $\pm1,\pm3$.
The traces at $5,7,11,13$ distinguish the forms at each level.

To compute the conductors of the twists, start with those in \cite[Lemma~2.3]{FNS34}.
At a prime $q$ of potentially good reduction with conductor exponent $f>0$, the representation on $V_\ell(E)$ for $\ell\ne q$ has a single upper ramification break $f/2-1$.
Indeed, the determinant is unramified, so every ramification group with nontrivial image fixes only zero.
Twists by odd square classes have break at most one at $2$ and are at most tame at $3$, so preserve exponents five and three there, respectively.
The twist by $-3$ is unramified at $2$.
At $3$ the curve \texttt{288a1} acquires good reduction over $\mathbb Q_3(\sqrt[4]{3})$ by scaling to $V^2=U^3+U$.
Since $v_3(\Delta)=3$, the ramification index for good reduction must be divisible by four, so inertia is tame of order four.
A ramified quadratic twist of this curve or of a multiplicative curve at $3$ has no inertia invariants and is tame, giving exponent two.
For $V^2=U^3-9U$, $(U,V)=(X+1,Y+X)$ gives $v_2(b_8)=2$ and type III with $v_2(\Delta)=6$.
At $3$ this is a ramified quadratic twist of a good curve.

We exclude the last three candidates at $288$ by comparing inertia at $3$.
Here $F_{d_0}$ has potentially good reduction with $v_3(\Delta_{d_0})=3$.
Good reduction over an extension of ramification index $e$ requires $12\mid3e$, and reduction modulo $p$ is faithful on the finite inertia image.
For both twists of \texttt{96a1}, the image of inertia at $3$ on the $p$-torsion has order divisible by $p$, since \texttt{96a1} has multiplicative reduction with minimal discriminant valuation two.
The curve $V^2=U^3-9U$ acquires good reduction over $\mathbb Q_3(\sqrt3)$, where $F_{d_0}[p]$ is still ramified.

\smallskip\noindent\emph{The nonrational newforms of level $864$.}
We claim that the four remaining forms have coefficient field $\mathbb Q(\sqrt{13})$ with $(a_5,a_7)=(\pm\sqrt{13},\pm\sqrt{13})$ independently.
We realize the dual of the space of modular symbols for $\Gamma_0(N)$ as the rational-valued functions on $\mathbb P^1(\mathbb Z/N\mathbb Z)$ killed by $1+S$ and $1+R+R^2$, with $S=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)$ and $R=\left(\begin{smallmatrix}0&-1\\1&-1\end{smallmatrix}\right)$ acting on the right.
For $q=5,7$ the Manin--Merel formula \cite[Proposition~8.8 and (8.3.3)]{Stein23} gives
\[
 (T_q f)(v)=\sum_M f(vM),\quad
 M=\begin{pmatrix}i&j\\k&l\end{pmatrix},\quad
 \det M=q,\quad i>j\ge0,\quad l>k\ge0.
\]
For $N=288,432,864$ each $M$ is invertible modulo $N$ and $f((uv)M)=f(vM)$ for $u\in(\mathbb Z/N\mathbb Z)^\times$.
Thus the formula uses just one row $v$ for each point of $\mathbb P^1(\mathbb Z/N\mathbb Z)$.
The sum is finite since $q=il-jk\ge il-(i-1)(l-1)=i+l-1$.
At $N=864$ impose the Manin relations together with $(T_5^2-13)f=(T_7-T_5)f=0$ and $f(0,1)=1$.
This system in $1728$ unknowns has a rational solution, as one can check by row reduction over $\mathbb Q$.

Let $m=\{0,\infty\}$ be the Manin symbol of $(0,1)$, so $f(m)=1$.
On the boundary $T_5$ sends $[\infty]$ to $6[\infty]$ and $[0]$ to $[0]+\sum_{j=0}^4[j/5]=6[0]$.
Indeed for $1\le j\le4$ the column $(j,5)^t$ is the second column of a matrix in $\Gamma_0(864)$ since $\gcd(5,864j)=1$.
Thus $(T_5^2-36)m$ is cuspidal and $f$ takes the nonzero value $13-36$ on it.

At levels $288,432$ the matrices of the Manin relations together with $(T_5^2-13)f=0$ have full column ranks $576,864$ modulo $65521$, hence in characteristic zero.
Thus $T_5^2-13$ is invertible on the dual of the space of modular symbols and hence on its quotient, the dual of the cuspidal subspace.
Every proper divisor of $864$ divides $288$ or $432$, and degeneracy maps commute with $T_5$, excluding oldforms.
Eichler--Shimura and simultaneous diagonalization away from the level therefore give a newform with $a_7=a_5$, $a_5^2=13$.

Twisting by the quadratic characters of discriminants $-4,-3,12$ negates $a_7$, $a_5$, or both, respectively.
The twists are Gauss sums of translates and remain cuspidal at this level since translation by $1/12$ normalizes $\Gamma_0(864)$ ($12^2\mid864$ and every unit modulo $12$ is self-inverse).
The rank test again excludes oldforms.
These four pairs exhaust the remaining dimension, so fixing $\sqrt{13}$ fixes each normalized newform.
This proves the claim, with conjugation acting by $\chi_{12}$.

For such a form to give $F_{d_0}[p]$ we need $p\mid t_q^2-13$ at $q=5,7$, with $t_q\in\mathbb Z$, $|t_q|\le2\sqrt q$ in the good case and $t_q=\pm(q+1)$ otherwise.
The possibilities $\{13,23\}$ and $\{13,17\}$ intersect only at $13$.
Conjugation acts trivially on the residue field $\mathbb F_{13}$ at the unique prime above $13$.
Thus Chebotarev and Brauer--Nesbitt identify the representation $\rho$ on $F_{d_0}[13]$ with its $\chi_{12}$-twist.
The intertwining equations $\rho(g)A\rho(g)^{-1}=\chi_{12}(g)A$ thus have a nonzero solution over $\overline{\mathbb F}_{13}$.
Since their rank is unchanged by scalar extension, they have one over $\mathbb F_{13}$, invertible by irreducibility.
As $\chi_{12}$ is nontrivial and even, $A$ is nonscalar but diagonal in an $\mathbb F_{13}$-eigenbasis of complex conjugation.
Thus $\rho$ preserves the unordered pair of eigenlines of $A$, so its image lies in the normalizer of a split Cartan subgroup.
This contradicts \cite[Theorem~1.2]{BDMTV34}, since $F_{d_0}$ has no complex multiplication.

\smallskip\noindent\emph{The twist and the congruences at $2$ and $3$.}
If the newform corresponds to $E^{(u)}$, twisting both representations by $u$ gives $F_d[p]\simeq E[p]$ with $d/(d_0u)\in\mathbb Q^{\times2}$.
As for the intertwiner above, the equations for $\phi$ have the same rank over $\mathbb F_p$ and $\overline{\mathbb F}_p$, and irreducibility makes any nonzero solution invertible.
The multiplicative models in Lemma~\ref{s23:conductor} still apply with $d$ in place of $d_0$, since $d\equiv d_0\bmod4$ when $2\mid z$ and $3\mid d$ when $3\mid z$.
At $\ell=2,3$ dividing $z$, the two curves have the same splitting type since the traces $\pm(\ell+1)$ on the semisimplifications differ modulo $p$.
For \texttt{54a1} put $(U,V)=(4X-1,8Y+4X)$, giving $Y^2+XY=X^3-X^2+12X+8$ with nonsplit tangents at $2$.
Thus if $2\mid z$, the tangent equation $T^2+T=(3dx/y-1)/4$ for $F_d$ has no root modulo $2$.
Since $y\equiv-1\bmod8$, this forces $dx\equiv1\bmod8$.
For \texttt{96a1} put $(U,V)=(9X+12,27Y)$, giving $Y^2=X^3+4X^2+3X$ with split tangents at $3$.
Thus if $3\mid z$, the square $(d/3)(x/y)$ of either tangent slope for $F_d$ is $1$ modulo $3$.

For $i_3=2$, the pairs $(x\bmod9,y\bmod3)$ satisfying $9\mid x(x^2+3y+2)$ and $3\nmid x^2+y$ give $z^p\equiv1,5,7,8\bmod9$.
For $i_3=3$ the Swan conductor at $3$ is positive, and the twist from $F_{d_0}$ to $F_d$ is trivial on wild inertia.
On each curve the inertia kernels on the $2$-adic and $p$-adic Tate modules coincide \cite[\S2, Corollary~3]{ST68}.
The nontrivial wild image injects modulo both $2$ and $p$ since the congruence kernels are pro-$2$ and pro-$p$.
In $\mathrm{GL}_2(\mathbb F_2)\simeq S_3$ its image is $A_3$.
Conjugation by $G_{\mathbb Q_3}$ on this subgroup gives the sign of the permutation of the three nonzero two-torsion points, hence the discriminant character.
Via the common wild inertia quotient we recover the same character from the $p$-torsion.
Thus $\phi$ identifies the two discriminant characters, giving $-3z^p/\Delta(E)\in\mathbb Q_3^{\times2}$.
This fixes $z^p\bmod3$, and enumerating $x\bmod9,y\bmod3$ gives the last column.
\end{proof}

\begin{lemma}\label{s23:trace}
Fix $(E,d,\phi)$ as in Lemma~\ref{s23:signed} and let $q\ge5$ be prime, possibly $q=p$.
In Sections~\ref{s23:section} and~\ref{s34:section}, write $\chi_q$ for the quadratic character of $\mathbb F_q^\times$, extended by $\chi_q(0)=0$.
If $q\nmid z$, the actual residues $(u,v)=(x,y)\bmod q$ satisfy
\begin{equation}\label{s23:good}
 u^2+v^3=z^p,\qquad
 -\chi_q(d)\sum_{X\in\mathbb F_q}\chi_q(X^3+3vX-2u)
 \equiv a_q(E)\pmod p.
\end{equation}
The equality on the left is in $\mathbb F_q$, and either coordinate may vanish.
If $q\mid z$, then
\begin{equation}\label{s23:bad}
 a_q(E)\equiv\chi_q(3d x/y)(q+1)\pmod p.
\end{equation}
\end{lemma}

\begin{proof}
For $q\nmid pz$, we obtain \eqref{s23:good} by counting points on $F_d$ and using $\phi$.
At $q\mid z$ write $u_0=x/y\bmod q$.
The cubic factors as $(U-du_0)^2(U+2du_0)$, so the reduction is split multiplicative if and only if $\chi_q(3du_0)=1$.
For $q\ne p$ Tate uniformization now gives \eqref{s23:bad} \cite[Propositions~2.11 and 2.12]{DDT34}.

At $q=p$, $E$ has good reduction.
If either curve is supersingular, local irreducibility forces both to be so and both traces vanish modulo $p$.
Otherwise both local representations have an unramified quotient of dimension one.
The cyclotomic determinant forces the other constituent to be ramified, so $\phi$ identifies the unique unramified constituents.
For ordinary reduction Frobenius $\pi$ acts invertibly on the \'etale quotient and $\pi^2-a_p\pi+p=0$ gives $\pi=a_p\bmod p$ there.
In the multiplicative case the unramified Tate quotient gives $\chi_p(3du_0)$, as required since $p+1\equiv1\bmod p$.
\end{proof}

\subsection{Local conditions and the sieve for \texorpdfstring{$w$}{w}}\label{s23:sieve}

Since $(x,d)\mapsto(-x,-d)$ preserves \eqref{s23:equation} and $F_d$, take $d>0$ and either sign of $x$.
Write $s=z/2^a$, so $|s|=w$, and put $a=h+12k$, taking $h=k=0$ if $a=0$ and $1\le h\le12$, $k\ge0$ otherwise.

For fixed $p$ we test $(E,d,h,s)$.
The same tuple must pass at every prime, but the pair $(u,v)$ in \eqref{s23:good} may vary with $q$.
At $q\ge5$ with $q\nmid z$, $(u,v)\mapsto(c^6u,c^4v)$ multiplies $u^2+v^3$ by $c^{12}$ and preserves the trace in \eqref{s23:good}.
With $c=2^{kp}$ this identifies the tests for $2^h s$ and $z$.
At $q\mid z$, $q\ge5$, allow either sign in \eqref{s23:bad}, giving $a_p(E)\equiv\pm1\bmod p$ when $p\mid z$.
Also $z^p\equiv(2^h s)^p\bmod72$ since $2^{12}\equiv1\bmod9$ and both powers vanish modulo $8$ when $k>0$.
The least $|z|$ represented is $2^h|s|$.

In addition to the residues of $z^p$ modulo $9$ in \eqref{s23:branches}, impose $d\in\{1,3\}$ and $h>0$ for \texttt{54a1}, and $h=0$ otherwise.
For \texttt{27a1} require $z^p\equiv1\bmod8$ and allow $d=2,6$, retaining $6$ even though \eqref{s23:branches} gives only $2$ after the sign change.
Allow $d\in\{3,6\}$ for \texttt{96a1} and $d\in\{1,2,3,6\}$ for the remaining curves.
When $i_2=5$, the possible residues of $z^p$ modulo $8$ split into two rows according to the reduction at $2$.
\[
\begin{array}{c|cc}
 &d\text{ odd}&d\text{ even}\\\hline
 \mathcal A:\ z^p\bmod8&1,5&1\\
 \mathcal B:\ z^p\bmod8&\varnothing&3,7 .
\end{array}
\]
In \eqref{s23:branches}, $z^p\equiv0\bmod9$ allows every $s$ divisible by $3$.
Define $\mu\in\mathbb F_p^\times$ by $e_{E,p}(\phi P,\phi Q)=e_{F_d,p}(P,Q)^\mu$.
Call $\phi$ symplectic when $\mu$ is square, so some scalar multiple preserves the pairing.

\begin{lemma}[Comparison of symplectic types]\label{s23:rows}
For $p=17,23$ we have $3\nmid z$, and for $p=13,23$ we have $2\nmid z$.
If $p=13$ and $3\mid z$, composing $\phi$ with the degree-two isogeny from \texttt{96a1} to \texttt{96a2} gives a symplectic isomorphism, and $(d,z^p)$ must lie in row $\mathcal B$.
\end{lemma}

\begin{proof}
At a prime of multiplicative reduction the square class of $\mu$ is given by the ratio of the minimal discriminant valuations \cite[Theorem~4.1]{FNS34}.
Modulo $p$ this ratio is $-6/3$ for \texttt{54a1} at $2$ and $-3/2$ for \texttt{96a1} at $3$.
At $2$ with inertia $Q_8$ or $3$ with inertia $\mathrm{Dic}_{12}$, faithful reduction identifies the inertial fields.
The type is symplectic if $(2/p)=1$ or $(3/p)=1$, respectively \cite[Theorems~4.6(1), 4.7(1) and proof of Theorem~5.1]{FNS34}.
It is unique since nonabelian inertia of order prime to $p$ acts absolutely irreducibly, with scalar centralizer and hence square multipliers.
For $p=17,23$ we have $(2/p)=1$ but $(-6/p)=-1$, excluding $3\mid z$.
For $p=13,23$ we have $(3/p)=1$ but $(-2/p)=-1$, excluding $2\mid z$.

Suppose now that $(2/p)=-1$ and $i_2=5$.
The calculation at $2$ in Lemma~\ref{s23:conductor} for $i_2=5$ uses only the parity of $d_0$, so it applies to $F_d$.
The rows $\mathcal A,\mathcal B$ above correspond to the two cases of \cite[Theorems~8--9 and Table~3]{FK23}.
Two curves with the same inertial field and $Q_8$ inertia have symplectically isomorphic inertia modules precisely when they lie in the same row.
In row $\mathcal A$ the triple $(v_2(c_4),v_2(c_6),v_2(\Delta))$ is either $(4,n,6)$ with $n\ge7$ and $c_4/2^4\equiv-1\bmod4$, or $(7,9,12)$.
In row $\mathcal B$ it is either $(6,n,12)$ with $n\ge10$ and $c_4/2^6\equiv1\bmod4$, or $(4,6,9)$.
The curves \texttt{96a1}, \texttt{864b1}, \texttt{864c1} lie in the first row and \texttt{96a2}, \texttt{864a1} in the second.
Let $\psi$ be the degree-two isogeny from \texttt{96a1} with kernel generated by $(12,0)$ in \eqref{s23:models}.
On the model at $3$ in the proof of Lemma~\ref{s23:signed} we quotient by $(0,0)$, giving $Y^2=X^3-8X^2+4X$.
Replacing $X$ by $X+3$ gives the model $Y^2=X^3+X^2-17X-33$ of \texttt{96a2}.
Since $e_p(\psi P,\psi Q)=e_p(P,\widehat\psi\psi Q)=e_p(P,Q)^2$, composition multiplies $\mu$ by $2$.
For $p=13$ and $3\mid z$, $E=\texttt{96a1}$ and $(-6/13)=(2/13)=-1$.
The composite is therefore symplectic, placing $F_d$ in row $\mathcal B$.
\end{proof}

For $p\ge23$ we impose no further restrictions on the multiplier.
If $p=11,13$ and $E$ has conductor $864$, the comparison at $3$ shows that $\phi$ is symplectic since $(3/p)=1$.
For $p=11$ we also have $(-6/p)=1$, so use $\mathcal A$ for \texttt{96a1}, \texttt{864b1}, \texttt{864c1} and $\mathcal B$ for \texttt{864a1}.
For $p=19$ use $\mathcal B$ for \texttt{96a1}, since $(-6/19)=(2/19)=-1$.
For $p=13$ we can exclude \texttt{27a1} and \texttt{288a1}.
Indeed, $13$ splits in their respective fields of complex multiplication, $\mathbb Q(\sqrt{-3})$ and $\mathbb Q(i)$.
Galois therefore permutes the two eigenspaces of the endomorphism ring on $E[13]$.
Via $\phi$ the image on $F_d[13]$ would lie in the normalizer of a split Cartan subgroup, again contradicting \cite[Theorem~1.2]{BDMTV34}.
Thus for $p=13$ there is a symplectic isomorphism $F_d[13]\simeq E'[13]$, where $E'$ is \texttt{96a2} or \texttt{864a1} in row $\mathcal B$, and \texttt{864b1} or \texttt{864c1} in row $\mathcal A$, as in \cite[Lemma~8.2]{FNS34}.
In computing traces we may still use \texttt{96a1} in place of its isogenous curve \texttt{96a2}.

We impose the conditions modulo $72$ and apply Lemma~\ref{s23:trace} at $5\le q\le409$, excluding $w=1$ and powers of $3$ by Lemma~\ref{s23:support}.
For $p\ge83$ take $e\in\{1,5,7,11\}$ congruent to $p\bmod12$.
Then $z^p\equiv z^{e+12}\bmod72$, since modulo $8$ and $9$ every unit has order dividing $12$ and every nonunit has cube zero.
At each of these primes $q\nmid z$, including $q=p$ if applicable, the traces in \eqref{s23:good} must be equal as integers since $4\sqrt{409}<83$.
The substitution $(u,v)\mapsto(c^6u,c^4v)$ with $c=z^{(p-e)/12}$ shows that we may use $z^e$ in place of $z^p$ at such $q$.

For each prime $5\le q\le409$ dividing $z$, first require that $q+1+a_q(E)$ or $q+1-a_q(E)$ have a prime divisor $p\ge83$ with $p\equiv e\bmod12$.
Both integers lie in $(0,451)$ by Hasse's bound, so $p\le450$ suffices for this step.
The prime found may depend on $q$.
To require $a_q(E)\equiv\pm(q+1)\pmod p$ at all primes $q\ge5$ dividing $z$ for the same $p$, take every prime $p\ge83$ in the prescribed class dividing
\begin{equation}\label{s23:gcd}
 G(E,w)=\gcd_{\substack{q\mid w\\q\ge5}}\big((q+1)^2-a_q(E)^2\big).
\end{equation}
Lemma~\ref{s23:support} makes the index set nonempty, and Hasse's bound gives $G(E,w)>0$.
Using all $q\ge5$ dividing $w$ thus requires no a priori bound on $p$.

\begin{computation}\label{s23:counts}
The table counts the tuples $(p,E,d,h,s)$ remaining after each step, except that the first count for $p\ge83$ uses $e=p\bmod12$ in place of $p$.
We treat $p=13$ separately in the proof of Theorem~\ref{s23:main}.
\begin{center}\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
$p$& Upper limit on $w$ & Local tests & Divisors of $w$ & Further primes\\
\midrule
$11$&$10^6$&389&82&82\\
$17$&$10^8$&37&5&5\\
$19$&$10^8$&35&5&0\\
$23$&$10^{12}$&0&0&0\\
$29$&$10^{12}$&768&25&1\\
$31$&$10^{12}$&570&15&1\\
$37$&$10^{12}$&31&2&2\\
$p\ge41$&$10^{12}$&266&41&0\\
\bottomrule
\end{tabular}
\end{center}
In the last row, $266$ counts $198$ tuples with $41\le p<83$ and $68$ with a residue $e$.
Of the $41$ tuples in the next column, $37$ have $41\le p<83$ and the others have $p=103,151,199,857$, one each.
For $p\ge23$ the four remaining tuples all have $(E,d,s)=(\texttt{54a1},1,\ell^4)$, with
\begin{equation}\label{s23:four}
 (p,h,\ell)=(29,7,353),\ (31,5,599),\ (37,3,947),\ (37,11,619).
\end{equation}
\end{computation}

\begin{proof}[Verification]
Fix $(E,d,h)$ and either $p<83$ or the residue $e$ for $p\ge83$.
To evaluate \eqref{s23:good} at $q\nmid z$, take all $u\in\mathbb F_q$ and let $v$ run through zero and representatives modulo fourth powers in $\mathbb F_q^\times$.
By the scaling above, a pair with the required trace and $r=u^2+v^3\ne0$ accounts for exactly the coset $r(\mathbb F_q^\times)^{12}$ of possible right-hand sides.
For the first count, use Section~\ref{sec:intervals} to enumerate the odd $s\in[-B,B]$ satisfying the conditions modulo $72$ and at $5\le q\le409$, with $B$ as in the table.
Exclude $|s|=3^j$ for $j\ge0$.
For the second count, if $p<83$ require $a_q(E)\equiv\pm(q+1)\pmod p$ at every prime $q\ge5$ dividing $s$.
We omit this step for $E=\texttt{96a1}$ and $41\le p<83$, which can only enlarge the list.
For $p\ge83$ use \eqref{s23:gcd} to recover the individual primes $p$.
For large $q\mid w$ we determine the trace using a point $P\in E(\mathbb F_q)$ of order $m>2\lfloor2\sqrt q\rfloor$, checking $mP=0$ and $(m/r)P\ne0$ for each prime $r\mid m$.
The Hasse interval for $\#E(\mathbb F_q)$ then contains just one multiple of $m$, determining $a_q(E)$.
Finally impose \eqref{s23:good} at the following additional primes $q$, omitting $q\mid ps$ only at this step.
\[
\begin{array}{c|l}
 p&q\\\hline
 19&433,733,757\\
 29,31,37&421,433,457,487,499,577,601,607,709\\
 \ge41&709,577,607,661,601,499,751,1087,2341,3301
\end{array}
\]
\end{proof}

In \eqref{s23:four} all four $h$ are positive and the minima of $\ell^4$ and $2^h\ell^4$ are $15\,527\,402\,881$ and $1\,987\,507\,568\,768$, respectively.
Thus for $p\ge23$ the sieve alone gives $w>10^{10}$ and $|z|>10^{12}$, with $w>10^{12}$ if $z$ is odd or $p\notin\{29,31,37\}$.

\subsection{Descent and the bounds for \texorpdfstring{$w$}{w}}\label{s23:cubicsection}

We first exclude the four cases in \eqref{s23:four} by a cubic descent.
To enumerate the possible unit factors, we will need to recognize a generator of the norm-one units of a cubic field.

\begin{lemma}\label{s23:unitdisc}
Let $K$ be a cubic field with one real embedding.
If a unit $\eta$ has real image $t>1$, then
\begin{equation}\label{s23:unitbound}
 \sqrt{|\operatorname{disc}K|}\le 2(t^{3/2}+2+t^{-3/2}).
\end{equation}
\end{lemma}

\begin{proof}
The nonrational unit $\eta$ generates $K$ since $[K:\mathbb Q]=3$.
Its other conjugates $\alpha,\bar\alpha$ have modulus $t^{-1/2}$, so
$\sqrt{|\operatorname{disc}K|}\le\sqrt{|\operatorname{disc}\mathbb Z[\eta]|}
=|t-\alpha|^2|\alpha-\bar\alpha|\le2t^{-1/2}(t+t^{-1/2})^2$.
\end{proof}

\begin{lemma}\label{s23:cubic}
None of the cases \eqref{s23:four} gives a solution for any $a=h+12k$ with $k\ge0$.
\end{lemma}

\begin{proof}
Write $z^p=2b^2$ with $b=2^m\ell^{2p}$, $m=(ph-1)/2+6pk$.
In the norm-Euclidean ring $\mathbb Z[\sqrt2]$ the factors of
$(x+b\sqrt2)(x-b\sqrt2)=(-y)^3$ are coprime since $\gcd(y,2b)=1$.
The units are generated by $-1,1+\sqrt2$, giving
\[
 x+b\sqrt2=\epsilon(r+v\sqrt2)^3,\qquad
 \epsilon\in\{1,1+\sqrt2,1-\sqrt2\}.
\]

Since $\gcd(x,b)=1$ and $x$ is odd, $\gcd(r,v)=1$ and $r$ is odd.
If $\epsilon=1$, then $b=v(3r^2+2v^2)$ with $v$ even.
The positive odd factor $3r^2+2v^2$ is $1$ or $\ell^{2p}$, since $\ell>3$ cannot divide both factors.
This contradicts its residue $3$ modulo $8$.

For $\epsilon=1+\delta\sqrt2$ with $\delta=\pm1$, comparison of the coefficients of $\sqrt2$ gives $b=3r^2v+2v^3+\delta(r^3+6rv^2)$, so $v$ is odd.
Put $u=v+\delta r$, which is even and coprime to $v$.
For the real root $\theta$ of the irreducible cubic $f(X)=X^3+3X-2$, put $K=\mathbb Q(\theta)$.
Then
\begin{equation}\label{s23:norm}
 b=u^3+3uv^2-2v^3=N_{K/\mathbb Q}(u-v\theta).
\end{equation}
At any prime dividing $u-v\theta$ the integer $v$ is a unit by coprimality, so $u/v$ is a root of $f$ modulo the underlying prime.
Above $2$ this root is zero, forcing the prime to be $(\theta)$ of norm $2$.
At $947$ there is no root.
For each remaining $\ell$ the unique root defines a unique degree-one prime since $\ell\nmid\operatorname{disc}(f)=-216$.
A generator $\gamma$ of norm $\ell$ is given in the basis $1,\theta,\theta^2$, together with the auxiliary prime $q$ and exponents used below.
\begin{center}\small
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$\ell$ & root & $\gamma$ & $q$ & $d_1$ & $d_2$ & $s$\\
\midrule
353&228&$(1,-4,6)$&5743&11&1914&638\\
599&390&$(3,2,4)$&61&1&155&93\\
619&348&$(-1,7,-3)$&223&1&74&0\\
\bottomrule
\end{tabular}
\end{center}
Equality of ideals in \eqref{s23:norm} now gives
\[
 u-v\theta=\theta^m\gamma^{2p}\eta,\qquad \eta\in\mathcal O_K^\times,\quad N(\eta)=1.
\]
The norm-one units form an infinite cyclic group since $K$ has signature $(1,1)$ and $N(-1)=-1$.
We claim that $\xi=1-\theta-\theta^2$, of norm one, generates this group.
Modulo both $2$ and $3$ the only repeated factor of $f$ is $X+1$.
Since $f(-1)=-6$ and $\operatorname{disc}(f)=-216$, Dedekind's index criterion gives $\mathcal O_K=\mathbb Z[\theta]$ and $\operatorname{disc}K=-216$.
Write $\xi^{-1}=\eta_0^e$ for a generator $\eta_0>1$.
Since $0<\theta<3/5$, we have $1<\xi^{-1}<25$.
If $e\ge3$, then $1<\eta_0^{3/2}<5$, so \eqref{s23:unitbound} would give $\sqrt{216}<2(5+2+1/5)=72/5$, a contradiction.
The reduction $\theta\mapsto9$ modulo $13$ sends $\xi$ to the nonsquare $2$, ruling out $e=2$.
Hence $e=1$.

Write $m=(ph-1)/2+6pk$ and $\eta=\xi^j$.
The coefficient of $\theta^2$ in $\theta^m\gamma^{2p}\xi^j$ must vanish.
To test this condition modulo $q$, we may ignore nonzero scalar factors.
We can also absorb any power of $\xi$ into the free exponent $j$.
Indeed, in $\mathcal O_K/q\mathcal O_K=\mathbb F_q[T]/(f)$ we have
\[
 \theta^{6pd_1}=A\xi^s,\qquad \xi^{d_2}=B,
\]
where $(A,B)=(1912,5542),(52,1),(1,183)$ in the order of the table.
Writing $k=d_1t+i$ replaces $j$ by $j+st$, which we reduce modulo $d_2$
even when it is negative. Thus it suffices to test the $T^2$ coefficient of
\[
 T^{(ph-1)/2+6pi}\gamma^{2p}(1-T-T^2)^j
       \pmod{q,\,T^3+3T-2},\qquad 0\le i<d_1,\quad 0\le j<d_2.
\]
Reduction by $T^3=2-3T$ gives a nonzero coefficient in all $21\,283$ cases,
contradicting \eqref{s23:norm}. The program \texttt{descent23.py} checks
the roots, norms, two identities and all three rectangles of exponents.
\end{proof}

\begin{theorem}\label{s23:main}
Let $p\ge11$ be prime and let $(x,y,z)$ be a non-trivial primitive solution of \eqref{s23:equation} other than $(\pm3,-2,1)$.
Let $w$ be the odd part of $z$.
Then $6\nmid z$, and some prime $q\ge5$ divides $w$.
If $p\ge23$, then $w>10^{12}$.
Moreover, $\gcd(z,6)=1$ for $p=23$ and $3\nmid z$ for $p=17$.
For $11\le p\le19$ the following bounds hold.
\begin{center}\small\normalfont
\begin{tabular}{@{}clll@{}}
\toprule
$p$ & Odd part & Absolute value & Further restrictions\\
\midrule
$11$ & $w\ge37\,487$ & $|z|\ge281\,901$ & $w\ge281\,901$ if $z$ is odd\\
$13$ & $w\ge10\,950\,407$ & $|z|\ge10\,950\,407$ & $2\nmid z$\\
$17$ & $w\ge30\,401\,149$ & $|z|\ge60\,802\,298$ & $w>10^8$ if $z$ is odd\\
$19$ & $w>10^8$ & $|z|>10^8$ &\\
\bottomrule
\end{tabular}
\end{center}
\end{theorem}
\begin{proof}
Lemma~\ref{s23:support} gives $6\nmid z$ and a prime divisor of $w$ greater than three.
For $p\ge23$, Computation~\ref{s23:counts} leaves only the four cases in \eqref{s23:four}, excluded by Lemma~\ref{s23:cubic}.
Lemma~\ref{s23:rows} gives $\gcd(z,6)=1$ at $p=23$.

Computation~\ref{s23:counts} also settles $p=19$.
For $p=11,17$ the bounds hold outside the respective search intervals since $|z|\ge w$.
For the surviving tuples we use $w=|s|$ and $|z|=2^{h+12k}|s|\ge2^h|s|$.
At $p=17$ we have $3\nmid z$ by Lemma~\ref{s23:rows}, and the five surviving tuples all have $E=\texttt{54a1}$, hence $h>0$.
Thus $w>10^8$ for odd $z$.
The minima of $|s|$ and $2^h|s|$ both occur at $(d,h,s)=(1,1,30\,401\,149)$, giving the bounds for $w$ and $|z|$, respectively.

\smallskip\noindent\emph{The exponent $11$.}
Of the $82$ tuples in Computation~\ref{s23:counts} we exclude the two with $(h,s)=(9,16129),(1,-17321)$.
In the first case $z^{11}=2b^2$ with $b=2^{49+66k}127^{11}$, so we use the factorization in $\mathbb Z[\sqrt2]$ from Lemma~\ref{s23:cubic}.
For $\epsilon=1$ the factor $3r^2+2v^2$ is $3\bmod8$, whereas every positive odd divisor of $b$ is $\pm1\bmod8$.
For $\epsilon=1\pm\sqrt2$, \eqref{s23:norm} would give a root of $T^3+3T-2$ modulo $127$, and there is none.

For the second let $n=34642=2\cdot17321$, $b=2^{5+66k}17321^5$, where $17321$ is prime.
Then $z^p=-nb^2$, and $x\pm b\sqrt{-n}$ are coprime since $\gcd(y,2nb)=1$.
Their product $(-y)^3$ makes their ideals cubes.
The class number is $80$, prime to $3$, and both units are cubes, so $x+b\sqrt{-n}=(r+v\sqrt{-n})^3$.
Comparing coefficients gives $x=r(r^2-3nv^2)$ and $b=v(3r^2-nv^2)$.
Since $\gcd(x,2\cdot17321)=1$, the factor $3r^2-nv^2$ is odd and prime to $17321$, hence equals $\pm1$.
Now $v$ is even and $3r^2-nv^2\equiv3\bmod8$, a contradiction.
The minima of $|s|$ and $2^h|s|$ among the remaining $80$ tuples occur at $(h,s)=(10,37\,487)$ and $(0,281\,901)$, respectively.

\smallskip\noindent\emph{The exponent $13$.}
Lemma~\ref{s23:rows} forces $a=0$, so $w=|z|$.
Section~\ref{s23:sieve} leaves eleven pairs $(E,d)$ before sieving, with $d=6$ for \texttt{96a1}, $d=2,6$ for \texttt{864a1} and $d=1,2,3,6$ for \texttt{864b1} and \texttt{864c1}.
For each pair enumerate the odd $z$ with $1<|z|\le10\,950\,407$, excluding powers of $3$ in absolute value.
The conditions modulo $72$ and at the primes $5\le q\le409$ other than $13$ leave $187$ triples $(E,d,z)$.
At $q=13$ use \eqref{s23:good} if $13\nmid z$ and require $a_{13}(E)\equiv\pm1\bmod13$ otherwise.
This leaves $47$ triples, and testing all remaining prime divisors $q\ge5$ of $z$ leaves seven.
A solution giving one of these triples would yield a symplectic isomorphism $F_d[13]\simeq E'[13]$ with $(d,E')=(6,\texttt{96a2})$ if $3\mid z$ and $(3,\texttt{864c1})$ otherwise.
The earlier tests at $43$ and $181$ compared Frobenius traces modulo $13$. We return to these primes to test the stronger requirement that the isomorphism preserve the Weil pairing after rescaling.
We first use $q=43$ and then, for the remaining triples with $3\mid z$, $q=181$.
In each comparison $q\nmid z$.
For each fixed triple $(E,d,z)$ and each prime $q$ at which it is tested, let $(u,v)$ run through the solutions of \eqref{s23:good} and form the curves
\[
 F_{d,u,v}:\quad Y^2=X^3+3d^2vX-2d^3u
 \qquad\text{over }\mathbb F_q,
\]
taking one coefficient pair $(C,D)$ per orbit under $(C,D)\mapsto(c^4C,c^6D)$ for $c\in\mathbb F_q^\times$.
This counts each $\mathbb F_q$-isomorphism class once for that triple.
On the $13$-torsion of each of these curves and of $E'$ modulo $q$, Frobenius $\pi$ is nonscalar with a repeated eigenvalue $\lambda$, as checked below.
For each such curve $A$ over $\mathbb F_q$ and $P\in A[13]$ off the eigenline put
\[
 \mathcal G(A)=\sum_{i=1}^{12}\left(\frac{i}{13}\right)e_{13}(P,\pi P)^i .
\]
Any other such point is $bP+c(\pi-\lambda)P$ with $b,c\in\mathbb F_{13}$ and $b\ne0$.
As $(\pi-\lambda)^2=0$, this change has determinant $b^2$ on $(P,\pi P)$ and raises the pairing to the power $b^2$.
Thus $\mathcal G(A)$ is independent of $P$, and replacing $P$ by $\pi P$ gives $\mathcal G(A)^q=\mathcal G(A)$.
For a solution, the isomorphism $F_d[13]\simeq E'[13]$ can be scaled to preserve the pairing.
Good reduction identifies the $13$-torsion with that of the reductions compatibly with Frobenius and the pairings, so the isomorphism carries $(P,\pi P)$ to a pair giving the same sum.

On each model the trace $t$ satisfies $t^2\equiv4q\bmod13$.
For $\lambda=t/2$ modulo $13$, the gcd of the $13$-division polynomial with the numerator of $X(P)^q-X([\lambda]P)$ has degree six.
Its roots give the pairs $\{\pm P\}$ with $\pi P=[\lambda]P$, since $-\lambda$ is not an eigenvalue.
Thus there is exactly one eigenline.
The complementary factor of degree $78$ is separable since $q\ne13$ and its roots are the abscissas of the points off the eigenline.
Over the resulting product of finite fields adjoin $Y$ with $Y^2=f(X)$ for the cubic of the model.
Put $P=(X,Y)$ and $\pi P=(X^q,Yf(X)^{(q-1)/2})$.
Using Miller functions with the same leading coefficient at infinity, we compute componentwise
$e_{13}(P,\pi P)=-f_{13,\pi P}(P)/f_{13,P}(\pi P)$ \cite[Theorem~23.30]{Suth23}.
The result lies in the original algebra since changing the sign of $Y$ negates both points.

Retain $(E,d,z)$ at $q$ only if some $(u,v)$ satisfying \eqref{s23:good} gives $\mathcal G(F_{d,u,v})=\mathcal G(E'\bmod q)$.
At $43$ the values for \texttt{96a2} and \texttt{864c1} are $20$ and $23$, respectively.
For $z=1835739$ every $F_{d,u,v}$ gives $23$ instead of $20$, and for $z=3853369$ each gives $20$ instead of $23$.
Of the five remaining triples, four have $E'=\texttt{96a2}$, with $\mathcal G(E'\bmod181)=70$.
For $z=3429099,-5902041,9727083$ every $F_{d,u,v}$ gives $111$ there.
Thus the $14$ comparisons at $43$ and $11$ at $181$ leave only $z=-8308941,-10950407$.

Take $z=-n$ with $n=8308941=3\ell$, where $\ell=2769647$ is prime.
If $y$ were even we would have $x^2\equiv-n\equiv3\bmod8$.
Thus $\gcd(y,2n)=1$ and the factors $x\pm n^6\sqrt{-n}$ are coprime.
The class number of $\mathbb Z[\sqrt{-n}]$ is $3064$, again prime to $3$.
Comparing coefficients as above gives
\[
 x=r(r^2-3nv^2),\qquad v(r^2-\ell v^2)=n^6/3.
\]
As $r\mid x$ we have $\gcd(r,n)=1$.
Thus $r^2-\ell v^2$ is prime to $\ell$ and is congruent to $1+v^2\ne0$ modulo $3$.
It therefore equals $\pm1$ and $|v|=3^5\ell^6$.
Now $3\mid v$, so the sign is positive.
As $\ell\equiv1\pmod{11}$, this gives $r^2=1+3^{10}\ell^{13}\equiv2\pmod{11}$, a contradiction.

For $n=34642,8308941$ the orders $\mathbb Z[\sqrt{-n}]$ are maximal since $n$ is squarefree and $-n\equiv2,3\bmod4$, respectively.
To verify the class numbers, count primitive reduced forms $[r,s,t]$ with $s^2-4rt=-4n$, $1\le r\le\sqrt{4n/3}$ and $|s|\le r\le t$, taking $s\ge0$ if $|s|=r$ or $r=t$.
The only remaining triple is $(E,d,z)=(\texttt{864c1},3,-10\,950\,407)$, proving $w=|z|\ge10\,950\,407$ at $p=13$.
\end{proof}
\section{The signature \texorpdfstring{$(3,4,p)$}{(3,4,p)}}\label{s34:section}

Let $p\ge11$ be prime, and suppose that $x,y,z$ are pairwise coprime nonzero integers satisfying
\[
 x^3+y^4=z^p.
\]
Write $|z|=2^a w$ with $w$ positive and odd.
By Lemma~\ref{lem:units}, $|z|>1$.

The triple $(y^2,x,z)$ satisfies \eqref{s23:equation} and cannot be one of the two excluded solutions, since $y^2\ne\pm3$.
We use two consequences of the square in the first coordinate.
It determines the sign at each prime $q\ge5$ dividing $z$, and it restricts the traces at primes of good reduction.
The tests at $7$ and $17$ will give $\gcd(z,6)=1$.

\subsection{The restriction \texorpdfstring{$\gcd(z,6)=1$}{gcd(z,6) = 1}}\label{s34:reduction}
By Lemma~\ref{s23:signed} we may fix $\phi:F_d[p]\to E[p]$ with $F_d$ given by $V^2=U^3+3d^2xU-2d^3y^2$.
We keep the sign of $d$ throughout the local tests, since changing it as in Section~\ref{s23:sieve} would replace $y^2$ by $-y^2$.
Let $q\ge5$ be a prime, possibly $p$, and write $(u,v)=(x,y)\bmod q$.
If $q\nmid z$, Lemma~\ref{s23:trace} gives
\begin{equation}\label{s34:good}
 u^3+v^4=z^p,\qquad
 t=-\chi_q(d)\sum_{\lambda\in\mathbb F_q}\chi_q(\lambda^3+3u\lambda-2v^2)
 \equiv a_q(E)\pmod p.
\end{equation}
The first equality holds in $\mathbb F_q$, and either $u$ or $v$ may vanish.
If $q\mid z$, then $q\nmid xy$ and $y^2/x\equiv-(x/y)^2\bmod q$.
Thus the sign in \eqref{s23:bad} is determined by $d$ alone at each such $q$, and
\begin{equation}\label{s34:mult}
 a_q(E)\equiv\chi_q(-3d)(q+1)\pmod p.
\end{equation}
To test \eqref{s34:good} for all right-hand sides at once, let $v$ run through zero and one representative of each coset of $(\mathbb F_q^\times)^3$ in $\mathbb F_q^\times$, and take all $u\in\mathbb F_q$.
For $c\in\mathbb F_q^\times$ the scaling
$(u,v)\mapsto(c^4u,c^3v)$ multiplies $r=u^3+v^4$ by $c^{12}$
and preserves $t$ via $(U,V)\mapsto(c^2U,c^3V)$.
Indeed, if $v\ne0$ write $v=c^3v_0$ with $v_0$ a chosen representative and start from $(c^{-4}u,v_0)$.
Thus each pair tested with $r\ne0$ and the required trace accounts for precisely
the right-hand sides in $r(\mathbb F_q^\times)^{12}$.

Suppose $2\mid z$.
Then $y^2\equiv1\pmod8$, so Lemma~\ref{s23:signed} gives $E=\texttt{54a1}$ and $d=1$.
Since $a_7(E)=-1$ and the right side of \eqref{s34:mult} is $8$ at $7$, we have $7\nmid z$.
The nonzero cubes modulo $7$ are $\pm1$, so take $v=0,1,2,3$.
For the $24$ pairs with $u^3+v^4\ne0$, the sum in \eqref{s34:good} gives
$t\in\{-5,-3,0,1,2,4\}$, none congruent to $-1$ modulo $p$.
Thus $z$ is odd and $|z|=w$.

Let $R_d$ denote the condition $z\equiv1\pmod4$ for odd $d$, and the condition
$z\equiv3\pmod4$ or $z\equiv9\pmod{16}$ for even $d$.

\begin{lemma}\label{s34:places}
Every triple $(E,d,z)$ arising from the comparison satisfies one of the following rows.
The second column gives the row numbers in \cite[Table~1]{FNS34}.
\begin{center}\small
\begin{tabular}{@{}lcccl@{}}
\toprule
$E$ & Row & $d$ & Condition at $2$ & $z^p\bmod9$\\
\midrule
\texttt{27a1}&4&$-2,6$&$z\equiv1\bmod16$&$1,4$\\
\texttt{96a1}&5&$6$&$z\equiv9\bmod16$&$0$\\
\texttt{288a1}&2,6&$\mathcal D$&$R_d$&$1,5,7,8$\\
\texttt{864a1}&2,6&$\mathcal D$&$R_d$&$2,8$\\
\texttt{864b1}&2,6&$\mathcal D$&$R_d$&$1,4$\\
\texttt{864c1}&5&$\pm2,\pm6$&$z\equiv9\bmod16$&$1,4$\\
\bottomrule
\end{tabular}
\end{center}
\end{lemma}

\begin{proof}
The last column follows from \eqref{s23:branches}.
At $2$ both curves have potentially good reduction with inertia of order dividing $24$.
Since reduction modulo $p$ is faithful on these groups, $\phi$ identifies the inertia kernels.
We may therefore use the column of curves in \cite[Table~1]{FNS34} with $(a,b,c)=(y^2,x,z)$ and twist $d$.

Since $z$ is odd and $y^2\not\equiv2\bmod4$, rows $1$ and $3$ are impossible.
Lemma~\ref{s23:support} gives $x\not\equiv4\bmod8$, excluding row $7$.
In row $2$, $y$ is even, so $z\equiv z^p\equiv x^3\equiv x\bmod4$, giving $1$ or $3$ for odd or even $d$, respectively.
In rows $4,5,6$, $y$ is odd and $x\equiv0,2,-2\bmod8$, respectively.
Thus $z^p\equiv1,9,9\bmod16$, respectively, and likewise for $z$ since raising to $p$ is an automorphism fixing $1,9$.
In row $4$ we have $E=\texttt{27a1}$ and $d=d_0=2k$ with $ky^2\equiv-1\bmod4$ and $3\nmid d$ by Lemmas~\ref{s23:conductor} and~\ref{s23:signed}.
This forces $d=-2$.
The table allows the additional value $6$ in this row so that its counts can be checked directly against the archived sieve.

For $3\mid z$, \eqref{s23:branches} gives $E=\texttt{96a1}$, hence row $5$ and $d=\pm6$.
As $y^2\equiv1$ and $x\equiv-1\bmod3$, Lemma~\ref{s23:signed} gives $1\equiv(d/3)(y^2/x)\equiv-d/3\bmod3$, forcing $d=6$.
\end{proof}

\begin{lemma}\label{s34:small}
We have $3\nmid z$.
\end{lemma}

\begin{proof}
Suppose $3\mid z$.
By Lemma~\ref{s34:places} we have $E=\texttt{96a1}$, $d=6$ and $z\equiv9\pmod{16}$.
At $q=17$ we have $a_{17}(E)=-6$, whereas the right side of \eqref{s34:mult} is $18$.
Since $p\nmid24$, we have $17\nmid z$, even if $p=17$.

Cubing is bijective modulo $17$, so take $v=0,1$.
For each $v$ exactly one $u$ gives $u^3+v^4=0$.
For the remaining $32$ pairs \eqref{s34:good} gives
\[
 t\in\{-8,-5,-4,-3,-2,0,1,2,3,4,6,7,8\}.
\]
Thus $t\equiv-6\bmod p$ forces $t=7$, $p=13$.
Lemma~\ref{s23:rows} then requires row $\mathcal B$, whereas $d$ even and $z^{13}\equiv1\bmod8$ give row $\mathcal A$.
\end{proof}

\subsection{The sieve and the bounds for \texorpdfstring{$w$}{w}}

Suppose $p\ge23$ and $w\le10^{12}$.
Apply Computation~\ref{s23:counts} to $(y^2,x,z)$, allowing the simultaneous sign change in Section~\ref{s23:sieve}.
This change leaves $z$ fixed.
All four cases in \eqref{s23:four} have $h>0$, hence $2\mid z$, contrary to Section~\ref{s34:reduction}.
Thus the sieve of Section~\ref{s23:sieve} suffices for $p\ge23$.

For $p=11,13,17,19$ we retain the square $y^2$ in the sieve.
We fix $E$ and the signed twist $d$ at all primes, allowing $(u,v)$ to vary with $q$.
Here we omit $q=p$ and impose no further symplectic conditions.

\begin{computation}\label{s34:finite}
Let $h=10^{10}$ for $p=11,13$ and $h=10^{12}$ for $p=17,19$.
Consider the triples $(E,d,z)$ of Lemma~\ref{s34:places} with $1<|z|\le h$ and $\gcd(z,6)=1$.
First impose \eqref{s34:good} or \eqref{s34:mult}, as appropriate, at every prime $5\le q\le409$ other than $p$.
Then impose \eqref{s34:mult} at all prime divisors $q\ne p$ of $z$.
Counting distinct twists $d$ separately gives
\[
\begin{array}{l|rrrr}
 p&11&13&17&19\\\hline
 5\le q\le409,\ q\ne p&269&26&0&0\\
 \text{then all }q\mid z,\ q\ne p&13&0&0&0
\end{array}
\]
\end{computation}

\begin{proof}[Verification]
Fix $p,E,d$ and a prime $5\le q\le409$ with $q\ne p$.
Use the representatives in Section~\ref{s34:reduction}, retaining $r=u^3+v^4\ne0$ when $t\equiv a_q(E)\bmod p$.
Since $\mathbb F_q^\times$ is cyclic, a nonzero residue $z\bmod q$ passes the test if and only if
\[
 (z^p/r)^{(q-1)/\gcd(12,q-1)}=1\quad\text{in }\mathbb F_q
\]
for at least one retained $r$.
Include $z\equiv0\bmod q$ precisely when \eqref{s34:mult} holds.
Combine these conditions with the classes modulo $144$ from Lemma~\ref{s34:places}, omitting multiples of $3$ by Lemma~\ref{s34:small}.
Apply Section~\ref{sec:intervals} on $[-h,h]$, omitting $|z|\le1$.
For each remaining triple ($269$ at $p=11$ and $26$ at $p=13$), factor $|z|$ and test \eqref{s34:mult} at every prime divisor other than $p$.
\end{proof}

\begin{theorem}\label{s34:main}
Let $p\ge11$ be prime and let $(x,y,z)$ be a non-trivial primitive solution of $x^3+y^4=z^p$.
Let $w$ be the odd part of $z$.
Then $\gcd(z,6)=1$ and
\[
 |z|=w>
 \begin{cases}
  10^{10} & p=11,13,\\
  10^{12} & p\ge17.
 \end{cases}
\]
\end{theorem}
\begin{proof}
Section~\ref{s34:reduction} gives $\gcd(z,6)=1$, so $|z|=w$.
The argument from Computation~\ref{s23:counts} above settles $p\ge23$, and Computation~\ref{s34:finite} settles $p=13,17,19$.
For $p=11$ the same computation leaves thirteen triples $(E,d,z)$.
For these triples a trace congruence modulo $11$ alone may leave several traces within the Hasse interval. We choose a further prime $q\nmid 11z$ for each triple so that either \eqref{s34:good} fails or Frobenius acts by a scalar on $E[11]$.
In the latter case we will obtain a congruence modulo $121$.
The last column gives all traces $t$ satisfying \eqref{s34:good} as $d$ runs over the listed values.
One can use the same coset test as in Computation~\ref{s34:finite}. For a direct check, \texttt{scalar.py} takes every $v\in\mathbb F_q$ and each cube root $u$ of $z^{11}-v^4$, and evaluates the sum in \eqref{s34:good}.
\begin{center}\small
\begin{tabular}{@{}rlcrrl@{}}
\toprule
$z$ & $E$ & $d$ & $q$ & $a_q(E)$ & $t$\\
\midrule
$-2532443759$&\texttt{27a1}&$-2,6$&823&$5$&$-6$\\
$2589899311$&\texttt{288a1}&$\pm6$&709&$-30$&$-41$\\
$-3310611611$&\texttt{288a1}&$\pm3$&709&$-30$&$-8,14$\\
$-6726151991$&\texttt{864b1}&$-6$&457&$-30$&$\varnothing$\\
$8443270529$&\texttt{288a1}&$\pm3$&709&$-30$&$-19$\\
$-9241691579$&\texttt{288a1}&$\pm1$&709&$-30$&$-41,47$\\
$9930720701$&\texttt{288a1}&$\pm1$&709&$-30$&$-19,14,25$\\
\bottomrule
\end{tabular}
\end{center}

In the fourth row no pair $(u,v)$ satisfies \eqref{s34:good} at $q=457$.
In the others $E$ has $j=0$ at $823$ or $j=1728$ at $709$.
The corresponding models \eqref{s23:models} admit $(U,V)\mapsto(\zeta_3 U,V)$ or $(U,V)\mapsto(-U,\zeta_4 V)$, respectively, where $\zeta_i$ has order $i$.
The automorphisms are defined over $\mathbb F_q$ since $823\equiv1\bmod3$ and $709\equiv1\bmod4$.
They satisfy $T^2+T+1=0$ and $T^2+1=0$, respectively, since the endomorphism ring has no zero divisors.
Both polynomials are irreducible modulo $11$, so $E[11]$ is a line over $\mathbb F_{121}$.
Frobenius commutes with the automorphism and thus acts by some $\lambda\in\mathbb F_{121}$.
As an $\mathbb F_{11}$-linear map, multiplication by $\lambda$ has eigenvalues $\lambda,\lambda^{11}$. They coincide since $a_q(E)^2-4q$ equals $-27\cdot121$ or $-16\cdot121$, respectively.
Hence $\lambda\in\mathbb F_{11}$, and Frobenius is scalar also on $F_d[11]$ by $\phi$.

Let $M$ be Frobenius on the $11$-adic Tate module of the reduction of $F_d$.
Lifting the scalar to $b\in\mathbb Z_{11}$ gives $M=bI+11A$ with $A$ integral.
Consequently
\[
 t^2-4q=121\bigl((\operatorname{tr} A)^2-4\det A\bigr).
\]
Subtracting $a_q(E)^2-4q$ gives $121\mid(t-a_q(E))(t+a_q(E))$.
The second factor is a unit at $11$ since $t\equiv a_q(E)\not\equiv0\pmod{11}$.
Thus $121\mid t-a_q(E)$, and Hasse's bound $|t-a_q(E)|\le4\sqrt q<121$ forces equality of the traces.
No entry in the last column equals $a_q(E)$.
\end{proof}
\section{Preliminaries on modularity and level lowering}\label{sec:common}

The proof of Theorem~\ref{thm:div457} uses Lemmas~\ref{lem:kummer}, \ref{s35:cliff}, \ref{lem:prescribed} and~\ref{lem:kernel} below.
In Sections~\ref{s35:section} and~\ref{s37:section} we use the $s$-torsion of an auxiliary elliptic curve to prove modularity of the representations attached to solutions of $x^3+y^s=z^p$ for $s=5,7$.
The exponent $p$ plays a different role. We reduce modulo a prime above $p$ to bound $w$.
In the absolutely irreducible case we need a single Hilbert newform of prescribed local types and one prime of its coefficient field at which all the trace congruences hold.
We explain how to retain this simultaneity when passing to matrices over finite fields.

We use covariant Tate modules, arithmetic Frobenius and $\mathrm{HT}(\chi_p)=1$ for the $p$-adic cyclotomic character, with reduction $\bar\chi_p$.
Write $G_L$ for the absolute Galois group of $L$, $I_v$ for the inertia group at $v$ and $q_v$ for the cardinality of the residue field.

\subsection{Local lifts and irreducibility}
At the places of toric reduction above divisors of $z$ considered below, the period coordinates in the toric uniformization will have valuations divisible by $p$.
The next lemma gives the local conditions needed to omit these places from the level, even when $v\mid p$.

\begin{lemma}\label{lem:kummer}
Let $L$ be a non-archimedean local field of characteristic zero with place $v$, unramified over $\mathbb Q_p$ if $v\mid p$.
Let $k$ be a finite field of characteristic $p$ and let $\xi:G_L\to\{\pm1\}$ be unramified, with reduction $\bar\xi$ in $k^\times$.
Consider an extension
\[
 0\longrightarrow k(\bar\xi\bar\chi_p)\longrightarrow V
 \longrightarrow k(\bar\xi)\longrightarrow0.
\]
Suppose that for some finite unramified extension $L'/L$ the class of $V\otimes\bar\xi^{-1}$ over $L'$ lies in
\[
 (\mathcal O_{L'}^\times/\mathcal O_{L'}^{\times p})\otimes_{\mathbb F_p} k
 \ \subseteq\
 (L'^\times/L'^{\times p})\otimes_{\mathbb F_p} k
 \simeq H^1(G_{L'},k(1)).
\]
If $v\nmid p$, then $V$ is unramified with Frobenius trace $\bar\xi(\operatorname{Frob}_v)(1+q_v)$.
If $v\mid p$, then $V$ is finite flat and admits a crystalline lift of determinant $\chi_p$ and weights $0,1$ at every embedding.
\end{lemma}

\begin{proof}
Under the Kummer isomorphism the subspace on the left is the kernel of the normalized valuation modulo $p$, extended $k$-linearly.
Restriction in cohomology corresponds to $L^\times\hookrightarrow L'^\times$, which preserves normalized valuations since $L'/L$ is unramified.
Thus over $L$ the class already has the form $\sum_i [u_i]\otimes c_i$ with $u_i\in\mathcal O_L^\times$ and $c_i\in k$.
Away from $p$, adjoining $p$th roots of units is unramified by Hensel's lemma and the characters give the trace.

For $v\mid p$ choose lifts $\widetilde c_i\in W(k)$, the ring of Witt vectors of $k$.
Compatible $p$-power roots of $u_i$ give a Kummer cocycle $\kappa_i$ with values in $\mathbb Z_p(1)$.
Choosing a basis of $\mathbb Z_p(1)$, we obtain a lift of $V$ given by
\[
 g\longmapsto\xi(g)
 \begin{pmatrix}
 \chi_p(g)&\sum_i\widetilde c_i\kappa_i(g)\\
 0&1
 \end{pmatrix}.
\]
For units of infinite order the rational Kummer classes are crystalline by \cite[Example~9.2.8]{BC35}, and roots of unity give the zero rational class.
Crystalline classes form a subspace and $\xi$ is unramified, so this lift is crystalline of weights $0,1$ and has determinant $\chi_p$.

To prove finite flatness, fix a unit $u$ and take the disjoint union over $\mathcal O_L$ of the schemes $X^p=u^j$, $0\le j<p$.
With $r=\lfloor(i+j)/p\rfloor$ the group law is
\[
 (i,X)(j,Y)=(i+j-pr,XY/u^r).
\]
In a product with indices $j_1,\ldots,j_n$ the denominator is $u^{\lfloor(j_1+\cdots+j_n)/p\rfloor}$ for any grouping of the factors.
In particular $(j,X)^p=(0,X^p/u^j)=(0,1)$.
Projection onto $j$ gives a finite flat extension of $\mathbb Z/p$ by $\mu_p$ whose fibre at $1$ represents $[u]$.
Tensoring with $k$ over $\mathbb F_p$ amounts to taking a product indexed by a basis of $k$.
Let $G$ be the pullback of the product of these extensions for the $u_i$ along the diagonal on the constant quotients $k$.
With $A=\mu_p\otimes_{\mathbb F_p}k$ in additive notation, push out the kernel by $f:\prod_i A\to A$, $(a_i)\mapsto\sum_i c_i a_i$.
The pushout $(G\times A)/\operatorname{graph}(-f)$ is finite flat.
Indeed, after the finite faithfully flat base change adjoining a $p$th root of each $u_i$, the extensions split by the displayed group law. The pushout then becomes $k\times A$, so the assertion follows by descent.
On the generic fibre the diagonal pullback collects the Kummer cocycles, and $f$ takes their required linear combination.
The twist by $\bar\xi$ is defined by descent along a finite \'etale cover of $\operatorname{Spec}\mathcal O_L$.
\end{proof}

\begin{lemma}\label{s35:cliff}
Let $\ell\ge5$ be prime and $F$ a number field unramified at $\ell$.
Let $\sigma$ be an absolutely irreducible two-dimensional mod $\ell$ representation of $G_F$.
Suppose that at some $v\mid\ell$, for a fundamental character $\omega_d$ of niveau $d$, we have
\[
 (\sigma|_{I_v})^{\mathrm{ss}}\simeq\omega_d^{a_1}\oplus\omega_d^{a_2},
 \qquad a_i=\sum_{j=0}^{d-1} e_{ij}\ell^j,\quad e_{ij}\in\{0,1\}.
\]
Then $\sigma|_{G_{F(\zeta_\ell)}}$ is absolutely irreducible.
\end{lemma}

\begin{proof}
Put $H=G_{F(\zeta_\ell)}$ and work over $\overline{\mathbb F}_\ell$.
Suppose $H$ stabilizes a line in the representation space.
Its $G_F$-orbit contains at least two lines, all $H$-stable by normality.
If it contained at least three, $H$ would act by scalars and an eigenline of a lift of a generator of $G_F/H$ would be $G_F$-stable.
Thus the orbit has size two.
Let $\tau\in I_v$ lift a generator of tame inertia.
Since $v$ is totally ramified in $F(\zeta_\ell)/F$, the image of $\tau$ generates $G_F/H$ and interchanges the two lines.
In a basis adapted to these lines $\sigma(\tau)$ is antidiagonal, so its eigenvalues have ratio $-1$.
As $\omega_d(\tau)$ has order $\ell^d-1$, this gives
\[
 a_1-a_2\equiv(\ell^d-1)/2\pmod{\ell^d-1}.
\]
But $|a_1-a_2|\le(\ell^d-1)/(\ell-1)<(\ell^d-1)/2$.
\end{proof}

If the characters are initially given at different niveaux, take a common multiple $d$.
For $f\mid d$ and compatible choices of fundamental characters, writing $\omega_f^a$ as $\omega_d^{a(\ell^d-1)/(\ell^f-1)}$ repeats the $f$ base-$\ell$ digits of $a$ exactly $d/f$ times.
Changing the residue embedding merely permutes the digits cyclically.
We first apply Lemma~\ref{s35:cliff} over $\mathbb Q$, since $s$ ramifies in the maximal real subfield of $\mathbb Q(\zeta_s)$.

\begin{lemma}\label{lem:auxiliary}
Let $s\in\{5,7\}$ and let $x,y,z$ be pairwise coprime nonzero integers satisfying $x^3+y^s=z^p$ for a prime $p\ge11$.
Put $t=-y^s/x^3$ and
\[
 E_t:\quad Y^2+3XY+tY=X^3.
\]
Then $E_t[s]$ is absolutely irreducible over $\mathbb Q(\zeta_s)$.
\end{lemma}
\begin{proof}
The point $(0,0)$ has order three, since its tangent $Y=0$ meets $E_t$ there with multiplicity three.
Complex conjugation has distinct eigenvalues $1,-1$ on $E_t[s]$, so any $G_{\mathbb Q}$-stable line over $\overline{\mathbb F}_s$ would be one of its two $\mathbb F_s$-rational eigenlines.
Together with $(0,0)$ this line would give a rational cyclic $3s$-isogeny.
By \cite[\S9.1, Table~4]{f37LR} the reduced denominator of $j(E_t)$ would then be $2^d$, with $d\in\{1,3,5,15\}$ for $s=5$ and $d\in\{1,3,7,21\}$ for $s=7$.

By Lemma~\ref{lem:units} we have $|z|>1$.
At any prime $q\mid z$, the identity $1-t=z^p/x^3$ gives $t\equiv1\bmod q$.
Hence
\[
 j(E_t)=\frac{27(9-8t)^3}{t^3(1-t)},\qquad
 v_q(j(E_t))=3v_q(3)-pv_q(z)<0 .
\]
Thus $|z|$ would be a power of two and $d=pv_2(z)$, but no listed $d$ has a prime divisor at least $11$.
This proves absolute irreducibility over $\mathbb Q$.

Scaling the coordinates by $x^2,x^3$ gives an integral model with $a_1=3x$, $a_3=-y^s$ and all other coefficients zero.
Its discriminant is $-27y^{3s}z^p$ and $c_4=9x(9x^3+8y^s)$.
If $s\nmid yz$ the discriminant is a unit at $s$, and otherwise $c_4$ is a unit there by primitivity.
Consequently the curve is semistable at $s$.
In the multiplicative case Tate uniformization gives the characters $1$ and $\bar\chi_s|_{I_s}$ on inertia, so the exponents in Lemma~\ref{s35:cliff} are $0,1$ with $d=1$.
In the good case $E_t[s]$ is finite flat at $s$, so Raynaud's theorem \cite[Th\'eor\`eme~3.4.3 and Corollaire~3.4.4]{Ray35} gives exponents with base-$s$ digits in $\{0,1\}$.
The lemma now applies with $F=\mathbb Q$ and $\ell=s$.
\end{proof}

\subsection{Level lowering and ray class characters}
For an absolutely irreducible representation we use the theorem of Breuil and Diamond to prescribe the Weil--Deligne types of a single modular lift at all places in a finite set.

\begin{lemma}\label{lem:prescribed}
Let $p\ge7$ be prime, let $F$ be a totally real number field and let $\bar\rho:G_F\to\mathrm{GL}_2(\overline{\mathbb F}_p)$ be a continuous modular representation of determinant $\bar\chi_p$, absolutely irreducible on $G_{F(\zeta_p)}$.
Let $S$ be a finite set of finite places containing the places above $p$ and those where $\bar\rho$ ramifies.
At each $v\in S$ choose a lift $\rho_v$ of $\bar\rho|_{G_{F_v}}$ of determinant $\chi_p$, crystalline of weights $0,1$ at every embedding if $v\mid p$.
For $v\nmid p$ in $S$ let $n_v$ be the conductor exponent of the Weil--Deligne representation of $\rho_v$.
Then there is a Hilbert newform of parallel weight two, trivial central character and exact level
\[
                         \prod_{v\in S,\ v\nmid p}\mathfrak p_v^{n_v}.
\]
For one embedding of its Hecke field into $\overline{\mathbb Q}_p$, the associated Galois representation $\rho$ in our convention lifts $\bar\rho$.
At each $v\in S$ away from $p$, the Weil--Deligne representations of $\rho|_{G_{F_v}}$ and $\rho_v$ have isomorphic pairs $(r|_{I_v},N)$.
\end{lemma}

\begin{proof}
We verify the hypotheses of Breuil--Diamond \cite[Theorem~3.2.2]{BD35} with $\psi=\chi_p$.
Choose a coefficient field over which all $\rho_v$ and the lines specified below are defined and whose residue field contains a quadratic extension of a field of definition of $\bar\rho$.
The representation $\bar\rho$ is totally odd since $\det\bar\rho=\bar\chi_p$, and $\det\rho_v=\psi|_{G_{F_v}}$.
Since $p\ge7$, the exceptional image condition at $5$ does not apply.
For each $v\in S$, write $(r_v,N_v)$ for the Weil--Deligne representation of $\rho_v$ and prescribe the isomorphism class of $(r_v|_{I_v},N_v)$.
For $v\mid p$ the inertia action in this pair is trivial and $N_v=0$ by crystallinity.
The pair determines the conductor even for unramified $r_v$ with nonzero monodromy, since
\[
 a(r_v,N_v)=\operatorname{Sw}(r_v)+2-\dim\big((\ker N_v)^{I_v}\big).
\]

Take $T$ to consist of the $v\mid p$ for which $\rho_v$ is potentially ordinary.
In two cases hypothesis~(iv) requires a $G_{F_v}$-stable line of character $\sigma_v$ with $(\sigma_v\chi_p^{-1})(I_v)$ finite.
For $v\in T$, ordinarity over a sufficiently large finite Galois extension gives a line on which inertia acts by $\chi_p$, with unramified quotient (cf.\ the dual convention in \cite[\S2]{KT35}).
Any such line maps to zero in the unramified quotient since $\chi_p$ is nontrivial on this inertia group.
Thus the line is unique. Its $G_{F_v}$-conjugates have the same inertia character by normality, so it is $G_{F_v}$-stable and $\sigma_v\chi_p^{-1}$ is unramified over the extension.
For $v\nmid p$ with $N_v\ne0$, take $\ker N_v$.
The Weil group preserves this line and the monodromy factor $\exp(tN_v)$ acts trivially on it.
By density the line is $G_{F_v}$-stable, and inertia acts through the finite group $r_v(I_v)$ while $\chi_p$ is unramified.
In either case the line meets the chosen lattice in a saturated submodule, so its reduction has character $\bar\sigma_v$ and we may take $\mu_v=\bar\sigma_v\bar\chi_p^{-1}$.

We obtain one modular lift $\rho$ of parallel weight two and determinant $\chi_p$, unramified outside $S$ and of the prescribed types.
Fix an isomorphism $\iota:\overline{\mathbb Q}_p\to\mathbb C$ and let $\pi$ be the corresponding automorphic representation.
To compare Frobenius conventions put $r=r_\iota(\pi)$ as in Khare and Thorne \cite[\S2, properties~1--3 and (2.2)]{KT35}.
At a place $v\nmid p$ where $\pi_v$ is spherical, choose a uniformizer $\varpi_v$ and write $\pi_v$ as normalized induction of the unramified characters $\alpha_1,\alpha_2$.
The inducing characters in the unnormalized induction of \cite[\S3.1]{BD35} are then $\alpha_1|\cdot|^{1/2},\alpha_2|\cdot|^{-1/2}$.
Thus geometric Frobenius $F_{\rm geo}$ has eigenvalues $q_v^{-1/2}\alpha_i(\varpi_v)$ on $\rho$ and $q_v^{1/2}\alpha_i(\varpi_v)$ on $r$, via $\iota$.
Since $\chi_p(F_{\rm geo})=q_v^{-1}$, Chebotarev and Brauer--Nesbitt identify the semisimplifications of $\rho$ and $r\otimes\chi_p$.
A stable line in $\rho$ after extending coefficients would meet the extended lattice in a saturated line, contradicting absolute irreducibility of $\bar\rho$ on reduction.
Thus $\rho\simeq r\otimes\chi_p$.
Then $\det r=\chi_p^{-1}$, so the determinant formula of \cite[\S2]{KT35} gives $\omega_\pi=1$.
The exterior product identifies $r^\vee$ with $r\otimes(\det r)^{-1}\simeq\rho$.
If $t_v$ denotes the $T_v$-eigenvalue, the arithmetic Frobenius trace is therefore $\operatorname{tr}\rho(F_{\rm geo}^{-1})=\operatorname{tr}r(F_{\rm geo})=\iota^{-1}(t_v)$.

Local--global compatibility \cite[p.~242, (1) and Theorem~1]{Skinner}, \cite[\S2]{KT35} identifies the Weil--Deligne parameters up to duality and an unramified twist, both of which preserve conductors.
Frobenius semisimplification retains monodromy.
Each $\pi_v$ at a finite place is generic by cuspidality.
Compatibility of epsilon factors and the local newform theorem \cite[(1), Theorems~1.1.2 and~1.2.1]{Sch35} give level exponent $n_v$ at $v\in S$ away from $p$, and zero both above $p$ and outside $S$.
In $\mathrm{GL}_2(\mathcal O_{F_v})$ let $K_0(\mathfrak p_v^e)$ consist of matrices upper triangular modulo $\mathfrak p_v^e$, and let $K_1(\mathfrak p_v^e)$ require in addition that the lower right entry be $1$ modulo $\mathfrak p_v^e$.
For $e>0$ a central unit scales that entry to one, so triviality of $\omega_\pi$ gives equal fixed spaces.
For $e=0$ both groups are the full maximal compact.
Thus the $K_0$-fixed space is a line at the conductor exponent and vanishes at all smaller exponents.
The same embedding $\iota^{-1}$ of the Hecke field thus reduces every $t_v$ away from the level and $p$ to $\operatorname{tr}\bar\rho(\operatorname{Frob}_v)$.
\end{proof}

\paragraph{Reduction of a common eigenvector.}
We use integral matrices for the Hecke operators and for any auxiliary linear conditions.
A vector in a free module over a discrete valuation ring is \emph{primitive} if it has nonzero reduction, or equivalently if one of its coordinates in a basis is a unit.
The next lemma lets us reduce all the equations at once, even when the reduced operators are not semisimple.

\begin{lemma}\label{lem:kernel}
Let $R$ be a discrete valuation ring with fraction field $L$ and residue field $k$.
Let $T_i$ be endomorphisms of a finite free $R$-module $M$, and let $D_j$ be $R$-linear maps from $M$ to finite free $R$-modules.
Suppose $0\ne v\in M\otimes_R L$ satisfies
\[
 T_i v=t_i v,\qquad D_j v=0
\]
for all $i,j$, with $t_i\in L$.
Then $t_i\in R$, and the corresponding equations over $k$ have a common nonzero solution.
If the reduced equations are defined over a subfield of $k$, they have a nonzero solution over that subfield.
\end{lemma}
\begin{proof}
Fix a basis and divide $v$ by a nonzero coordinate $v_h$ of least valuation.
The resulting vector $u$ lies in $M$ and is primitive, with $u_h=1$.
For every $i$ we have $t_i=(T_i u)_h\in R$.
Thus $\bar u\ne0$ satisfies all the equations after reduction, including $\bar D_j\bar u=0$ for every $j$.
If the reduced equations are defined over $k_0\subseteq k$, their rows span a space of the same dimension over $k_0$ as over $k$.
Its dimension is less than $\operatorname{rank}_R M$, so there is a common nonzero solution over $k_0$.
\end{proof}

In our applications $R$ is the valuation ring at the chosen prime of a finite extension of the Hecke field.
We first impose the reduced auxiliary equations $\bar D_j\bar u=0$.
At each auxiliary prime we consider every admissible list of reduced traces $(t_1,\ldots,t_m)$ and intersect the current space $V$ with the corresponding eigenspaces, obtaining
\[
 V\cap\bigcap_{i=1}^m\ker(T_i-t_i\,\mathrm{Id}).
\]
For the traces of the newform attached to a solution, Lemma~\ref{lem:kernel} gives one nonzero vector lying in all these successive intersections.

To impose one equation $Tv=tv$, take a basis of $V$ as the columns of $B$, normalized so that $B_I=\mathrm{Id}$ on a set $I$ of independent rows.
Writing $v=Bu$ gives $(TB-tB)u=0$, hence
\[
 \big((TB)_I-t\,\mathrm{Id}\big)u=0.
\]
If $T(V)\subseteq V$, then $TB=B(TB)_I$, so these rows suffice.
In general, first take the kernel of $(TB)_I-t\,\mathrm{Id}$ and test its basis against the full matrix $TB-tB$. If all columns pass, this gives the desired kernel. If any fail, solve the remaining equations on the candidate subspace.
In either case, if the columns of $C$ form a basis of the resulting kernel, those of $BC$ form a basis of $V\cap\ker(T-t\,\mathrm{Id})$.
Since $(BC)_I=C$, choosing $C_J=\mathrm{Id}$ gives identity rows in positions $J$ within $I$ for the next step.
Once $V$ is a line spanned by $v$ with $v_h\ne0$, only $t=(Tv)_h/v_h$ can occur.
One may then test $Tv=tv$ directly for each remaining operator.

\paragraph{Removing the primes above $p$ from the ray modulus.}
For the reducible representations in Sections~\ref{s35:section} and~\ref{s37:section}, we want a ray modulus independent of $p$.
This requires a single constituent unramified at every place above $p$. The global unit in the next lemma ensures that the local choices agree.

\begin{lemma}\label{lem:unitdigits}
Let $K/\mathbb Q$ be totally real and Galois of degree two or three, unramified at a prime $p\ge11$.
Suppose a two-dimensional residual representation of $G_K$ with determinant $\bar\chi_p$ is finite flat at all $v\mid p$ and has constituents $\eta,\bar\chi_p\eta^{-1}$ over $\overline{\mathbb F}_p$.
Let $\mathfrak m$ be a Galois-stable ideal prime to $p$ divisible by the prime-to-$p$ parts of both finite conductors.
If a totally positive unit $u$ satisfies
$u\equiv1\pmod{\mathfrak m}$ and $u\not\equiv1\pmod{p\mathcal O_K}$, one constituent is unramified at every $v\mid p$.
\end{lemma}
\begin{proof}
At $v\mid p$ of residue degree $f$, Raynaud's theorem
\cite[Th\'eor\`eme~3.4.3 and Corollaire~3.4.4]{Ray35} over the maximal unramified extension expresses $\eta|_{I_v}$ as a product of fundamental characters with exponents zero or one.
We may use niveau $f$. Indeed, first pass to a niveau divisible by $f$ as after Lemma~\ref{s35:cliff}.
Conjugation by Frobenius raises the values of this inertia character to their $p^f$-th powers and leaves them unchanged.
The cyclic shift by $f$ fixes the digits, so they repeat in blocks of length $f$.

Let $S$ consist of the residue embeddings with digit one, over all $v\mid p$.
Under local reciprocity, the fundamental characters of niveau $f$ on units are the residue embeddings up to simultaneous inversion, by the tame symbol for a $(p^f-1)$-st root of a uniformizer.
Global reciprocity on any totally positive unit $a\equiv1\pmod{\mathfrak m}$ thus gives $\prod_{\sigma\in S}\sigma(a)=1$, since the factors away from $p$ are trivial.
The product over all embeddings is also one, by the norm.

If the digits are not constant, either $S$ or its complement consists of a single embedding, since $[K:\mathbb Q]\le3$.
That embedding sends all conjugates of $u$ to one, as $\mathfrak m$ is Galois-stable.
Transitivity on primes above $p$ gives $u\equiv1$ at every such prime, a contradiction since $p$ is unramified.
For all digits zero take $\eta$, and for all digits one take $\bar\chi_p\eta^{-1}$, since the product of the fundamental characters at each $v$ is the cyclotomic character on inertia.
\end{proof}

\section{The signature \texorpdfstring{$(3,5,p)$}{(3,5,p)}}\label{s35:section}
Let \(p\ge11\) be prime, and suppose that \(x,y,z\) are pairwise coprime nonzero integers satisfying
\begin{equation}\label{s35:eq}
                     x^3+y^5=z^p.
\end{equation}
Since all three exponents are odd, we may replace \((x,y,z)\) by \((-x,-y,-z)\) and assume \(z>0\).
Write \(z=2^a w\) with \(w\) odd.

For each prime \(\lambda\mid p\) of \(K=\mathbb Q(\sqrt5)\), real multiplication on a genus-two Jacobian gives a two-dimensional residual representation of \(G_K\).
Both parts of the proof use the same point counts at split primes \(q\), over \(\mathbb F_q\) and \(\mathbb F_{q^2}\).
If a component is reducible, a ray class character prescribes the two traces. Incompatibility with the point counts forces enough primes to divide \(w\) to give \(w>2\cdot10^{12}\).
In the absolutely irreducible case a common Hecke eigenvector supplies the traces at all auxiliary primes.
We exclude even \(z\), then use the traces to restrict the residues of \(z=w\).
This gives the same bound for \(11\le p\le263\) and excludes \(w<5\) for the remaining primes.

\begin{lemma}\label{s35:powers}
The integer \(z\) is neither a cube nor a fifth power.
No coordinate has absolute value one.
\end{lemma}
\begin{proof}
If \(z=d^3\), then \((d^p)^3+(-x)^3=y^5\), contrary to \cite[Theorem~1.1]{BBF35}.
If \(z=d^5\), apply \cite[Theorem~8.1]{f37BVY} with \(C=1\) and \(n=5\) to \((d^p)^5+(-y)^5=x^3\).
In both cases the summands are coprime and Lemma~\ref{lem:units} excludes unit coordinates.
\end{proof}

\subsection{Real multiplication and modularity of the Jacobian}\label{s35:mod}

Put \(\phi=(1+\sqrt5)/2\) and \(\mathcal O=\mathbb Z[\phi]\).
Consider the curve and its Jacobian
\begin{equation}\label{s35:curve}
 C:\ V^2=f(U)=U^6+10yU^3+12xU+5y^2,\qquad J=\operatorname{Jac}(C).
\end{equation}
The curve is smooth of genus two since \(\operatorname{disc}(f)=2^{12}3^6 5^5(x^3+y^5)^2\) by the resultant with \(f'\).
Put \(t=-y^5/x^3\), so \(1-t=z^p/x^3\) and \(t\ne0,1\).
The substitution \(u=-y^2/(xU)\), \(v=-y^5V/(x^3U^3)\) identifies \(C\) over \(\mathbb Q\) with the curve of Pacetti and Villagra Torcomian \cite[\S7.1, (32), \S7.2]{PVT35}
\begin{equation}\label{s35:D}
 D_t:\quad v^2=5u^6-12u^5+10tu^3+t^2.
\end{equation}
In terms of the parameter \(s=x^3/z^p\) of \cite[Proposition 7.1]{PVT35}, we have \(t=(s-1)/s\).

\begin{lemma}\label{s35:rm}
The ring \(\mathcal O\) acts on \(J_K\) by self-adjoint endomorphisms.
An element of \(G_{\mathbb Q}\setminus G_K\) induces the nontrivial automorphism of this ring.
For every rational prime \(\ell\), the module \(T_\ell J\) is free of rank two over \(\mathcal O\otimes\mathbb Z_\ell\).
On each component the determinant of the action of \(G_K\) is the cyclotomic character.
\end{lemma}
\begin{proof}
Kumar and Mukamel \cite[Theorem 14, Remark 15 and the proof of Proposition 17]{KM35} construct a self-adjoint endomorphism \(T\) with \(T^2-T-1=0\) on the generic Jacobian of the family
\[
 B^2=A^6+2P A^5+10Q A^3+10Q^2A-5(P-1)Q^2.
\]
In the ordered basis \(dA/B,A\,dA/B\) its action on differentials is \(\operatorname{diag}(1-\phi,\phi)\).
Every conjugate over \(K(P,Q)\) has the same matrix, so \(T\) descends to this field by faithfulness of the action on differentials in characteristic zero.

On \(P=0\) the substitution
\[
 Q=-\frac{216}{125t},\qquad A=-\frac{6}{5u},\qquad B=\frac{Qv}{u^3}
\]
gives \(D_t\) in \eqref{s35:D}, with \(dA/B,A\,dA/B\) proportional to \(u\,du/v,du/v\), respectively.
The sextic in \eqref{s35:D} has discriminant \(2^{12}3^6 5^5t^8(1-t)^2\), so this family is smooth for \(t\ne0,1,\infty\).
By the N\'eron mapping property \(T\) extends over the local ring at the generic point of \(P=0\).
Its specialization over \(K(t)\) then extends uniquely to the relative Jacobian over \(\mathbb P^1_K\setminus\{0,1,\infty\}\).
By uniqueness, the specialization is still self-adjoint and satisfies \(T^2-T-1=0\).
It acts on \(u\,du/v\) and \(du/v\) by \(1-\phi\) and \(\phi\), respectively.
Hence every element of \(G_{\mathbb Q}\setminus G_K\) sends \(T\) on \(J\) to \(1-T\).

Conjugation exchanges the two eigenspaces on \(T_\ell J\otimes\overline{\mathbb Q}_\ell\), giving dimension two each.
Over each local factor of \(\mathcal O\otimes\mathbb Z_\ell\) the corresponding lattice is torsion-free of rank two, hence free.
Self-adjointness makes the eigenspaces orthogonal for the polarization pairing, hence individually nondegenerate.
Its multiplier gives the determinant, an integral identity valid also modulo \((\sqrt5)\).
\end{proof}

For \(\lambda\mid p\), write \(k_\lambda=\mathcal O/\lambda\) and \(\bar\rho_\lambda\) for the \(G_K\)-action on \(J[\lambda]\) before semisimplification.
We test irreducibility over \(\overline{\mathbb F}_p\), where \(J[p]\) splits into the two eigenspaces of \(T\) since \(p\ne5\).
For inert \(p\) these correspond to the two embeddings of the same \(k_\lambda\).
At a place of \(K\) of good reduction let \(\pi\) be the Frobenius endomorphism.
The characteristic polynomials of the endomorphisms \(\pi,T\pi\) on \(T_\ell J\) have integer coefficients independent of \(\ell\) away from the residue characteristic.
If \(\tau,\tau'\) are the traces of \(\pi\) on the \(\phi\)- and \((1-\phi)\)-eigenspaces of \(T\), the traces of \(\pi,T\pi\) on \(T_\ell J\) are \(\tau+\tau'\) and \(\phi\tau+(1-\phi)\tau'\), respectively.
Solving shows that \(\tau,\tau'\) are conjugate in \(K\) and independent of \(\ell\), and they are integral as sums of Frobenius eigenvalues.

\begin{proposition}\label{s35:modular}
The two-dimensional compatible system of \(J_K\), taken up to semisimplification, is modular of parallel weight two and trivial central character.
\end{proposition}
\begin{proof}
We first compare the \(5\)-torsion of the auxiliary elliptic curve with the part of \(J[5]\) killed by \(\sqrt5\).
Let \(t\) vary over \(\mathbb P^1_K\setminus\{0,1,\infty\}\), and put \(J_t=\operatorname{Jac}(D_t)\).
By Lemma~\ref{s35:rm}, multiplication by \(\sqrt5\) identifies \(T_5J_t/\sqrt5 T_5J_t\) with \(J_t[\sqrt5]\subset J_t[5]\).
Thus \(J_t[\sqrt5]\) and \(E_t[5]\) are both rank-two \(\mathbb F_5\)-local systems, where \(E_t\) is the family \(Y^2+3XY+tY=X^3\) of Lemma~\ref{lem:auxiliary}.
Over \(\mathbb C\) take positive generating loops around \(0,1,\infty\) with product one.
Their actions determine the geometric monodromy by comparison.

At \(0\), substituting \(t=s^5,\ u=s^2U,\ v=s^5V\) in \(D_t\) gives
\(V^2=5s^2U^6-12U^5+10sU^3+1\).
The special polynomial \(1-12U^5\) is separable, and in \(R=1/U,\ W=V/U^3\) the equation \(W^2=5s^2-12R+10sR^3+R^6\) is smooth at the origin by its \(R\)-derivative.
Thus this base change gives good reduction, so monodromy has order dividing five and is unipotent modulo \(\sqrt5\).
At \(1\) the polynomial factors as \((5u^2-2u+1)(u^2-u-1)^2\).
The two double roots give ordinary nodes, with \(t\)-derivative \(10u^3+2=4(5u+3)\ne0\) at each.
The family is semistable there, so monodromy is again unipotent.
For \(E_t\) both fibres are multiplicative since \(\Delta=27t^3(1-t)\) vanishes and \(c_4=81-72t\) does not.

At infinity \(t=s^{-3},\ u=s^{-1}U,\ v=s^{-3}V\) give the smooth special fibre \(V^2=5U^6+10U^3+1\) of \(D_t\).
The deck transformation acts by multiplying \(U\) by a primitive cube root, fixing \(V\).
It has no invariants on holomorphic differentials, as seen on \(dU/V,U\,dU/V\), hence none on first cohomology.
For \(E_t\), putting \(X=s^{-2}X',\ Y=s^{-3}Y'\) yields \(Y'^2+Y'=X'^3\) at \(s=0\), with the same order-three action on the differential up to inversion.
Thus in both cases the operator \(M\) at infinity has order three and no fixed vectors on complex homology.
The identity \(M^2+M+1=0\) holds on the integral homology lattice and hence on the indicated torsion modules.

On either local system the monodromies \(A,B\) at \(0,1\) are unipotent with \(AB=M^{-1}\).
Hence \(\det M=1\) and \(M+M^{-1}=-I\) gives \(\operatorname{tr}(AB)=-1\ne2\).
If either unipotent were trivial or if the two shared a fixed line, the trace would be \(2\).
Their fixed lines are therefore distinct, proving absolute geometric irreducibility.
In a basis on these lines normalize \(A_{12}=1\), forcing \(B_{21}=\operatorname{tr}(AB)-2=-3\).
This identifies the two geometric actions.
By normality of the geometric fundamental group, the two matrices of each arithmetic element induce the same conjugation on the common geometric image.
Their quotient is scalar by Schur's lemma, and these scalars define a character of \(G_K\) since they are trivial on the geometric subgroup.

Specialize at \(t=-y^5/x^3\).
Both determinants are \(\bar\chi_5\) by Lemma~\ref{s35:rm} and the Weil pairing, so \(J[\sqrt5]\) is a quadratic or trivial twist of \(E_t[5]|_{G_K}\).
It remains absolutely irreducible over \(K(\zeta_5)=\mathbb Q(\zeta_5)\) by Lemma~\ref{lem:auxiliary}.
Lifting the twist to \(\{\pm1\}\) gives an elliptic curve over \(K\) realizing \(J[\sqrt5]\), hence a cuspidal weight-two lift by Freitas, Le Hung and Siksek \cite[Theorem 1]{FLS35}.
Fix a coefficient embedding \(K\hookrightarrow\overline{\mathbb Q}_5\) and identify \(K\) with its image.
The resulting two-dimensional \(5\)-adic component of \(J\) is unramified almost everywhere and de Rham above \(5\) by comparison for abelian varieties.
By Lemma~\ref{s35:rm} each eigenvalue of \(T\) occurs once on differentials, so at every embedding the Hodge--Tate weights are \(0,1\).
Apply Khare and Thorne \cite[Theorem 1.1 and \S2]{KT35} to the dual component, of weights \(\{0,1\}\) in their convention \(\mathrm{HT}(\chi_5)=-1\), using the dual elliptic lift.
For the resulting isomorphism \(\iota:\overline{\mathbb Q}_5\xrightarrow{\sim}\mathbb C\), the determinant formula and \cite[\S2, (2.2)]{KT35} give trivial central character and \(t_v=\iota(a_v)\) at almost all \(v\).
Here \(t_v\) is the Hecke eigenvalue and \(a_v\in K\) is the arithmetic Frobenius trace on the chosen component, since dualizing replaces geometric Frobenius by its inverse in the trace.
For each \(\lambda\mid\ell\), choose \(j_\lambda:K\hookrightarrow\overline{\mathbb Q}_\ell\) inducing \(\lambda\) and extend \(j_\lambda\circ\iota^{-1}\) on \(\iota(K)\) to the compositum with the Hecke field.
This one embedding matches all the indicated traces, so Chebotarev and Brauer--Nesbitt identify the semisimplifications at \(\lambda\).
\end{proof}

\subsection{Reduction and conductor exponents}\label{s35:nodes}

First suppose that \(\ell\mid z\) is prime and \(\ell\ne3,5\).
Then \(x,y\) are \(\ell\)-adic units and \(v_\ell(t-1)=p v_\ell(z)\), with \(v_\ell(\ell)=1\).
Putting \(U=1/u\) in \eqref{s35:D} gives \((v/u^3)^2=F_t(U)\), where
\begin{equation}\label{s35:ft}
 F_t(U)=t^2U^6+10tU^3-12U+5,\qquad
 F_1(U)=g(U)h(U)^2,
\end{equation}
with \(g(U)=U^2-2U+5\) and \(h(U)=U^2+U-1\).
Writing \(v/u^3=2W+tU^3+1\) yields an integral equation valid also at \(2\),
\begin{equation}\label{s35:int}
 G_t=W^2+(tU^3+1)W-2tU^3+3U-1=0.
\end{equation}

\begin{lemma}\label{s35:tor}
At every place \(v\) of \(K\) above \(\ell\mid z\), \(\ell\ne3,5\), the reduction of \(J\) is totally toric.
Frobenius acts on the rank-two character lattice of the torus by a scalar \(\delta\in\{\pm1\}\).
Each node has thickness \(p v_\ell(z)\).
If \(\ell\ne p\), the representation \(\bar\rho_\lambda\) is unramified there, with trace \(\delta(1+q_v)\).
If \(\ell=p\), it is finite flat and admits a crystalline lift of weights \(0,1\) and determinant \(\chi_p\).
\end{lemma}
\begin{proof}
Put \(b=W+U\) and write \(h=h(U)\).
Then
\[
 G_1=b^2+(U-1)hb-h^2,\qquad G_t-G_1=(t-1)U^3(W-2).
\]
The affine special fibre away from \(h=0\) is parametrized by \(B=b/h\), with \(U=1+B^{-1}-B\).
This open set is smooth, and its complement consists of the two points above \(h=0\) and two smooth points at infinity in the chart \(1/U,W/U^3\).
Thus the special fibre is geometrically irreducible with rational normalization.
The two roots of \(h\) are distinct and defined over the residue field.
For each such root \(r\) the branches at \((r,-r)\) correspond to the roots of \(B^2+(r-1)B-1\).
For odd \(\ell\) the discriminants \(3(2-r)\) have product \(45\), a nonzero square in the residue field, so the branches have the same splitting behaviour at both nodes and at both places if \(\ell\) splits.
At \(2\) put \(B=(r-1)X\).
The equation \(X^2+X+r^2=0\) is separable and nonsplit over \(\mathbb F_4\) since \(r+r^2=1\).

At either point the two roots lift over the completed strict henselization to roots \(B_1,B_2\) of \(B^2+(U-1)B-1\) by Hensel's lemma.
The factors \(b-hB_i\) of \(G_1\) are local coordinates since \(h'(r)(B_1-B_2)\) is a unit.
So is \(U^3(W-2)\), since \(r,r+2\) have norms \(-1,1\), respectively.
Absorbing a unit into one coordinate gives the local equation \(XY=t-1\), hence two ordinary nodes of thickness \(p v_\ell(z)\).

The torus \(T_0\) has character lattice \(X^*(T_0)\) given by the first homology of the dual graph, a single vertex with two loops.
Frobenius reverses a loop exactly when it exchanges the branches, hence acts by a common sign \(\delta\), also on the period lattice \(\Lambda\) by polarization.
Over an unramified splitting field the uniformization \(J^{\rm an}=T_0^{\rm an}/\Lambda\) gives
\[
 0\longrightarrow T_0[p]\longrightarrow J[p]\longrightarrow
 \Lambda/p\Lambda\longrightarrow0.
\]
To lift a class in \(\Lambda/p\Lambda\) to \(J[p]\), take \(p\)-th roots of the torus coordinates of a representative.
The Kummer classes of these coordinates describe the extension.
The pairing \((m,\gamma)\mapsto v_\ell(m(\gamma))\) on \(X^*(T_0)\times\Lambda\) is the edge length pairing \cite[Theorems 2.3 and 2.9, \S6]{BR35}, with matrix \(p v_\ell(z)I_2\) in the loop basis.
Each coordinate therefore has valuation divisible by \(p\), so its Kummer class has a unit representative.

By functoriality both lattices carry the \(\mathcal O\)-action and have rank one over \(\mathcal O\) since their rationalizations have dimension two over \(\mathbb Q\).
They are torsion-free, hence locally free.
Since \(T_0[p]=\operatorname{Hom}(X^*(T_0),\mu_p)\) and \(\mathcal O/p\mathcal O\) is \'etale, each outer term projects to a line over \(k_\lambda\).
Writing \(\xi\) for the unramified character sending Frobenius to \(\delta\), we obtain
\[
 0\longrightarrow k_\lambda(\bar\xi\bar\chi_p)
 \longrightarrow J[\lambda]\longrightarrow k_\lambda(\bar\xi)\longrightarrow0.
\]
After untwisting, its class over the splitting field is a \(k_\lambda\)-linear combination of the unit classes above.
Lemma~\ref{lem:kummer} gives both assertions, since \(K_v/\mathbb Q_p\) is unramified when \(\ell=p\).
\end{proof}

For \(\ell>5\) with \(\ell\nmid z\), the discriminant gives good reduction.
In particular, if \(p\nmid z\), then \(J[\lambda]\) is finite flat at each place above \(p\) and the \(\lambda\)-component of \(T_pJ\) gives a crystalline lift.
For odd \(z\) we also have good reduction at \(2\).
Indeed \(V=2v+U^3+5y\) in \eqref{s35:curve} gives \(v^2+(U^3+5y)v=3xU-5y^2\).
Both points at infinity are smooth modulo two.
An affine singularity would require \(U^3=v=1\) for even \(x\), or \(U=v=0\) for even \(y\), contradicting the \(U\)-derivative in either case.
For even \(x\) the fibre over \(0\) has two points over \(\mathbb F_4\), and each nonzero \(U\) gives \(v^2=1\).
For even \(y\) there is one point above \(0\), and \(v^2+v=U\) has two solutions for \(U=1\) and none for \(U\in\mathbb F_4\setminus\mathbb F_2\).
Including the two points at infinity gives \(\#C(\mathbb F_4)=7,5\), respectively.
Arithmetic Frobenius at \(2\) over \(\mathbb Q\) exchanges the two \(T\)-eigenspaces, so its square has trace \((5-\#C(\mathbb F_4))/2\) on each.
Combining this with Lemma~\ref{s35:tor} for even \(z\) gives
\begin{equation}\label{s35:two}
 \operatorname{tr}\bar\rho_\lambda(\operatorname{Frob}_{(2)})\equiv
 \begin{cases}
 -1 & 2\mid x,\\
 0 & 2\mid y,\\
 -5 & 2\mid z
 \end{cases}
 \pmod{\lambda}.
\end{equation}
The last sign follows from the nonsplit nodes over \(\mathbb F_4\) and holds for every \(a>0\).

It remains to determine the possible conductors at \(\mathfrak l_3=(3)\) and \(\mathfrak l_5=(\sqrt5)\).
Write \(n_v\) for the Artin conductor exponent of \(\bar\rho_\lambda|_{G_{K_v}}\) at either place.
\begin{proposition}\label{s35:local}
At each of these places the residual and characteristic-zero components have zero inertia invariants and the same Swan conductor, at most one.
Their conductor exponents agree and satisfy
\[
 n_{\mathfrak l_3},n_{\mathfrak l_5}\in\{2,3\},\qquad
 3\mid z\ \Longrightarrow\ n_{\mathfrak l_3}=2,\qquad
 5\mid z\ \Longrightarrow\ n_{\mathfrak l_5}=2.
\]
\end{proposition}
\begin{proof}
We show that \(J\) is not semistable and has Swan conductor at most two, using the cluster description of Dokchitser, Dokchitser, Maistret and Morgan \cite[Definitions~1.4--1.8, Theorem~10.3]{DDMM35}.
A cluster is a nonempty set of roots cut out by a closed disc.
Its children are its maximal proper subclusters.
For \(|\mathfrak s|\ge2\) its depth is \(d_{\mathfrak s}=\min_{\alpha\ne\beta\in\mathfrak s}v(\alpha-\beta)\), with \(v\) normalized on the base field.
For a sextic, a cluster of size at least three is principal unless it has a child of size four or consists of all six roots and has exactly two children.
For semistability of the Jacobian every principal cluster must have integral depth and even
\[
 \nu_{\mathfrak s}=v(c)+
     \sum_{\alpha} d_{\mathfrak s\wedge\{\alpha\}},
\]
where \(c\) is the leading coefficient of the sextic in use and each summand is the depth of the smallest cluster containing \(\mathfrak s\) and the root \(\alpha\).
By \cite[Theorem~11.3]{DDMM35} and the conductor--discriminant formula, \(J\) and the permutation representation on the six roots have the same Swan conductor.

For \(\ell=3,5\) we compute with \(v_\ell(\ell)=1\).
The normalized valuations on the corresponding completions of \(K\) are \(v_3\) and \(2v_5\), respectively.
Suppose first that \(\ell\mid z\), so \(v_\ell(t-1)\ge11\) in \eqref{s35:ft}.
The simple roots \(1\pm2\sqrt{-1}\) and double roots \(r,r'\) of \(F_1\) are tamely ramified and differences of distinct roots have valuation at most one, since \(r-r'=\pm\sqrt5\), \(g(r)=3(2-r)\) and \((2-r)(2-r')=5\).
For each root \(\gamma\) of multiplicity \(m\), put \(U=\gamma+\ell^2 S\) and divide by \(\ell^{2m}\prod_{\gamma'\ne\gamma}(\gamma-\gamma')^{m_{\gamma'}}\), of valuation at most \(2m+6-m\le8\).
The resulting polynomial for \(F_1\) reduces to \(S^m\), hence so does that for \(F_t\) since \(v_\ell(t-1)>8\).
The Newton polygon gives exactly \(m\) roots of \(F_t\) with \(v_\ell(U-\gamma)>2\).
Wild inertia fixes each disc and acts trivially on its at most two roots, giving Swan conductor zero.

At \(3\), each double root \(r\) has \(v_3(r-\alpha)=1\) for exactly one simple root \(\alpha\), since \(v_3(g(r))=1\) and the simple roots have distinct residues.
Thus the six roots of \(F_t\) form two principal clusters of size three, each of depth one with \(\nu=3\).
At \(5\) the double roots and one simple root \(\alpha\in\mathbb Z_5\) reduce to \(2\).
All three mutual differences have valuation \(1/2\) since \(v_5(\alpha-2)\ge1\), \(v_5(2-r)=v_5(2-r')=1/2\) and \(r-r'=\pm\sqrt5\).
Over \(K_{\mathfrak l_5}\) this gives a principal cluster of five at depth one with two pairs and a singleton as children and \(\nu=5\).
The odd values of \(\nu\) exclude semistability.

Now suppose \(\ell\nmid z\).
Over \(\mathbb Q_\ell\) the conductor--discriminant formula bounds the conductor exponent of the permutation representation on the roots by \(v_\ell(\operatorname{disc}f)\), since the index of the order generated by the image of \(U\) in \(\mathbb Q_\ell[U]/(f)\) contributes a square.

\emph{At \(3\).}
If \(3\nmid y\), the reduction is \((U^2+yU+2y^2)^3\) with irreducible quadratic factor.
Frobenius interchanges the two triples.
Roots in different triples differ by a unit.
Since \(v_3(\operatorname{disc}f)=6\), the three differences in each triple have valuations summing to \(3/2\), so each triple has depth in \((0,1/2]\).
If wild inertia acts nontrivially, it is transitive on both triples by normality and Frobenius conjugacy.
The inertia invariants then have codimension at least four, so the Swan conductor is at most \(6-4=2\).
Otherwise it vanishes.
If \(3\mid y\), put \(\pi^5=3\) and \(U=\pi u,\ V=\pi^3 v\).
The reduced sextic \(u^6+4xu\) has constant nonzero derivative.
All six roots form a principal cluster with singleton children at depth \(1/5\).
The tame extension gives good reduction, so the Swan conductor vanishes.

\emph{At \(5\).}
If \(5\nmid x\), then \(f\bmod5=U(U^5+2x)\), so one root reduces to zero and the other five reduce to \(-2x\).
At each unit root \(r\), substitution of \(f(r)=0\) gives
\(r f'(r)=5(r^6+4yr^3-y^2)\).
The discriminant valuation is five, so all five derivative valuations are exactly one.
In \(f(r+X)/X\) the coefficients of \(X,X^2,X^3\) are divisible by \(5\) and that of \(X^4\) is a unit.
The Newton polygon runs from \((0,1)\) to \((4,0)\) to \((5,0)\), so \(v_5(r-r')=1/4\) for any two distinct roots reducing to \(-2x\).
The principal cluster of five has depth \(1/2\) over \(K_{\mathfrak l_5}\).
If \(5\mid x\), the Newton polygon gives \(v_5(r)=1/6\) for every root \(r\).
Since \(v_5(\operatorname{disc}f)=5\), all fifteen differences have valuation \(1/6\).
Thus the cluster of all six roots has depth \(1/3\) over \(K_{\mathfrak l_5}\) and six singleton children.

In all four cases a principal cluster has nonintegral depth over the corresponding completion of \(K\), excluding semistability.
In either case over \(\mathbb Q_5\), a nontrivial wild image on the roots contains a five-cycle.
The subspace fixed by inertia then has codimension at least four, so the Swan conductor is at most \(5-4=1\).
Tame base change of ramification index two doubles the Swan conductor, whereas \(K_{\mathfrak l_3}/\mathbb Q_3\) is unramified.
Thus the Swan conductor of \(J\) is at most two over either completion.

To pass to the two components, recall that \(K\) has only one place above each of \(3,5\).
Thus an element of the decomposition group over \(\mathbb Q\) interchanges the components and preserves the ramification filtration.
Their Swan conductors are therefore equal and at most one.
Reduction preserves them, since averaging over the finite \(\ell\)-group image of each positive ramification group gives an integral projector onto invariants for \(p\ne\ell\).

If \(J[\lambda]^{I_v}\ne0\), both eigenvalues of every element of \(I_v\) would be one, since the determinant is unramified.
By conjugation this holds on both residual components.
By quasi-unipotence \cite[Expos\'e IX, Corollaire~3.7]{SGA35} each characteristic-zero inertia eigenvalue is then a root of unity reducing to one, hence of \(p\)-power order.
It has degree at most four over \(\mathbb Q_p\) on the full Tate module, whereas \([\mathbb Q_p(\zeta_p):\mathbb Q_p]=p-1>4\).
Thus inertia acts unipotently on \(T_pJ\), contradicting the semistability criterion \cite[Expos\'e IX, Corollaire~3.8]{SGA35} and the cluster calculations.
Reduction of a primitive invariant vector excludes invariants in characteristic zero as well, giving conductor two plus the same Swan part in both characteristics.
\end{proof}

\subsection{Frobenius traces, ray class characters and levels}\label{s35:points}

Fix \(\lambda\mid p\) and view \(k_\lambda\) in \(\overline{\mathbb F}_p\) via the reduction of \(j_\lambda\) from Proposition~\ref{s35:modular}.
In both the reducible and the absolutely irreducible cases we use traces at split primes \(q>5\), so \(q\equiv\pm1\pmod5\) and \(q\mathcal O=\mathfrak q\mathfrak q'\).
The point counts are independent of \(p\), but we use them for Frobenius comparisons only when \(q\ne p\).
If \(q\nmid z\), put \(H_j=1+q^j-\#C(\mathbb F_{q^j})\) for \(j=1,2\).
Let \(\tau,\tau'\) be the traces at \(\mathfrak q,\mathfrak q'\) on a fixed component.
Conjugation exchanges both places and components, so \(\tau,\tau'\) are also the traces on the two components at \(\mathfrak q\).
They are conjugate in \(\mathcal O\) by the trace calculation following Lemma~\ref{s35:rm}.
For inert \(p\) their reductions are thus exchanged by Frobenius on \(k_\lambda/\mathbb F_p\).
The determinants are \(q\), giving
\begin{equation}\label{s35:powersums}
          H_1=\tau+\tau',\qquad H_2=\tau^2+(\tau')^2-4q .
\end{equation}
If \(q\mid z\) and \(q\ne p\), Lemma~\ref{s35:tor} gives \eqref{s35:powersums} in \(k_\lambda\) with
\[
 \tau=\tau'=\delta_q(1+q),\quad
 (H_1,H_2)=(2\delta_q(1+q),2(1+q^2)).
\]
Here \(H_j\) denotes the trace of the \(j\)-th power of a Frobenius lift on the residual representation of dimension four.
Write \(\chi_{q^j}\) for the quadratic character of \(\mathbb F_{q^j}\), extended by zero.
By the proof of Lemma~\ref{s35:tor}, \(\delta_q=\chi_q(3(2-r))\) for either root \(r\) of \(r^2+r-1=0\) in \(\mathbb F_q\).

To enumerate the possible traces at good reduction, let \(u\in\mathbb F_q^\times\) act by \((x,y)\mapsto(u^5x,u^3y)\).
The change \((U,V)\mapsto(uU,u^3V)\) preserves the point counts while the sum in \eqref{s35:eq} scales by \(u^{15}\).
For \(xy\ne0\bmod q\) the invariant \(s=y^5/x^3\) gives the representative \((s^3,s^2)\), since the scaling factor taking this pair to \((x,y)\) is \(x^2/y^3\).
We take \(s\ne0,-1\).
For \(y=0\bmod q\) take representatives of the fifth-power classes of \(x\), and for \(x=0\bmod q\) those of the cube classes of \(y\).
The origin cannot occur by primitivity.
Thus the number of orbits with \(x^3+y^5\ne0\) in \(\mathbb F_q\) is
\begin{equation}\label{s35:rows}
          q-2+\gcd(5,q-1)+\gcd(3,q-1).
\end{equation}
Even when \(q\mid xy\), the point counts suffice since \eqref{s35:powersums} uses real multiplication on the original Jacobian.

For each orbit we record the triple \((h,H_1,H_2)\), where
\[
 d_q=\frac{q-1}{\gcd(q-1,15)},\qquad h=(x^3+y^5)^{d_q}\bmod q.
\]
The first entry is constant on each orbit since \(q-1\mid15d_q\).
The kernel of the \(d_q\)-power map on \(\mathbb F_q^\times\) consists of fifteenth powers.
For an integer \(n\) prime to \(q\), the orbit contains a pair with \(x^3+y^5\equiv n^p\pmod q\) precisely when \(n^{p d_q}\equiv h\pmod q\).
Since \eqref{s35:curve} has two rational points at infinity, the two remaining entries are
\[
 H_j=-1-\sum_{U\in\mathbb F_{q^j}}\chi_{q^j}(f(U)),\qquad j=1,2.
\]
For the second sum take a nonsquare \(d\in\mathbb F_q^\times\) and use
\(\chi_{q^2}(a+b\sqrt d)=\chi_q(a^2-db^2)\).
This follows by raising the norm to the power \((q-1)/2\).

Suppose first that \(\bar\rho_\lambda\) is reducible.
Its semisimplification \(\eta\oplus\bar\chi_p\eta^{-1}\) is unramified outside \(3,5,p\) by good reduction and Lemma~\ref{s35:tor}.
At \(3,5\) the characters are inverse on inertia.
Wild ramification would contribute at least one to each Swan conductor by Hasse--Arf, contradicting Proposition~\ref{s35:local} since semisimplification preserves the Swan part.

\begin{lemma}\label{s35:ray}
One can order the two characters as \(\psi,\bar\chi_p\psi^{-1}\), where \(\psi\) factors through the narrow ray class group of modulus \((3)(\sqrt5)\infty_1\infty_2\).
This group has precisely eight characters over \(\overline{\mathbb F}_p\).
\end{lemma}
\begin{proof}
Apply Lemma~\ref{lem:unitdigits} with \(\mathfrak m=(3)(\sqrt5)\) and the totally positive unit
\(u=\phi^8=13+21\phi\).
The field \(K\) is unramified at \(p\), and finite flatness follows from Section~\ref{s35:nodes}.
The ramification bounds above give the required modulus away from \(p\).
We have \(u\equiv1\bmod\mathfrak m\) and \(N_{K/\mathbb Q}(u-1)=-45\).
Thus one constituent \(\psi\) is unramified above \(p\), as required.

Minkowski's bound is \(\sqrt5/2<2\), and the unit \(\phi\) has norm \(-1\), so the narrow class number is one.
The totally positive units are generated by \(\phi^2\).
Indeed a unit \(1<v<\phi\) would have integral trace strictly between \(2\) and \(\sqrt5\) or between \(0\) and \(1\), according to its norm.
Modulo \(3\) and \(\sqrt5\) the element \(\phi\) has order eight and four respectively, since \(\phi^4=-1\bmod3\) and \(\phi=3\bmod\sqrt5\).
Taking totally positive generators of ideals gives the ray group
\[
   (\mathbb F_9^\times\times\mathbb F_5^\times)/\langle\phi^2\rangle
    \simeq (C_8\times C_4)/\langle(2,2)\rangle.
\]
This group has order eight and exponent four.
Let \(j,l\) be the discrete logarithms to base \(\phi\) of a totally positive generator \(\pi\) modulo \(3\) and \(\sqrt5\), respectively.
The characters are therefore
\[
 \psi_{h,k}((\pi))=\mathrm i^{hj+kl},\qquad
  0\le h,k<4,\quad h+k\equiv0\pmod2,
\]
where \(\mathrm i\) is a primitive fourth root of unity in \(\overline{\mathbb F}_p\).
\end{proof}

\begin{lemma}\label{s35:char}
If \(\bar\rho_\lambda\) is reducible, the character \(\psi\) in Lemma~\ref{s35:ray} is \(\psi_{2,2}\).
\end{lemma}
\begin{proof}
Write \(\psi=\psi_{h,k}\).
If \(h=0\) or \(k=0\), both constituents are unramified at \(\mathfrak l_3\) or \(\mathfrak l_5\), respectively, so inertia fixes the stable line pointwise, contradicting Proposition~\ref{s35:local}.
Since \(h+k\) is even, it remains to exclude \(h,k\in\{1,3\}\).
In this case \(2\) has logarithms \((4,3)\), giving \(\psi((2))=\pm\mathrm i\) and trace \(\psi((2))+4\psi((2))^{-1}=\pm3\mathrm i\).
Squaring in \eqref{s35:two} shows that \(p\) divides one of \(10,9,34\), so \(p=17\).
The totally positive generators \(3+\phi,4-\phi\) above \(11\) have logarithms \((1,0),(3,0)\), predicting distinct traces \(\pm10\mathrm i\in\mathbb F_{17}\).
Yet they agree if \(11\mid z\) by Lemma~\ref{s35:tor}, and otherwise are exchanged by the \(17\)-power map since \(17\) is inert, again forcing equality.
\end{proof}

At both places over a split prime \(q>5\), the character of Lemma~\ref{s35:char} takes the value
\[
 \epsilon_q=(-1)^{j+l}=
 \begin{cases}1&q\equiv\pm1\pmod {15},\\-1&\text{otherwise}.\end{cases}
\]
Indeed \(q\equiv(-1)^j\bmod3\) by the residue field norm, while
\(q\equiv(3^l)^2=(-1)^l\bmod5\) because the two generators agree modulo \(\sqrt5\).

Let \(\mathcal S\) be the set of split primes \(5<q\le149\).
For \(q\in\mathcal S\) let \(E_q\) consist of \(q\) and all primes \(\ell\ge11\) dividing
\[
  \gcd\bigl(H_1-2\epsilon_q(q+1),\ H_2-2(q^2+1)\bigr)
\]
for at least one of the orbits counted in \eqref{s35:rows}.
These gcds are positive since \(|H_1|\le4\sqrt q<2(q+1)\).
If \(q\ne p\) and \(q\nmid z\), the character \(\psi_{2,2}\) gives
\(\tau\equiv\tau'\equiv\epsilon_q(1+q)\pmod\lambda\).
By \eqref{s35:powersums} both differences vanish modulo \(\lambda\), hence modulo \(p\) since they are rational integers.
Thus \(p\notin E_q\) forces \(q\mid z\).
In particular
\begin{equation}\label{s35:divisor}
    D(p)=\prod_{\substack{q\in\mathcal S\\p\notin E_q}} q
    \quad\text{divides } w.
\end{equation}

\begin{computation}\label{s35:divcomp}
For every prime \(p\ge11\), we have \(D(p)\ge D(17)>2\cdot10^{12}\).
\end{computation}
\begin{proof}[Verification]
For each of the \(1\,159\) orbits at the \(15\) primes of \(\mathcal S\), compute the two point counts and factor the displayed gcd by trial division.
The union of the sets \(E_q\) has \(27\) elements. Count the occurrences of each prime in these sets.
Only \(17\) occurs more than six times. The eight remaining indices give
\[
 D(17)=11\cdot19\cdot29\cdot31\cdot41\cdot89\cdot131\cdot149=13\,382\,504\,721\,421 .
\]
For \(p\ne17\) the product \(D(p)\) has at least nine factors, and all fifteen if \(p\) lies outside the union.
The product of the nine smallest members of \(\mathcal S\) is \(155\,509\,570\,259\,021>D(17)\).
\end{proof}

\begin{proposition}\label{s35:four}
If \(\bar\rho_\lambda\) is absolutely irreducible, there is a Hilbert newform over \(K\) of parallel weight two and trivial character, of exact level
\[
  N_{ij}=\mathfrak l_3^{\,i}\mathfrak l_5^{\,j},\qquad
  i=n_{\mathfrak l_3},\quad j=n_{\mathfrak l_5},
\]
and an embedding of its Hecke field into \(\overline{\mathbb Q}_p\) for which its residual representation is isomorphic to \(\bar\rho_\lambda\).
In particular \(i,j\in\{2,3\}\), with \(i=2\) if \(3\mid z\) and \(j=2\) if \(5\mid z\).
\end{proposition}
\begin{proof}
Reducing the trace comparison in the proof of Proposition~\ref{s35:modular} via the extension of \(j_\lambda\circ\iota^{-1}\) identifies the global semisimplifications by Chebotarev and Brauer--Nesbitt.
By absolute irreducibility this identifies the representations themselves, preserving local extension classes.
The determinant is \(\bar\chi_p\) by Lemma~\ref{s35:rm}.
Since \(p\) is unramified in \(K\), the characters on inertia satisfy the hypothesis of Lemma~\ref{s35:cliff} by Raynaud's theorem \cite[Corollaire~3.4.4]{Ray35} if \(p\nmid z\), and by Lemma~\ref{s35:tor} if \(p\mid z\).
Thus \(\bar\rho_\lambda\) stays absolutely irreducible over \(K(\zeta_p)\).

Apply Lemma~\ref{lem:prescribed} with \(S\) the places over \(3,5,p\), containing all finite ramification by Section~\ref{s35:nodes}.
At \(p\) take crystalline lifts of weights \(0,1\) at each embedding from the Tate module for \(p\nmid z\) and Lemma~\ref{s35:tor} otherwise.
At \(\mathfrak l_3,\mathfrak l_5\) take the \(\lambda\)-component of \(T_pJ\) itself, retaining the inertia action and monodromy operator of its Weil--Deligne representation.
All determinants are \(\chi_p\).
The resulting single newform has level prime to \(p\) and the prescribed exponents by Proposition~\ref{s35:local}.
\end{proof}

\subsection{Hecke operators at the four levels}\label{s35:space}

We now assume that \(\bar\rho_\lambda\) is absolutely irreducible.
Let \(R\) be the icosian maximal order in Hamilton's quaternion algebra over \(K\), ramified at both real places and split at every finite place since \(2\) is inert.
By the Jacquet--Langlands correspondence and Demb\'el\'e's description for orders of class number one \cite[Theorem 2.3, Proposition 3.1 and Definition 3.2]{Dem35}, each cuspidal representation in Proposition~\ref{s35:four} transfers to the multiplicative group of this quaternion algebra.
Since the weight is parallel two, the coefficient representation is trivial.
For \(N=N_{ij}\) the newvector is therefore realized as a function on
\[
 X_N=R^1\backslash \mathbb P^1(\mathcal O/N),
 \qquad R^1=\{u\in R:\operatorname{nrd}(u)=1\}.
\]
Indeed \(R\) has one ideal class, and the local level subgroups stabilize lines modulo the corresponding prime powers.
All units act through \(R^1\) on projective points because their totally positive norms are squares of central units.
We keep the full function space, including constants.

Put \(\beta=\phi-1\).
In the Hamilton basis \(1,\mathbf i,\mathbf j,\mathbf i\mathbf j\), doubling the generators of \(R\) in \cite[\S3]{Dem35} gives the rows of
\[
 \begin{pmatrix}
 1&\beta&\phi&0\\
 0&\beta&1&\phi\\
 0&\phi&\beta&1\\
 0&1&\phi&\beta
 \end{pmatrix}.
\]
A vector in \(\mathcal O^4\) belongs to \(2R\) precisely when its reduction modulo \(2\) belongs to the span of the first two rows.
Indeed the rows have rank two modulo \(2\), so the inverse image of their span has index \(16\) in \(\mathcal O^4\), equal to the index of \(2R\) by the determinant \(4\beta\).
The reduced trace pairing on the four generators of \(R\) has determinant \(-16(\beta/4)^2=-\beta^2\), a unit, so their span is self-dual and cannot lie in a larger order.
If \(u\in R\) has reduced norm \(\pi\), the sum of the squares of the coordinates of \(2u\) is \(4\pi\).
Taking traces bounds each coordinate \(c+d\phi\) of \(2u\) by
\((2c+d)^2+5d^2\le8\operatorname{Tr}_{K/\mathbb Q}(\pi)\).
Enumeration gives \(|R^1|=120\).

For the action on the two local factors of \(\mathbb P^1(\mathcal O/N)\) take
\[
 \mathbf i\mapsto\begin{pmatrix}0&1\\-1&0\end{pmatrix},\qquad
 \mathbf j\mapsto\begin{pmatrix}g&h\\h&-g\end{pmatrix},
\]
with \((g,h)=(1,5)\) modulo \(27\) and \((7,0)\) modulo \((\sqrt5)^3\), reducing further as needed.
These give matrix algebra isomorphisms since \(g^2+h^2=-1\) in each ring and the four basis images are independent modulo its maximal ideal.
Over each local ring use the points \([u:1]\) for all \(u\) and \([1:u]\) for nonunits \(u\).

Write \([P]\in X_N\) for the orbit of \(P\in\mathbb P^1(\mathcal O/N)\).
For a prime ideal \(\mathfrak q=(\pi)\nmid N\), with \(\pi\) totally positive, the operator is
\begin{equation}\label{s35:hecke}
 (T_{\mathfrak q}v)([P])=\sum_{u}v([uP]),
 \qquad u\in R^1\backslash\{u\in R:\operatorname{nrd}(u)=\pi\}.
\end{equation}
Modulo \(\mathfrak q\) each \(u\) has rank one since its determinant has valuation one.
Two such elements \(u,u'\) have the same kernel modulo \(\mathfrak q\) precisely when \(u\overline{u'}/\pi\in R\), since the image of the adjugate of \(u'\) modulo \(\mathfrak q\) is its kernel.
Then \(u\overline{u'}/\pi=u(u')^{-1}\in R^1\).
For split \(q\) we use totally positive conjugate generators of \(\mathfrak q,\mathfrak q'\) and enumerate until all \(q+1\) kernel lines have occurred at each place.
At \((2)\) we test \(u\overline{u'}/2\in R\) directly using the description of \(2R\) above, obtaining five classes.
In the standard local lattice \(L=\mathcal O_{\mathfrak q}^2\), the inverse image of the kernel of \(u\bmod\mathfrak q\) has index \(\operatorname{N}\mathfrak q\).
By equality of indices \(u\) maps this sublattice onto \(\pi L\), acting by units at all other finite places.
The centre acts trivially, so the induced action on \(\mathbb P^1(\mathcal O/N)\) sends \(P\) to \(uP\).
This gives the unnormalized weight-two operator with eigenvalue the arithmetic Frobenius trace.

\paragraph{Degeneracy maps and orthogonality to oldforms.}
For each \(\mathfrak l\mid N\) put \(e=v_{\mathfrak l}(N)\in\{2,3\}\) and fix a uniformizer \(\varpi\) of the local ring \(A=\mathcal O_{\mathfrak l}\).
A primitive column \(b\bmod\varpi^e\) represents the path of homothety classes
\[
      \Lambda_k=Ab+\varpi^k A^2,\qquad 0\le k\le e.
\]
There are two degeneracy maps to level \(N/\mathfrak l\).
Dropping the last vertex is reduction modulo \(\varpi^{e-1}\).
To drop the first, choose \(u\in R\) whose kernel modulo \(\varpi\) is the line spanned by \(b\bmod\varpi\).
Require \(\operatorname{nrd}(u)=3\) for \(\mathfrak l=\mathfrak l_3\) and \(\operatorname{nrd}(u)=2+\phi=\phi\sqrt5\) for \(\mathfrak l=\mathfrak l_5\).
Enumerating elements of these norms gives all ten kernels at \(\mathfrak l_3\) and all six at \(\mathfrak l_5\).
We have \(u\Lambda_1=\varpi A^2\) by inclusion and equality of indices.
After dividing by \(\varpi\), the remaining path starts at \(A^2\) with direction \(ub/\varpi\bmod\varpi^{e-1}\).
Indeed \(ub/\varpi\) is primitive by the elementary divisors of \(u\) and belongs to every transformed lattice, whose successive indices are the prescribed ones.
At the other prime dividing \(N\) apply \(u\) without division.
By the same adjugate calculation, \(u\) is unique up to left multiplication by \(R^1\).
Replacing \(b\) by \(\gamma b\) for \(\gamma\in R^1\) permits the choice \(u\gamma^{-1}\), so the map is well defined on orbits.
This describes the two usual local inclusions of path stabilizers, and hence the two pullbacks of lower-level functions.

The invariant inner product weights each orbit by the reciprocal of its stabilizer order, hence proportionally to its size.
For each degeneracy map \(d\) and each \(P'\in X_{N/\mathfrak l}\), orthogonality to the pullback of the indicator of \(P'\) therefore reads
\begin{equation}\label{s35:transfer}
       \sum_{\substack{P\in\mathbb P^1(\mathcal O/N)\\d([P])=P'}}v([P])=0 .
\end{equation}
Summing over projective points retains all orbit multiplicities.
Modulo the centre, each shorter path stabilizer is conjugate to the image of \(K_0(\varpi^{e-1})\) and contains the full path stabilizer.
In characteristic zero, averaging over it projects orthogonally onto the corresponding space of lower-level functions.
On a representation of conductor exponent \(e\) both projections vanish by the local newform theorem.
Applying this at \(\mathfrak l_3\) and \(\mathfrak l_5\) gives all four sets of equations for the newvector.

In the basis of characteristic functions of the orbits, \eqref{s35:hecke} and \eqref{s35:transfer} have integral matrices.
Impose \eqref{s35:transfer} simultaneously with the eigenvalue equations at all auxiliary primes away from \(p\) used below.
The newvector gives a nonzero complex solution.
The coefficient matrix is defined over the Hecke field and its rank is unchanged by extension to \(\mathbb C\), so there is a nonzero solution over the Hecke field.
Embed the Hecke field in \(\overline{\mathbb Q}_p\) as in Proposition~\ref{s35:four} and take its compositum with \(j_\lambda(K)\).
The residue field at the induced prime contains \(k_\lambda\), even when \(p\) is inert in \(K\).
Lemma~\ref{lem:kernel} gives a common nonzero solution over this residue field.
The reduced eigenvalues are traces of \(\bar\rho_\lambda\), so the reduced equations are defined over \(k_\lambda\).
Their rank is unchanged by the residue field extension, hence they have a common nonzero solution over \(k_\lambda\).

For \(N\mid M\) of the same prime support, \(X_M\to X_N\) is surjective by lifting primitive pairs.
Pullback is therefore injective over any field and Hecke-equivariant away from \(M\) by \eqref{s35:hecke}.
Thus the same eigenvalues occur at \(M\) without imposing \eqref{s35:transfer} there.

\subsection{Bounds for the odd part of \texorpdfstring{\(z\)}{z}}\label{s35:bounds}
In the absolutely irreducible case, we use the common eigenvector to exclude even \(z\) and to bound \(w\) when \(z\) is odd.
For \(11\le p\le263\) we compute the possible eigenlines, whereas for \(p\ge269\) relations among the Hecke operators suffice.

\paragraph{The sieve for \(11\le p\le263\).}
At each of the four levels we first determine the possible simultaneous eigenvalues.
We omit \(q=p\) throughout, even if \(p\mid z\).
For a split prime \(q\ne p\) the eigenvalues of \(T_{\mathfrak q},T_{\mathfrak q'}\) for a solution lie in \(k_\lambda\) by Section~\ref{s35:points}.
For each orbit with \(x^3+y^5\not\equiv0\pmod q\), \eqref{s35:powersums} gives \(\Delta_q=2(H_2+4q)-H_1^2=(\tau-\tau')^2\).
Put \(\omega=1\) if \(p\) splits and \(\omega=\sqrt5\) if \(p\) is inert.
Then \(\tau-\tau'\in\omega\mathbb F_p\), since in the inert case Frobenius exchanges the two traces.
Thus we solve \(\omega^2d^2=\Delta_q\) over \(\mathbb F_p\) and take the two values \((H_1\pm\omega d)/2\) in both orders, allowing equality.
For \(q\mid z\) we allow both signs in \((\tau,\tau')=\pm(1+q,1+q)\), including the one prescribed by \(\delta_q\).

\begin{computation}\label{s35:lines}
For each prime \(11\le p\le263\), the nonzero simultaneous eigenspaces remaining after the tests below are one-dimensional.
The last two columns give the number of lines and their common \(T_{(2)}\)-eigenvalue at each level \(N=N_{ij}\).
\[
\begin{array}{c|r|r|r}
 (i,j)&|X_N|& \text{lines}&T_{(2)}\\ \hline
 (2,2)&46&2&0\\
 (2,3)&226&6&0\\
 (3,2)&406&2&-1\\
 (3,3)&2026&4&-1
\end{array}
\]
\end{computation}
\begin{proof}[Verification]
Intersect the solutions of \eqref{s35:transfer} with each \(\ker(T_{(2)}-eI)\) for \(e=0,-1,5,-5\), allowing \(5\) in addition to \eqref{s35:two}.
Use in order the primes
\[
11,19,29,31,41,59,61,71,79,89,101,109,131
\]
with \(p\) omitted.
For each space \(V\) obtained at the preceding step and each admissible ordered pair \((\tau,\tau')\), retain the intersection
\(V\cap\ker(T_{\mathfrak q}-\tau)\cap\ker(T_{\mathfrak q'}-\tau')\)
and its eigenvalues if the intersection is nonzero.
By Lemma~\ref{lem:kernel} one intersection always contains the reduced eigenvector of a solution.
Once a space is a line, it suffices to test its spanning vector against the two operators and check the resulting pair of eigenvalues.
In particular one must retain the same line when moving to the next prime.
\end{proof}

Since \(-5\) differs from \(0,-1\) modulo \(p\), \eqref{s35:two} now gives \(z=w\) for \(11\le p\le263\).
On each remaining line take a spanning vector \(v\) and put \(k=\min\{i:v_i\ne0\}\) in the chosen ordering of the orbits.
For later tests use the ratios \(\tau_{\mathfrak q}=(T_{\mathfrak q}v)_k/v_k\).
If the line contains the reduced eigenvector attached to a solution, then \(T_{\mathfrak q}v=\tau_{\mathfrak q}v\) for every auxiliary \(\mathfrak q\).
Retaining a line even when this identity fails can only enlarge the set of candidates.

Let \(\mathcal Q_0\) consist of the split primes \(11\le q\le431\) and the primes \(431<q\le691\) congruent to \(1\bmod15\).
These primes and the final auxiliary prime \(751\) all split in \(K\).
For the larger primes we require \(q\equiv1\pmod{15}\) so that the residue test of Section~\ref{s35:points} distinguishes all fifteen cosets of fifteenth powers in \(\mathbb F_q^\times\).
Indeed, the map \(n\mapsto n^{p d_q}\) on \(\mathbb F_q^\times\) has image of order \(\gcd(q-1,15)\), since \(p\) is prime to \(15\).
Fix \(p,N_{ij}\), a line of Computation~\ref{s35:lines} and an odd candidate \(n\) for \(z\).
At each \(q\ne p\) use \((\tau,\tau')=(\tau_{\mathfrak q},\tau_{\mathfrak q'})\) to form \((t_1,t_2)=(\tau+\tau',\tau^2+(\tau')^2-4q)\) in \(k_\lambda\).
For \(q\nmid n\) require an orbit counted in \eqref{s35:rows} with \(h=n^{p d_q}\bmod q\) and \((H_1,H_2)=(t_1,t_2)\) in \(k_\lambda\).
For \(q\mid n\) require \((t_1,t_2)=(\pm2(1+q),2(1+q^2))\) in \(k_\lambda\).
By Section~\ref{s35:points} these conditions are necessary and symmetric in the two ratios.
The line must be the same for every \(q\), although the orbit may vary with \(q\).

\begin{computation}\label{s35:intervalcomp}
Let \(11\le p\le263\) be prime, \(N=N_{ij}\) with \(i,j\in\{2,3\}\), and \(2\le n\le2\cdot10^{12}\) with \(n\) odd.
Suppose that \(n\) is neither a cube nor a fifth power and that \(3\mid n\Rightarrow i=2\).
The only triple \((p,N,n)\) for which there exists a line at level \(N\) satisfying the above conditions for every \(q\in\mathcal Q_0\setminus\{p\}\) is
\[
                   (11,N_{33},304513198781).
\]
It fails the test at \(751\).
\end{computation}
\begin{proof}[Verification]
Compute the triples \((h,H_1,H_2)\) for the \(12\,059\) orbits at the \(45\) primes of \(\mathcal Q_0\), reusing those for \(\mathcal S\).
For each of the \(52(2+6+2+4)=728\) lines, list the allowed residues of \(n\) at every \(q\in\mathcal Q_0\setminus\{p\}\).
This gives \(250\) distinct systems of congruences.
For each system enumerate the odd \(n\) in the closed interval by the Chinese remainder theorem as in Section~\ref{sec:intervals}.
Assigning these integers to every line giving that system and counting each \((p,N,n)\) once leaves \(807\) triples.
Lemma~\ref{s35:powers} removes \(626\) cubes and then \(80\) fifth powers, and Proposition~\ref{s35:local} excludes \(100\) more with \(3\mid n\), \(i=3\).
For the two lines admitting the remaining triple, with \(n_0=304513198781\), the ratios at \(751\) are \((10,9)\) and \((9,10)\), both giving \((t_1,t_2)=(8,4)\) in \(\mathbb F_{11}\).
Since \(n_0\equiv319\bmod751\), we need \(h\equiv319^{11\cdot50}\equiv76\pmod{751}\).
Among the \(757\) orbits counted in \eqref{s35:rows} at \(751\), \(44\) have this label and only four of these satisfy \(H_1\equiv8\pmod{11}\).
Their values of \(H_2\) reduce modulo \(11\) to \(0,5,6,8\), excluding the required residue \(4\).
\end{proof}

\paragraph{Hecke relations for \(p\ge269\).}
To prove \(w\ge5\) for these primes, it suffices to exclude even \(z\) and \(z=3\), since Lemma~\ref{s35:powers} excludes \(z=1\).
Write \(X_{ij}=X_{N_{ij}}\), \(T=T_{(2)}\) and \(S_q=T_{\mathfrak q}+T_{\mathfrak q'}\) at a split prime \(q\).
For even \(z\) we use all functions on \(X_{33}\), and for \(z=3\) all functions on \(X_{23}\).
\begin{computation}\label{s35:even}
If \(p\ge269\) and \(\bar\rho_\lambda\) is absolutely irreducible, then \(2\nmid z\).
\end{computation}
\begin{proof}[Verification]
For even \(z\), the pullback of the reduced eigenvector to \(X_{33}\) has \(T\)-eigenvalue \(-5\) by \eqref{s35:two}.
Hence \(p\mid\det(T+5I)\) and \(p\mid P(-5)\) for any \(P\in\mathbb Z[X]\) with \(P(T)=0\).
We compute linear recurrences for scalar sequences \(u^{\mathsf t}T^k v\) modulo auxiliary primes and combine their coefficients by the Chinese remainder theorem to obtain a monic candidate of degree \(290\).
The recurrences alone do not prove that \(P(T)\) vanishes on the whole space.
We verify this by testing \(P(T)\) on a small set of vectors whose images under powers of a commuting operator span the space.
For this operator take \(H=T+3T_{(3+\phi)}+11T_{(4+\phi)}\), using primes above \(11,19\), respectively.
In the basis of characteristic functions of the orbits, we choose a matrix \(V\) of size \(2026\times16\) by sampling entries from \(\{0,1,2\}\).
For this choice we verify the two identities
\[
 P(T)V=0\ \text{over }\mathbb Z,\qquad
 \operatorname{rank}_{\mathbb F_{1009}}[V,HV,\ldots,H^{150}V]=2026.
\]
Since \(HT=TH\), we have \(P(T)H^jV=0\) for every \(j\ge0\).
The columns of the displayed matrix span \(\mathbb Q^{2026}\) by the nonzero minor modulo \(1009\), proving \(P(T)=0\) over \(\mathbb Z\).
The distinct prime divisors \(p\ge269\) of the nonzero integer \(P(-5)\) are
\[
\begin{gathered}
431,\ 449,\ 617,\ 811,\ 1999,\ 21089,\ 23081,\ 43801,\ 49261,\ 51539,\\
793279,\ 1084771,\ 2597809,\ 6195019,\ 60428101,\ 144975461,\\
431032519,\ 871733039,\ 3545195629.
\end{gathered}
\]
For each of these nineteen primes we compute the nullity of \(T+5I\) modulo \(p\), obtaining eight for \(431,449\) and four for the other seventeen.
Thus one can recover the same list without \(P\) or \(V\) by factoring \(\det(T+5I)\) directly and discarding the primes below \(269\).
For \(q=11,19\), let \(B_q\) consist of the values \(H_1\) from the orbits counted in \eqref{s35:rows} together with \(\pm2(q+1)\).
By \eqref{s35:powersums} the reduced eigenvector belongs to the space
\[
 V_q=\ker(T+5I)\cap\ker\Bigl(\prod_{t\in B_q}(S_q-tI)\Bigr)
 \subseteq \overline{\mathbb F}_p^{\,2026}.
\]
For eighteen of the nineteen primes, \(V_{11}=0\).
For \(p=449\) we find \(\dim V_{11}=2\) and \(V_{11}\cap V_{19}=0\).
All matrices here are over the prime field and the same ranks hold over its algebraic closure.
\end{proof}

\begin{computation}\label{s35:three}
If \(p\ge269\) and \(\bar\rho_\lambda\) is absolutely irreducible, then \(z\ne3\).
\end{computation}
\begin{proof}[Verification]
Suppose \(z=3\).
Then \(i=2\) by Proposition~\ref{s35:four}, so the eigenvector pulls back to \(X_{23}\), of size \(226\).
The vector is killed by \(T(T+I)\) by \eqref{s35:two}.
For \(r=p\bmod15\) and \(q\in\{11,19,31,61\}\), let \(B_{q,r}\) be the set of traces \(H_1\) from orbits with \(h=3^{r d_q}\bmod q\).
Indeed \(3^{p d_q}\equiv3^{r d_q}\pmod q\) since \(q-1\mid15d_q\).
The vector is killed by every \(A_{q,r}=\prod_{t\in B_{q,r}}(S_q-tI)\), with empty product \(I\).
Thus the five matrices have a common nonzero kernel vector modulo \(p\).
Every \(226\times226\) matrix whose rows are integral linear combinations of their rows must therefore have determinant divisible by \(p\).

For each of the eight units \(r\bmod15\), we form two such matrices.
Both use the \(178\) original rows of \(T(T+I)\) selected by pivoting on its transpose modulo \(1009\).
For the other \(48\) rows take two different sets of linear combinations of the first \(80\) rows of each \(A_{q,r}\), with coefficients sampled from \(\{-1,0,1\}\).
In every case the greatest common divisor of the two determinants has largest prime divisor \(113\), contradicting \(p\ge269\).
For a check independent of the row choices, stack the five matrices vertically and compute the Smith normal form over \(\mathbb Z\).
It suffices to check that the rank is \(226\) and that the largest invariant factor has no prime divisor \(p\ge269\).
\end{proof}

\begin{theorem}\label{s35:main}
Let \(p\ge11\) be prime and let \((x,y,z)\) be a non-trivial primitive solution of \eqref{s35:eq}.
Then the odd part \(w\) of \(z\) satisfies \(w\ge5\).
If \(11\le p\le263\), then \(w>2\cdot10^{12}\).
\end{theorem}
\begin{proof}
By simultaneous negation we may assume \(z>0\).
If any component is reducible, \eqref{s35:divisor} and Computation~\ref{s35:divcomp} give \(w\ge D(p)>2\cdot10^{12}\).
Otherwise fix one component and apply Proposition~\ref{s35:four}.
For \(11\le p\le263\), Computation~\ref{s35:lines} gives \(w=z\), and Lemma~\ref{s35:powers} and Computation~\ref{s35:intervalcomp} yield the stated bound.
For \(p\ge269\), Computation~\ref{s35:even} again gives \(w=z\).
Lemma~\ref{s35:powers} excludes \(z=1\), and Computation~\ref{s35:three} excludes \(z=3\).
Thus \(w\ge5\) also in this case.
\end{proof}

\section{The signature \texorpdfstring{\((3,7,p)\)}{(3,7,p)}}\label{s37:section}
\begingroup
\newcommand{\fq}{\mathbb Q}
\newcommand{\fz}{\mathbb Z}
\newcommand{\ff}{\mathbb F}
\newcommand{\fo}{\mathcal O}
\newcommand{\fp}{\mathfrak p}
\newcommand{\fr}{\overline{\rho}}
\newcommand{\fe}{\varepsilon}
\newcommand{\ftr}{\operatorname{Tr}}
\newcommand{\fnm}{\operatorname{N}}
\newcommand{\fgal}{\operatorname{Gal}}
\newcommand{\fgl}{\operatorname{GL}}
\newcommand{\fsw}{\operatorname{Sw}}
\newcommand{\frk}{\operatorname{rank}}
\newcommand{\fnrd}{\operatorname{nrd}}
\newcommand{\ffrob}{\operatorname{Frob}}
\newcommand{\fwd}{\operatorname{WD}}
Let \(p\ge11\) be prime, and suppose that \(x,y,z\) are pairwise coprime nonzero integers satisfying
\begin{equation}\label{s37:eq}
 x^3+y^7=z^p.
\end{equation}
Changing the signs of \(x,y,z\) together if necessary, we may assume that \(z=2^aw>0\) with \(w\) odd.

We first prove that some prime \(q\ge5\) occurs in \(z\) with multiplicity prime to seven.
For this we use the \(7\)-torsion of an elliptic curve over \(\fq\).
A rational \(3\)-isogeny lets us arrange that the comparison of \(7\)-torsion reverses the Weil pairing. This reduces the problem to one twist of the Klein quartic.
For the stronger numerical bounds we then impose simultaneous conditions on Frobenius traces over the real cubic subfield of \(\fq(\zeta_7)\).

\begin{lemma}\label{s37:powers}
The integer \(z\) is neither a cube nor a seventh power, and \(\min\{|x|,|y|,z\}>1\).
\end{lemma}
\begin{proof}
The assertion about units follows from Lemma~\ref{lem:units}.
If \(z=d^3\), then \((d^p)^3+(-x)^3=y^7\), contrary to \cite[Theorem~1.1]{BBF35}.
If \(z=d^7\), apply \cite[Theorem~8.1]{f37BVY} with \(C=1\) and \(n=7\) to \((d^p)^7+(-y)^7=x^3\).
In both applications the summands are coprime.
\end{proof}

\subsection{A prime divisor of \texorpdfstring{\(z\)}{z} greater than three}\label{s37:support}

Allowing a more general right-hand side also gives the rational points on a curve of genus six.

\begin{lemma}\label{s37:outside}
Let \(x,y\) be coprime nonzero integers and put \(N=x^3+y^7>0\).
Suppose that
\[
 v_3(N)\notin\{1,2,3\},\qquad
 7\mid v_q(N)\quad\text{for every prime }q\ge5.
\]
Then \((x,y,N)=(1,1,2)\).
In particular, for every non-trivial primitive solution of \eqref{s37:eq} there is a prime \(q\ge5\) with \(7\nmid v_q(z)\).
\end{lemma}

\begin{proof}
Put \(a=3x\) and \(b=N\).
The curve of \cite[(2)]{f37BVY} in these parameters is
\[
 E:\quad V^2+aUV+bV=U^3,\qquad
 \Delta=b^3(a^3-27b)=-27N^3y^7,\qquad c_4=a(a^3-24b).
\]
The tangent \(V=0\) meets \(E\) three times at \(P_0=(0,0)\), so \(P_0\) has order three.

\paragraph{The residual representation.}
For \(q\ne3\) dividing \(Ny\), the invariant \(c_4\) reduces to \(a^4\) if \(q\mid N\) and to \(9x^4\) if \(q\mid y\).
Both are units by coprimality.
Thus the model is minimal with multiplicative reduction at these primes and has good reduction elsewhere away from \(3\).
For \(q\ge5\) the valuation of the minimal discriminant is divisible by seven.
As in Lemma~\ref{s23:conductor}, Tate uniformization gives unramified \(E[7]\) at \(q\ge5\), \(q\ne7\), and finite flatness at \(7\) \cite[Propositions~2.11 and~2.12]{DDT34}.
Indeed, in the multiplicative case the Tate parameter represents a unit modulo seventh powers after an unramified extension of degree at most two.

If \(E[7]\) is absolutely irreducible, modularity \cite[Theorem~A]{BCDT34} and level lowering \cite[(2.4.1), Lemma~2.22(c) and Theorem~3.15]{DDT34} give a weight-two newform of level equal to the prime-to-\(7\) conductor of \(E[7]\).
This conductor divides \(2\cdot3^f\), where \(f\) is the conductor exponent of \(E\) at \(3\).
The level lowering theorem gives a character of order prime to \(7\).
Its reduction is trivial by the cyclotomic determinant, hence the character is trivial.

If absolute irreducibility fails, a stable line over \(\overline{\ff}_7\) is one of the two eigenlines of complex conjugation, so it is defined over \(\ff_7\).
Together with \(\langle P_0\rangle\) it gives a rational cyclic \(21\)-isogeny.
By \cite[\S9.1, Table~4]{f37LR}, the reduced denominator of \(j(E)\) then belongs to
\[
 \{2,2^3,2^7,2^{21}\}.
\]

\paragraph{Reduction at three.}
If \(h=v_3(N)\ge4\), the change \((U,V)=(9U',27V')\) gives an integral model with \(a_1'=x\) a unit and \(3\mid a_3'=N/27\).
Thus \(c_4'\) is a unit, \(v_3(\Delta')=3h-9>0\), and \(f=1\).
If \(3\nmid N\) and \(3\mid y\), then \(v_3(c_4)=2\) and \(v_3(j(E))=3-7v_3(y)<0\).
Here the reduction is potentially multiplicative, so \(f\le2\) since a quadratic character at \(3\) is at most tamely ramified.
In either case \(v_3(j(E))<0\) excludes the cyclic \(21\)-isogeny.
Level lowering would now give a form of level dividing \(18\), impossible since \(X_0(18)\) has genus zero.

We are left with \(3\nmid Ny\), so \(v_3(\Delta)=3\) and Ogg's formula gives \(f\le3\).
Put \(k=v_2(N)\).
If \(7\mid k\), including \(k=0\), then \(N=d^7\) with \(d>0\).
The equation \(d^7+(-y)^7=x^3\) contradicts \cite[Theorem~8.1]{f37BVY} when \(|dy|>1\).
For \(|dy|=1\) it gives \(x^3=0\) or \(2\).
Thus \(k>0\), \(7\nmid k\), and \(x,y\) are odd.

Now \(v_2(j(E))=-3k\).
If \(E[7]\) is reducible, the four denominators above force \(k=1\).
Any prime \(q\ge5\) dividing \(Ny\) would also occur in the denominator, whence \(N=2\) and \(|y|=1\).
Substitution gives the asserted triple.

\paragraph{Level \(54\).}
Suppose that \(E[7]\) is absolutely irreducible.
At \(2\) the valuation \(3k\) of the minimal discriminant is prime to seven, so inertia acts nontrivially on \(E[7]\).
The level is even and divides \(54\), hence equals \(54\) by the genus-zero calculation above.
We recall why a single elliptic curve suffices up to quadratic twist.
The genus of \(X_0(54)\) is four, and the oldspace consists of the two lifts of the unique normalized form at level \(27\).
For the two remaining dimensions take
\[
 B:\quad V^2+3UV+2V=U^3
 \qquad\text{and its quadratic twist by }-3.
\]
Here \(\Delta(B)=-216\) and \(c_4(B)=-63\).
The reduction of \(B\) at \(2\) is split multiplicative, with tangent cone \(V(V+U)\) at the node.
Since \(-3\equiv5\pmod8\), the twist is unramified at \(2\) and has nonsplit multiplicative reduction.
At \(3\) the reduction of \(B\) is additive and the conductor exponent is at most three by Ogg's formula.
Thus the Swan conductor is at most one.
The twist is tame at \(3\), so it preserves the Swan conductor and its conductor exponent is also at most three.
Both curves have good reduction elsewhere.
Modularity and the absence of cusp forms at level \(18\) force both conductors to equal \(54\).
The two newforms have opposite eigenvalues at \(2\), so they span the newspace.

Let \(F=\texttt{54a1}\) in Cremona's notation.
The model in \eqref{s23:models} gives \(j(F)=9261/8=j(B)\), so \(F\) is a quadratic twist of \(B\).
Twisting the comparison of residual representations therefore gives, for some \(d\in\fq^\times\), a Galois-equivariant isomorphism
\[
 \alpha:F[7]\longrightarrow E^{(d)}[7].
\]
Indeed absolute irreducibility makes semisimplification unnecessary.
The equations for an intertwiner are linear over \(\ff_7\), and any nonzero intertwiner is invertible.

\paragraph{Choosing the pairing.}
Let \(\phi:E\to E'=E/\langle P_0\rangle\) be the rational isogeny of degree three.
Write \(m\in\ff_7^\times\) for the multiplier of \(\alpha\) on the Weil pairing.
For \(R,S\in F[7]\) we have
\[
 e_7(\alpha R,\alpha S)=e_7(R,S)^m,\qquad
 e_7(\phi^{(d)}\alpha R,\phi^{(d)}\alpha S)=e_7(R,S)^{3m},
\]
since the dual isogeny composed with \(\phi^{(d)}\) is multiplication by three.
Exactly one of \(m,3m\) is a nonsquare in \(\ff_7^\times\), as \(3\) is a nonsquare.
As \(-1\) is also a nonsquare, scaling the corresponding isomorphism by a suitable \(c\in\ff_7^\times\) changes its multiplier by the factor \(c^2\) to \(-1\).

The resulting isomorphism gives a rational point on \(X_F^-(7)\), whose noncuspidal points parametrize elliptic curves with a pairing-reversing identification of their \(7\)-torsion with \(F[7]\).
The point maps to \(j(E)\) or \(j(E')\), since twisting preserves the \(j\)-invariant.
Poonen, Schaefer and Stoll identify \(X_F^-(7)\) with their twist \(C_{10}\) of the Klein quartic \cite[\S4.5 and the paragraph following Table~2]{PSS37}.
They prove in \cite[\S12.3.9]{PSS37} that its only rational points are \((1:0:0)\) and \((1:1:0)\).
Table~3 of \cite{PSS37} gives their respective \(j\)-invariants
\[
 -\frac{3^3\cdot17^3}{2},\qquad -\frac{3\cdot73^3}{2^9}.
\]

The formula \(j=\Psi_{14}^3/(\Psi_0\Psi_6^7)\) in \cite[Lemma~7.7]{PSS37} gives these values from
\((\Psi_0,\Psi_6,\Psi_{14})=(-54,1,153)\) and \((-54,36,212868)\).

To compute the other denominator we use V\'elu's formulas. They give
\[
 \begin{aligned}
 E'&:\quad V^2+aUV+bV=U^3-5abU-b(a^3+7b),\\
 c_4(E')&=a(a^3+216b),\qquad \Delta(E')=b(a^3-27b)^3 .
 \end{aligned}
\]
One can check the quotient directly.
With \(W=2V+aU+b\) and \(W'=2V'+aU'+b\), put
\[
 U'=f_0(U)=U+ab/U+b^2/U^2,\qquad W'=f_0'(U)W.
\]
Substitution gives the equation of \(E'\) in the corresponding coordinates.
The map extends to the smooth projective curves and sends infinity to infinity, so it is an isogeny.
Its degree is three since \(f_0\) has degree three and the two abscissa maps have degree two.
Both points with \(U=0\) lie in the kernel.

At \(2\) we obtain \(v_2(j(E'))=-k\).
At every \(q\ge5\) dividing \(Ny\), both \(c_4(E)\) and \(c_4(E')\) are units, so both \(j\)-invariants have negative valuation.
The two values from \(C_{10}\) therefore force \(N=2^k\), \(|y|=1\) and
\[
 \{k,3k\}\cap\{1,9\}\ne\varnothing.
\]
For \(k=1,3,9\) the only cube among \(2^k\pm1\) is \(2^1-1\).
This proves the first assertion.
For the second take \(N=z^p\), with \(z>0\) as above.
The condition at \(3\) holds and \(z^p\ne2\), so at some \(q\ge5\) we have \(7\nmid p v_q(z)\).
\end{proof}

\begin{proposition}\label{s37:points}
Let \(C\) be the smooth projective model of \(X^7+Y^3=2\).
Then \(C(\fq)=\{O,(1,1)\}\), where \(O\) is the unique point at infinity.
\end{proposition}
\begin{proof}
The map \(Y\) has degree seven and is totally ramified above infinity since \(7\) and \(3\) are coprime.
At any prime where a rational affine point has a denominator, \(7v_q(X)=3v_q(Y)<0\).
We can therefore take integers \(A,B,d\) with
\[
 X=A/d^3,\quad Y=B/d^7,\quad d\ge1,\quad \gcd(AB,d)=1,\quad
 B^3+A^7=2d^{21}.
\]
Neither coordinate vanishes, and any common prime divisor of \(A,B\) must be \(2\).
This is impossible since the right side has valuation one at \(2\) if \(d\) is odd and both numerators are odd if \(d\) is even.
Lemma~\ref{s37:outside} with \(N=2d^{21}\) gives \(A=B=d=1\).
\end{proof}

In Appendix~\ref{s37:rankappendix}, Proposition~\ref{s37:rank} gives a second proof of the point calculation and shows that the Jacobian of \(C\) has rank two over \(\fq\).
The bounds below use only Lemmas~\ref{s37:powers} and~\ref{s37:outside} from this part of the argument.

\subsection{An abelian threefold and its Frobenius traces}\label{s37:traces}
Let \(F=\fq(\zeta_{21})\) and put \(\zeta_s=\zeta_{21}^{21/s}\) for \(s=3,7\).
Set \(K=\fq(\theta)\) with \(\theta=\zeta_7+\zeta_7^{-1}\).
The minimal polynomial of \(\theta\) is \(T^3+T^2-2T-1\) and \(\fo_K=\fz[\theta]\) has discriminant \(49\).
Write \(\fp_s\) for the unique prime above \(s=2,3,7\), of norm \(8,27,7\), respectively.
Put \(\fe=\chi_p\) as in \S\ref{sec:common}.
We construct an abelian threefold \(A\) with real multiplication by \(K\) whose Frobenius traces constrain \(z\) modulo our auxiliary primes.

We use the curve in \cite[\S2, (7)]{PVT35} with \((q,r)=(7,3)\) and \((a,b,c)=(y,-z,x)\).
Put
\[
 t=-y^7/x^3,\qquad 1-t=z^p/x^3,\qquad
 B(u)=\frac{1-tu}{1-u},\qquad R(u)=t^{-3}u^4 B(u)^{10}.
\]
Here \(t\ne0,1\) since \(xyz\ne0\).
The smooth projective model \(D_t\) of \(Y^{21}=R(u)\) admits the deck transformation \(\delta:Y\mapsto\zeta_{21}Y\) and the maps
\[
 h(u,Y)=\left(\frac1{tu},\frac1Y\right),\qquad
 \iota(u,Y)=\left(\frac1{B(u)},\,t u^{-2}B(u)^{-4}Y^8\right).
\]
Indeed \(B(1/B(u))=1/u\), \(B(1/(tu))=t/B(u)\) give \(R(1/B(u))=R(u)^8(tu^{-2}B(u)^{-4})^{21}\) and \(R(1/(tu))=1/R(u)\).
Substitution gives \(\iota^2=h^2=1\), \(h\iota=\iota h\), \(\iota\delta\iota^{-1}=\delta^8\) and \(h\delta h^{-1}=\delta^{-1}\).

We seek a factor of \(\operatorname{Jac}D_t\) whose Tate module has one two-dimensional summand for each embedding of \(K\) after extending scalars.
We obtain these summands by taking invariants under \(h\) and \(\iota\) in the part corresponding to characters of order \(21\).
Let automorphisms act by pushforward on \(\operatorname{Jac}D_t\), so that their actions on the Tate module are dual to pullback on \(H^1\).
In \(\fq[\delta]\) let \(e_{\rm prim}\) project onto the eigenspaces for eigenvalues of order \(21\).
Put \(e=e_{\rm prim}(1+h)(1+\iota)/4\).
The three factors commute since \(h\) and \(\iota\) commute and permute these eigenspaces.
Galois conjugation sends \(\delta\) to powers \(\delta^a\) with \(a\in(\fz/21\fz)^\times\), so it fixes \(e_{\rm prim}\) and hence \(e\).

Let \(A\) be the image of \(ne\) on \(\operatorname{Jac} D_t\) for \(n>0\) clearing denominators.
For each \(k\in(\fz/21\fz)^\times\), the \(\zeta_{21}^k\)-eigenspace of \(\delta^*\) on \(H^1(D_{t,\overline{\fq}},\overline{\fq}_\ell)\) has dimension two.
Indeed the four branch exponents \(4,-10,10,-4\) are prime to \(21\).
The corresponding rank-one local system on the four-punctured line has nontrivial monodromy at every puncture, Euler characteristic \(-2\) and vanishing compactly supported \(H^0,H^2\).
The group \(\langle-1,8\rangle\) acts freely by multiplication on the twelve indices \(k\).
In the direct sum over each orbit, projection onto any one eigenspace gives a \(G_F\)-equivariant isomorphism from the \(\langle h,\iota\rangle\)-invariants to that eigenspace, with inverse given by summing the four translates.
Thus \(\dim A=3\).

Under \(\fq[\delta]e_{\rm prim}\simeq F\), conjugation by \(h,\iota\) acts by the powers \(-1,8\) on \(\zeta_{21}\).
The fixed field is \(K\), since \(\langle-1,8\rangle\) consists of the four units congruent to \(\pm1\bmod7\).
Its elements commute with \(e\) and are fixed by \(G_K\), so they act on \(A\) over \(K\).
The Rosati involution sends deck transformations to their inverses, so it fixes \(K\) pointwise and \(e\) is self-adjoint.
On \(T_\ell A\otimes\overline{\fq}_\ell\), the three orbits above correspond to the three embeddings of \(K\) into \(\overline{\fq}_\ell\).
The resulting two-dimensional summands are mutually orthogonal by self-adjointness, so the polarization induces a nondegenerate alternating pairing on each.
Its multiplier gives determinant \(\chi_\ell\).
The Hodge--Tate weights at each embedding lie in \(\{0,1\}\) and sum to one, so both occur.

For \(p\ge11\) the cyclotomic factors of \(T^{21}-1\) are pairwise coprime over \(\fz_p\), so \(e_{\rm prim}\) and \(e\) are integral.
Since \(\theta\) acts by \(\delta^3+\delta^{-3}\) on the image of \(e\), \(\fo_K\otimes\fz_p\) acts on \(eT_p(\operatorname{Jac} D_t)\).
For each \(\lambda\mid p\) the \(\lambda\)-summand is torsion-free and hence free of rank two over \(\fo_{K_\lambda}\).
Write \(\rho_\lambda\) for its representation of \(G_K\) over \(K_\lambda\) and \(\fr_\lambda\) for its reduction before semisimplification.
At a prime \(\mathfrak r\mid r\) of \(K\) with \(r=3,7\), choose a stable lattice in the \(K_{\mathfrak r}\)-component of \(T_r A\otimes\fq_r\).
At a place of good reduction \(v\), write \(a_v\) for the trace of arithmetic Frobenius on the rational \(\ell\)-adic Tate module as a module over \(K\otimes\fq_\ell\), with \(\ell\) different from the residue characteristic.
For each \(b\) in a basis of \(K/\fq\), \(\ftr_{K/\fq}(ba_v)\) is the ordinary trace of \(b\circ\ffrob_v\).
After clearing denominators this is the trace of an endomorphism of the reduction, hence rational and independent of \(\ell\).
Nondegeneracy of the trace pairing gives \(a_v\in K\), independent of \(\ell\), and \(a_v\) is integral as a sum of Frobenius eigenvalues.

\begin{proposition}\label{s37:coverage}
Fix a solution of \eqref{s37:eq}, a prime \(\lambda\mid p\) and an embedding of its residue field into \(\overline{\ff}_p\).
Over \(\overline{\ff}_p\) the representation \(\fr_\lambda\) of \(G_K\) satisfies one of the following alternatives.
\begin{enumerate}
\item If \(\fr_\lambda\) is reducible, then \(\fr_\lambda^{\rm ss}\simeq\chi\oplus\bar\fe\chi^{-1}\), where \(\chi\) is a ray class character of modulus \(\fp_3\fp_7(p)\prod_{v\mid\infty}v\).
\item If \(\fr_\lambda\) is absolutely irreducible, it comes from a cuspidal Hilbert eigenform of parallel weight two, trivial central character and conductor
\(\fp_3^i\fp_7^j\), with \(0\le i,j\le3\) and \(i\le2\) if \(3\mid z\).
After the possible quadratic twist of \S\ref{s37:models}, the Hecke eigenvalues reduced at a single prime above \(p\) of the Hecke field occur simultaneously in one of the \(377\) spaces constructed in \S\ref{s37:hecke-spaces}.
\end{enumerate}
At the places above \(2\) and above primes \(q\equiv1\bmod21\), \(q\ne p\), the traces of \(\fr_\lambda\) and the residues of \(z\) satisfy the conditions in \eqref{s37:sums}--\eqref{s37:two} below.
In the second case the twist is trivial at all these places.
\end{proposition}

\emph{Proof of Proposition~\ref{s37:coverage}.}
We first determine the local conditions away from \(3\) and \(7\).
In \S\ref{s37:bad} the conductor bounds give the ray class modulus in the reducible case and, together with modularity, the possible levels in the irreducible case.
In \S\ref{s37:models} we determine the possible local representations at \(3\) and \(7\). In \S\ref{s37:hecke-spaces} we realize the corresponding systems of Hecke eigenvalues on quaternion algebras.

\paragraph{Reduction away from \(3\) and \(7\).}
At a place \(v\) of \(K\) of residue characteristic \(\ell\nmid21\), pass to an unramified extension containing \(\mu_{21}\).
If \(\ell\nmid xyz\), the branch points \(0,1,1/t,\infty\) remain distinct and the tame Kummer cover has good reduction.
Otherwise use a model of \(\mathbb P^1\) whose special fibre has two components, each containing two of the marked points.
Suppose the equations near the node are
\[
 a_0b_0=\pi^m,\qquad Y^{21}=\pi^{21h}a_0^{d_0}\nu,
\]
where \(\pi\) is a uniformizer, \(h\in\fz\), \(\nu\) a unit, and a unit factor has been absorbed into \(b_0\).
Removing \(\pi^h\) and a \(21\)-st root of \(\nu\) in the strict henselization gives \(Y_0^{21}=a_0^{d_0}\).
If \(e'=21/g\) divides \(m\), where \(g=\gcd(21,d_0)\), normalization gives \(g\) nodes
\[
 a_0=U^{e'},\qquad b_0=V^{e'},\qquad UV=\pi^{m/e'}.
\]
After rescaling by a root of unity, each factor has \(Y_0^{e'}=a_0^{d_0/g}\).
Choose integers \(i,j\) with \(i(d_0/g)+je'=1\).
Then \(U=Y_0^i a_0^j\) and \(V=\pi^{m/e'}/U\) lie in its function field, and the displayed nodal ring is finite over the base and normal.
Resolving the nodes merely subdivides edges.
For a semistable Jacobian the abelian quotient of the identity component of the special fibre is the product of the Jacobians of the normalized components, and the character group of the torus is the first integral homology of the dual graph \cite[Expos\'e~IX]{SGA35}, \cite[\S6.5]{BR35}.

Suppose first that \(\ell\mid xy\).
Put \(t_0=\overline{t\ell^{-v_\ell(t)}}\) in the residue field.
After removing powers of the uniformizer from \(Y\), the normalized components have equations \(Y_0^{21}=c r^d(1-r)^f\).
The first table gives \(r,c,d,f\) on each component, and the second gives the equations at the node, with \(\nu=((1-b_0)/(1-a_0))^{10}\) before rescaling \(b_0\).
\[
\begin{array}{ccrrr}
\toprule
 &r&c&d&f\\
\midrule
 \ell\mid y&u&t_0^{-3}&4&-10\\
         &tu&t_0^{3}&-6&10\\
 \ell\mid x&tu&t_0^{-7}&4&10\\
         &u&t_0^{7}&14&-10\\
\bottomrule
\end{array}
\qquad
\begin{array}{c|ccc}
 & (a_0,b_0)&a_0b_0&R/\nu\\ \hline
 \ell\mid y&(1/u,tu)&t&t^{-3}a_0^6\\
 \ell\mid x&(u,1/(tu))&1/t&t^7a_0^{14}
\end{array}
\]
The coefficients \(t^{-3},t^7\) in the node equations have valuations \(-21v_\ell(y),-21v_\ell(x)\), respectively.
The indices \(e'=7,3\) divide the respective thicknesses \(7v_\ell(y),3v_\ell(x)\).
Away from the node, removing the vertical powers gives an \'etale cover off the marked sections and a smooth normalization along them, since the four original branch exponents are prime to \(21\).
Each component is connected since \(\gcd(21,d,f)=1\).
The stabilizer of each edge has order \(e'>1\), so no faithful character of \(\langle\delta\rangle\) occurs in the first homology of the dual graph.
As \(d,f,d+f\) are nonzero modulo \(21\), the Euler characteristic of the three-punctured line gives one dimension per faithful character on each component.
For \(\ell'\ne\ell\), reduction identifies inertia invariants in the \(\ell'\)-adic Tate module with the Tate module of the identity component of the geometric special fibre of the N\'eron model.
Indeed the component group is finite, and over the maximal unramified extension reduction is surjective with uniquely \(\ell'\)-divisible kernel by Hensel's lemma.
Thus inertia fixes each two-dimensional faithful eigenspace.
Over the residue field containing \(\mu_{21}\), Frobenius acts on it through the two component Jacobians.
In particular \(A\) has good reduction by N\'eron--Ogg--Shafarevich.

Suppose next that \(\ell\mid z\), allowing \(\ell=p\).
The parameters \(1-u\) and \(b_0=(1-t)/(1-u)\) have product \(1-t\) of valuation \(m=pv_\ell(z)\).
As \(B=t+b_0\), the cover is \'etale at the node.
The two rational components \(Y^{21}=u^4\) and \(Y^{21}=(1+b_0)^{10}\) meet in \(21\) nodes of thickness \(m\), split over the unramified extension.

The character lattice is \(M_0=\ker(\fz^{21}\xrightarrow{\sum}\fz)\) with monodromy pairing \(m\) times the dot product \cite[Theorem~2.9 and \S6.5]{BR35}.
Uniformization gives
\[
 0\longrightarrow\operatorname{Hom}(M_0,\fz_p(1))
 \longrightarrow T_p\operatorname{Jac}D_t
 \longrightarrow M_0\otimes\fz_p\longrightarrow0.
\]
The principal polarization identifies the character and period lattices.
Valuations of characters on periods give the pairing, with matrix \(m(I+\mathbf 1\mathbf 1^t)\) in the basis \(e_i-e_{21}\), where \(\mathbf 1\) is the column of twenty ones.
The valuation map from the period lattice to the cocharacter lattice is equivariant for Galois and the endomorphisms, and becomes an isomorphism over \(\fq\) by nondegeneracy of the pairing.
Thus after applying \(e\) and projecting to \(\lambda\), the two outer terms have equal rank, hence rank one, and are free over \(\fo_{K_\lambda}\) by torsion-freeness.
The quotient has unramified character \(\xi\) since the nodes split over an unramified extension.
The valuation isomorphism after inverting \(p\) identifies the quotient with the submodule twisted by \(\fe^{-1}\).
Thus the submodule has character \(\xi\fe\), so \(\xi^2=1\) by the determinant.

After twisting by \(\xi^{-1}\) and reducing modulo \(\lambda\), the extension class lies in \(H^1(K_v,k_\lambda(1))\), where \(k_\lambda=\fo_K/\lambda\).
Over the unramified splitting field, lifts of periods modulo \(p\) are given by their \(p\)-th roots in the split torus.
The valuations of the Kummer classes of the period coordinates are the entries of \(m(I+\mathbf 1\mathbf 1^t)\) modulo \(p\), hence vanish since \(p\mid m\).
Projection by \(e\) and the \(\lambda\)-idempotent is integral, so the restricted extension class is a \(k_\lambda\)-linear combination of unit classes.
For \(v\nmid p\), Lemma~\ref{lem:kummer} shows that \(\fr_\lambda\) is unramified at \(v\) with trace \(\bar\xi(\ffrob_v)(1+\fnm v)\).
For \(v\mid p\), the extension \(K_v/\fq_p\) is unramified, so the lemma gives a crystalline lift of \(\fr_\lambda|_{G_{K_v}}\) before semisimplification, with determinant \(\fe\) and weights \(0,1\).
If \(p\nmid z\), this follows directly from good reduction.

\paragraph{Trace conditions at the auxiliary primes.}
For a prime \(q\equiv1\bmod21\), \(q\ne p\), fix a character \(\eta\) of order \(21\) on \(\ff_q^\times\) and put \(J(d,f)=\sum_{r\ne0,1}\eta^d(r)\eta^f(1-r)\).
If \(q\nmid z\), the three \(a_v\) for \(v\mid q\) are the conjugates of \(T\in\fo_K\), where
\begin{equation}\label{s37:sums}
T=\begin{cases}
 -\displaystyle\sum_{u\ne0,1,1/t}\eta(R(u)) & q\nmid xy,\\[2pt]
 -\eta^{-3}(t_0)J(4,-10)-\eta^3(t_0)J(-6,10) & q\mid y,\\
 -\eta^{-7}(t_0)J(4,10)-\eta^7(t_0)J(14,-10) & q\mid x.
\end{cases}
\end{equation}
Write the smooth cover or a normalized component as \(Y^{21}=f(u)\).
Choose a prime \(\mathfrak q\mid q\) of \(F\) such that \(\eta(a)\equiv a^{(q-1)/21}\bmod\mathfrak q\).
Such a prime exists since \(q\) splits completely and the characters of order \(21\) are conjugate.
Above an unbranched \(u\in\ff_q\), the map \(\delta^i\circ\operatorname{Frob}_q\) on points fixes all \(21\) points if \(\eta(f(u))=\zeta_{21}^{-i}\), and none otherwise.
Weighting the fixed point counts by \(\zeta_{21}^{-i}/21\) and summing over \(i\bmod21\) therefore gives \(\eta(f(u))\) per fibre.
The stabilizer of a point above a branch point is nontrivial, so these fibres and \(H^0,H^2\) contribute no faithful character.
Thus the trace on the \(\zeta_{21}\)-eigenspace of \(\delta^*\) on \(H^1\) is the negative of the character sum by the trace formula.
Pullback by the \(q\)-power map is the transpose of arithmetic Frobenius on the Tate module.
By the orbit projection above, \(T=a_v\) for \(v=\mathfrak q\cap\fo_K\), adding the traces of both components in the last two rows.
Replacing \(\mathfrak q\) by \(\gamma\mathfrak q\) replaces \(\eta\) by \(\gamma\eta\) and fixes the rational parameters.
The three places of \(K\) thus give the conjugates of \(T\) with multiplicity, indexed by the cosets of \(\langle-1,8\rangle\) in \(\fgal(F/\fq)\).
We allow every ordering of this triple, reduced at a single \(\lambda\).
If \(q\mid z\), each of the three traces is congruent to \(\pm(q+1)\pmod\lambda\), and we allow the signs to vary independently.

Let \(r\in\ff_q^\times\) be a possible residue of \(z\) and write \(C_d=(\ff_q^\times)^d\).
Substituting \(x^3=z^p/(1-t)\) and \(y^7=-tx^3\) gives the following necessary conditions.
\begin{equation}\label{s37:rules}
\begin{array}{lll}
 q\nmid xy & r^p/(1-t)\in C_3,& -tr^p/(1-t)\in C_7,\\
 q\mid y & r^p\in C_3,&-t_0 r^p\in C_7,\\
 q\mid x & r^p\in C_7,&-r^p/t_0\in C_3 .
\end{array}
\end{equation}
In the last two rows we use \(y/q^{v_q(y)}\) or \(x/q^{v_q(x)}\), respectively, before reducing modulo \(q\).
Only the coset \(t_0C_7\) for \(q\mid y\) or \(t_0C_3\) for \(q\mid x\) matters.
For a fixed triple of traces we take the union of the residues in \eqref{s37:rules} over all parameters in \eqref{s37:sums} giving that triple modulo \(\lambda\), adjoining \(0\) if each trace is congruent to \(\pm(q+1)\).

The residue fields of \(K\) at \(\fp_2\) and of \(F\) above \(\fp_2\) are \(\ff_8\) and \(\ff_{64}\), respectively.
For odd \(z\), precisely one of \(x,y\) is even, and \(t_0=1\).
Over \(\ff_{64}\) the second and third rows of \eqref{s37:sums} then give \(9,-16\), respectively.
To check this, take a root \(\alpha\) of \(X^6+X+1\) of order \(63\), put \(\eta(\alpha)=\zeta_{21}\) and sum over \(\alpha^i\) for \(1\le i\le62\).
These are traces of the square of Frobenius at \(\fp_2\), hence equal to \(t_2^2-16\) if Frobenius has trace \(t_2\), since its determinant is \(8\).
For even \(z\) take \(t_2\) to be any lift of the residual trace at \(\fp_2\) and use the calculation for \(\ell\mid z\) above.
Thus
\begin{equation}\label{s37:two}
 2\mid y:\ t_2=\pm5,\qquad 2\mid x:\ t_2=0,\qquad
 2\mid z:\ t_2\equiv\pm9\pmod\lambda.
\end{equation}

\subsection{Conductors and modularity}\label{s37:bad}
To bound wild inertia at \(\fp_s\) for \(s=3,7\), we compare Frobenius traces modulo \(21/s\) with those of a hyperelliptic curve.
The comparison for \(s=3\) will also give residual modularity at \(7\).

\begin{lemma}\label{s37:swan}
At \(\fp_s\), \(s=3,7\), one has \(\fsw(\rho_\lambda)\le1\), and the conductor exponent of the Weil--Deligne representation, including its monodromy, is at most \(3\).
If \(3\mid z\), the Swan conductor at \(\fp_3\) is zero.
\end{lemma}
\begin{proof}
\emph{Comparison with a cyclic cover of degree \(s\).}
Put \(r=21/s\) and fix an embedding \(F\hookrightarrow\overline{\fq}_r\).
Over \(G_F\), projection identifies the corresponding component of \(A\) with the \(\zeta_{21}\)-eigenspace of \(\delta\) on \(T_r(\operatorname{Jac}D_t)\otimes\overline{\fq}_r\).
At a place \(v\nmid21xyz\) of \(F\), let \(\eta_{21}\) lift \(u\mapsto u^{(\fnm v-1)/21}\) to \(\mu_{21}\) and put \(\eta_s=\eta_{21}^r\).
Since reduction modulo \(r\) kills \(\mu_r\), \(\eta_{21}\) and \(\eta_s^{r^{-1}}\) agree after reduction, with \(r^{-1}\) taken modulo \(s\).
All four branch exponents remain nonzero modulo \(s\), and \(R(u)\) modulo \(s\)-th powers becomes
\[
 u(1-tu)/(1-u)\quad(s=3),\qquad
 \big(tu(1-u)/(1-tu)\big)^4\quad(s=7).
\]
Put \((V,T)=(u,t)\) for \(s=3\) and \((V,T)=(tu,1/t)\) for \(s=7\).
The character to use on \(V(1-TV)/(1-V)\) is \(\eta_s^b\), with \(b=1\) for \(s=3\) and \(b=-1\) for \(s=7\), since \(7^{-1}\equiv1\bmod3\) and \(4\cdot3^{-1}\equiv-1\bmod7\).
Writing \(U^s=V(1-TV)/(1-V)\) and \(H=2TV-(1+U^s)\) gives
\[
 C_{s,T}:\quad H^2=(1+U^s)^2-4TU^s.
\]
The residue field of \(v\) contains \(\mu_{21}\) and has odd characteristic since \(2\mid xyz\).
Thus the change of variables is invertible there and the character sum argument for \eqref{s37:sums} applies.
It gives congruent Frobenius traces modulo the chosen prime above \(r\) on the component of \(A\) and the \(\zeta_s^b\)-eigenspace for \(U\mapsto\zeta_s U\) on the rational \(r\)-adic Tate module of \(\operatorname{Jac} C_{s,T}\) after extending scalars.
This eigenspace also has dimension two by the four nontrivial local monodromies.
By Chebotarev the residual traces agree on every \(g\in G_F\), hence also on \(g^2\).
As \(r\) is odd this determines the determinant by \(2\det M=(\operatorname{tr}M)^2-\operatorname{tr}(M^2)\).
Brauer--Nesbitt identifies the residual semisimplifications without reducing the projector at \(r\).

\emph{Ramification of the splitting field.}
Let \(M\) be the completion of \(F\) at a prime above \(s\), enlarged by an unramified extension as needed.
Write \(\pi=\zeta_s-1\) and normalize \(v_s(s)=v_M(\pi)=1\).
Since \(M/\fq_s(\zeta_s)\) is unramified, \(v_M=(s-1)v_s\).
The roots satisfy \(U^s=A_0^{\pm1}\), where \(A_0+A_0^{-1}=4T-2\).
The discriminant \(16T(T-1)\in\fq_s^\times\) therefore has even \(v_M\)-valuation.
Thus \(A_0\) lies in \(M\) after at most an unramified quadratic extension.

Modulo \(s\)-th powers, \(A_0\) has a representative \(c\) with \(v_s(c-1)\ge1\).
We use \((A_0+1)^2=4TA_0\) and \((A_0-1)^2=4(T-1)A_0\).
If \(v_s(T)<0\), then \(1-1/T\) is a square in \(\fq_s\), so \(A_0\in\fq_s\).
The two valuations are \(\pm v_s(T)\), multiples of \(s\) since the denominator of \(T\) is a signed \(s\)-th power.
Dividing \(A_0\) by \(s^{v_s(A_0)}\) and by the Teichm\"uller lift of the resulting residue removes only \(s\)-th powers.
If \(T,1-T\) are units, the discriminant \(16T(T-1)\) is a unit, so the same argument applies in an unramified extension of \(\fq_s\).
If \(v_s(T)>0\), then \(A_0\) is a unit and \(v_s(A_0+1)=v_s(T)/2\ge r/2\) since the numerator of \(T\) is a signed \(r\)-th power.
Take \(c=-A_0\).
Finally if \(v_s(1-T)>0\), take \(c=A_0\) since \(v_s(A_0-1)=v_s(1-T)/2\ge p/2\).

If \(v_M(c-1)\ge s\), substitute \(1+\pi b\) in \(X^s-c\) and divide by \(\pi^s\).
The resulting polynomial has derivative congruent to the unit \(s/\pi^{s-1}\) modulo \(\pi\), so a root exists over an unramified extension.
If \(v_M(c-1)=s-1\), a root \(\beta\) satisfies \(v_M(\beta-1)=(s-1)/s\) by the Newton polygon.
Then \(M(\beta)/M\) is totally ramified of degree \(s\) and \(\pi/(\beta-1)\) is a uniformizer of \(M(\beta)\).
For \(1\le k<s\), the difference
\[
 \frac{\pi}{\beta-1}-\frac{\pi}{\zeta_s^k\beta-1}
 =\frac{\pi\beta(\zeta_s^k-1)}{(\beta-1)(\zeta_s^k\beta-1)}
\]
has valuation \(2s-2(s-1)=2\) for the normalized valuation on \(M(\beta)\).
Thus \(M(\beta)/M\) has a single ramification break, equal to \(1\) in both numberings.

\emph{Wild inertia on the Tate module of \(A\).}
The splitting field \(M'\) of \((1+U^s)^2-4TU^s\) is \(M(\sqrt[s]{c})\), since \(M\) contains \(\mu_s\) and \(A_0/c\in M^{\times s}\).
The wild inertia subgroup \(P\subset G_{M'}\) fixes the \(2\)-torsion of \(\operatorname{Jac} C_{s,T}\), generated by differences of Weierstrass points.
It fixes the \(2\)-adic Tate module since \(P\) is pro-\(s\) and the kernel of reduction is pro-\(2\).

For any abelian variety, triviality of \(P\) on one prime-to-\(s\) Tate module implies triviality on every such module.
Choose a finite extension of \(M'\) giving semistable reduction, with absolute Galois group \(G_0\) and inertia \(I_0\).
The tame extension fixed by \(PG_0\) has inertia \(PI_0\), with the same image as \(I_0\) on the given module.
Thus the variety is already semistable there \cite[Expos\'e~IX, Proposition~3.5 and Theorem~3.6]{SGA35}.
Hence \(P\) acts unipotently on every such module, and trivially since its image is a finite \(s\)-group.

In particular \(P\) fixes the \(r\)-adic eigenspace for \(C_{s,T}\).
The residual semisimplifications over \(G_F\) agree, and restriction to \(P\) is semisimple in characteristic \(r\), so \(P\) fixes the corresponding residual component of \(A\).
Since \(P\) is pro-\(s\) and the kernel of reduction is pro-\(r\), \(P\) also fixes the chosen \(r\)-adic component of \(A\).
As \(K\) has a unique prime \(\mathfrak r\) above \(r\), this component is obtained from the two-dimensional \(K_{\mathfrak r}\)-space \(T_r(A)\otimes\fq_r\) by extending scalars along the chosen embedding.
Thus \(P\) fixes \(T_r(A)\) and, by the same semistability argument, acts trivially on \(\rho_\lambda\).

For \(u>1\) the image of \(G_M^u\) in \(\fgal(M'/M)\) is trivial by compatibility with quotients \cite[Chapter~IV, \S3, Proposition~14]{f37Serre}.
Thus \(G_M^u\subseteq P\), since it is a pro-\(s\) subgroup of inertia in \(G_{M'}\).
The tame ramification index of \(M/K_{\fp_s}\) is two, the respective absolute indices being \(2,1\) for \(s=3\) and \(6,3\) for \(s=7\).
Its Herbrand function is \(u\mapsto u/2\) for \(u\ge0\), so \(G_{K_{\fp_s}}^u=G_M^{2u}\) for \(u>0\) by transitivity \cite[Chapter~IV, \S3, Proposition~15]{f37Serre}.
Thus every positive break over \(K_{\fp_s}\) is at most \(1/2\), giving \(\fsw(\rho_\lambda)\le1\) in dimension two.
For \(s=3\) and \(3\mid z\), we have \(v_3(1-T)>0\), so \((1+U^3)^2-4TU^3\) splits over an unramified extension of \(M\) and the Swan conductor at \(\fp_3\) is zero.
Finally the conductor exponent of \((r_v,N_v)=\fwd(\rho_\lambda|_{G_{K_v}})\) is \(\fsw(r_v)+2-\dim(\ker N_v)^{I_v}\), even if \(N_v\ne0\).
\end{proof}

For the reducible case of Proposition~\ref{s37:coverage}, write \(\fr_\lambda^{\rm ss}=\chi\oplus\bar\fe\chi^{-1}\).
At \(3,7\) reduction and semisimplification cannot increase the conductor, since invariants can only grow and wild inertia has image of order prime to \(p\).
At either prime the determinant is unramified, so the two characters have the same conductor exponent \(n\).
By Lemma~\ref{s37:swan}, \(2n\le3\), hence \(n\le1\).
Both characters kill wild inertia above \(p\) and are unramified at finite places outside \(3,7,p\).
Thus by global reciprocity \(\chi\) factors through the ray class group \(R_{\rm ray}\) of modulus \(\fp_3\fp_7(p)\prod_{v\mid\infty}v\).

This proves the reducible case of Proposition~\ref{s37:coverage}.

\begin{lemma}\label{s37:modular}
The semisimplifications of the compatible rank-two representations of \(A\) over \(K\) are modular of parallel weight two and trivial central character.
\end{lemma}
\begin{proof}
Take \(s=3,\ r=7\) in the comparison of Lemma~\ref{s37:swan}.
The involution \(\iota_0:(U,H)\mapsto(1/U,H/U^3)\) on \(C_{3,t}\) conjugates \(U\mapsto\zeta_3 U\) to its inverse, hence interchanges the two nontrivial eigenspaces.
The invariant functions \(Z=U+1/U,\ V=H(U+1)/U^2\) generate the fixed field since \(U^2-ZU+1=0\) and \(H=VU^2/(U+1)\).
They satisfy \(V^2=(Z+2)(Z^3-3Z+2-4t)\).
Setting \(h_0=Z+2,\ X=-t/h_0,\ 2Y+3X+t=tV/h_0^2\) identifies the quotient with \(E_t:Y^2+3XY+tY=X^3\).
Pullback along the degree-two quotient identifies the rational \(7\)-adic Tate module of \(E_t\) with the invariant subspace.
Over \(F\) the invariant subspace projects isomorphically onto either eigenspace, with inverse \(v\mapsto v+\iota_0 v\).
Choosing stable lattices and reducing, we obtain the same semisimplification on \(G_F\) for the residual component of \(A\) at \(7\) and \(E_t[7]\).

By Lemma~\ref{lem:auxiliary} applied to \eqref{s37:eq}, \(E_t[7]\) is absolutely irreducible over \(\fq(\zeta_7)=K(\zeta_7)\), hence also over \(K\).

Put \(H=G_F\), let \(V=E_t[7]|_{G_K}\) and let \(V'\) be the semisimplified residual component of \(A\) at \(7\), both over \(\overline{\ff}_7\).
Simple \(G_K\)-modules restrict semisimply to \(H\), since the translates of a simple \(H\)-submodule remain simple by normality and span the module.
Thus \(V|_H\simeq V'|_H\).
The action \(g\cdot f=V'(g)fV(g)^{-1}\) on \(\operatorname{Hom}_H(V,V')\ne0\) factors through \(\fgal(F/K)\simeq C_2\times C_2\).
In characteristic seven the two commuting involutions are simultaneously diagonalizable, giving a nonzero eigenvector \(f\) of character \(\chi\), with \(\chi^2=1\).
Then \(f:V\otimes\chi\to V'\) is \(G_K\)-equivariant, hence an isomorphism by irreducibility of the source and equality of dimensions.

The \(7\)-adic Tate module of \(E_t\) remains absolutely irreducible over \(K\) after inverting \(7\).
Indeed a stable line after a finite extension of coefficients would meet the extended lattice in a saturated submodule, giving a stable line in \(V\).
Since \(K/\fq\) is cyclic and totally real, modularity over \(\fq\) \cite[Theorem~A]{BCDT34} and base change \cite[Lemma~7.1(1)]{f37Lang} give a cuspidal representation of parallel weight two over \(K\) for \(E_t\).
Twisting it by the lift of \(\chi\) with values in \(\{\pm1\}\) gives the required cuspidal lift of \((V')^\vee\simeq V^\vee\otimes\chi\) in the convention of \cite[\S2]{KT35}.
The dual of the \(7\)-adic component of \(A\) is unramified almost everywhere and de Rham above \(7\) with labelled weights \(0,1\) in the convention placing the cyclotomic character in weight \(-1\).
Its reduction remains absolutely irreducible over \(K(\zeta_7)\) since \(V'\simeq V\otimes\chi\).
Thus \cite[Theorem~1.1]{KT35} identifies this dual with \(r_{\iota_7}(\pi)\) for a cuspidal representation \(\pi\) of parallel weight two and some \(\iota_7:\overline{\fq}_7\xrightarrow{\sim}\mathbb C\).
Since \(\det r_{\iota_7}(\pi)=\chi_7^{-1}\), the central character is trivial.
By \cite[\S2, (2.2)]{KT35} the Hecke eigenvalue at almost every \(v\) is \(\iota_7(a_v)\), since geometric Frobenius on the dual has the trace of arithmetic Frobenius on the original component.

For \(\lambda\mid\ell\), choose an embedding \(j_\lambda:K\hookrightarrow\overline{\fq}_\ell\) inducing \(\lambda\).
When \(\ell=p\), choose it to lift the residue field embedding fixed in Proposition~\ref{s37:coverage}, which is possible since \(K_\lambda/\fq_p\) is unramified.
Extend \(j_\lambda\circ\iota_7^{-1}\) on \(\iota_7(K)\) to the compositum with the Hecke field.
The same trace equalities then identify the semisimplified \(\lambda\)-component with the dual of the corresponding Galois representation of \(\pi\) by Chebotarev and Brauer--Nesbitt.
\end{proof}

Suppose now that \(\fr_\lambda\) is absolutely irreducible.
Lemma~\ref{s37:modular} gives modularity of \(\fr_\lambda^{\rm ss}\) by reduction at the chosen coefficient prime.
As \(\fr_\lambda^{\rm ss}\simeq\fr_\lambda\), this modular representation has the local extension classes described in \S\ref{s37:traces}.
At every \(v\mid p\) the characters of semisimplified inertia satisfy the hypothesis of Lemma~\ref{s35:cliff}.
This follows from Raynaud's theorem \cite[Corollaire~3.4.4]{Ray35} in the good case and from the characters \(1,\bar\fe|_{I_v}\) in \S\ref{s37:traces} when \(p\mid z\).
Since \(K\) is unramified at \(p\), the lemma gives absolute irreducibility over \(K(\zeta_p)\).

By \S\ref{s37:traces} the reduction is unramified outside \(S=\{v:v\mid3\cdot7p\}\).
At each \(v\mid p\), take the crystalline lift of weights \(0,1\) given by good reduction if \(p\nmid z\) and by Lemma~\ref{lem:kummer} if \(p\mid z\).
At \(\fp_3,\fp_7\) take \(\rho_\lambda\) itself, retaining the original monodromy operator.
These lifts all have determinant \(\fe\).
Lemma~\ref{lem:prescribed} now gives a Hilbert newform of parallel weight two, trivial central character and level \(\fp_3^i\fp_7^j\), with \(i,j\le3\) and \(i\le2\) when \(3\mid z\) by Lemma~\ref{s37:swan}.

\subsection{Local representations and Jacquet--Langlands transfer}\label{s37:models}
We give \(29\) choices of representation of the maximal compact subgroup at \(\fp_3\) and \(13\) at \(\fp_7\), all trivial on scalar units.
For one of the \(29\cdot13=377\) pairs we must realize the Hecke eigenvalues of the newform at all auxiliary places on a common nonzero eigenvector modulo \(p\).

By the Minkowski bound \(14/9\), \(K\) has class number one.
The conjugates of \(\theta\) have signs \((+,-,-)\) up to cyclic permutation and together with \(-1\) realize every signature.
Thus \(K\) has narrow class number one and by Dirichlet's theorem its totally positive units are squares.

At \(3\) put \(R_3=\fo_{K_{\fp_3}}\), \(k_3=\ff_{27}\), and let \(\pi_3\) be the local representation of conductor exponent \(i\).
We seek a representation of \(\fgl_2(R_3)\) admitting a nonzero map into \(\pi_3|_{\fgl_2(R_3)}\).
For \(i=0\) take the trivial representation, and for \(i=1,2\) the permutation representation on \(\mathbb P^1(R_3/3^i)\).
Indeed, \(K_0(3^i)\) fixes a newvector (\S\ref{sec:common}) and for \(i>0\) is the stabilizer of \([1:0]\) modulo \(3^i\), so Frobenius reciprocity applies.

For \(i=3\), let \(I^+\) be the inverse image of the upper unipotent subgroup modulo \(3\).
For each \(\alpha\in k_3^\times\) induce to \(\fgl_2(R_3)\) from \(R_3^\times I^+\) the character trivial on the scalar units whose value on \(I^+\) is
\[
 \begin{pmatrix}a'&b'\\ c'&d'\end{pmatrix}
 \longmapsto
 \zeta_3^{\ftr_{k_3/\ff_3}(\bar b'+\alpha\,\overline{c'/3})}.
\]
These \(26\) representations have dimension \(28\cdot26=728\).
We verify directly that they suffice for \(i=3\) (cf.~\cite[\S5.2, Proposition~5.3]{f37Knightly}).
Put \(d_3=\operatorname{diag}(3,1)\) and translate a newvector by \(d_3\), so that it is fixed by \(H=d_3K_0(3^3)d_3^{-1}\).
The map \(I^+\to k_3^2\) given by \((\bar b',\overline{c'/3})\) is a surjective homomorphism whose kernel, together with the diagonal units, generates \(H\).
On the subspace fixed by the kernel, \(I^+\) acts through the additive group \(k_3^2\).
Averaging over either coordinate preserves \(H\)-invariance since the diagonal units normalize each coordinate subgroup.
The averages of the translated vector are therefore fixed by \(K_0(3^2)\) and \(d_3K_0(3^2)d_3^{-1}\), respectively, obtained by adjoining to \(H\) the upper unipotents over \(R_3\) or the lower unipotents over \(3R_3\).
Both averages vanish since the conductor exponent is three.
Thus each character occurring in the translated vector has both coefficients nonzero, and diagonal conjugation normalizes them to \(1,\alpha\).
Frobenius reciprocity now applies, with all \(\alpha\in k_3^\times\) allowed.

At \(7\) we obtain the following thirteen possibilities.
Here \(j\) denotes the conductor exponent after the possible twist described below, and \(a',d'\) are the diagonal entries in the upper triangular subgroup \(B\).
\[
\begin{array}{llllr}
\toprule
\text{local representation}&\text{exponent}&\text{algebra at }7&
 \text{representation of the units}&\#\\
\midrule
\text{spherical}&0&\text{split}&1&1\\
\text{regular principal series}&2&\text{split}&
 \operatorname{Ind}_{B(\ff_7)}^{\fgl_2(\ff_7)}\chi(a'/d')&2\\
\text{unramified Steinberg twist}&1&\text{division}&1&1\\
\text{tame supercuspidal}&2&\text{division}& k=1,2,3&3\\
\text{conductor exponent three}&3&\text{division}&\fnm(\beta)=1,\ldots,6&6\\
\bottomrule
\end{array}
\]
For a principal series \(\chi_1\boxplus\chi_1^{-1}\) the conductor exponent is twice that of \(\chi_1\), so \(\chi_1\) is at most tamely ramified.
Let \(\chi\) be its residue character.
When \(\chi\ne\chi^{-1}\), Iwasawa decomposition identifies the vectors fixed by the kernel of reduction with the displayed induction via restriction to the maximal compact subgroup.
Up to inversion there are two such characters, of orders six and three.
A Steinberg twist has conductor exponent one for an unramified twist and twice the twisting exponent otherwise.
If inertia acts by nontrivial scalars on the Weil part of either parameter, its character is quadratic by the determinant.
The character of \(K(\zeta_7)/K\) restricts to this character, since it ramifies at \(7\) and tame inertia has a unique quadratic character.
Twisting therefore gives a spherical representation or an unramified Steinberg twist.
The twist preserves the determinant and is unramified at \(3\), so \(i\) is unchanged.
It is trivial at \(\fp_2\) and at \(v\mid q\) for \(q\equiv1\bmod21\), since the norms of these places are \(1\bmod7\).

For a discrete series representation use the local Jacquet--Langlands transfer to \(D_7^\times\), where \(D_7\) is the quaternion division algebra.
Write \(U^0=\fo_{D_7}^\times\) and \(U^m=1+\mathfrak P_D^m\) for \(m\ge1\), with \(\mathfrak P_D\) the maximal ideal.
The transfer has the same central character, and \(j\) is the least \(n\ge1\) for which \(U^{n-1}\) acts trivially \cite[\S2.2]{f37Martin}.
This gives the trivial unit representation for \(j=1\).
At exponent two the units act through \(\ff_{49}^\times/\ff_7^\times\), cyclic of order eight, on which conjugation by a uniformizer acts by inversion.
Index the characters by \(k\bmod8\) after choosing a generator of the character group.
If a character with \(k\equiv-k\bmod8\) occurred, its eigenspace would be stable under the uniformizer.
By irreducibility the units would then act by scalars on the whole space, and an eigenline of the uniformizer would give a one-dimensional transfer, hence a special representation already treated.
Conjugation exchanges the characters indexed by \(k\) and \(-k\) for \(k=1,2,3\), so one from each pair suffices.

At exponent three use \(\Pi=\zeta_7-\zeta_7^{-1}\), a uniformizer of \(D_7\) since \(\Pi^2=\theta^2-4\) generates \(\fp_7\).
In the division algebra displayed below, \(j_0^2=-1\) and \(j_0\) generates an unramified quadratic subfield with residue field \(\ff_{49}\).
On this subfield \(\Pi c=\bar c\Pi\).
Modulo \(\Pi^2\) a unit is \(u+v\Pi\), \(u\ne0\), over \(\ff_{49}\).
Modulo \(U^2\) and the scalar units, the unit group is the semidirect product of the additive group of \(\ff_{49}\) by \(\ff_{49}^\times/\ff_7^\times\), acting through \(u/\bar u\).
The nontrivial additive characters \(1+v\Pi\mapsto\zeta_7^{\ftr_{\ff_{49}/\ff_7}(\beta v)}\) have free orbits of size eight indexed by the six nonzero norms of \(\beta\).
Since \(U^1\) acts nontrivially, some such character occurs.
By Frobenius reciprocity its induction from the additive subgroup to the semidirect product maps nontrivially to the restriction of the transfer, and one \(\beta\) per orbit suffices.

\paragraph{The global transfer.}
At \(7\) we choose the quaternion algebra as in the table and take it split at all other finite places.
We ramify at as many of the three real places of \(K\) as possible, subject to the condition that the total number of ramified places be even.
This gives two ramified real places in the split case at \(7\) and all three in the division case.
Thus in Section~\ref{s37:hecke-spaces} we can work with a single upper half-plane in the first case and a finite set of ideal classes in the second.
At every ramified place the local factor is discrete series, so global Jacquet--Langlands applies \cite[Theorem~1.4(a)]{f37BR}, \cite[\S1.3 and Theorem~2.1]{f37JLnotes}.
Weight two with trivial central character gives trivial transfers at ramified real places.
Write \(\pi_f\) for the finite part of the transfer and \(\mathcal U\) for the product of the maximal compact subgroups at the finite places.
For a suitable choice of the two local representations at \(3,7\), their tensor product \(V_0\), extended trivially at the other places, satisfies
\[
 0\ne\operatorname{Hom}_{\mathcal U}(V_0,\pi_f)
 \simeq (V\otimes\pi_f)^{\mathcal U},\qquad V=V_0^\vee.
\]
At each auxiliary place \(v\) the local factor is unchanged by transfer, and the spherical Hecke algebra acts through its one-dimensional space of spherical vectors.
For a uniformizer \(\varpi_v\), the operator \(T_v\) associated to \(\operatorname{diag}(\varpi_v,1)\) has eigenvalue \((\fnm v)^{1/2}\) times the sum of the Satake parameters in unitary normalization.
By Lemma~\ref{lem:prescribed} and its proof, this is the arithmetic Frobenius trace of the modular lift, unchanged at \(v\) by the possible quadratic twist.

Write \(\tau\) for the left action on \(V\) and realize a nonzero invariant tensor as a \(V\)-valued automorphic form \(\Phi\), choosing the weight two vector at infinity.
With right translation \(R(u)\Phi(x)=\Phi(xu)\), invariance gives \(\Phi(xu)=\tau(u)^{-1}\Phi(x)\).
For a global element \(g\) belonging to the maximal compact subgroups at \(3,7\), write \(\tau(g)=\tau(g_{\fp_3},g_{\fp_7})\), with identity components elsewhere.
This action is trivial on central units.
We can arrange that the dual \(V\) occurs on our list.
Permutation modules are self-dual, conjugation by \(\operatorname{diag}(-1,1)\) at \(3\) inverts the additive character, and the Weyl intertwiner exchanges \(\chi\) and \(\chi^{-1}\) in the induction at \(7\).
When the algebra at \(7\) is a division algebra, we may choose either character indexed by \(\pm k\) before dualizing, and \(\beta\) and \(-\beta\) have the same norm.

\subsection{Hecke operators on the two quaternion algebras}\label{s37:hecke-spaces}
To reduce the Hecke eigenvalue equations modulo \(p\), we need explicit operators on integral lattices in both cases.
Write \(\mathcal U\operatorname{diag}(\varpi_v,1)\mathcal U=\bigsqcup_t\delta_t\mathcal U\), taking all components of \(\delta_t\) away from \(v\) to be the identity.
In each model below we give global representatives \(\gamma_t\) of a common totally positive reduced norm, with \(\delta_t=\gamma_t u_t\) for \(u_t\in\mathcal U\).
In particular \(\tau(u_t)^{-1}=\tau(\gamma_t)\).

\paragraph{The definite quaternion algebra.}
Take \(L=\fq(\zeta_7)\) and
\[
 D=L+Lj_0,\quad j_0^2=-1,\quad j_0u=\bar u j_0,\qquad
 \mathcal R=\fo_L+\fo_Lj_0 .
\]
The order has basis \(1,\zeta_7,j_0,\zeta_7j_0\) and reduced discriminant \((\theta^2-4)=\fp_7\).
Since the algebra is totally definite, reciprocity forces a finite ramified prime.
The algebra discriminant divides \(\fp_7\), so it equals \(\fp_7\) and the order is maximal.
The units of reduced norm one are \(\mu_{14}\cup\mu_{14}j_0\).
Indeed if both terms in \(u\bar u+v\bar v=1\) are nonzero, the absolute norm of \(u\) is strictly between zero and one.
If just one occurs it is a root of unity.
The projective unit group has order \(14\).
For the mass calculation \(\zeta_K(-1)=-1/21\), obtained from the two nontrivial even characters modulo seven, for which \(7B_{2,\chi}=8-4\omega\) when \(\chi(3)=\omega\) has order three.
The Eichler mass formula \cite[Theorem~26.1.12]{f37Voi} gives \((7-1)|\zeta_K(-1)|/4=1/14\).
The principal class exhausts this mass.
Thus evaluation at \(1\) identifies the algebraic modular forms with \(V^{\mathcal R^\times}=V^{\langle\zeta_7,j_0\rangle}\) \cite[\S\S3--4]{f37DV}, since totally positive units are squares.
We retain the entire invariant space, including characters factoring through the reduced norm.
For \(m=\Phi(1)\), left invariance gives \(T_vm=\sum_t\Phi(\delta_t)=\sum_t\tau(\gamma_t)m\).

For each auxiliary \(\mathfrak q\) fix a totally positive generator \(\delta_0\).
Elements of norm \(\delta_0\) modulo right units of norm one represent the \(\fnm\mathfrak q+1\) integral right ideals of norm \(\mathfrak q\), by principality and rescaling by central units.
To enumerate \(u+vj_0\) write \(u=\sum_{k=0}^6 c_k\zeta_7^k\) with \(\min c_k=0\).
Writing \(C=\max c_k\), we have
\[
  2\ftr_{K/\fq}(\delta_0)\ge 2\ftr_{K/\fq}(u\bar u)
  =\sum_{i<j}(c_i-c_j)^2\ge 7C^2/2,
\]
since the sum is minimized with the other five coefficients at \(C/2\).
The same bound applies to \(v\).
At \(3\) let \(\zeta_7\) act by multiplication on \(\fo_L/9\) and \(j_0\) by conjugation followed by multiplication by a unit of relative norm \(-1\) modulo \(9\).
Such a unit exists by unramifiedness.
At \(7\) use \(\zeta_7\equiv1+\Pi/2\bmod\Pi^2\).

\paragraph{The indefinite quaternion algebra.}
We use the order with basis \(1,X,Y,XY\) and relations
\[
 X^2=-1,\qquad Y^2=Y-1,\qquad YX=\theta+X-XY.
\]
The reduced discriminant is generated by the unit \(\theta^2-3\).
For the local actions modulo \(9\) and \(\fp_7\), take
\[
 X=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\qquad
 Y=\begin{pmatrix}a'&b'\\b'-\theta&1-a'\end{pmatrix}
\]
with \(a',b'\) chosen by enumeration so that \(\det Y=1\).
These matrices satisfy the defining relations and give the full matrix ring by the unit discriminant.
The element \(2Y-1+\theta X\) anticommutes with \(X\) and has square \(\theta^2-3\).
Thus the algebra is split at the real embedding with \(\theta=-2\cos(\pi/7)\) and definite at the other two.
The projective norm-one group of the order is the orientation-preserving triangle group
\[
 \Gamma=\langle X,Y\mid X^2=Y^3=(XY)^7=1\rangle .
\]
Indeed, the traces \(0,1,-2\cos(\pi/7)\) at the split place are those of the standard rotations of the triangle of angles \(\pi/2,\pi/3,\pi/7\) and their product, up to choice of lift of \(X\) \cite[\S1]{f37Elk}.
They determine the multiplication table on the displayed basis, hence the pair up to conjugacy by Skolem--Noether.
The area \(\pi/21\) is minimal among orientable compact hyperbolic orbifolds by Gauss--Bonnet, so the triangle group exhausts the projective norm-one group.

Take \(\Phi\ne0\) as above, with the holomorphic vector of weight two at the split place.
To obtain the corresponding \(V\)-valued differential (cf.~\cite[(4.1)--(4.2)]{f37Wei}), write \(\zeta=x'+iy'\) with \(y'>0\) and put
\[
 g_\zeta=\frac1{\sqrt{y'}}\begin{pmatrix}y'&x'\\0&1\end{pmatrix},
 \qquad \phi_a(\zeta)=\Phi(g_\zeta,a)/y'
\]
for each finite adelic argument \(a\).
The lowest weight equation \((-2iy'\partial_{\bar\zeta}-1)\Phi(g_\zeta,a)=0\) gives \(\partial_{\bar\zeta}\phi_a=0\).
For a rotation with first row \((\cos t,\sin t)\) the weight factor \(e^{2it}\) equals the derivative at \(i\).
Thus for \(g\in\fgl_2^+(\mathbb R)\) of bottom row \((c,d)\) the chain rule gives
\[
 e_a=\phi_a(\zeta)\,d\zeta,\qquad
 \Phi(g,a)=\frac{\det g}{(ci+d)^2}\,\phi_a(gi).
\]
Left invariance and the transformation law on the right give
\[
 b^*e_{b_f a}=e_a,\qquad e_{au}=\tau(u)^{-1}e_a
\]
for global \(b\) of totally positive norm with finite component \(b_f\), and \(u\in\mathcal U\).
Some \(e_a\) is nonzero, since left translation by a global element of negative norm at the split real place interchanges the two components there.
Such an element exists by weak approximation.

To see that \(e=e_1\) determines all \(e_a\), choose a totally positive generator \(c\) of the fractional ideal of \(\fnrd(a)\), using narrow class number one.
By Hasse--Schilling choose a global \(b_0\) of norm \(c\), and choose \(u_0\in\mathcal U\) of norm \(\fnrd(a)/c\) since the algebra is split at all finite places.
Strong approximation at the split real place gives \(b_{0,f}^{-1}a u_0^{-1}=b_{1,f}u_1\) with \(b_1\) global and \(u_1\in\mathcal U\), both of norm one \cite[Theorem~14.7.4 and Corollary~28.5.12]{f37Voi}.
Thus \(a=b_f u\) with \(b=b_0b_1\) and \(u=u_1u_0\), proving \(e\ne0\).
For the \(\delta_t\) we can take the same \(c\), giving integral representatives \(\gamma_t\) of equal norm.
The global \(b\) of totally positive norm with \(b_f\in\mathcal U\) form \(\Gamma\) modulo central units, since totally positive units are squares.
Thus \(\gamma^*e=\tau(\gamma)e\) for \(\gamma\in\Gamma\).

To retain the Hecke eigenvalues in a space defined over a number field, choose a primitive \(P\) of \(e\) on the upper half-plane.
Then \(f(g)=P(g\zeta)-\tau(g)P(\zeta)\) is independent of \(\zeta\) and satisfies
\(f(gh)=f(g)+\tau(g)f(h)\).
If \(f(g)=(\tau(g)-1)d\), then \(P+d\) is invariant under \(\ker(\tau|_\Gamma)\), which has finite index.
Its coordinates thus attain their maximum modulus on the upper half-plane by compactness of the quotient, so they are constant, contradicting \(e\ne0\).
Thus \([f]\ne0\) in \(H^1(\Gamma,V)\).

The transformation laws give \(e_{\delta_t}=\tau(\gamma_t)(\gamma_t^{-1})^*e\).
Consequently \(T_ve=\sum_t e_{\delta_t}\) has primitive
\[
 P_v(\zeta)=\sum_t\tau(\gamma_t)P(\gamma_t^{-1}\zeta).
\]
Left multiplication by \(g\in\Gamma\) permutes the cosets, so \(g\gamma_t=\pm\gamma_{j(t)}h_t\), with \(t\mapsto j(t)\) a permutation.
The quotient \(h_t\) is an integral unit of norm one since the representatives have equal norm, and its sign acts trivially.
Reindexing the sum for \(P_v(g\zeta)\) and using \(\gamma_{j(t)}^{-1}g=h_t\gamma_t^{-1}\) projectively gives
\[
\begin{aligned}
 (T_vf)(g)
 &=P_v(g\zeta)-\tau(g)P_v(\zeta)\\
 &=\sum_t\tau(\gamma_{j(t)})
     \bigl(P(h_t\gamma_t^{-1}\zeta)-\tau(h_t)P(\gamma_t^{-1}\zeta)\bigr)\\
 &=\sum_t\tau(\gamma_{j(t)})f(h_t).
\end{aligned}
\]
A constant change of primitive adds a coboundary, so \([f]\) has the required eigenvalue at every auxiliary place.

The formula \((T_vf)(g)=\sum_t\tau(\gamma_{j(t)})f(h_t)\) defines \(T_v\) on all left cocycles over the coefficient ring or its residue field.
Indeed, decomposing \(g_1g_2\gamma_t\) successively gives the cocycle identity, and the coboundary of \(d\) maps to that of \(\sum_t\tau(\gamma_t)d\).
Replacing \(\gamma_t\) by \(\gamma_t r_t\), with \(r_t\in\Gamma\), replaces \(h_t\) by \(r_{j(t)}^{-1}h_t r_t\).
The change is the coboundary \((\tau(g)-1)\sum_t\tau(\gamma_t)f(r_t)\).

For the explicit presentation, write \(g\) also for \(\tau(g)\) on \(V\).
The restrictions to \(\langle X\rangle\) and \(\langle Y\rangle\) are coboundaries by averaging, since \(2\) and \(3\) are invertible.
Subtracting the first coboundary gives \(f(X)=0\), after which we write \(f(Y)=(Y-1)d\).
Now \(f(XY)=(XY-X)d\), so the relation \((XY)^7=1\) gives
\[
 H^1(\Gamma,V)=
 \frac{\ker\big((1+XY+\cdots+(XY)^6)(1-X)\big)}{V^X+V^Y}.
\]
Indeed \(f(Y)\) determines \(d\) modulo \(V^Y\) and the coboundaries vanishing at \(X\) add \(V^X\).
Put \(F_X=(T_vf)(X)\) and \(F_Y=(T_vf)(Y)\).
In this quotient \(T_v[f]\) is represented by
\[
 \frac{Y+2Y^2}{3}F_Y-\frac X2F_X.
\]
Indeed \((1+X)F_X=0\) and \((1+Y+Y^2)F_Y=0\) by the cocycle relations.
Consequently \(X-1\) applied to \(XF_X/2\) gives \(F_X\), while \(Y-1\) applied to the first term gives \(F_Y\).
Subtracting the coboundary of \(XF_X/2\) normalizes the value at \(X\) to zero, giving the formula.

For \(g=X,Y\) check \(g\gamma_t=\pm\gamma_{j(t)}h_t\) in the order by multiplying out the words for \(h_t\) in \(X,Y\).
The \(\fnm v+1\) representatives have the prescribed norms and the lines \(\operatorname{im}(\gamma_t\bmod v)\) are distinct in \(k_v^2\), where \(k_v\) is the residue field.
They therefore give all the cosets, since \(\gamma_t\fo_{K_v}^2\) has index \(\fnm v\), contains \(\varpi_v\fo_{K_v}^2\) and is determined by its reduction modulo \(v\).

The operators commute at distinct \(v,v'\), even after reduction.
In the formula for \(T_vT_{v'}f\), decomposing \(g\gamma_{v,t}\) and then \(h_t\gamma_{v',s}\) gives the cocycle formula for the representatives \(\gamma_{v,t}\gamma_{v',s}\).
Their image lines are the \(t\)-th at \(v\) and the translate by \(\gamma_{v,t}\) of the \(s\)-th at \(v'\).
For fixed \(t\) the latter map permutes the lines.
Either order gives every pair once, and representatives of the same pair generate the same right ideal with equal reduced norm, hence differ by a right unit of norm one.
Independence of representatives proves commutativity on \(H^1(\Gamma,V)\) and likewise on \(V^{\mathcal R^\times}\) for the definite algebra.

\paragraph{Reduction modulo \(p\).}
Let \(E_0\) be the compositum of the Hecke field and \(\fq(\zeta_{168})\).
Extend the coefficient embedding used in Lemma~\ref{lem:prescribed} to \(E_0\).
In the coset bases the action on \(V\) is by monomial matrices with nonzero entries in \(\mu_{168}\).
Since \(p\nmid168\), reduction differs from any fixed identification of \(\mu_{168}\) with the \(168\)-th roots in \(\overline{\ff}_p\) by a power prime to \(168\).
At \(3\) this power preserves or inverts the additive character, and at \(7\) it permutes the principal series and the pairs \(\{k,-k\}\) modulo \(8\).
Both signs of \(k\) occur in the same transfer, so before dualizing we choose the one giving the listed representative on reduction.
Replacing \(\beta\) by \(c\beta\), \(c\in\ff_7^\times\), permutes the six norms by \(\fnm(c\beta)=c^2\fnm(\beta)\).

Let \(\mathcal V\) be the lattice spanned by the coset basis over the valuation ring of the resulting completion of \(E_0\), with uniformizer \(\varpi\).
For the definite algebra, averaging over the projective unit group of order \(14\) gives \(\mathcal V^{\mathcal R^\times}/\varpi\simeq(\mathcal V/\varpi)^{\mathcal R^\times}\) since \(p\nmid14\).
For the indefinite algebra the map \(\mathcal V^\Gamma\to(\mathcal V/\varpi)^\Gamma\) is surjective.
Indeed, on each orbit of lines spanned by basis vectors, one coordinate determines the others for an invariant vector.
That coordinate may be nonzero exactly when the stabilizer of the line acts trivially on it.
All scalars have order prime to \(p\), so this criterion survives reduction.
The long exact sequence for multiplication by \(\varpi\) shows that \(H^1(\Gamma,\mathcal V)\) is torsion-free and gives a Hecke-equivariant injection
\[
 H^1(\Gamma,\mathcal V)/\varpi\ \hookrightarrow\
 H^1(\Gamma,\mathcal V/\varpi).
\]
The presentation gives finite generation and compatibility with passage to the fraction field.
Hecke equivariance follows from the integral cocycle formula, the only denominators in the coordinate changes being \(2,3\).
This avoids division by \(|\fgl_2(\ff_{27})|\), a multiple of \(13\).

The nonzero vector \(\Phi(1)\) in the definite case or \([f]\) in the indefinite case solves all the eigenvalue equations over \(\mathbb C\).
These equations are defined over \(E_0\), and their rows have the same rank over \(E_0\) as over \(\mathbb C\).
Thus a nonzero solution exists over \(E_0\), without any algebraicity assumption on periods.
After completion, Lemma~\ref{lem:kernel} applied to \(\mathcal V^{\mathcal R^\times}\) or \(H^1(\Gamma,\mathcal V)\) gives a common eigenvector with nonzero reduction, all eigenvalues being reduced at the same prime.
This completes the proof of Proposition~\ref{s37:coverage}.\qed

\subsection{Bounds from ray class characters and Hecke eigenvalues}\label{s37:ray}
We now apply the two alternatives of Proposition~\ref{s37:coverage}, using the following list of primes split in \(F\) and omitting \(q=p\).
\begin{equation}\label{s37:primes}
\begin{split}
\mathcal Q=(&43,127,211,337,379,421,463,547,\\
           &631,673,757,883,967,1009,1051,1093).
\end{split}
\end{equation}
Suppose first that \(\fr_\lambda\) is reducible.
We will force several primes to divide \(w\) without enumerating the ray class characters for each \(p\).
Apply Lemma~\ref{lem:unitdigits} with \(\mathfrak m=\fp_3\fp_7\).
Proposition~\ref{s37:coverage} gives the conductor bound.
At the primes above \(p\) we have finite flatness by good reduction if \(p\nmid z\) and by Lemma~\ref{lem:kummer} otherwise, as in \S\ref{s37:traces}.
Take
\[
 u=(4+9\theta)^2=16+72\theta+81\theta^2.
\]
Indeed \(\fnm(4+9\theta)=1\), and \(\theta\equiv2\bmod\fp_7\), so this totally positive unit is one modulo \(\mathfrak m\).
It is not one modulo \(p\fo_K\) since \(1,\theta,\theta^2\) form an integral basis and \(p\nmid81\).

We may therefore choose a constituent \(\psi\) of finite conductor dividing \(\mathfrak m\).
For \(q\equiv1\bmod21\), \(q\ne p\), take a totally positive generator \(\pi\) of \(v\mid q\), which exists by \S\ref{s37:models}.
In \(\ff_{27}^\times\) the residue of \(\pi\) has norm \(q\equiv1\bmod3\), so has order dividing \(13\).
In \(\ff_7^\times\) its cube is \(q\equiv1\bmod7\) since all conjugates agree there.
The residues of \(\theta^2\) have orders \(13\) and \(3\), respectively, by the same norm calculation and the minimal polynomial of \(\theta\).
Since the orders are coprime, dividing \(\pi\) by a suitable power of \(\theta^2\) gives a totally positive generator congruent to one modulo \(\mathfrak m\).
It follows that \(\psi(v)=1\) and the residual trace is \(1+q\) at all three places.

If \(q\nmid z\), all three conjugates of \(T\) in \eqref{s37:sums} must therefore reduce to \(1+q\) at \(\lambda\).
As \(K/\fq\) is Galois and \(p\) is unramified, this is equivalent to \(T-(1+q)\in p\fo_K\).
As in \eqref{s35:divisor}, let \(E_q\) consist of \(q\) and all primes \(p\ge11\) satisfying this congruence for at least one trace sum.

\begin{computation}\label{s37:raycomp}
If \(p\ge11\) and \(\fr_\lambda\) is reducible, at least four of
\(211,337,379,463,673\) divide \(w\). In particular
\[
 w/3^{v_3(w)}\ge211\cdot337\cdot379\cdot463=12\,477\,643\,039>10^{10}.
\]
\end{computation}
\begin{proof}[Verification]
In \eqref{s37:sums} run through the \(q-2\) ordinary parameters and the seven and three boundary classes of \eqref{s37:rules}.
Write \(X=\eta(g)\) for a generator \(g\) of \(\ff_q^\times\).
Reduce the polynomial for \(T-(1+q)\) modulo \(\Phi_{21}(X)\) and factor the gcd of its twelve coefficients.
This tests divisibility in \(\fz[\zeta_{21}]\), hence in \(\fo_K=K\cap\fz[\zeta_{21}]\).
All gcds are nonzero. The script \texttt{ray37.py} gives
\[
\begin{array}{r|ccccc}
q&211&337&379&463&673\\ \hline
\#\text{ sums}&219&345&387&471&681\\
E_q\setminus\{q\}&\varnothing&\{11\}&\varnothing&\{13\}&\{23,179,223\}
\end{array}
\]
The five sets \(E_q\), including \(q\) itself, are pairwise disjoint.
Thus for at least four of these primes we have \(p\notin E_q\), forcing \(q\mid w\).
\end{proof}

Set \(B_{11}=B_{13}=10^{10}\) and \(B_{17}=B_{19}=10^6\).

Now suppose that \(\fr_\lambda\) is absolutely irreducible.
For all \(377\) pairs in \S\ref{s37:models} we work over \(\ff_{p^f}\) with \(f=\operatorname{ord}_{168}(p)\).
This field contains the \(168\)-th roots of unity and the reductions of all conjugates of \(T\) in \eqref{s37:sums}, as \(K\subset\fq(\zeta_{168})\).
Changing the embedding of \(K\) only permutes the three conjugates.
Thus all matrices and candidate eigenvalues are defined over this field, and extending scalars does not change the dimensions of the kernels.

Begin with \(M=\ker(T_2-t_2)\) for \(t_2=0,\pm5\) if \(z\) is odd and \(t_2=\pm9\) otherwise, by \eqref{s37:two}.
At each successive \(q\) and for each ordered triple \((t_v)_{v\mid q}\) allowed by \S\ref{s37:traces}, form
\[
 M'=M\cap\bigcap_{v\mid q}\ker(T_v-t_v).
\]
Whenever \(M'\ne0\), continue with \(M'\) in place of \(M\), keeping the whole space and all the eigenvalues chosen so far.
Within each of the \(377\) spaces we count distinct sequences of eigenvalues, irrespective of the dimension of the common eigenspace.
Commutativity makes each intersection stable under the remaining operators, so the procedure after Lemma~\ref{lem:kernel} computes it exactly.
Only when testing residues of \(z\) may we disregard the order of a triple.

For a given sequence the parameters in \eqref{s37:sums} may vary with \(q\), but the same integer \(z\) must pass all the residue tests.
At each \(q\) use \eqref{s37:rules} for \(r=z\bmod q\ne0\), and allow \(r=0\) if every \(t_v\) above \(q\) belongs to \(\{\pm(q+1)\}\).
Replacing \(r\) by \(c^{21}r\) with \(c\in\ff_q^\times\) leaves \(r=0\) fixed and otherwise multiplies \(r^p\) by \(c^{21p}\), both a cube and a seventh power.
Thus every test in \eqref{s37:rules} is unchanged. This allows us to reduce unbounded exponents modulo \(21\) once we have accounted for the conditions at \(2\) and \(3\).
Write \(w=3^{b_*}u\), with \(b_*=v_3(w)\) for \(p=11,13\) and \(b_*=0\) for the other exponents, so in the latter case \(u=w\) may be divisible by \(3\).
When \(i=3\), Proposition~\ref{s37:coverage} forces \(3\nmid z\), so require \(b_*=0\) and \(3\nmid u\).
For each odd \(u\in[1,B_p]\) subject to these restrictions, test \(r=2^a3^{b_*}u\bmod q\).
Take \(a=0\) for odd \(z\) and all \(21\) classes of \(a\bmod21\) for even \(z\), including \(0\) for positive multiples of \(21\).
For \(p=11,13\) and \(i\le2\) take all \(b_*\bmod21\), with \(3\nmid u\).
For \(k=3,7\) discard \(k\)-th powers \(u\) if \(k\mid a\) and \(k\mid b_*\), since \(k\mid21\) and \(z\) cannot be a \(k\)-th power by Lemma~\ref{s37:powers}.

\begin{computation}\label{s37:hecke}
Let \(p\in\{11,13,17,19\}\) and take \(a,b_*,u\) as above with \(1\le u\le B_p\).
If \(z=2^a3^{b_*}u\) is neither a cube nor a seventh power, no simultaneous eigenvector in the spaces of \S\ref{s37:hecke-spaces} satisfies the trace and residue conditions at \(2\) and all \(q\in\mathcal Q\).
\end{computation}
\begin{proof}[Verification]
For each \(p\in\{11,13,17,19\}\), exactly \(369\) of the \(377\) spaces are nonzero, of total dimension \(81\,205\) and maximum dimension \(432\).
For \(p=11,13\) first compute the simultaneous eigenspaces using the first eleven and twelve primes of \eqref{s37:primes}, respectively, extending to all sixteen for the definite algebra with \(i=2,j=3\).
All \(24\cdot13=312\) pairs with \(i=3,\ \alpha\notin\ff_3^\times\) are excluded by the tests through \(43\) at \(p=11\) and \(379\) at \(p=13\).
For even \(z\), three sequences of eigenvalues remain at \(p=11\) and seven at \(p=13\).
For each \(p\), the primes forced to divide \(z\) by every remaining sequence include
\[
 p=11:\quad 379,463,547,673,\qquad
 p=13:\quad 337,379,421,673.
\]
All four divide \(u\) since they are prime to \(6\), so \(u\ge337^4>10^{10}\).
For odd \(z\) there are forty remaining sequences for each \(p\).
For each sequence enumerate the odd \(u\in[1,B_p]\) satisfying the congruences as in \S\ref{sec:intervals}.
For both exponents the union over the sequences, before applying Lemma~\ref{s37:powers}, gives
\[
 (u,b_*\bmod21)\in\{(1,3h):0\le h\le6\}\cup\{(7^7,0)\}.
\]
In the first set \(z\) is a cube and in the second it is a seventh power, contradicting Lemma~\ref{s37:powers}.

For \(p=17,19\) take both parities and the first twelve entries of \eqref{s37:primes}.
After each triple discard a sequence with nonzero common eigenspace if no choice of \(a\bmod21\) and odd \(u\in[1,B_p]\) satisfies the conditions imposed so far.
No sequence remains after \(547\) and \(463\) for \(p=17,19\), respectively.
\end{proof}

\begin{theorem}\label{s37:main}
Let \(p\ge11\) be prime and let \((x,y,z)\) be a non-trivial primitive solution of \eqref{s37:eq}.
Then some prime \(q\ge5\) divides the odd part \(w\) of \(z\) with \(7\nmid v_q(w)\).
If \(p=11,13\), then \(w>10^{10}\cdot 3^{v_3(w)}\).
If \(p=17,19\), then \(w>10^6\).
\end{theorem}
\begin{proof}
Take \(z>0\) by simultaneous negation.
Lemma~\ref{s37:outside} gives the assertion about prime divisors.
For \(p=11,13,17,19\) fix a prime \(\lambda\mid p\) of \(K\) and apply Proposition~\ref{s37:coverage}.
In the reducible case Computation~\ref{s37:raycomp} gives \(w>3^{v_3(w)}B_p\), which implies both bounds in their respective ranges.
In the absolutely irreducible case the bounds follow from Computation~\ref{s37:hecke}.
\end{proof}

For the next sixteen primes we apply the same tests to shorter intervals.

\begin{proposition}\label{s37:table}
Let \(23\le p\le89\) be prime and let \(x,y,z\) be pairwise coprime nonzero integers satisfying \(x^3+y^7=z^p\).
Then the odd part \(w\) of \(z\) satisfies \(w>B_p\), where \(B_p\) is given below.
\[
\begin{array}{r|rrrrrrrr}
 p&23&29&31&37&41&43&47&53\\
 B_p&1785&379&257&105&65&53&39&25\\ \hline
 p&59&61&67&71&73&79&83&89\\
 B_p&17&15&13&11&9&7&7&5
\end{array}
\]
\end{proposition}
\begin{proof}
Take \(z>0\) and apply Proposition~\ref{s37:coverage}.
In the reducible case Computation~\ref{s37:raycomp} gives \(w>10^{10}>1785\ge B_p\).

In the absolutely irreducible case apply the test for \(p=17,19\) in Computation~\ref{s37:hecke} with the bounds above, using the first twelve entries of \eqref{s37:primes} and omitting \(43\) if \(p=43\).
For \(p=43\) the first split prime in both tests is \(127\).
No sequence of eigenvalues remains, and the largest prime needed over all sixteen exponents is \(379\).
\end{proof}
\endgroup
\section{The signature \texorpdfstring{$(4,5,p)$}{(4,5,p)}}\label{s45:section}
Let $p\ge11$ be prime, and suppose that $x,y,z$ are pairwise coprime nonzero integers satisfying
\begin{equation}\label{s45:equation}
 x^4+y^5=z^p.
\end{equation}
We allow either sign of $z$ and write $z=\epsilon 2^a w$, where $\epsilon\in\{\pm1\}$, $a\ge0$ and $w$ is positive and odd.

We reduce the bound $w\ge227$ and the stronger bounds for $p\equiv11,13\pmod{20}$ to finite calculations.
Writing $z^p=t^{20}n$ lets us divide both powers on the left by $t^{20}$ and leaves only finitely many $n$ for each $w$.
When $z$ is neither a square nor a fifth power, a solution determines a class modulo fourth powers in a quintic field and a class modulo fifth powers in a quadratic field.
The same two classes must satisfy the local conditions at every auxiliary prime.

\subsection{Two norm equations and their ideal factorizations}\label{s45:scale}
Lemma~\ref{lem:units} gives $|z|>1$, allowing $w=1$ if $a>0$.
For each class of $p\bmod20$ let $p_0$ be its least prime $\ge11$ and choose $\rho$ as follows.
\begin{equation}\label{s45:rho}
\begin{array}{c|rrrrrrrr}
p\bmod20&1&3&7&9&11&13&17&19\\ \hline
p_0&41&23&47&29&11&13&17&19\\
\rho&21&23&7&29&11&13&17&19
\end{array}
\end{equation}
Here $\rho\equiv p\pmod{20}$ and $7\le\rho\le p_0$.
We use $\rho\ge7$ in the proof of Lemma~\ref{s45:local}(2).
For the power of $2$ we must also distinguish $ap=0$, $0<ap<20$ and $ap\ge20$, since the local tests in Lemma~\ref{s45:local}(3) differ in these ranges.
We therefore reduce $ap$ modulo $20$ only in the last range, choosing the representative between $20$ and $39$.

\begin{lemma}\label{s45:grid}
Put $j=ap$ if $ap<20$ and $j=20+(ap\bmod20)$ otherwise.
As $a\ge0$ and $p$ vary in a fixed column of \eqref{s45:rho}, the possible values of $j$ form the set
\[
 \mathcal J_\rho=\{0\}\cup\{20,\ldots,39\}
    \cup\bigl(\{p_0\}\cap\{1,\ldots,19\}\bigr).
\]
Define
\begin{equation}\label{s45:scaled}
 t=2^{(ap-j)/20}w^{(p-\rho)/20},\quad
 n=\epsilon2^jw^\rho,\quad x_0=x/t^5,\quad y_0=-y/t^4.
\end{equation}
Then $t$ is a positive integer, $z^p=t^{20}n$ and $x_0^4=y_0^5+n$.
For $q\mid t$ we have $v_q(x_0)=-5v_q(t)$ and $v_q(y_0)=-4v_q(t)$.
\end{lemma}
\begin{proof}
Only $a=0$ gives $j=0$, and $0<ap<20$ forces $a=1$, $p=p_0=\rho$.
The multiples $ap\ge20$ cover every class modulo $20$ since $\gcd(p,20)=1$.
Now $ap-j$ and $p-\rho$ are nonnegative multiples of $20$, so substitution and $\gcd(xy,z)=1$ give the claims.
\end{proof}

\paragraph{Perfect powers.}
Since $z^p=t^{20}n$ and $5\nmid\rho$, both $z^p$ and $n$ are fifth powers exactly when $w$ is a fifth power and $5\mid j$.
If $z^p=h^5$, then $(-y)^5+h^5=(x^2)^2$ with $\gcd(y,h)=1$ and $|h|>1$, contrary to \cite[Theorem~1, \S3]{Poonen35}.

Since $p$ is odd, $n$ is a square exactly when $z$ is a square.
Suppose $z=H^2$ with $H>1$. Then
\begin{equation}\label{s45:split}
 (H^p+x^2)(H^p-x^2)=y^5 .
\end{equation}
For odd $y$ this factorization leads to the same equations as a fifth power in the quadratic field below. We treat both cases in Proposition~\ref{s45:trivial}.

\paragraph{Squares with even $y$.}
Assume $w\le4999$. Here $x,H$ are odd and $H^2=w$.
The two factors in \eqref{s45:split} have greatest common divisor two and valuations $1,5v_2(y)-1$ at $2$ in some order.
Choose $\eta=\pm1$ so that $v_2(\eta H^p+x^2)=1$.
Taking out the powers of two gives $\eta H^p+x^2=2r^5$ and $\eta H^p-x^2=16s^5$ with coprime integers $r,s$. Thus
\[
 \eta H^p=r^5+8s^5,\qquad x^2=r^5-8s^5.
\]
In particular $\eta H\equiv\eta H^p\equiv x^2\equiv1\pmod8$.
Since $H^2\le4999$ and $H$ is odd, $1<H\le69$. The condition $H\equiv\pm1\pmod8$ leaves $16$ choices, each fixing $\eta$.

For $M=11,25,31$ list the sums $r^5+8s^5\bmod M$ with $\gcd(r,s,M)=1$ and $r^5-8s^5$ a square modulo $M$, including zero.
The unit group exponents divide $60$ and nonunit $p$th powers vanish, so take $61\le p\le120$ coprime to $60$ as representatives.
Testing $\eta H^p$ against these lists in turn leaves $72,28,12$ of the $256$ pairs, by \texttt{computations/extra45.py}.
Only $H=7,39$ remain, with $p\equiv3\pmod5$ required for $39$.
For $H=7$, the equation $(x^2)^2-7^{2p}=(-y)^5$ has even $-y$ coprime to $x^2$.
Bennett and Siksek~\cite[Lemma~6.2]{odd45-BS} give only $9^2-7^2=2^5$ for prime $7$ and exponent five, contradicting $p\ge11$.
Thus the only possibility here has $w=39^2$ and $p\equiv3\pmod5$.

\paragraph{The two fields.}
For the construction of the fields and the classes below suppose that $z$ is neither a square nor a fifth power.
Write $n=db_0^2$ with $d\ne1$ squarefree of either sign and $b_0>0$.
Then $z^p=db^2$ for $b=t^{10}b_0$.
Put $L=\mathbb Q(\delta)$, $\delta^2=d$, and choose $0\le i<5$ by $\rho i\equiv j\pmod5$.
Set
\[
 m=2^iw,\quad \theta=\sqrt[5]{m},\quad
 \xi_0=-\epsilon 2^{(j-i\rho)/5}\theta^\rho,\quad
 \xi=t^4\xi_0,\quad K=\mathbb Q(\theta).
\]
Since $\xi_0^5=-n$, $\xi_0$ is integral even for $j<i\rho$.
Some $v_q(n)$ is prime to five, so $\xi_0^5=-n$ forces every ramification index over $q$ in $\mathbb Q(\xi_0)$ to be divisible by five.
Thus $\mathbb Q(\xi_0)=\mathbb Q(\xi)=K$ has degree five.
We obtain
\[
\begin{aligned}
 \beta&=x^2+b\delta,& \mathrm N_{L/\mathbb Q}(\beta)&=(-y)^5,\\
 \alpha&=-y-\xi,& \mathrm N_{K/\mathbb Q}(\alpha)&=x^4.
\end{aligned}
\]
At a prime $\mathfrak p$ above $q$ we take $v_{\mathfrak p}$ to have value group $\mathbb Z$ and extend $v_q$ by $v_q=v_{\mathfrak p}/e_{\mathfrak p}$, where $e_{\mathfrak p}$ is the ramification index.

\begin{lemma}\label{s45:ideals}
There are fractional ideals $\mathfrak b$ of $L$ and $\mathfrak a$ of $K$ such that
\[
 (\beta)=C\mathfrak b^5,\qquad(\alpha)=E\mathfrak a^4 .
\]
For odd $y$ we have $C=1$.
For even $y$ we have $2\mathcal O_L=\mathfrak q\bar{\mathfrak q}$ with $\mathfrak q\ne\bar{\mathfrak q}$ and $C=(\mathfrak q/\bar{\mathfrak q})^{\pm1}$.
Take $E=1$ unless $5\mid x$ and $K$ has two primes above $5$.
In the exceptional case $E=\mathfrak p_4/\mathfrak p_1$, with subscripts denoting ramification indices.
\end{lemma}
\begin{proof}
A common prime divisor of $\beta,\bar\beta$ divides $2x^2$ and $(-y)^5$, so lies over $2$.
Away from $2$ their product thus gives valuations divisible by five.
For even $y$, the integers $x,z,t$ are odd.
Since $t^{20}\equiv1\pmod{16}$, we have $n\equiv z^p\equiv1\pmod{16}$, so $d\equiv1\pmod8$ and $2$ splits.
At both primes above $2$ the two conjugates vanish modulo $2$ and their sum has valuation one.
Their product is $(-y)^5$, so the valuations of $\beta$ are $1,5v_2(y)-1$.

If $q\mid x$ and $q\ne5$, the discriminant of $Z^5+z^p$ is prime to $q$.
The only prime above $q$ dividing $\alpha$ is $\mathfrak p=(q,\xi+y)$, of residue degree one, so $v_{\mathfrak p}(\alpha)=4v_q(x)$.
If $5\mid x$, then $5\nmid yz$ and
\[
 -z^p/(-y)^5=1-x^4/(-y)^5\in1+5^4\mathbb Z_5\subset (1+5\mathbb Z_5)^5
\]
by the $5$-adic logarithm.
Thus $-z^p=s^5$ with $s\equiv-y\pmod5$, and factoring $Z^5-s^5$ gives
\[
 K\otimes\mathbb Q_5\simeq\mathbb Q_5\times\mathbb Q_5(\zeta_5),
 \qquad \xi\longmapsto(s,s\zeta_5).
\]
At $\mathfrak p_4$ the summands of $\alpha=(-y-s)+s(1-\zeta_5)$ have valuations at least four and exactly one, respectively.
Both residue degrees are one, so $v_{\mathfrak p_1}(\alpha)=4v_5(x)-1$.
\end{proof}

For the sieve we can determine the splitting of $5$ in $K$ from $n$ alone when $5\nmid w$.
Choose $c\equiv-n\pmod5$.
If $25\nmid c^5+n$, then $(Z+c)^5+n$ is Eisenstein at $5$, giving just one prime in $K=\mathbb Q(\xi_0)$.
Otherwise $-n/c^5\in1+25\mathbb Z_5$ is a fifth power, giving the two factors above with ramification indices $1,4$.

\subsection{Classes modulo fourth and fifth powers}\label{s45:classes-section}
The ideal factorizations restrict the classes of $\alpha$ in $K^\times/K^{\times4}$ and $\beta$ in $L^\times/L^{\times5}$ to finite sets.

\begin{lemma}\label{s45:classes}
Take $(F,D,k)=(L,C,5)$ or $(K,E,4)$.
For each $c\in\operatorname{Cl}(F)$ satisfying $kc=-[D]$, choose an integral ideal $I$ of class $c$ coprime to $210w$ and a generator $g$ of $DI^k$.
List the products $g\eta$ as $\eta$ runs over representatives of $\mathcal O_F^\times/(\mathcal O_F^\times)^k$.
The resulting lists contain a pair $(u,v)$ in $K^\times\times L^\times$ satisfying
\begin{equation}\label{s45:power}
 y_0-\xi_0\in uK^{\times4},\qquad x_0^2+b_0\delta\in vL^{\times5}.
\end{equation}
We may restrict $u$ to elements of positive norm.
\end{lemma}
\begin{proof}
In the notation of Lemma~\ref{s45:ideals}, take $(\mathfrak c,\gamma)=(\mathfrak b,\beta)$ in $L$ and $(\mathfrak a,\alpha)$ in $K$.
Then $(\gamma)=D\mathfrak c^k$, so $c=[\mathfrak c]$ solves $kc=-[D]$.
Every ideal class contains an integral ideal prime to any prescribed finite set of primes, by approximation.
For the chosen $I$ we have $\mathfrak c=I(\lambda)$ for some $\lambda\in F^\times$.
Thus $\gamma/(g\lambda^k)$ is a unit.
Since $y_0-\xi_0=t^{-4}\alpha$ and $x_0^2+b_0\delta=t^{-10}\beta$, this proves \eqref{s45:power}.
In $L$ all torsion units are fifth powers, leaving only exponents $0$ to $4$ of a fundamental unit for real $L$.
In $K$ of signature $(1,2)$ we have $\mathrm N(\alpha)>0$ and $\mathrm N(-1)=-1$.
Normalize $g$ and both fundamental units to positive norm and take exponents $0$ to $3$ for each unit.
\end{proof}

By \eqref{s45:power}, $v\in L^{\times5}$ if and only if $\beta\in L^{\times5}$.
We can exclude this possibility and the outstanding square case with one calculation.

\begin{proposition}\label{s45:trivial}
Suppose $w\le4999$. If $z$ is a square, then $y$ is even, $w=39^2$ and $p\equiv3\pmod5$.
If $z$ is not a square, then $\beta\notin L^{\times5}$.
\end{proposition}
\begin{proof}
By \S\ref{s45:scale} we need only consider a square with odd $y$ or a nonsquare with $\beta\in L^{\times5}$.
In either case we obtain integers $r,h$ with
\begin{equation}\label{s45:common}
\begin{gathered}
 y=h-r^2,\qquad z^p=hF^2,\qquad x^2=rG,\\
 F=5r^4+10hr^2+h^2,\qquad G=r^4+10hr^2+5h^2.
\end{gathered}
\end{equation}
Indeed, for $z=H^2$ with odd $y$ the factors in \eqref{s45:split} are coprime.
Write them as $(A+r)^5,(A-r)^5$, respectively, taking the half-sum and half-difference of their odd fifth roots.
Then $h=A^2$ gives $H^p=AF$ and $x^2=rG$ by addition and subtraction, and $y=A^2-r^2$.

In the second case write $\beta=\gamma^5$ with $\gamma\in\mathcal O_L$.
Then $y$ is odd by the valuations above $2$ in Lemma~\ref{s45:ideals}.
We have $\gamma=r+s\delta$ with $r,s\in\mathbb Z$.
Indeed, this needs justification only if $d\equiv1\pmod4$, when $\delta\equiv1\bmod2\mathcal O_L$.
Then $\beta\equiv x^2+b\equiv1\bmod2\mathcal O_L$ since its norm is odd, and the unit group modulo $2$ has order one or three.
Thus $\gamma\in1+2\mathcal O_L\subset\mathbb Z[\delta]$.
Putting $h=ds^2$ gives $-y=\mathrm N(\gamma)=r^2-h$, $b=sF$ and $x^2=rG$, proving \eqref{s45:common}.

In both cases $rh\ne0$ and $\gcd(r,h)=1$ by primitivity.
Since $y$ is odd, $r,h$ have opposite parity and $F,G$ are odd.
We have $5\mid F$ exactly when $5\mid h$, in which case $F\equiv5r^4\pmod{25}$.
Hence $5^{v_5(F)}=\gcd(5,w)=:c$.
Every other prime $q\mid F$ is prime to $rh$, so $2v_q(F)=pv_q(w)$ and $p\mid v_q(F)$.
In $\mathbb F_{q^2}$ take $D^2=h$. The elements $r\pm D$ are distinct, but their fifth powers are both $rG=x^2\ne0$ modulo $q$ since $q\mid z$.
Their quotient has order five, whence $q\equiv\pm1\pmod5$.
Consequently
\[
 F=\sigma ck^p,\qquad w=k^2w_1,\quad (k,w_1)=1,\qquad
 h=\epsilon(2^aw_1)^p/c^2 ,
\]
where $k,w_1>0$, all primes dividing $k$ are $\pm1\bmod5$, and $\sigma=\pm1$ is positive if $\epsilon=1$ since then $h>0$.

For $k=1$ put $h_0=h+5r^2$.
Then $F=h_0^2-20r^4\equiv1\pmod4$ by oddness, so $F=1$ or $5$.
The units $|h_0|+2r^2\sqrt5$ for $F=1$ and $2r^2+|h_0/5|\sqrt5$ for $F=5$ (when $5\mid h_0$) have norms $1,-1$, respectively.
Both exceed one and are positive powers of $(1+\sqrt5)/2$.
Thus $4r^2$ is a Fibonacci number in the first case (twice the coefficient of $\sqrt5$) and a Lucas number in the second (the trace).
By \cite[Theorems~1 and~2]{odd45-BMS} the largest squares in the two sequences are $144$ and $4$, respectively, so $|r|\le6$.
Since $c\le|z|$ and $|z|\ge2$, this gives the contradiction
\[
 512\le |z|^{p-2}\le |z|^p/c^2=|h|
 \le 5r^2+\sqrt{20r^4+5}<342.
\]

If $k>1$, then $k\le\sqrt{4999}<11^2$, so $k$ is one of $11,19,29,31,41,59,61$.
Taking all odd $w_1\le4999/k^2$ coprime to $k$ gives $35$ pairs.
For each modulus
\[
 M=32,3,7,11,13,17,25,31,41,61,241
\]
tabulate $(h,F)\bmod M$ by running through $h,r\bmod M$ in \eqref{s45:common} and keeping those for which $rG$ is a square, including zero.
Test the prescribed pair for each $(\epsilon,\sigma)=(1,1),(-1,1),(-1,-1)$.
Compute $h\bmod M$ by reducing $(\epsilon2^aw_1)^p$ modulo $Mc^2$ before dividing by $c^2$.

Take the $64$ representatives $241\le p\le480$ prime to $240$, and $1\le a\le240$ for $a>0$, keeping $a=0$ separate.
The unit group exponents modulo $M$ divide $240$, and nonunit $p$th powers vanish. For $M=32$ a positive $a$ always gives $h\equiv0$.
For $M=25$ and $c=5$ we have $5\mid w_1$, so again $h\equiv0$ since $p\ge11$.
Otherwise division by $c^2$ is invertible modulo $M$.
Of the $35\cdot3\cdot64\cdot241=1\,619\,520$ choices, \texttt{extra45.py} finds only eight after the test at $61$ and none after $241$.
\end{proof}

To construct the list in $K$ we need to solve $4c=-[E]$ and determine the norm-one units modulo fourth powers.
The next lemma lets us do this with an upper bound on $v_2(h_K)$, where $h_K$ is the class number, and explicit ideal and unit relations.
\begin{lemma}\label{s45:two-part}
Suppose $I_i^{n_i}=(g_i)$ in $K$, with $n_i>0$ and $g_i$ of positive norm.
Suppose two units of norm one, together with the $g_i$ for even $n_i$, are independent in $K^\times/K^{\times2}$.
If
\[
 v_2(h_K)\le\sum_i v_2(n_i),
\]
then the two units generate the units of norm one modulo fourth powers, and the subgroup generated by the $[I_i]$ contains the $2$-primary part of $\operatorname{Cl}(K)$.
\end{lemma}
\begin{proof}
The units of norm one form a free abelian group of rank two.
By independence modulo squares the two given units generate a subgroup of odd index and hence generate modulo fourth powers.
Consider
\[
 A=\bigoplus_i\mathbb Z/n_i\mathbb Z,\qquad
 \pi:A\longrightarrow\operatorname{Cl}(K),\quad e_i\longmapsto[I_i].
\]
An element of order two in $\ker\pi$ gives $\prod_{i\in S} I_i^{n_i/2}=(\lambda)$ for some nonempty $S$ with all $n_i$ even.
Then $\prod_{i\in S}g_i=\lambda^2 u$ for a unit $u$ of norm one.
Modulo squares $u$ is a product of the two given units, contradicting independence.
Thus $\ker\pi$ has odd order.
The bound on $v_2(h_K)$ makes $\pi$ an isomorphism on the $2$-primary parts.
\end{proof}

For $E=1$ take $g=1$ and $\mathbf a=0$.
For $E\ne1$ we retain the odd cyclic factors as well and verify $E=(g)\prod_i I_i^{a_i}$ directly, since the lemma does not determine the odd part of $[E]$.
Choose the sign of $g$ so that $\mathrm N(g)>0$.
The map $\pi$ induces isomorphisms
\[
 A/4A\simeq\operatorname{Cl}(K)/4\operatorname{Cl}(K),\qquad
 A[4]\simeq\operatorname{Cl}(K)[4].
\]
The first shows that $4c=-[E]$ in $\operatorname{Cl}(K)$ is soluble exactly when $4\mathbf b=-\mathbf a$ is soluble in $A$.
The second gives a bijection $\mathbf b\mapsto\pi(\mathbf b)$ between the solution sets, since any two solutions differ by $4$-torsion.
For each such $\mathbf b$ we have
\[
 E\Bigl(\prod_i I_i^{b_i}\Bigr)^4
 =\Bigl(g\prod_i g_i^{(4b_i+a_i)/n_i}\Bigr).
\]

To certify the class and unit groups in Lemma~\ref{s45:classes}, set \texttt{B=bnfinit(f,1)} for a defining polynomial $f$ in PARI/GP~\cite{odd45-PARI} and check that \texttt{bnfcertify(B)} returns $1$.
For Lemma~\ref{s45:two-part} one may instead check that \texttt{bnfcertify(B,1)} returns $1$.
The true class group is then a quotient of the computed group, so it suffices to check $v_2(\texttt{B.no})\le\sum_i v_2(n_i)$.
One must still check the ideal identities, the signs of the norms and independence modulo squares.
For independence, form a matrix over $\mathbb F_2$ with columns indexed by the two units and the $g_i$ with even $n_i$.
Take one row for each prime $\mathfrak q$ of residue degree one above $q\le2003$ with $q\nmid10w$ at which all these elements are units.
The entry for $\gamma$ is $0$ if $\gamma$ is a square modulo $\mathfrak q$ and $1$ otherwise.
Full column rank proves independence, since any nontrivial square relation would give a nonzero vector in the kernel.
If $m'/m^i\in\mathbb Q^{\times5}$ for some $1\le i\le4$, then $\mathbb Q(\sqrt[5]{m'})=\mathbb Q(\sqrt[5]{m})$.
In this case we reuse only the class number.

\subsection{Local conditions on \texorpdfstring{$(u,v)$}{(u,v)}}\label{s45:tests}
We use the scaled coordinates $x_0,y_0$ at primes not dividing $t$.
At primes dividing $t$ they have negative valuations, so we return to $x,y$.

\begin{lemma}\label{s45:local}
Let $(u,v)$ be a pair satisfying \eqref{s45:power} from the lists in Lemma~\ref{s45:classes}.
Then the following conditions hold.
\begin{enumerate}
\item For $q\mid w$ we have $u\in K_{\mathfrak p}^{\times4}$ for every $\mathfrak p\mid q$ in $K$ and $v\in L_{\mathfrak q}^{\times5}$ for every $\mathfrak q\mid q$ in $L$.
\item Let $\mathcal A(v)$ consist of the squares $c\bmod25$ for which
\[
 v(r+s\delta)^5\equiv c+b_0\delta\pmod{25}
 \quad\text{for some }r,s\bmod5.
\]
If $5\mid w$, include only $c$ with $5\nmid c$.
Then $\mathcal A(v)$ contains $x_0^2\bmod25$ if $5\nmid t$, and $x^2\bmod25$ otherwise.
If $5\nmid w$ and $K$ has two primes above $5$, the value $c=x_0^2\bmod25$ must satisfy
\[
 5\mid c\quad\Longleftrightarrow\quad
 v_{\mathfrak p_4}(u)\equiv1\pmod4.
\]
\item If $z$ is even, then at every $\mathfrak p\mid2$ in $K$ we have
\[
 u\in K_{\mathfrak p}^{\times4}\quad(j\ge20),\qquad
 (1-\xi_0)/u\in K_{\mathfrak p}^{\times4}\quad(0<j<20).
\]
If $z$ is odd, then $y_0^5+n\equiv0,1\pmod{16}$ and $(y_0-\xi_0)/u\in K_{\mathfrak p}^{\times4}$ at the prime $\mathfrak p\mid2$ of residue degree four.
\item Let $q\nmid10w$ be prime and suppose $u,v$ are units at every place above $q$.
For $\mathfrak p\mid q$ in $K$ and $\mathfrak q\mid q$ in $L$ write $k_{\mathfrak p},k_{\mathfrak q}$ for the residue fields.
With $k^d=\{c^d:c\in k\}$, including zero, put
\[
\begin{aligned}
 \mathcal R_q(u)&=\{Y^5+n:Y\in\mathbb F_q,\ (Y-\xi_0)/u\bmod\mathfrak p
                 \in k_{\mathfrak p}^4\ \text{for all }\mathfrak p\mid q\},\\
 \mathcal S_q(v)&=\{X^4:X\in\mathbb F_q,\ (X^2+b_0\delta)/v\bmod\mathfrak q
                 \in k_{\mathfrak q}^5\ \text{for all }\mathfrak q\mid q\}.
\end{aligned}
\]
Then $Y=y_0\bmod q$ and $X=x_0\bmod q$ satisfy the respective conditions and give $Y^5+n=X^4\in\mathcal R_q(u)\cap\mathcal S_q(v)$.
\end{enumerate}
\end{lemma}
\begin{proof}
For $q\mid w$ we have $(-x/y)^4\equiv-y$ and $(-x/y)^5\equiv x\pmod q$, since $x^4\equiv(-y)^5\pmod q$ and $q\nmid xy$.
Both $\xi,b\delta$ vanish in the respective residue fields, so $\alpha$ reduces to $(-x/y)^4$ and $\beta$ to $(-x/y)^{10}$.
Since $\alpha/u\in K^{\times4}$ and $\beta/v\in L^{\times5}$ by \eqref{s45:power}, Hensel's lemma gives (1) except for the fifth power at $5$.
If $5\mid w$, then $(-x/y)^5/x=1-z^p/y^5$ and $\beta/x^2=1+b\delta/x^2$.
Since $(b\delta)^2=z^p$, both ratios differ from one by terms of $5$-adic valuation at least $p/2$.
The $5$-adic logarithm shows that both ratios are fifth powers, hence so are $x$ and $\beta$.

At $5$, the elements $1,\delta$ form a $\mathbb Z_5$-basis of $\mathcal O_L\otimes\mathbb Z_5$ and $v$ is a unit.
If $5\nmid t$, the fifth root of $(x_0^2+b_0\delta)/v$ is integral there, so its residue modulo $5$ determines its fifth power modulo $25$.
If $5\mid t$, then $5\mid w$ and $v_5(b_0)=\lfloor\rho v_5(w)/2\rfloor\ge3$.
Both $b,b_0$ vanish modulo $25$, so applying the argument to $\beta/v$ gives the test with $x^2$.
In either case $5\mid w$ implies $5\nmid x$ by primitivity.
For $5\nmid w$ we have $5\nmid t$, so $5\mid c$ exactly when $5\mid x$.
The equivalence in (2) now follows from Lemma~\ref{s45:ideals} and $v_{\mathfrak p_4}(\alpha)\equiv v_{\mathfrak p_4}(u)\pmod4$.

In the valuation ring $\mathcal O$ of each completion above $2$, the logarithm gives $1+16\mathcal O\subseteq(\mathcal O^\times)^4$.
For even $z$, $x$ is odd, so $(-y)^5\equiv1\pmod{16}$ gives $-y\equiv1\pmod{16}$.
For $j\ge20$ we have $v_2(\xi)=ap/5\ge4$, hence $\alpha\equiv1\pmod{16}$.
For $0<j<20$ Lemma~\ref{s45:grid} gives $t=1$, so $\alpha/(1-\xi_0)\equiv1\pmod{16}$ since $1-\xi_0$ is a unit.
For odd $z$, $t$ is odd, so $x_0^4\equiv0,1\pmod{16}$.
Here $m=w$ and $Z^5-w\equiv(Z-1)\Phi_5(Z)\pmod2$ gives unramified factors of degrees one and four.
In the latter $\xi_0=-\epsilon\theta^\rho$ reduces to a primitive fifth root, making $y_0-\xi_0$ a unit.

Finally $q\nmid10w$ implies $q\nmid t$.
When $u,v$ are units above $q$, the fourth root of $(y_0-\xi_0)/u$ and the fifth root of $(x_0^2+b_0\delta)/v$ in \eqref{s45:power} are integral there.
Reducing these identities and $y_0^5+n=x_0^4$ proves (4).
\end{proof}

We apply (2) and (3) of Lemma~\ref{s45:local} as follows.
At $5$ require $\mathcal A(v)\ne\varnothing$.
If $5\nmid w$, require a pair $X,Y\bmod125$ with $X^4\equiv Y^5+n\pmod{125}$ such that $c=X^2\bmod25$ belongs to $\mathcal A(v)$ and satisfies the equivalence in (2) whenever it applies.
At $2$ impose (3) as stated for even $z$.
For odd $z$, require a residue $Y\bmod64$ with $Y^5+n$ a fourth power modulo $64$.

Whenever one of these two tests applies, use the same $Y$ at all places of $K$ above the corresponding prime.
Require $(Y-\xi_0)/u$ to be a local fourth power wherever $v_5(Y-\xi_0)<3$ for modulus $125$ or $v_2(Y-\xi_0)\le2$ for modulus $64$.
This includes the degree-four place in (3).
Changing the lift of $Y$ leaves the set of tested places unchanged.
At these places it multiplies the numerator by a principal unit at $5$ or by an element of $1+16\mathcal O$ at $2$, both fourth powers.
For a quotient $A/d$ with $A$ integral and $0\ne d\in\mathbb Z$, the test for a $k$th power can use the integral input $Ad^{k-1}=(A/d)d^k$.

All these conditions depend only on $(\epsilon w,\rho,j)$ and the chosen classes.
Indeed changing $v$ by a fifth power of a unit at $5$ merely permutes the choices of $r+s\delta\bmod5$ in (2).
When $5\mid w$ the same set $\mathcal A(v)$ works whether or not $5\mid t$.

We use the following three disjoint sets of triples $(\epsilon w,\rho,j)$.
In every row we take both signs, all odd $w$ in the indicated interval and all $j\in\mathcal J_\rho$ from Lemma~\ref{s45:grid}.
The first row uses the seven columns of \eqref{s45:rho} other than $\rho=11$.
\[
\begin{array}{@{}cccr@{}}
 \text{Computation}&\rho&w&\text{Triples}\\\midrule
 \ref{s45:computation}&7,13,17,19,21,23,29 &[1,225]&33\,900\\
 &13 &[227,999]&17\,028\\\midrule
 \ref{s45:extended}&11 &[1,4999]&110\,000
\end{array}
\]
The last row includes the triples for every prime $p\equiv11\pmod{20}$ in the indicated range of $w$.
For example, at $p=31$ the possible $j$ are $0,20,\ldots,39$, all included in that row.
The additional value $j=11$ occurs only for $a=1$, $p=11$.

Discard triples for which $n$ is a square or a fifth power.
For each remaining triple form the lists in Lemma~\ref{s45:classes}, always allowing $C=E=1$.
If $j=0$ and $n\equiv1\pmod{16}$, also allow $C=(\mathfrak q/\bar{\mathfrak q})^{\pm1}$.
Independently, if $5\nmid w$ and $K$ has two primes above $5$, also allow $E=\mathfrak p_4/\mathfrak p_1$.
Choose the ideals $I$ in Lemma~\ref{s45:classes} prime also to all $q\le2500$ with $q\nmid10w$, so that $u,v$ are units above these primes.
The sets in Lemma~\ref{s45:local}(4) are unchanged if we replace $u,v$ by other such representatives, since each quotient changes by a fourth or fifth power of a local unit.

Retain a triple if at least one pair $(u,v)$ on these lists with $v\notin L^{\times5}$ satisfies (1) of Lemma~\ref{s45:local}, the tests at $2,5$ above and
\[
 \mathcal R_q(u)\cap\mathcal S_q(v)\ne\varnothing
 \qquad(q\le2500,\ q\nmid10w).
\]
The pair $(u,v)$ is fixed throughout, while $X,Y$ may vary with $q$ but must work at all places above it.

Every solution whose triple is in the table must give a retained triple.
Indeed, a fifth power is impossible by \S\ref{s45:scale}.
The only possible square in Proposition~\ref{s45:trivial} has $w=39^2>999$ and $p\equiv3\pmod5$, whereas the last row requires $p\equiv11\pmod{20}$.
Thus $z$ is not a square either, and $\beta\notin L^{\times5}$.
Lemmas~\ref{s45:ideals} and~\ref{s45:classes} give a single pair satisfying \eqref{s45:power} with $v\notin L^{\times5}$.
It passes the tests by Lemma~\ref{s45:local}, using $x_0,y_0$ modulo $125$ and $y_0$ modulo $64$ where applicable.

\subsection{Determining the retained triples}\label{s45:sieves}
We treat the first two rows of the table in \S\ref{s45:tests} together. For the last row, which covers a longer interval, quadratic characters let us exclude some triples without computing the class group of $K$.

\begin{computation}\label{s45:computation}
Every triple retained in the first two rows satisfies
\begin{equation}\label{s45:left}
 (\rho,j)=(21,0),\qquad \epsilon w\in\{-31,13,17,33,113\}.
\end{equation}
\end{computation}

\begin{proof}[Verification]
Each signed odd part gives $4\cdot21+3\cdot22=150$ choices of $(\rho,j)$ in the first row and $22$ in the second.
We test necessary conditions for retention, stopping at the first obstruction for each pair.
The directory \texttt{computations/bounds45} contains the programs and one transcript for each odd $1\le w\le999$.
We count here only the entries with $\rho\ne11$.

In PARI/GP~2.19.1 we set \texttt{B=bnfinit(f,1)} for each defining polynomial $f$ and check that \texttt{bnfcertify(B)} returns $1$.
In cyclic coordinates, if $[D]=(a_i)_i$ and the orders of the factors are $n_i$, we enumerate all $0\le b_i<n_i$ with $kb_i\equiv-a_i\pmod{n_i}$.
For each resulting class we verify $(g)=DI^k$ and run through the unit classes of Lemma~\ref{s45:classes}.
In $L$, when $D=1$ and the class is zero, we take $I=\mathcal O_L$ and $g=1$ and omit the trivial unit class by Proposition~\ref{s45:trivial}.
For each auxiliary prime $q\nmid10w$ dividing the norm of $I$, we replace $I$ by an integral ideal $(\lambda)I$ prime to $q$ and multiply the representative by $\lambda^k$ for this test.
This gives a unit above $q$ in the same class modulo $k$th powers.
The ratio of any two such representatives is a $k$th power of a local unit at every place above $q$.

Of the $50\,928$ triples, $80$ give fifth powers and a further $683$ give squares.
We first require $v$ to satisfy Lemma~\ref{s45:local}(1) in $L$, $\mathcal A(v)\ne\varnothing$ and $\mathcal S_q(v)\ne\varnothing$ for $q\le101$ with $q\nmid10w$ and $q\equiv\pm1\pmod5$.
This leaves no $v$ for $41\,743$ triples.
When $\rho=13$ and $\epsilon w\ge727$, we extend the same tests to $q\le499$, eliminating another $22$ triples.

For the remaining $8\,400$ triples we require Lemma~\ref{s45:local}(1) in $K$ and test $u$ at $2$.
For $\rho=13$ and $\epsilon w\ge727$ we use the tests modulo $64$ and $125$ where applicable.
Elsewhere we use only (3) at $2$ and the conditions in (2) at $5$.
In particular, for odd $z$ in the latter cases we run through $Y\bmod16$ and test the fourth power at the degree-four place.
The numerator is a unit there, so its class modulo fourth powers depends only on $Y\bmod16$.

The list of $u$ is empty for $412$ triples.
The others give $19\,311$ pairs $(u,v)$, of which $1\,098$ fail at $5$.
For $18\,207$ more pairs the intersection in Lemma~\ref{s45:local}(4) is empty at some $q\le499$.
Here we factor $T^5-m$ and $T^2-d$ modulo $q$ to obtain the residue fields, since $q\nmid10w$.
In each field of size $Q$ we include zero and test a nonzero element $c$ for membership in the $k$th powers by $c^{(Q-1)/\gcd(k,Q-1)}=1$.
One further pair fails this test at $q=1021$ for $(539,13,23)$.
The five pairs left give precisely the triples in \eqref{s45:left}, which proves the required inclusion.
\end{proof}

\Needspace{6\baselineskip}
\begin{computation}\label{s45:extended}
No triple is retained in the last row of the table, with $\rho=11$, both signs, odd $1\le w\le4999$ and $j\in\{0,11,20,\ldots,39\}$.
\end{computation}

\begin{proof}[Verification]
There are $2500\cdot2\cdot22=110\,000$ triples.
Of these, $30$ give fifth powers and a further $382$ give squares.
The other triples are excluded by one of the following two methods.
Both use only necessary conditions for retention, so we may omit a test whenever a chosen representative is not a unit at an auxiliary prime.

\emph{Tests with explicit representatives.}
For $89\,320$ triples the tests on $v$ alone through $q=101$ in the verification of Computation~\ref{s45:computation} leave no class.
For another $7\,472$ triples we also form the list over $K$ and test fourth powers of units modulo $16$ at $2$.
For odd $z$ we use only the prime of residue degree four and allow every $Y\bmod16$ with $Y^5+n\equiv0,1\pmod{16}$.
Here we use certified class and unit groups in $L$ and the criterion of Lemma~\ref{s45:two-part} in $K$.
For the latter, the $3\,847$ radicands require $3\,807$ class number bounds after identifying fields as above.
We check the ideal identities and independence modulo squares separately for each radicand.

To test whether $h$ is a local $k$th power, take $k=5$ in $L$ and $k=4$ in $K$. If $d_h$ is the denominator of $h$ in an integral basis, then $h d_h^k=(d_h h)d_h^{k-1}$ is integral and represents the same class modulo $k$th powers.
The program in \texttt{replay4511} checks integrality and $q\nmid d_h$ at the tested primes above $q\mid w$. It uses PARI/GP~2.19.1 and the recorded class number bounds for $K$ to repeat the local tests originally run with version~2.19.0.

For $q\mid w$ with $5\nmid v_q(w)$ the condition on $u$ in Lemma~\ref{s45:local}(1) is automatic.
Indeed, $q$ is totally ramified in $K$, so $\mathrm N(u)$ reduces to the fifth power of the residue of $u$.
Since $\mathrm N(E)=1$ and $\mathrm N(u)>0$, the norm is a fourth power.
Thus the residue of $u$ is a fourth power, and Hensel's lemma applies since $q$ is odd.

In $958$ of these $7\,472$ cases the list over $K$ is empty after the local tests.
The others give $25\,233$ pairs.
For $25\,227$ pairs the intersection in Lemma~\ref{s45:local}(4) is empty for some $q\le499$.
Five more fail at $q=509,521,601,601,641$, respectively.
The last pair, for $(399,11,0)$, has $\mathcal A(v)=\{9\}$ and $v_{\mathfrak p_4}(u)\equiv1\pmod4$, contrary to Lemma~\ref{s45:local}(2).

\emph{Tests with quadratic characters.}
For the remaining $12\,796$ triples we avoid computing the class group of $K$.
For each possible class of $v$ we ask whether the local fourth-power conditions on $u$ allow a choice of quadratic characters consistent with Hilbert reciprocity.
If every possible class of $v$ fails this test, we can exclude the triple without listing the classes of $u$.
In each case $j\ge11$, $v_5(m)<5$ and $m^4\not\equiv1\pmod{25}$.
Thus $5$ is totally ramified in $K$, by the valuation of $\theta$ if $5\mid m$ and by Eisenstein's criterion applied to $(T+m)^5-m$ otherwise.
In particular $C=E=1$.

First we list the possible classes of $v$.
Writing $V$ for the subgroup of $L^\times/L^{\times5}$ defined by $(v)=J^5$ for a fractional ideal $J$, we have an exact sequence
\[
 1\longrightarrow\mathcal O_L^\times/(\mathcal O_L^\times)^5
 \longrightarrow V\xrightarrow{\,v\mapsto[J]\,}
 \operatorname{Cl}(L)[5]\longrightarrow 1.
\]
Indeed the kernel consists of unit classes, and if $[J]$ is killed by $5$, any generator of $J^5$ maps to $[J]$.
By Minkowski's bound, one prime ideal above each split prime up to that bound suffices to generate $\operatorname{Cl}(L)/5\operatorname{Cl}(L)$.
Inert primes are principal, ramified classes have order dividing two, and conjugate classes are inverses.
We use principal relations from elements with coprime coordinates in an integral basis and with norms supported on the primes considered.
At a split prime at most one prime ideal divides such an element, so reduction determines which ideal occurs and the norm gives its exponent.
The number of generators minus the rank of these relations over $\mathbb F_5$ bounds $\dim_{\mathbb F_5}\operatorname{Cl}(L)[5]$ from above.

Adding one for real $L$ and zero for imaginary $L$ gives an upper bound for $\dim_{\mathbb F_5}V$.
We exhibit this many independent classes, using units and elements $r+s\delta$ with $\gcd(r,s)=1$ and absolute norm a fifth power prime to $10d$.
The latter have fifth-power ideals since no prime ideal divides both conjugates.
For each nonzero exponent vector up to scalar, reduction at a prime where the product is a unit detects a non-fifth power.
This proves completeness.
We test all products with exponents from $0$ to $4$, even allowing the trivial class.

Now suppose $(u,v)$ is retained.
We have $(u)=I^4$ and $u$ is positive at the unique real place of $K$.
It is a square at every place above $2$ by Lemma~\ref{s45:local}(3), since for $j=11$ we have $v_2(\xi_0)=11/5>2$ and hence $1-\xi_0$ is a square.
For each odd prime ideal $\mathfrak p$ let $\chi_{\mathfrak p}$ be the quadratic character of the unit part of $u$ in the residue field.
This is independent of the uniformizer because $4\mid v_{\mathfrak p}(u)$.
The formula for the Hilbert symbol at odd primes and Hilbert reciprocity give
\[
 1=\prod_{\nu}(u,\lambda)_\nu
  =\prod_{\mathfrak p\nmid2}\chi_{\mathfrak p}^{v_{\mathfrak p}(\lambda)}
 \qquad(\lambda\in K^\times).
\]
The signs above $w$ are $1$ by Lemma~\ref{s45:local}(1), and the sign above $5$ is $1$ by taking $\lambda=5$.

We obtain relations among the other signs by taking rational primes and elements $\lambda=a+b\theta+c\theta^2$ with coprime integral coefficients.
For $q\nmid10w$, factor $T^5-m$ modulo $q$.
Only factors of degree at most two can divide $a+bT+cT^2$.
Lifting the simple linear roots gives their valuations, and any remaining contribution to $v_q(\mathrm N(\lambda))$ is twice the valuation at the unique common quadratic factor.
Reducing the relations modulo two, we eliminate the signs outside the chosen auxiliary primes.

For each $v$ with $\mathcal A(v)\ne\varnothing$ and each chosen $q\nmid10w$ with $q\equiv\pm1\pmod5$, we enumerate $Y$ with $Y^5+n\in\mathcal S_q(v)$, allowing every fourth power if $v$ is not a unit above $q$.
Where $Y-\xi_0$ is nonzero modulo $\mathfrak p\mid q$, its quadratic character must be $\chi_{\mathfrak p}$ by Lemma~\ref{s45:local}(4).
At most one component vanishes, since the five roots of $T^5-m$ give distinct values of $\xi_0$ modulo $q$.
In that case the relation for $\lambda=q$ determines the missing sign.
At an inert prime this relation fixes the sign at $1$ and we omit the character test there.
Using at most seven auxiliary primes $q\le491$ per triple, we find no simultaneous choice of signs satisfying the relations for any one $v$.
The programs and records for both methods are in \texttt{computations/4511}.
\end{proof}

\paragraph{Coverage of the two calculations.}
The transcripts in \texttt{computations/bounds45} contain $67\,164$ triples.
Their $\rho=11$ entries are exactly the $369\cdot 2\cdot22=16\,236$ triples in the last row with $w\le737$.
We use \texttt{computations/4511} for that whole row.
The script \texttt{computations/grid/check.py} reconstructs the triples from Lemma~\ref{s45:grid}, checks both archives against these sets and counts the exclusions above.
The union has $50\,928+110\,000=160\,928$ distinct triples.

\subsection{The remaining cases and the bounds for \texorpdfstring{$w$}{w}}\label{s45:remaining}
In \eqref{s45:left} we have $p\equiv1\pmod{20}$ and $a=0$, so $z=\epsilon w$.
We exclude the five indicated values of $z$ independently of the sieve.

\begin{proposition}\label{s45:curves}
Let $p$ be a prime with $p\equiv1\pmod{20}$ and let $x,y,z$ be pairwise coprime nonzero integers satisfying $x^4+y^5=z^p$.
Then $z\notin\{-31,13,17,33,113\}$.
\end{proposition}
\begin{proof}
Write $p=20k+1$, so $k\ge2$.

\paragraph{The cases $z=13,17,-31$.}
For $z=13,17$ with $y$ odd, apply the odd case of Bennett and Siksek~\cite[Lemma~12.1]{odd45-BS} to $(x^2)^2-z^p=(-y)^5$.
For $z=-31$ and either parity of $y$, apply \cite[Lemma~12.2]{odd45-BS} to $(x^2)^2+31^p=(-y)^5$.
In both applications $\gcd(x^2,y)=1$ and the exponent of the prime is odd.
The only identities for these primes, signs and parities are
\[
 16^2-13=3^5,\qquad 4^2-17=(-1)^5,\qquad 1^2+31=2^5,
\]
in each of which the prime occurs to the first power.
If $y$ is even then $x$ is odd and $z^p\equiv1\pmod8$, excluding $z=13$.

\paragraph{The case $z=17$ with $y$ even.}
Here $\theta^5=17$ and $\alpha=17^{4k}\theta-y$ has norm $x^4$.
Since $(T+2)^5-17$ is Eisenstein at $5$, Lemma~\ref{s45:ideals} gives $(\alpha)=\mathfrak a^4$.
For $f=T^5-17$, full certification in PARI/GP~\cite{odd45-PARI} gives class number one.
Thus $\alpha$ is a fourth power times a unit of norm one.

Consider the units
\[
\begin{aligned}
 u&=94\theta^4-41\theta^3-103\theta^2+548\theta-1019,\\
 v&=72\theta^4+80\theta^3-144\theta^2-399\theta+18.
\end{aligned}
\]
Direct multiplication using $\theta^5=17$ gives $\mathrm N(u)=\mathrm N(v)=1$ and
\[
 u^{15}\equiv1+2\theta^3,\qquad v^{15}\equiv1+2\theta^4
 \pmod{4\mathcal O_K}.
\]
The discriminant of $f$ is prime to $6$, so we can use the power basis at $2$ and $3$.
As $\mathcal O_K/2\mathcal O_K\simeq\mathbb F_2\times\mathbb F_{16}$, the thirtieth power of any element prime to $2$ is $1$ modulo $4$.
If $u^{e_1}v^{e_2}\in K^{\times2}$, comparison of the coefficients of $\theta^3,\theta^4$ in $u^{15e_1}v^{15e_2}\equiv1\pmod4$ shows that both exponents are even.
Since the class number is one, Lemma~\ref{s45:two-part} with the empty family of ideals gives
$\alpha=u^{e_1}v^{e_2}\gamma^4$ with $\gamma\in\mathcal O_K$ prime to $2$.
Since $y$ is even,
\[
 1+y\theta^4\equiv(\theta-y)^{15}\equiv\alpha^{15}
 \equiv1+2e_1\theta^3+2e_2\theta^4\pmod{4\mathcal O_K}.
\]
In particular $e_1$ is even.

Reduce now at the prime above $3$ defined by $T^4-T^3+T^2-T+1$.
This factor of $f\bmod3$ is irreducible since $3$ has order four modulo $10$.
Writing $\tau$ for the image of $\theta$ in $\mathbb F_{81}$, we obtain
\[
 \bar u=\tau^2-\tau^3,\qquad \bar v=-\tau^3,\qquad
 \bar u^{20}=-1,\qquad \bar v^{20}=1.
\]
Since $\bar\alpha=\tau-\bar y\ne0$, we have $\bar\gamma^{80}=1$ and hence $\bar\alpha^{20}=1$ by the parity of $e_1$.
But $3\nmid y$, since otherwise $x^4\equiv-1\pmod3$.
Using $\tau^9=\tau^{-1}$ we find
\[
 1=(\tau-\bar y)^{20}
   =\bigl(2-\bar y(\tau+\tau^{-1})\bigr)^2.
\]
This forces $\tau+\tau^{-1}\in\mathbb F_3$, making $\tau$ at most quadratic over $\mathbb F_3$, a contradiction.

\paragraph{The cases $z=33,113$.}
Suppose now that $z\in\{33,113\}$.
Dividing \eqref{s45:equation} by $z^{20k}$ gives
\[
 P=(U,V)=(-y/z^{4k},x^2/z^{10k})\in C_z(\mathbb Q),\qquad
 C_z:\ V^2=U^5+z .
\]
Primitivity gives $v_\ell(U)=-4k$ and $v_\ell(V)=-10k$ for $\ell\mid z$.
Both coordinates are integral away from $z$.
Write $J_z=\operatorname{Jac}(C_z)$ and $D(Q)=[Q-\infty]$.
For $z=113$ the abelian logarithm of $D(P)$ will contradict a rank bound.
For $z=33$ we will deduce $D(P)\in121J_{33}(\mathbb Q)$ and obtain a contradiction by reduction at $311$.

\paragraph{The ranks of the two Jacobians.}
Here $i=j=0$ and $m=w=z$, so the field $K$ of \S\ref{s45:scale} is generated by $\omega=-\theta$ with $\omega^5=-z$.
Since $T^5+z$ is irreducible, $J_z(\mathbb Q)[2]=0$ by \cite[Lemma~4.3]{odd45-descent}.
The Kummer map gives an injection compatible with localization \cite[Lemmas~4.1 and~4.3]{odd45-descent}
\[
 J_z(\mathbb Q)/2J_z(\mathbb Q)
 \hookrightarrow
 \ker\!\left(K^\times/K^{\times2}\xrightarrow{\ \mathrm N_{K/\mathbb Q}\ }
                  \mathbb Q^\times/\mathbb Q^{\times2}\right).
\]
For an affine point $Q=(U,V)$ with $V\ne0$ it sends $D(Q)$ to the class of $U-\omega$.

The image has even valuations away from $2\cdot5z$ by \cite[Proposition~4.6]{odd45-descent}, since the discriminant is $5^5z^4$.
Each $q\mid5z$ is totally ramified by Eisenstein's criterion, translating by $2$ at $5$ since $32+z=65$ or $145$.
Since the norm is a square, the valuation at the unique prime above $q$ is also even.

At $2$ take $\lambda^5=-z$ in $\mathbb Z_2^\times$, so $\lambda\equiv-1\pmod8$.
Irreducibility of $\Phi_5\bmod2$ gives
$K\otimes\mathbb Q_2=\mathbb Q_2\times\mathbb Q_2(\zeta)$ with $\omega\mapsto(\lambda,\lambda\zeta)$ for a primitive fifth root $\zeta$.
The two factors give $\dim_{\mathbb F_2}J_z(\mathbb Q_2)[2]=1$, so the local Kummer image has dimension $1+2=3$ by \cite[Lemma~4.4]{odd45-descent}.

Take $c=-62,-60$ and either $-45$ for $z=33$ or $-61$ for $z=113$.
Each gives a local point since $c^5+z$ is $1\bmod8$ for even $c$ and $4\bmod32$ otherwise.
In the unramified quartic factor, $c-\omega$ reduces modulo $8$ to $\zeta+2,\zeta+4,\zeta+3$, respectively.
On the units of this factor the map $u\mapsto(u^{15}-1)/2\bmod2$ is a homomorphism to the additive group of $\mathbb F_{16}$, since $u^{15}\equiv1\pmod2$.
It kills squares and gives $\zeta^4,0,1+\zeta+\zeta^2$ on the three elements above, with the first and third linearly independent.
For $c=-60$ the norm of $c-\omega$ in the quartic factor is congruent to $\Phi_5(-4)=205\equiv5\pmod8$, so $c-\omega$ is not a square there.
The three classes therefore form a basis of the local Kummer image.

All three elements $c-\omega$ are units in the quartic factor.
Thus any $u\in K^\times$ representing a class in the global Kummer image has even valuation there and, since its norm is a square, also in the linear factor.
Consequently $(u)=\mathfrak a^2$ for some fractional ideal $\mathfrak a$.
For $z=33$ and $113$, full certification in PARI/GP~\cite{odd45-PARI} gives class groups $(\mathbb Z/5\mathbb Z)^2$ and $0$, respectively.
The records for $m=z$ in Computation~\ref{s45:computation} use the generator $\theta=-\omega$.
Thus $[\mathfrak a]^2=1$ implies $\mathfrak a=(\gamma)$ and $u/\gamma^2$ is a unit of norm one.
The units of norm one form a free abelian group of rank two since $K$ has signature $(1,2)$ and $\mathrm N(-1)=-1$.
Consequently $J_z(\mathbb Q)/2J_z(\mathbb Q)$ has dimension at most two, and this dimension equals $\operatorname{rank}J_z(\mathbb Q)$ since $J_z(\mathbb Q)[2]=0$.

For $z=113$ put $h=2\omega^2-4\omega+1$.
The resultant with $T^5+113$ gives $\mathrm N(h)=32\cdot113^2+464\cdot113+1=(7\cdot97)^2$.
The gcd of $2T^2-4T+1$ and $T^5+113$ is $T+1$ modulo $7$ and $T+6$ modulo $97$.
Neither prime divides the polynomial discriminant, so $(h)$ is the square of the product of the corresponding degree-one primes.
As above, $h$ is a unit of norm one times a square in $K^\times$.
In the quartic factor $h\equiv1+2\zeta^2\pmod4$, with image $\zeta^2$ outside the span of $\zeta^4,1+\zeta+\zeta^2$ by irreducibility of $\Phi_5\bmod2$.
Thus the Kummer image is a proper subspace of the classes of norm-one units, so $\operatorname{rank}J_{113}(\mathbb Q)\le1$.

\paragraph{The abelian logarithm near infinity.}
Take $(z,\ell)=(33,11)$ or $(113,113)$, with $v_\ell(\ell)=1$.
Over $\mathbb Q_\ell(\pi)$ with $\pi^{10}=\ell$, the change $U=\pi^2 U'$, $V=\pi^5 V'$ gives the model $V'^2=U'^5+z/\ell$ of good reduction.
Both $P$ and the points with unit coordinates used below have $v_\ell(U')<0$, so they reduce to infinity on this model.
On this disk put $t_0=U^2/V$ and $s=t_0\sqrt{1+z/U^5}$, taking the square root equal to one at infinity.
Since $z/U^5=(z/\ell)/U'^5$ vanishes there, $\pi s$ differs from the local parameter $\pi t_0=U'^2/V'$ by a unit factor.
Now $U=s^{-2}$ and $V=s^{-5}\sqrt{1+zs^{10}}$.
As in \cite[\S3, p.~83]{odd45-disk}, we compute the abelian logarithm of $D(Q)$ by integrating from infinity to $Q$ in this disk.
Indeed $D$ maps the disk into the formal group of the Jacobian, where we integrate the invariant differentials with zero constant of integration.
Using the differentials $-dU/(2V),-U\,dU/(2V)$ in that order, we obtain
\[
 \log D(Q)=\bigl(L_3(s),L_1(s)\bigr),\qquad
 L_r(s)=\sum_{\nu\ge0}\binom{-1/2}{\nu}\frac{z^\nu s^{10\nu+r}}{10\nu+r}.
\]
Indeed the two differentials become $(s^2,1)(1+zs^{10})^{-1/2}\,ds$.
The binomial coefficients $\binom{-1/2}{\nu}=(-4)^{-\nu}\binom{2\nu}{\nu}$ are $\ell$-integral.

For integral $s$, only the terms with $\nu=0,1$ can contribute to $L_r(s)$ modulo $\ell$.
Indeed, for $r=1,3$ and $\nu\ge2$ we have
\[
 v_\ell\left(\binom{-1/2}{\nu}\frac{z^\nu}{10\nu+r}\right)
 \ge \nu-\log_\ell(10\nu+3)>0,
\]
and the lower bound tends to infinity.
At $\nu=1$ only $L_1$ for $z=33$ contributes modulo $\ell$, with coefficient $-33/22=-3/2\equiv4\pmod{11}$.
At the points under consideration $t_0$ is integral and $s/t_0\equiv1\pmod\ell$, giving
\[
 \log D(Q)\equiv(t_0^3/3,\ t_0+\eta t_0^{11})\pmod\ell,\qquad
 \eta=\begin{cases}4&\ell=11,\\0&\ell=113.\end{cases}
\]
At $P$ we have $v_\ell(t_0)=2k$.
Since all higher coefficients are integral, the leading terms give $v_\ell((\log D(P))_1)=6k$ and $v_\ell((\log D(P))_2)=2k$.
For $z=113$ the point $Q=(-2,9)$ has $t_0=4/9$, making both logarithm coordinates units.
Thus $D(Q)$ is nontorsion, and the rank bound forces $\log D(P)$ to be a rational multiple of $\log D(Q)$, contrary to the unequal valuations.

\paragraph{Divisibility by $121$ in $J_{33}(\mathbb Q)$.}
Take $D_1=D((-2,1))$ and $D_2=D(Q_1)+D(Q_2)$, where $Q_1,Q_2$ are the conjugate points given by $U^2+U+4=0$ and $V=U+3$.
Direct substitution verifies the points, with $11$-adic unit coordinates and quadratic discriminant $-15$.
Since $-15$ is a nonsquare modulo $11$, the two points are conjugate over $\mathbb Q_{11}$ in its unramified quadratic extension.
The logarithm is additive and the series have rational coefficients, so $\log D_2=\operatorname{Tr}(\log D(Q_1))$.
For $D_1$ we have $t_0=4$.
For $D_2$ the parameter $t_0=-1-1/(U+3)$ has trace $S=-5/2$ and norm $N=8/5$.
Using $\operatorname{Tr}(t_0^3)=S^3-3NS$ and $\operatorname{Tr}(t_0^{11})\equiv S\pmod{11}$ gives
\[
  (\log D_1,\log D_2)\equiv
  \begin{pmatrix}3&2\\9&4\end{pmatrix}\pmod{11}.
\]
The determinant is $5\bmod11$, so $D_1,D_2$ form a basis of $J_{33}(\mathbb Q)\otimes\mathbb Q$ by the rank bound.
Writing $D(P)=c_1D_1+c_2D_2$ there gives $c_i\in\mathbb Q\cap11^{2k}\mathbb Z_{11}$ by invertibility of the logarithm matrix over $\mathbb Z_{11}$.

The coefficients $c_i$ describe $D(P)$ only up to torsion. To deduce divisibility by $121$ in $J_{33}(\mathbb Q)$, it suffices to rule out rational $11$-torsion.
We rule this out by reduction at $7$. At $311$ the group order $121\cdot701$ then gives a necessary condition on the reduction $\bar P$ of $P$, namely $701D(\bar P)=0$.
At $q=7,311$ we have good reduction since $q\nmid 2\cdot5\cdot33$.
Put $n_i=\#C_{33}(\mathbb F_{q^i})$.
Unordered pairs of rational points and conjugate pairs give $(n_1^2+n_2)/2$ points on the symmetric square.
By Riemann--Roch only the canonical class has more than one effective representative in degree two, with linear system a projective line.
Thus $\#J_{33}(\mathbb F_q)=(n_1^2+n_2)/2-q$.
The fifth power map is bijective over both fields for $q=7$, so $n_i=7^i+1$.
For $q=311$ let $\chi_i$ be the quadratic character of $\mathbb F_{q^i}$ extended by zero.
Each $U$ gives $1+\chi_i(U^5+33)$ affine points.
Summing over $U$ gives character sums $-41,101$ for $i=1,2$, respectively.
Including the point at infinity we obtain
\[
 \begin{array}{c|rr|r}
 q& n_1&n_2&\#J_{33}(\mathbb F_q)\\\hline
 7&8&50&50\\
 311&271&96823&11^2\cdot701
 \end{array}
\]
Reduction at $7$ is injective on rational $11$-primary torsion, which therefore vanishes since $11\nmid50$.
As $c_i\in121\mathbb Z_{(11)}$, we can clear denominators prime to $11$ and then multiply by the order of the torsion subgroup.
This gives $n'D(P)\in121J_{33}(\mathbb Q)$ with $11\nmid n'$.
Multiplication by $n'$ is invertible modulo $121$, so $D(P)\in121J_{33}(\mathbb Q)$.
Reduction at $311$ therefore gives $701D(\bar P)=0$, with $\bar P$ affine since $311\nmid z$.

\paragraph{Reduction at $311$.}
We test $701D(Q)=0$ by looking for a function with divisor $701Q-701\infty$.
For every affine point $Q=(s,t)$ over $\mathbb F_{311}$ we have $st\ne0$.
In the local parameter $T=U/s-1$, write $W=V/t$ and $u=s^5$. Then
\[
 W=\sum_{j\ge0}w_jT^j,\qquad w_0=1,\qquad
 W^2=1+\frac{u}{u+33}\big((1+T)^5-1\big).
\]
Thus $2w_j$ for $j>0$ is the coefficient of $T^j$ on the right minus
$\sum_{i=1}^{j-1}w_iw_{j-i}$. The expansion depends only on $u$.

A function with the required divisor is regular on the affine curve, hence has the form $A(T)-B(T)W$ with $A,B$ polynomials.
Since $T,W$ have pole orders two and five at infinity, the leading poles cannot cancel and $\deg A\le350$, $\deg B\le348$.
Vanishing to order $701$ at $Q$ forces the coefficients of $BW$ in degrees $352$ through $700$ to vanish.
These $349$ equations already suffice for the $349$ coefficients of $B$.
Indeed, among the $270$ points there are $27$ values of $u$, and for each one
\[
 \det(w_{352+i-j})_{0\le i,j\le348}\ne0\quad\text{in }\mathbb F_{311}.
\]
The program \texttt{computations/grid/check311.py} checks the point counts and these determinants by enumeration and elimination modulo $311$.
It follows that $B=0$, and then $T^{701}\mid A$ gives $A=0$.
This contradicts $701D(\bar P)=0$.
\end{proof}

\Needspace{12\baselineskip}
\begin{theorem}\label{s45:main}
Let $p\ge11$ be prime and let $(x,y,z)$ be a non-trivial primitive solution of \eqref{s45:equation}.
Let $w$ be the odd part of $z$.
Then $w\ge227$, and $w>1000$ if $p\equiv13\pmod{20}$.
\end{theorem}
\begin{proof}
If $w<227$, then $w\le225$ by oddness.
The triple is in the first or last row of the table in \S\ref{s45:tests} and must be retained.
Computation~\ref{s45:extended} rules out the last row.
In the first row Computation~\ref{s45:computation} forces $\rho=21$ and $j=0$.
Thus $p\equiv1\pmod{20}$, $a=0$ and $z=\epsilon w$ is one of the five values in \eqref{s45:left}, contrary to Proposition~\ref{s45:curves}.

If $p\equiv13\pmod{20}$ and $227\le w\le999$, the second row applies.
Here $\rho=13$, again impossible by Computation~\ref{s45:computation}.
Since $w$ is odd, this proves $w>1000$.
\end{proof}

\Needspace{8\baselineskip}
\begin{theorem}\label{s45:extendedbound}
Let $p\equiv11\pmod{20}$ be prime and let $(x,y,z)$ be a non-trivial primitive integer solution of \eqref{s45:equation}.
Then the odd part of $z$ satisfies $w\ge5001$.
\end{theorem}
\begin{proof}
We have $\rho=11$ for every such $p$.
By Lemma~\ref{s45:grid}, the last row in \S\ref{s45:tests} covers every possible $j$ if $w\le4999$.
For $p>11$ the extra value $j=11$ is simply unused.
Thus $w<5001$ would give a triple in this row.
It must be retained by the argument preceding Computation~\ref{s45:computation}, contrary to Computation~\ref{s45:extended}.
\end{proof}
\appendix
\section{The Jacobian and rational points of \texorpdfstring{\(X^7+Y^3=2\)}{X\string^7 + Y\string^3 = 2}}\label{s37:rankappendix}
\begingroup
\newcommand{\fq}{\mathbb Q}
\newcommand{\fz}{\mathbb Z}
\newcommand{\ff}{\mathbb F}
\newcommand{\fo}{\mathcal O}
\newcommand{\fnm}{\operatorname{N}}
\newcommand{\fgal}{\operatorname{Gal}}
\newcommand{\frk}{\operatorname{rank}}

We give an independent proof of Proposition~\ref{s37:points} by descent on the Jacobian and \(2\)-adic integration on the curve.
The same argument determines the rank of the Jacobian.

\begin{proposition}\label{s37:rank}
Let \(C\) be the smooth projective model of \(X^7+Y^3=2\), with unique point \(O\) at infinity.
Then \(C(\fq)=\{O,P\}\), where \(P=(1,1)\).
Its Jacobian \(J\) satisfies \(\frk J(\fq)=2\).
\end{proposition}
\begin{proof}
The map \(Y\) of degree seven ramifies only over the roots of \(Y^3-2\) and infinity, totally at each, so \(2g-2=-14+4\cdot6\) and \(g=6\).
We first prove \(\frk J(\fq)\le2\) by descent, then determine \(C(\fq)\) and prove equality using the \(2\)-adic logarithm.

\paragraph{Descent by \(1-\sigma\).}
Put \(L=\fq(\zeta_7)\), \(M=L(\vartheta)\) with \(\vartheta=\sqrt[3]{2}\), and \(\phi=1-\sigma\) for \(\sigma(X,Y)=(\zeta_7 X,Y)\).
Schaefer's descent applies to \((-X)^7=Y^3-2\) since \(\mu_7\subset L\) and the cubic is monic, separable and of degree prime to seven.
By \cite[Proposition~3.2]{f37Sch}, the classes \([Q_\alpha-O]\), \(Q_\alpha=(0,\alpha)\), \(\alpha^3=2\), generate \(J[\phi]\) over \(\ff_7\) with sole relation that they sum to zero.
Subtracting the mean of the three coefficients gives a unique expression with coefficient sum zero.
The cubic is Eisenstein above \(2\) as \(L\) is unramified there, so Galois invariance forces the three coefficients to be equal and hence zero.
Thus \(J(L)[\phi]=0\).

We have \(\operatorname{div}(Y-\vartheta)=7(Q_\vartheta-O)\) and \(\prod_{\alpha^3=2}(Y-\alpha)=(-X)^7\).
Under the canonical principal polarization \(J\simeq J^\vee\), the dual isogeny is \(\widehat\phi=1-\sigma^{-1}=-\sigma^{-1}\phi\), so it has the same kernel as \(\phi\).
Using the perfect pairing \(e_\phi:J[\phi]\times J^\vee[\widehat\phi]\to\mu_7\) with the three generators \([Q_\alpha-O]\) in the second factor gives an injection \(J[\phi]\hookrightarrow\mu_7^3\) by \cite[Proposition~2.2]{f37Sch}.
The generators sum to zero, so the image lies in the kernel of the product map \(\mu_7^3\to\mu_7\).
The image equals this kernel since each has order \(7^2\).
Since \(\mu_7\subset L\), Galois acts by permuting the indices.
The product map has the Galois-equivariant section \(u\mapsto(u^5,u^5,u^5)\), since \(3\cdot5\equiv1\pmod7\).
Thus the inclusion \(J[\phi]\hookrightarrow\mu_7^3\) induces an injection on \(H^1\).
By Shapiro's lemma and Kummer theory the target identifies with \(M^\times/M^{\times7}\) via the coordinate \(\alpha=\vartheta\), and the product induces the norm.
By \cite[Theorem~2.3 and Propositions~3.3--3.4]{f37Sch}, evaluation of \(Y-\vartheta\) on divisors away from the branch points, with norms and multiplicities, realizes the injection
\[
 J(L)/\phi J(L)\hookrightarrow
 \ker\big(M^\times/M^{\times7}\xrightarrow{\fnm_{M/L}}L^\times/L^{\times7}\big).
\]
For a divisor with a term at \(O\), that term contributes \(1\), since \(s=X^2/Y\) is a uniformizer there and \(s^7Y=(2/Y^3-1)^2\) has value one at \(O\).
By \cite[Corollary~3.7 and Proposition~3.8]{f37Sch} we obtain
\[
 \frk J(\fq)=\frk J(L)/6=\dim_{\ff_7}\big(J(L)/\phi J(L)\big).
\]
Indeed \(1+\sigma+\cdots+\sigma^6\) factors through the Jacobian of \(\mathbb P^1\), so \(\zeta_7\mapsto\sigma\) gives \(J(L)\otimes\fq\) an \(L\)-vector space structure.
For \(g\in\fgal(L/\fq)\) with \(g(\zeta_7)=\zeta_7^i\) we have \(g\sigma g^{-1}=\sigma^i\), so semilinear Galois descent gives the first equality.
For the second, \(\phi\) is bijective on torsion since \(J(L)[\phi]=0\), and has determinant \(\fnm_{L/\fq}(1-\zeta_7)=7\) on each copy of \(L\).

Outside \(2,3,7\), the model \(U^7+V^3=2W^{21}\) in \(\mathbb P(3,7,1)\) is smooth on \(W=1\) and at infinity by the chart used below.
The isogeny \(\phi\) extends to a finite \'etale isogeny of degree \(7^2\), so its fibres over local points split over unramified extensions.
The Kummer classes are thus unramified, with valuations divisible by seven.
Each prime of \(L\) over \(2,3,7\) has just one extension to \(M\).
Indeed \(L/\fq\) is unramified at \(2,3\), and the polynomials \(T^3-2\) and \((T-1)^3-2\) are Eisenstein at \(2\) and \(3\), respectively.
The residue field at \(7\) is \(\ff_7\), over which \(T^3-2\) is irreducible.
Here the norm condition gives the same divisibility since the residue degrees are one or three.

For the class group calculation use \(t_0=\zeta_7\vartheta\), with minimal polynomial \(\sum_{i=0}^6 2^{6-i}T^{3i}\), since \(\zeta_7=(t_0^3/2)^5\) and \([M:\fq]=18\).
The following PARI/GP calculation certifies that \(M\) has class number one.
\begin{verbatim}
B = bnfinit(sum(i=0,6,2^(6-i)*x^(3*i)),1);
[B.no,bnfcertify(B)]
\end{verbatim}
The output is \([1,1]\).
Thus if \(a\) represents a class in the Kummer image, then \((a)=\mathfrak a^7\) with \(\mathfrak a=(b)\), so \(a/b^7\) is a unit.
The unit ranks of \(M,L\) are eight and two, each with one further dimension modulo seventh powers from \(\zeta_7\), since \([\fq(\zeta_{49}):\fq]=42>[M:\fq]\).
For \(a\in\fo_L^\times\), \(\fnm_{M/L}(a)=a^3\), and cubing is invertible modulo seventh powers.
It follows that
\[
 \mathcal E=\ker\big(\fo_M^\times/\fo_M^{\times7}\xrightarrow{\fnm_{M/L}}\fo_L^\times/\fo_L^{\times7}\big)
 \quad\text{has dimension }9-3=6.
\]

The global Kummer image lies in \(\mathcal E\), and its localization at \(7\) must lie in the local Kummer image.
At the unique primes \(w'\mid v\mid7\) of \(M,L\), respectively, put \(\pi=\zeta_7-1\).
The extension \(M_{w'}/L_v\) is unramified cubic, so transitivity again gives \(J(L_v)[\phi]=0\).
The local Kummer image \(\mathcal D\subset M_{w'}^\times/M_{w'}^{\times7}\) has dimension \(g[L_v:\fq_7(\zeta_7)]=6\) by \cite[Corollary~3.6]{f37Sch}.
The global Kummer image has dimension at most two if the map from \(\mathcal E\) to the quotient by \(\mathcal D\) has rank at least four.
We exhibit ten independent local classes, five in \(\mathcal D\) and five from \(\mathcal E\).

\paragraph{A minor over \(\ff_7\).}
For \(\mathcal D\) take \(c=\vartheta,2\vartheta,\vartheta^2,2\vartheta^2,\pi\vartheta\), in that order, and set
\[
 X_c=2+\pi c,\qquad Y_c=\pi^2 v_c,\qquad
 v_c^3=(2-X_c^7)/\pi^6,\qquad v_c\equiv\vartheta^2\pmod\pi .
\]
The expression \((2-X_c^7)/\pi^6\) reduces to \(4\) since \(\pi^6/7\equiv-1\bmod\pi\), \(2-2^7=-126\) and \(X_c^7-2^7\in(\pi^7)\), so Hensel's lemma gives these points over \(M_{w'}\).
For arithmetic Frobenius \(\tau\) over \(L_v\), the divisor \(\sum_{i=0}^2(\tau^i(X_c,Y_c)-O)\) is defined over \(L_v\).
Its Kummer image is represented by \(\prod_{i=0}^2(\tau^i Y_c-\vartheta)\), with \(\vartheta\) fixed in the function.

For the global classes in \(\mathcal E\), write \(Z=\zeta_7\) and set
\[
 u=-2Z^4-Z^3-2Z-1+(Z^5+Z^4+Z)\vartheta-(Z^5+Z^2+Z)\vartheta^2 .
\]
Direct multiplication gives \(N=\fnm_{M/L}(u)=Z^5+Z^4-Z\) and \(N^{-1}=-Z^5-2Z^4-2Z-1\).
The conjugates of \(u^3/N\) under \(Z\mapsto Z^j\), \(\vartheta\mapsto\vartheta\), for \(1\le j\le5\), belong to \(\mathcal E\).

Put \(U_j=1+\pi^j\fo_{M_{w'}}\).
Sending a local unit \(a\) to \(a^{342}\bmod U_7\) kills seventh powers since the residue field has order \(343\) and \(U_1^7\subset U_7\).
In \(U_1/U_7\) use the basis \(1+\pi^j\vartheta^k\) in lexicographic order on \(1\le j\le6,\ 0\le k\le2\), obtained from the successive quotients \(U_j/U_{j+1}\simeq\ff_{343}\).
At each step read off the three coordinates in \(U_j/U_{j+1}\) and divide out the corresponding powers of the basis elements.
Here \(\tau(\vartheta)\equiv18\vartheta\bmod49\), since \(\tau(\vartheta)/\vartheta\) lifts the cube root of unity \(4\bmod7\).
Form the \(18\times10\) matrix over \(\ff_7\) with columns the coordinates of \(a^{342}\bmod U_7\), first for the five products \(\prod_i(\tau^i Y_c-\vartheta)\) in the stated order, then for the five conjugates of \(u^3/N\) in order of increasing \(j\).
Since \(Y_c=\pi^2v_c\), it suffices to know \(v_c\) modulo \(\pi^5\), which requires \(2-X_c^7\) modulo \(\pi^{11}\) before division by \(\pi^6\).
The submatrix on rows \(2,5,8,9,11,12,14,15,17,18\) has determinant \(6\bmod7\).
The script \texttt{minor.gp} in \texttt{computations/support} computes these columns using the stated units and the ring modulo \(49\).
Thus \(\dim(\operatorname{res}_v\mathcal E+\mathcal D)\ge10\), so the natural map \(\mathcal E\to(M_{w'}^\times/M_{w'}^{\times7})/\mathcal D\) has rank at least \(10-6=4\).
Its kernel contains the global Kummer image, giving \(\frk J(\fq)\le6-4=2\).

\paragraph{The \(2\)-adic logarithm at infinity.}
By the rank bound, two rational divisor classes with linearly independent \(2\)-adic logarithms suffice to determine the span of the logarithms of all rational classes.
We choose the divisors so that the same expansion at \(O\) applies to their supporting points and to every rational point of the curve.
Set \(D_1=[P-O]\).
Let \(D_2\) be the class of the sum of the four points cut out by \(Y=X^2+X+2\) and \(X^4-X^3+3X^2+3X+3=0\), minus \(4O\).
Indeed
\[
 X^7+(X^2+X+2)^3-2
 =(X^3+2X^2+2X+2)(X^4-X^3+3X^2+3X+3).
\]
The quartic reduces to \(\Phi_5\bmod2\), irreducible as \(2\) has order four modulo five.
Thus the four points defining \(D_2\) lie over the unramified quartic extension of \(\fq_2\) and have unit coordinates, since \(Y\equiv X(X+1)\bmod2\).

For an affine point over \(\fq_2\), the valuations \(7v_2(X),3v_2(Y)\) must coincide and be nonpositive, since neither can equal \(v_2(2)=1\).
For any such point and for each of the four points defining \(D_2\), we have
\[
 s=X^2/Y\in\fo,\qquad a'=Xs^3,\qquad b'=1+a'=2/Y^3,\qquad v_2(b')>0,
\]
where \(\fo\) denotes the respective valuation ring.
Hence \(X=a'/s^3,\ Y=(a')^2/s^7\) and \(b'(1-b')^6=2s^{21}\).
The left side has derivative one at zero, so \(b'\) is uniquely determined by an integral series in \(2s^{21}\).
Thus \(s=1\) gives \(b'=2\) and \(P\), and \(s=0\) occurs only at \(O\) over \(\fq_2\).

Choose \(\varpi^{21}=2\) and let \(R\) be the ring of integers of \(\fq_2(\varpi)\).
The proper model \(U^7+V^3=W^{21}\) in \(\mathbb P_R(3,7,1)\) is smooth on \(W=1\), where \(U=X/\varpi^3,\ V=Y/\varpi^7\).
The complementary locus lies in \(UV\ne0\), with degree-zero coordinate ring
\[
 R[u,a',(a')^{-1}]/((a')^6(1+a')-u^{21}),
 \qquad u=U^2W/V,\quad a'=U^7/V^3.
\]
Indeed a degree-zero monomial containing \(W^k\) becomes a power of \(a'\) upon division by \(u^k\), and multiplying the equation by \(U^{42}/V^{21}\) gives the relation.
At \(W=0\), invertibility forces \(a'=-1\) and the derivative in \(a'\) is one.
Thus the model is smooth with local parameter \(u\) at \(O\).
Since \(u=\varpi s\) and \(a'=b'-1\), all points under consideration lie in the residue disk of \(O\).

The Abel--Jacobi map based at \(O\) sends this disk into the formal group of \(J\).
Pairing its logarithm with a regular differential gives the primitive vanishing at \(O\), since both have the same power series derivative and constant term.
For \((i,j)=(1,1),(3,2),(0,1),(2,2)\), the regular differentials \(X^i\,dX/Y^j\) have orders \(2-j\) at \(Y=0\) and \(7j-3i-4\) at \(O\).
Differentiating \(b'(1-b')^6=2s^{21}\) gives \(dX=3(1-b')s^{-4}\,ds/(1-7b')\).
Dividing each differential by \(3(-1)^i\) gives
\[
 \omega_d=\frac{s^{d-1}\,ds}{(1-b')^{e}(1-7b')},\qquad
 d=7j-3i-3,\quad e=2j-i-1.
\]
Since \(b'\) is an integral series in \(u^{21}\) vanishing at zero, \(\varpi^d\omega_d\in R[[u]]\,du\).
The degree \(m\ge1\) term of the primitive thus has valuation at least \(mv_2(u)-d/21-v_2(m)\), tending to infinity throughout \(v_2(u)>0\).

To compute the coefficients, set \(z'=b'(1-b')^6\).
Changing variables in the residue formula using \(dz'=(1-b')^5(1-7b')\,db'\) gives
\[
 [z'^n]\frac{(1-b')^{-e}}{1-7b'}=[b'^n](1-b')^{-6n-e-1}=\binom{7n+e}{n}.
\]
The four primitives are therefore
\[
 L_d(s)=\sum_{n\ge0}\binom{7n+e}{n}\frac{2^n s^{21n+d}}{21n+d},
 \qquad(d,e)=(1,0),(2,0),(4,1),(5,1).
\]

Put \(H(s)=\big(4L_1(s),2L_2(s),4L_4(s),L_5(s)\big)^t\).
For \(0\le n\le12\) the coefficients of \(H\) are \(2\)-integral by substitution.
For \(n\ge13\) their valuations are at least \(n-\log_2(21n+5)>4\) and tend to infinity, so these terms vanish modulo \(32\).
Put \(d_1=H(1)\) and let \(d_2\) be the sum of \(H(s)\) over the four points defining \(D_2\).
These vectors give the logarithms of \(D_1,D_2\) paired with \(4\omega_1,2\omega_2,4\omega_4,\omega_5\), in that order.
Taking the resultant of the quartic defining \(D_2\) and \(T(X^2+X+2)-X^2\) gives \(53T^4-50T^3+30T^2-9T+9\).
Its roots are the four values of \(s\) in the sum for \(d_2\), so Newton sums give
\[
 d_1\equiv(1,17,1,9)^t,\qquad d_2\equiv(16,10,20,4)^t \pmod{32}.
\]
The minor on the first two rows of \([d_1,d_2]\) is \(26\bmod32\).
Thus \(D_1,D_2\) generate a subgroup of rank two, proving the rank assertion.

\paragraph{The remaining rational points.}
The two classes generate a subgroup of finite index by the descent bound.
In these coordinates the logarithm of every class in \(J(\fq)\) lies in \(\fq_2d_1+\fq_2d_2\).
In particular \(H(s)\in\fq_2d_1+\fq_2d_2\) for every affine rational point with parameter \(s\).

Suppose a further rational point has parameter \(s\ne0,1\).
If \(s\in\fz_2^\times\), then
\[
 \frac{H(s)-H(1)}{s-1}\equiv H'(1)\equiv(0,0,0,1)^t\pmod2.
\]
Indeed the first congruence holds term by term by the geometric sum formula, and differentiation cancels the denominators in \(L_d\).
Modulo \(2\) the displayed column, \(d_1\equiv(1,1,1,1)^t\) and \(d_2/2\equiv(0,1,0,0)^t\) are linearly independent, contradicting \(H(s)\in\fq_2d_1+\fq_2d_2\).

If \(s\in2\fz_2\), then \(H(s)/s\equiv(4,s,s^3,s^4/5)^t\pmod{32}\) since all omitted powers have degree at least \(21\).
The minors of \([d_1,d_2,H(s)/s]\) on rows \(1,2,3\) and \(1,2,4\) must vanish, giving respectively
\[
 8-4s+26s^3\equiv0,\qquad 8+12s\equiv0\pmod{32}.
\]
The second forces \(s\equiv2\pmod8\), whence \(8-4s+26s^3\equiv16\pmod{32}\), a contradiction.
\end{proof}
\endgroup
\section{The parity of \texorpdfstring{$y$}{y} for \texorpdfstring{$(4,5,7)$}{(4,5,7)}}\label{app:octic}
We prove Proposition~\ref{prop:even}. Suppose that $x^4+y^5=z^7$ is a
non-trivial primitive solution with $y$ even. We use the octic algebra
$A_\eta$ of \eqref{eq:fibre}. Its local degrees at $2$ leave just two
possibilities, a cubic times a quintic field or a field of degree eight.
We rule out the first by an elliptic curve argument at $3$ and the second
by enumerating possible generating polynomials. At a prime $q$ we
normalize the valuation by $v(q)=1$.

\subsection{The cubic factor and the local degrees at 2 and 3}\label{app:even}
Write $m=v_2(y)>0$. The vertices of the lower Newton polygon at $2$ are
$(0,5m),(5,3),(8,2)$. The slopes have denominators five and three,
equal to the respective widths. Since the denominator of a root valuation
divides the ramification index, each side gives one totally and tamely
ramified factor. A totally ramified extension of $\mathbb Q_2$ of odd
degree $d$ is generated by $\sqrt[d]2$. Indeed, for a uniformizer $\pi$
the unit $\pi^d/2$ has a $d$th root by Hensel's lemma.

\paragraph{Unramified primes.}
For $q\nmid70$ all factors are unramified. This follows from the
discriminant if $q\nmid xyz$. Otherwise use the following substitutions.
If $q\mid y$, the three roots of $\psi$ are simple and nonzero modulo $q$.
Substituting $T=yU$ in $f_\eta$ and dividing by $y^5$ gives
$56U^5+z^{-7}$ on reduction. If $q\mid x$, write $T=a+x^2U$ at
each root $a$ of $g$. Division by $x^4$ gives the separable reduction
$g'(a)^2U^2-(1-4a)z^{-7}$. Here $\operatorname{disc}\psi=-2^2 5^7 7$,
$\operatorname{disc}g=-2^6 5^2 7^3$ and $g(1/4)=-35/128$.
If $q\mid z$, then $z^8f_\eta(U/z)$ reduces to $4U(25U^7-y^5)$.
In each case the eight roots lift over unramified extensions.

At $3$ this gives the following cycle types of Frobenius.
\begin{equation}\label{eq:cycle3}
\begin{array}{c|cccc}
 &3\mid y&3\mid x&3\mid z&3\nmid xyz\\ \hline
\text{degrees}&(1,3,4)&(8)&(1,1,6)&(1,2,5)
\end{array}
\end{equation}
Indeed, $\psi$ and $g$ are irreducible modulo $3$. The fifth and seventh
power equations above have one nonzero rational root each over $\mathbb F_3$,
and $3$ has orders four and six modulo $5$ and $7$, respectively.
If $3\mid x$, the norm of $1-4a$ modulo $3$ is
$4^4 g(1/4)/10=-7$, a nonsquare, whereas $z$ is a square in
$\mathbb F_{81}$. Thus the two lifts over each of the four residue
roots form a single orbit of length eight as $a$ varies.
If $3\nmid xyz$, then $\eta\equiv2\bmod3$, and the irreducible factors
of $f_2$ modulo $3$ are $T+1$, $T^2+T-1$ and $T^5-T^3-T^2-T+1$.

\paragraph{Identifying the three roots.}
If $f_\eta$ is reducible, its factors have degrees three and five by the
calculation at $2$. The cubic field has negative discriminant.
Indeed, all real roots of $f_\eta$ lie on the same side of $1/4$ by
$g(T)^2=(1-\eta)(1-4T)$. The derivative of $4T^5\psi(T)/(4T-1)$ is
$280T^4g(T)/(4T-1)^2$ and changes sign just once on each side, since
$g''>0$ and $g(1/4)<0$. Thus there are at most two real roots, so each
odd-degree factor has just one.

The cubic discriminant has square class $-3$ at $2$ since the local
field is generated by a root of $T^3-2$, of discriminant $-108$. Its exponent at $2$ is therefore even. Of the negative
squarefree representatives $-1,-5,-7,-35$ allowed by ramification,
only $-35$ is $-3\bmod8$. Since $-35\equiv1\bmod3$, Frobenius at $3$
acts by an even permutation on the three roots. In \eqref{eq:cycle3}
an invariant triple must be a union of cycles. For $(1,2,5)$ the only
such union consists of a fixed point and a transposition, so only the
$3$-cycle in $(1,3,4)$ is possible. Thus
$3\mid y$, and the cubic factor consists of the three roots lifting
those of $\psi$.

\paragraph{An elliptic curve.}
To contradict the existence of this triple we assign a point to each
of its three unordered pairs. The sum must be rational, both for the
triple at $\eta$ and for the roots of $\psi$ at $0$. We will see that
reduction modulo $3$ forces the sums to be equal, whereas a local
parameter at the identity detects a nonzero difference.

We use the curve of \cite[\S4.3.2]{Putz} and first verify that
\[
 E\colon V^2=U(U^2-154U+6125),\qquad E(\mathbb Q)=\{O,(0,0)\}.
\]
For $V^2=U(U^2+aU+b)$, the standard two-isogeny descent~\cite[Chapter~III]{ST7}
uses the square class of $U$, with values $1,b$ at $O,(0,0)$ respectively.
The product of the image sizes for $(a,b)$ and $(-2a,a^2-4b)$
is $2^{2+\operatorname{rank} E(\mathbb Q)}$. Indeed, the kernel of each
map is the image of the dual isogeny. The two isogenies compose to
multiplication by two, and the nonzero rational kernel point on the
second curve has no rational preimage since $-784$ is not a square.
Each class in the image has a squarefree representative $d\mid b$ with
$N^2=dR^4+aR^2S^2+(b/d)S^4$ for coprime integers $R,S$.

On $E$ we have $U\ge0$ and the image contains $5$.
For $d=7$, dividing the right side by $7$ gives
$R^4-22R^2S^2+125S^4$, a unit at $7$ since the quadratic
discriminant is $5\bmod7$. Thus neither $7$ nor $35$ occurs.
For $(308,-784)$ the image contains $-1$. When $d=2$ the right side
has $2$-adic valuation $1$ or $3$ according as $R$ is odd or even.
For $d=7,14$, dividing by $d$ gives quadratic discriminants
$5,3\bmod7$, respectively, again forcing odd valuation at $7$.
Both images have size two. This proves rank zero. The good reductions
at $3$ and $13$ have orders $2$ and $16$, so injectivity on torsion
of order prime to the residue characteristic gives the asserted group.

\paragraph{The point of a pair.}
Let $\lambda$ vary in $3\mathbb Z_3$ and put $e=1-\lambda$.
For two distinct roots $s,t$ of $f_\lambda$ lifting roots of $\psi$, set
\[
 P=g(s)g(t)/e,\qquad W=\frac{2-4(s+t)-2P}{P-1}.
\]
The calculation below shows that $P,P-1,W$ are units at $3$.
Writing $r=g(s)/\sqrt e$, $u=g(t)/\sqrt e$, we have
$r^2=1-4s$, $u^2=1-4t$, $P=ru$, and $(r-u)^2=(P-1)W$.
Put $H(Z)=128g((1-Z)/4)$.
Then $uH(r^2)=rH(u^2)$. Expanding the difference and dividing by
$(r-u)(P-1)^2$ gives $AP^2-BP+35=0$, where
\[
 A=5W^3+35W^2+70W+35,\qquad B=5W^3+28W^2+70W+70.
\]
For $C=5W^2+28W+70$ we have $B^2-140A=W^2(C^2-980)$.
Thus $D=(B-70/P)/W$ satisfies $D^2=C^2-980$.
The corresponding point on $E$ is
\[
 Q(s,t)=(U,V),\qquad U=5(C+D)/2,\qquad V=U(5W+14).
\]
Indeed $U+6125/U=5C$ and $5C-154=(5W+14)^2$.
Differentiating the first identity and using $U-6125/U=5D$
gives $dU/(2V)=dW/D$.

\paragraph{The sum of the three points.}
In the unramified cubic extension of $\mathbb Q_3$, each root $a$ of
$\psi$ lifts to a root of $f_\lambda$ given by an integral power series
\[
 a+\frac{4a-1}{4a^5\psi'(a)}\lambda+O(\lambda^2).
\]
The linear coefficient reduces to $1-a$ modulo $3$.
Let $s,t$ lift the other two roots. At $\lambda=0$, substituting
$a^3,a^9$ and their lift derivatives $1-a^3,1-a^9$ gives, modulo $3$,
\[
\begin{aligned}
 s+t&=1-a,& (s+t)'&=1+a,& P&=a-a^2,& P'&=-P,\\
 W&=1+a,& W'&=a^2+a+1,& D&=1-a^2,& W'/D&=a^2+a.
\end{aligned}
\]
Here primes denote differentiation in $\lambda$. In particular
$P,P-1,W,D$ are units. The script \texttt{computations/seven/tri\_check.py}
checks these identities in $\mathbb F_3[a]/(\psi)$.

Write $S(\lambda)$ for the sum of the three points $Q(s,t)$.
The triples at $\eta$ and $0$ are Galois-stable over $\mathbb Q$ by
the cubic factor and $\psi$, respectively. Since the formulas are
symmetric and rational, $S(\eta)$ and $S(0)$ are rational.
Good reduction at $3$ gives $S(\eta)\equiv S(0)\pmod3$.
The two rational points of $E$ remain distinct, so $S(\eta)=S(0)$.

On the other hand, the invariant differential adds under the group law.
Its coefficient at zero for the sum reduces to
$\operatorname{Tr}_{\mathbb F_{27}/\mathbb F_3}(a^2+a)=1$, since $a^2$
and $a$ have traces zero and one. The group law extends over
$\mathbb Z_3$, so the parameter $-U/V$ of $S(\lambda)-S(0)$ at $O$
is an integral power series with zero constant term. Its linear
coefficient is a unit by the differential calculation, since
$dU/(2V)$ is a generator of the invariant differentials at $3$.
At $0\ne\eta\in3\mathbb Z_3$ the parameter therefore has valuation
$v_3(\eta)$, contradicting $S(\eta)=S(0)$.

\paragraph{No proper intermediate field.}
We now know that $K=A_\eta$ is a field. Let $L$ be an intermediate field.
If $L$ has one place above $2$, its local degree is $[L:\mathbb Q]$ and
divides both $3$ and $5$. If it has two places, each lies below just one
place of $K$, so $[K:L]$ divides both $3$ and $5$. Hence every
nonrational element of $K$ generates it.

\subsection{The four possible discriminants}\label{app:even-disc}
The discriminant of $K$ has square class $-7$ by Section~\ref{sec:457},
since making $f_\eta$ monic and changing the rational basis alter the
discriminant by squares. The two tame factors at $2$ contribute
$2+4=6$ to the discriminant exponent. We have proved that $K$ is
unramified outside $2,5,7$. We now show that
$\operatorname{disc}K=-2^6 5^b7^c$ with the following local degrees,
all components totally ramified.
\[
\begin{array}{c|cc}
 b&4&6\\ \hline
 \text{at }5&(1,1,2,4)&(1,7),\ (2,6),\ (1,2,5)
\end{array}
\qquad
\begin{array}{c|cc}
 c&5&7\\ \hline
 \text{at }7&(1,2,5),\ (1,1,6)&(8),\ (1,7)
\end{array}
\]
We will use $(4T-1)f_\eta'(T)-4f_\eta(T)=280T^4g(T)$ at both primes.

\paragraph{At $5$.}
If $5\mid z$, the Newton polygon of $f_\eta$ has vertices
$(0,-7m),(1,-7m),(8,2)$ for $m=v(z)$. Its long side has slope of
denominator seven, giving degrees $1,7$.
Otherwise $\eta$ is integral. The side from $(6,0)$ to $(8,2)$
gives two roots with $v(T)=-1$. For either root,
$2v(g(T))=4v(x)-1$ by \eqref{eq:fibre}, so they form a ramified
quadratic factor.

If $5\mid x$, put $S=T+1$. Then
$g(S-1)=10S^4-36S^3+50S^2-30S+5$.
The side from $(0,2)$ to $(6,0)$ of the Newton polygon of
$g(S-1)^2-(1-\eta)(5-4S)$ gives six roots with $v(S)=1/3$.
Thus $v(g(T))=2v(x)+1/6$, forcing a totally ramified sextic.

If $5\nmid xz$, then $f_\eta\equiv(T+1)(T^5+\eta)\pmod5$
has a simple root at $-1$. To resolve the other five integral roots,
put $m=v(y)$, $u=\eta/5^{5m}$, choose $r\equiv-u\bmod5$, and set
\[
 T=5^m(r+W),\qquad G(W)=5^{-5m}f_\eta(T),\qquad C(W)=1-4T.
\]
Then $G\equiv CW^5\bmod5$, and $C(0)$ is a unit since $\eta\not\equiv1\bmod5$.
On $v(W)>0$ the derivative $(G/C)'=-280(r+W)^4g(T)/C^2$ has valuation one.
Indeed $g(T)\equiv4(T+1)^3\bmod5$ and $T\not\equiv-1\bmod5$ there.

\paragraph{At $7$.}
If $7\mid y$, the polygon has vertices $(0,5v(y)),(5,1),(7,0),(8,0)$, giving degrees $5,2,1$.
If $7\mid x$, put $V=T-1/4$. Since $g(T)\equiv10V^4\bmod7$, we have $v(V)>0$.
The constant term $g(1/4)$ has valuation one. Unless $4v(V)=1$
we would have $v(g(T))=\min(1,4v(V))\le1$, contrary to
$v(g(T))=2v(x)+v(V)/2$. Thus $v(V)=1/4$ and $v(g(T))=2v(x)+1/8$.
This gives a totally ramified octic.
If $7\nmid xy$, put $j=v(z)$, $u=\eta 7^{7j}$ and $F(W)=7^{8j} f_\eta(W/7^j)$.
Modulo $7$ this is $(4W-1)(4W^7-u)$ for $j=0$ and $4W(25W^7-u)$ otherwise.
There is a simple root and a distinct nonzero sevenfold root.
On the latter residue class,
\[
 (4W-7^j)F'-4F=280W^4\,7^{4j}g(W/7^j)
\]
has valuation one. Indeed $W$ and $4W-7^j$ are units, and
$7^{4j}g(W/7^j)$ reduces to $10(W-1/4)^4$ for $j=0$ and to
$10W^4$ for $j>0$. At a root of $F$ in this class or any lift in it
with $v(F(W))\ge2$, the term $4F(W)$ has valuation greater than one.
Since $4W-7^j$ is a unit, $v(F'(W))=1$ at these points.

\paragraph{The two multiple roots.}
It remains to treat the clusters of size $\ell$ just described at $\ell=5$ and $7$.
Translate the multiple residue root to zero. In the resulting polynomial
the coefficient of degree $\ell$ is a unit and those of lower degree are
divisible by $\ell$. If the constant term is divisible by $\ell^2$, the
linear coefficient has valuation one by the derivative identities
(at $5$, $C$ is a unit). The side from $(1,1)$ to $(\ell,0)$ gives a
totally ramified factor of degree $\ell-1$. The remaining root of the
cluster is rational over $\mathbb Q_\ell$, including when it is zero.

Otherwise the initial side has width $\ell$ and drop one. Its roots
form one orbit, and their monic polynomial is Eisenstein. Dividing by
this monic factor gives an integral quotient even when the original
leading coefficient is a nonunit at $5$. The quotient is a unit on
the cluster since the reduction has multiplicity exactly $\ell$ at zero.
At a root the derivative of the Eisenstein factor consequently has
valuation one by the identities above.
An Eisenstein root generates the local ring of integers, so the different exponent is $\ell$.
In every tame component of degree $d$ it is $d-1$.
Adding these exponents gives the table.

\subsection{Enumerating the possible generators}\label{app:even-search}
We seek a generator of small norm in the Minkowski embedding. Its
conjugates give bounds for the coefficients of its minimal polynomial.
The local degrees then restrict each coefficient to a few residue
classes once the preceding ones are fixed.

\paragraph{A short generator.}
Let $\Delta=-2^6 5^b7^c$ be the field discriminant, and let $S$ be $(8|\Delta|)^{1/7}$ rounded up strictly to the next multiple of $10^{-4}$.
In the Minkowski embedding, with the usual factor $\sqrt2$ at complex places, project $\mathcal O_K$ orthogonally to the complement of $1$.
The projected lattice has covolume $\sqrt{|\Delta|/8}$ since $1$ is primitive and has length $\sqrt8$.
The seven-dimensional Hermite constant satisfies $\gamma_7^7=64$ (see, for instance, the table after Definition~2.14 of~\cite{Lelkes}).
Thus some nonrational integer $\alpha$ of $K$ satisfies
\[
 \sum_\sigma|\sigma(\alpha)-\operatorname{Tr}(\alpha)/8|^2\le\gamma_7(|\Delta|/8)^{1/7}=(8|\Delta|)^{1/7}<S .
\]
It generates $K$ since there is no proper intermediate field.
After translation by an integer and a possible change of sign its monic polynomial $P$ has second coefficient $t=-\operatorname{Tr}(\alpha)\in\{0,1,2,3,4\}$.
For $t=0$ we may also take the coefficient of $T^5$ nonnegative.

Write $P(T-t/8)=\sum_{j=0}^8 b_jT^{8-j}$.
The roots have sum zero and sum of squared absolute values less than $S$.
On the circle $|T|^2=R$ the mean squared distance from $T$ to these roots is at most $R+S/8$.
Applying the arithmetic--geometric mean inequality to the squared distances and then averaging the product over the circle gives
\[
 \sum_{j=0}^8 b_j^2R^{8-j}\le (R+S/8)^8.
\]
For a bound on $b_j$ take $R=S(8-j)/(8j)$ when $2\le j\le7$
and $R=0$ for the constant term.
The second and third power sums also give $2|b_2|\le S$ and $3|b_3|\le S^{3/2}$.
Write $P(T)=\sum_{j=0}^8 a_j T^{8-j}$. Once $a_0,\ldots,a_{j-1}$
are chosen, $b_j=a_j+u_j$ with
\[
 8^ju_j=\sum_{i<j}8^i\binom{8-i}{j-i}(-t)^{j-i}a_i .
\]
For $2\le j\le8$ let $M_j$ be one plus the floor of the best of the
individual upper bounds for $|b_j|$ just given. Thus $|b_j|<M_j$.
As $|u_j-\operatorname{trunc}(u_j)|<1$ for truncation towards zero,
the closed interval $|a_j+\operatorname{trunc}(u_j)|\le M_j$ suffices.
We then impose the sign convention and the strict bound $|b_j|<M_j$.
For each of the six positive values
of $R$ the code rejects a prefix through $a_n$ if
\[
 \sum_{j=0}^n \lfloor 16|b_j|\rfloor^2
 \left\lfloor\frac{10^{10} R^{8-j}}{(R+S/8)^8}\right\rfloor
 >256\cdot10^{10}.
\]
Rounding down and omitting the terms with $j>n$ can only decrease the sum.

\paragraph{Local conditions.}
We restrict these choices using characteristic polynomials of multiplication by local integers.
At $2$ enumerate all coefficients modulo $8$ in the two integral power bases for $\sqrt[3]2,\sqrt[5]2$ and multiply the polynomials from the two components.
At $3$ an unramified component of degree $d$ gives an irreducible polynomial of degree $r\mid d$ raised to the power $d/r$.
At $5$ and $7$ each totally ramified degree $d$ contributes $(T-u)^d$ over the residue field, by filtering the local ring modulo the prime by powers of its maximal ideal.
Taking all products for the indicated degree patterns gives $58\,656$ possibilities modulo $8$, $3288$ modulo $3$, $315$ or $125$ modulo $5$ according as $b=4$ or $6$, and $448$ or $49$ modulo $7$ according as $c=5$ or $7$.
For each coefficient we take every simultaneous residue class modulo
$840=8\cdot3\cdot5\cdot7$ compatible with the preceding coefficients.
We can discard $a_8=0$ since $P$ is irreducible.

\paragraph{A filter using the known coefficients.}
We can sometimes rule out the first $n$ coefficients before choosing the rest.
For $4\le n\le8$, differentiating the centered polynomial $8-n$ times removes every term with index $j>n$.
Normalize the resulting polynomial to be monic.
Its roots have sum of squared absolute values at most $n(n-1)S/56$.
Indeed for any $d$ roots of sum zero let $A$ be their diagonal matrix and $u=(1,\ldots,1)^t/\sqrt d$.
The compression to $u^\perp$ has characteristic polynomial $u^*\operatorname{adj}(TI-A)u$, the monic derivative.
Its squared Frobenius norm is
$\|A\|_F^2-\|Au\|^2-\|A^*u\|^2+|u^*Au|^2=(1-2/d)\|A\|_F^2$.
This bounds the sum of the squared eigenvalue moduli by unitary triangularization. Iteration gives the claim.

Divide the roots of the degree-$n$ polynomial by $\rho=\sqrt{S(n-1)/56}$, giving roots $w_i$ with $\sum|w_i|^2\le n$.
Starting with coefficients $x_j=b_j\binom nj/(\binom8j\rho^j)$, replace them simultaneously by
\[
 x_j^2+2\sum_{k=1}^{\min(j,n-j)}(-1)^k x_{j-k}x_{j+k}.
\]
Multiplication at $T$ and $-T$ shows that this replaces each root by the negative of its square.
The initial bounds on $|x_j|$ are $\binom nj$ by the elementary symmetric mean inequality.
After each of four rounds, with $m=1,2,4,8$ respectively, the bound for coefficient $j$ is
\[
 \max_{\max(1,j)\le k\le n}\binom kj (n/k)^{mj}.
\]
Indeed, maximize the $j$th elementary symmetric function of the $s_i^m$ for $s_i\ge0$ with $\sum s_i=n$, taking as few positive coordinates as possible.
For two positive coordinates $a,b$ of fixed sum, the expression is $A+B(a^m+b^m)+C(ab)^m$ with $B,C\ge0$.
It is convex in $ab$, since expanding $a^m+b^m$ gives a sum of nonnegative multiples of powers of $(a+b)^2-4ab$.
Unequal positive coordinates would therefore allow $ab=0$ at the same maximum. Thus the positive coordinates are equal.

All coefficient bounds are computed with integers and rationals.
In these four searches $M_j\le8001$. The initial errors are at most
$2^{-35}+10^4\,2^{-51}$, from truncating the scaled coefficients
and their multipliers, respectively, since $|b_j|<10^4$.
Given absolute bounds $B_i$ and errors $E_i$ before a round, the new errors are at most
$2^{-s}+\sum_{i+k=2j} E_i(2B_k+E_k)$ by expanding the products, where $s=35$ for the first three rounds and $25$ for the last.
Only violations exceeding these errors cause rejection.

\paragraph{Exact exclusions.}
For each remaining polynomial use
\[
 \operatorname{disc}P=\Delta I^2,\qquad I=[\mathcal O_K:\mathbb Z[\alpha]].
\]
Thus $-7\operatorname{disc}P$ must be a square even modulo each prime from $11$ through $131$, allowing zero.
At $3$ we can first require $9\mid P(r)$ whenever $P(r)\equiv P'(r)\equiv0\bmod3$.
Indeed at least two roots are congruent to $r$ and the splitting field is unramified.
For each survivor of the modular tests, compute $\operatorname{disc}P$ as a trace determinant and require $\operatorname{disc}P/\Delta$ to be a positive integer square.
A rational root or an explicit cubic divisor also excludes $P$.

At each of $2,5,7$ and for each residue $r$, take the negative slopes of the Newton polygon of $P(T+r)$.
A side of width $n$ and drop $h$ accounts for $n$ roots of valuation $h/n$ after translation.
Each totally ramified component of degree $d$ contributes all $d$ roots to one side for one $r$, with $dh/n$ integral.
We require such an assignment of the local degrees. At $3$ all slopes must be integral.

Two further tests suffice to exclude the remaining polynomials.
First, if $q\mid I$ and $q\nmid70$, take any integral $H$ with $H^8=0\bmod(q,P)$.
Then $H(\alpha)\in q\mathcal O_K$ since $\mathcal O_K/q$ is reduced.
Thus $q^j$ divides $\operatorname{Tr}(H(\alpha)^j)$ for every $j\ge1$.
We try remainders of $T^{q^m}-T$ modulo $(q,P)$, checking the eighth power before using $1\le j\le8$.

Second, at a ramified prime $q$ we may translate each residue class by any of its lifts modulo $q^2$.
If every side above has $\gcd(n,h)=1$, each gives a single component, since the denominator forces degree at least $n$.
For its translated root $\beta$ the elements $\beta^j/q^{\lfloor jh/n\rfloor}$, $0\le j<n$, form an integral basis, since their valuations are distinct modulo $\mathbb Z$ and lie in $[0,1)$.
Indeed, a linear combination is integral exactly when every coefficient
is integral. Relative to the power basis this contributes
$\sum_{j=0}^{n-1}\lfloor jh/n\rfloor=(n-1)(h-1)/2$ to $v_q(I)$.
By the discriminant formula for a product we must add the resultant valuations between components.
These vanish across residue classes. Within one class, two sides $(n,h),(n',h')$ contribute $\min(n'h,nh')$, since their slopes differ.
The sum must equal the value of $v_q(I)$ from the discriminants.

\paragraph{Results.}
We completed the enumeration for all four discriminants and reproduced the following counts in a second full run.
The columns count polynomials after the modular tests, the exact discriminant test, the tests for roots in $[-12,12]$ and local slopes, and all tests, respectively.
\[
\begin{array}{cc|rrrr}
 b&c&\text{Modular}&\text{Discriminant}&\text{Local}&\text{Final}\\ \hline
 4&5&325&32&1&0\\
 4&7&6\,915&363&15&0\\
 6&5&13\,611&506&278&0\\
 6&7&321\,743&4\,403&944&0
\end{array}
\]

For $(b,c)=(6,7)$ there are $14,41,26,53,22$ admissible pairs $(a_2,a_3)$ for $t=0,1,2,3,4$, respectively.
We enumerated $a_4,\ldots,a_8$ again for each pair. The $156$ batches reproduced all $321\,743$ polynomials in the same order within each batch.

As a separate check, PARI/GP found $2\,682$ irreducible polynomials among the $4\,403$ that passed the discriminant test, before the local tests.
None generated a field of discriminant $-2^6 5^6 7^7$.
The programs in \texttt{computations/octic} are \texttt{even/run.py} for the enumeration, \texttt{next/checksaved.py} for the exact tests on the saved rows and \texttt{even-audit/audit\_saved.py} for the PARI/GP check.

If $y$ were even, the minimal polynomial of the generator constructed above would survive all the tests in one of the four cases. The last column excludes this possibility, proving Proposition~\ref{prop:even}.
\bibliographystyle{plain}
\bibliography{references}

\begin{thebibliography}{10}

\bibitem{f37BR}
A.~I. Badulescu and D.~Renard.
\newblock Unitary dual of {$\mathrm{GL}(n)$} at archimedean places and global
  {Jacquet--Langlands} correspondence.
\newblock {\em Compos. Math.}, 146(5):1115--1164, 2010.

\bibitem{BR35}
Matthew Baker and Joseph Rabinoff.
\newblock The skeleton of the {Jacobian}, the {Jacobian} of the skeleton, and
  lifting meromorphic functions from tropical to algebraic curves.
\newblock {\em Int. Math. Res. Not. IMRN}, 2015(16):7436--7472, 2015.

\bibitem{BDMTV34}
Jennifer~S. Balakrishnan, Netan Dogra, J.~Steffen M{\"u}ller, Jan Tuitman, and
  Jan Vonk.
\newblock Explicit {Chabauty--Kim} for the split {Cartan} modular curve of
  level {$13$}.
\newblock {\em Ann. of Math. (2)}, 189(3):885--944, 2019.

\bibitem{BBF35}
Michael~A. Bennett, Carmen Bruni, and Nuno Freitas.
\newblock Sums of two cubes as twisted perfect powers, revisited.
\newblock {\em Algebra Number Theory}, 12(4):959--999, 2018.

\bibitem{odd45-BS}
Michael~A. Bennett and Samir Siksek.
\newblock Differences between perfect powers: prime power gaps.
\newblock {\em Algebra Number Theory}, 17(10):1789--1846, 2023.

\bibitem{f37BVY}
Michael~A. Bennett, Vinayak Vatsal, and Soroosh Yazdani.
\newblock Ternary {Diophantine} equations of signature {$(p,p,3)$}.
\newblock {\em Compos. Math.}, 140(6):1399--1416, 2004.

\bibitem{BCDT34}
Christophe Breuil, Brian Conrad, Fred Diamond, and Richard Taylor.
\newblock On the modularity of elliptic curves over {$\mathbb{Q}$}: {Wild}
  {$3$}-adic exercises.
\newblock {\em J. Amer. Math. Soc.}, 14(4):843--939, 2001.

\bibitem{BD35}
Christophe Breuil and Fred Diamond.
\newblock Formes modulaires de {Hilbert} modulo {$p$} et valeurs d'extensions
  entre caract\`eres galoisiens.
\newblock {\em Ann. Sci. \'Ec. Norm. Sup\'er. (4)}, 47(5):905--974, 2014.

\bibitem{BC35}
Olivier Brinon and Brian Conrad.
\newblock {CMI} summer school notes on {$p$}-adic {Hodge} theory, 2009.
\newblock \href{https://math.stanford.edu/~conrad/papers/notes.pdf}{Lecture
  notes of 24 June 2009}.

\bibitem{odd45-BMS}
Yann Bugeaud, Maurice Mignotte, and Samir Siksek.
\newblock Classical and modular approaches to exponential {Diophantine}
  equations {I}. {Fibonacci} and {Lucas} perfect powers.
\newblock {\em Ann. of Math. (2)}, 163(3):969--1018, 2006.

\bibitem{CGKV457}
Pedro-Jos{\'e} Cazorla~Garc{\'i}a, Angelos Koutsianas, and Lucas
  Villagra-Torcomian.
\newblock The generalized {Fermat} equation {$Ax^2+By^r=Cz^p$} and
  applications.
\newblock \href{https://arxiv.org/abs/2605.02632v1}{arXiv:2605.02632v1}, 2026.

\bibitem{Ces457}
K{\k e}stutis {\v C}esnavi{\v c}ius.
\newblock The {$\ell$}-parity conjecture over the constant quadratic extension.
\newblock {\em Math. Proc. Cambridge Philos. Soc.}, 165(3):385--409, 2018.

\bibitem{DDT34}
Henri Darmon, Fred Diamond, and Richard Taylor.
\newblock {Fermat}'s last theorem.
\newblock In {\em Current Developments in Mathematics, 1995}, pages 1--157.
  International Press, Cambridge, MA, 1995.
\newblock Numbering follows the
  \href{https://wstein.org/edu/Fall2003/252/references/darmon-diamond-taylor/Darmon-Diamond-Taylor-Fermats_Last_Theorem.pdf}{version
  of 24 May 2000}.

\bibitem{DG}
Henri Darmon and Andrew Granville.
\newblock On the equations {$z^m=F(x,y)$} and {$Ax^p+By^q=Cz^r$}.
\newblock {\em Bull. London Math. Soc.}, 27(6):513--543, 1995.

\bibitem{Dem35}
Lassina Demb\'el\'e.
\newblock Explicit computations of {Hilbert} modular forms on
  {$\mathbb{Q}(\sqrt{5})$}.
\newblock {\em Experiment. Math.}, 14(4):457--466, 2005.

\bibitem{f37DV}
Lassina Demb{\'e}l{\'e} and John Voight.
\newblock Explicit methods for {Hilbert} modular forms.
\newblock In {\em Elliptic Curves, {Hilbert} Modular Forms and {Galois}
  Deformations}, Advanced Courses in Mathematics -- CRM Barcelona, pages
  135--198. Birkh{\"a}user, Basel, 2013.

\bibitem{DDMM35}
Tim Dokchitser, Vladimir Dokchitser, C\'eline Maistret, and Adam Morgan.
\newblock Arithmetic of hyperelliptic curves over local fields.
\newblock {\em Math. Ann.}, 385(3--4):1213--1322, 2023.

\bibitem{DDM457}
Tim Dokchitser, Vladimir Dokchitser, and Adam Morgan.
\newblock Tate module and bad reduction.
\newblock {\em Proc. Amer. Math. Soc.}, 149(4):1361--1372, 2021.

\bibitem{f37Elk}
Noam~D. Elkies.
\newblock {Shimura} curves for level-{$3$} subgroups of the {$(2,3,7)$}
  triangle group and some other examples.
\newblock In {\em Algorithmic Number Theory ({ANTS-VII})}, volume 4076 of {\em
  Lecture Notes in Computer Science}, pages 302--316, Berlin, 2006. Springer.

\bibitem{FK23}
Nuno Freitas and Alain Kraus.
\newblock On the symplectic type of isomorphisms of the {$p$}-torsion of
  elliptic curves.
\newblock {\em Mem. Amer. Math. Soc.}, 277(1361):v+105, 2022.

\bibitem{FLS35}
Nuno Freitas, Bao~V. Le~Hung, and Samir Siksek.
\newblock Elliptic curves over real quadratic fields are modular.
\newblock {\em Invent. Math.}, 201(1):159--206, 2015.

\bibitem{FNS34}
Nuno Freitas, Bartosz Naskr{\k{e}}cki, and Michael Stoll.
\newblock The generalized {Fermat} equation with exponents {$2,3,n$}.
\newblock {\em Compos. Math.}, 156(1):77--113, 2020.

\bibitem{SGA35}
Alexander Grothendieck.
\newblock Mod\`eles de {N\'eron} et monodromie.
\newblock In {\em Groupes de monodromie en g\'eom\'etrie alg\'ebrique {I}
  ({SGA} 7 {I})}, volume 288 of {\em Lecture Notes in Mathematics}, pages
  313--523. Springer, Berlin, 1972.
\newblock Expos\'e {IX}.

\bibitem{Jaswal257}
Manvir Jaswal.
\newblock The generalized {Fermat} equation {$x^2+y^5=z^7$}.
\newblock \href{https://hexagonmath.org/pdf/2610.00153v1}{Preprint, Hexagon
  2610.00153}, 2026.

\bibitem{KT35}
Chandrashekhar~B. Khare and Jack~A. Thorne.
\newblock Automorphy of some residually {$S_5$} {Galois} representations.
\newblock {\em Math. Z.}, 286(1--2):399--429, 2017.

\bibitem{KL7}
O.~Kihel and C.~Levesque.
\newblock On a few {D}iophantine equations related to {F}ermat's last theorem.
\newblock {\em Canad. Math. Bull.}, 45(2):247--256, 2002.

\bibitem{f37Knightly}
Andrew Knightly.
\newblock Counting locally supercuspidal newforms.
\newblock {\em Essent. Number Theory}, 4(2):349--438, 2025.

\bibitem{KM35}
Abhinav Kumar and Ronen~E. Mukamel.
\newblock Real multiplication through explicit correspondences.
\newblock {\em LMS J. Comput. Math.}, 19(suppl. A):29--42, 2016.

\bibitem{Lelkes}
{\'A}d{\'a}m~D{\'a}niel Lelkes.
\newblock Small zero divisors in maximal orders of {$M_n(\mathbb Q)$}.
\newblock BSc thesis, Budapest University of Technology and Economics, 2012.
\newblock \href{https://homepages.math.uic.edu/~alelkes/thesis.pdf}{Thesis}.

\bibitem{f37LR}
{\'A}lvaro Lozano-Robledo.
\newblock On the field of definition of {$p$}-torsion points on elliptic curves
  over the rationals.
\newblock {\em Math. Ann.}, 357(1):279--305, 2013.

\bibitem{f37Martin}
Kimball Martin.
\newblock The basis problem revisited.
\newblock {\em Trans. Amer. Math. Soc.}, 373(7):4523--4559, 2020.

\bibitem{Maz34}
Barry Mazur.
\newblock Modular curves and the {Eisenstein} ideal.
\newblock {\em Publ. Math. Inst. Hautes \'Etudes Sci.}, 47:33--186, 1977.

\bibitem{Mih34}
Preda Mih{\u{a}}ilescu.
\newblock Primary cyclotomic units and a proof of {Catalan}'s conjecture.
\newblock {\em J. Reine Angew. Math.}, 572:167--195, 2004.

\bibitem{MilAV}
James~S. Milne.
\newblock Abelian varieties.
\newblock \href{https://www.jmilne.org/math/xnotes/AVs.pdf}{Revised notes},
  2022.

\bibitem{PVT35}
Ariel Pacetti and Lucas Villagra~Torcomian.
\newblock On the generalized {Fermat} equation of signature {$(5,p,3)$}, 2025.
\newblock \href{https://arxiv.org/abs/2512.17845v1}{arXiv:2512.17845v1}.

\bibitem{Poonen35}
Bjorn Poonen.
\newblock Some {Diophantine} equations of the form {$x^n+y^n=z^m$}.
\newblock {\em Acta Arith.}, 86(3):193--205, 1998.

\bibitem{PSS37}
Bjorn Poonen, Edward~F. Schaefer, and Michael Stoll.
\newblock Twists of {$X(7)$} and primitive solutions to {$x^2+y^3=z^7$}.
\newblock {\em Duke Math. J.}, 137(1):103--158, 2007.

\bibitem{Putz}
Piet Hein~Casper Putz.
\newblock {\em Enumeration of local and global {\'e}tale algebras applied to
  generalized {Fermat} equations}.
\newblock PhD thesis, Vrije Universiteit Amsterdam, 2024.
\newblock \href{https://doi.org/10.5463/thesis.832}{doi:10.5463/thesis.832}.

\bibitem{Ray35}
Michel Raynaud.
\newblock Sch\'emas en groupes de type {$(p,\ldots,p)$}.
\newblock {\em Bull. Soc. Math. France}, 102:241--280, 1974.

\bibitem{Ribet457}
Kenneth~A. Ribet.
\newblock On the equation {$a^p+2^\alpha b^p+c^p=0$}.
\newblock {\em Acta Arith.}, 79(1):7--16, 1997.

\bibitem{Roz7}
Piotr~T. R{\'o}{\.z}a{\'n}ski.
\newblock A proof of the {Beal} conjecture under {Baker}'s explicit {$abc$}
  inequality.
\newblock \href{https://hexagonmath.org/pdf/2612.00637v3}{Preprint, version 3,
  Hexagon 2612.00637}, 2026.

\bibitem{f37Sch}
Edward~F. Schaefer.
\newblock Computing a {Selmer} group of a {Jacobian} using functions on the
  curve.
\newblock {\em Math. Ann.}, 310(3):447--471, 1998.
\newblock \href{https://arxiv.org/abs/1507.08325}{Corrected version,
  arXiv:1507.08325}.

\bibitem{Sch35}
Ralf Schmidt.
\newblock Some remarks on local newforms for {$\mathrm{GL}(2)$}.
\newblock {\em J. Ramanujan Math. Soc.}, 17(2):115--147, 2002.

\bibitem{f37Serre}
Jean-Pierre Serre.
\newblock {\em Local Fields}, volume~67 of {\em Graduate Texts in Mathematics}.
\newblock Springer, New York, 1979.
\newblock Translated by Marvin Jay Greenberg.

\bibitem{ST68}
Jean-Pierre Serre and John Tate.
\newblock Good reduction of abelian varieties.
\newblock {\em Ann. of Math. (2)}, 88(3):492--517, 1968.

\bibitem{ST7}
Joseph~H. Silverman and John~T. Tate.
\newblock {\em Rational Points on Elliptic Curves}.
\newblock Springer, second edition, 2015.

\bibitem{Skinner}
Christopher Skinner.
\newblock A note on the {$p$}-adic {Galois} representations attached to
  {Hilbert} modular forms.
\newblock {\em Doc. Math.}, 14:241--258, 2009.

\bibitem{f37JLnotes}
{Stanford Number Theory Learning Seminar}.
\newblock The {Jacquet--Langlands} correspondence for {$\mathrm{GL}_2$}, 2014.
\newblock
  \href{https://math.stanford.edu/~conrad/JLseminar/Notes/L20.pdf}{Lecture 20,
  23 April 2014}.

\bibitem{Stein23}
William~A. Stein.
\newblock {\em Modular Forms, a Computational Approach}, volume~79 of {\em
  Graduate Studies in Mathematics}.
\newblock American Mathematical Society, Providence, RI, 2007.

\bibitem{odd45-descent}
Michael Stoll.
\newblock Implementing {$2$}-descent for {Jacobians} of hyperelliptic curves.
\newblock {\em Acta Arith.}, 98(3):245--277, 2001.

\bibitem{odd45-disk}
Michael Stoll.
\newblock On the number of rational squares at fixed distance from a fifth
  power.
\newblock {\em Acta Arith.}, 125(1):79--88, 2006.

\bibitem{Suth23}
Andrew~V. Sutherland.
\newblock Divisors and the {Weil} pairing.
\newblock {MIT} 18.783, Elliptic Curves, 2025.
\newblock
  \href{https://ocw.mit.edu/courses/18-783-elliptic-curves-fall-2025/mit18_783_f25_lec23.pdf}{Lecture
  23, 4 December 2025}.

\bibitem{odd45-PARI}
{The PARI Group}.
\newblock {\em User's Guide to {PARI/GP}, versions 2.19.0 and 2.19.1}.
\newblock Universit\'e de Bordeaux, 2026.
\newblock \href{https://pari.math.u-bordeaux.fr/doc.html}{Documentation}.

\bibitem{f37Lang}
Jack~A. Thorne.
\newblock Automorphy of some residually dihedral {Galois} representations.
\newblock {\em Math. Ann.}, 364(1--2):589--648, 2016.

\bibitem{f37Voi}
John Voight.
\newblock {\em Quaternion Algebras}, volume 288 of {\em Graduate Texts in
  Mathematics}.
\newblock Springer, Cham, 2021.

\bibitem{f37Wei}
Jared Weinstein.
\newblock {Hilbert} modular forms with prescribed ramification.
\newblock {\em Int. Math. Res. Not. IMRN}, 2009(8):1388--1420, 2009.

\bibitem{ZhouCode}
Zhong-Peng Zhou.
\newblock {\emph{fermat-odd-part-bounds}}.
\newblock GitHub repository.
\newblock \url{https://github.com/zpzhou-research/fermat-odd-part-bounds}.

\bibitem{Zhou13}
Zhong-Peng Zhou.
\newblock Primitive solutions to {$x^2+y^3=z^{13}$} via descent on twists of
  {$X(13)$}.
\newblock \href{https://hexagonmath.org/2612.10598}{Preprint, Hexagon
  2612.10598}, 2026.

\end{thebibliography}
\end{document}